\documentclass{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[cal=euler]{mathalpha}
\usepackage{cochineal}
\usepackage{booktabs,microtype,enumitem,array,tabularx}
\usepackage{hyperref}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{graphicx}
\usepackage{placeins}

\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\KL}{D}

\DeclareMathOperator{\Cov}{Cov}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{P}

\newcommand{\N}{\mathbb{N}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\dif}{\,\mathrm{d}}

\newcommand{\Aix}{\mathcal{A}}  
\newcommand{\Clk}{C}  
\newcommand{\Lib}{\mathcal{L}}  
\newcommand{\cPS}{\mathcal{S}_{\mathrm{ps}}}  

\providecommand{\F}{\mathcal{F}}

\title{The price of anticipation: stopping at any random time}
\author{Akshay Balsubramani \\ {\small \texttt{akshay@vac.bio}}}
\date{}
\usepackage{xcolor}
\newcommand{\authcmt}[2]{\textcolor{#1}{#2}}
\newcommand{\akshay}[1]{\authcmt{red}{[AB: #1]}}
\newcommand{\vac}[1]{\authcmt{blue}{[VAC: #1]}}
\providecommand{\todo}[1]{}
\providecommand{\dd}{\mathrm{d}}

\providecommand{\N}{\mathbb{N}}

\providecommand{\E}{\mathbb{E}}

\providecommand{\Cov}{\mathrm{Cov}}

\providecommand{\citep}{\cite}
\providecommand{\cite}{\cite}

\providecommand{\citeauthor}{\cite}
\providecommand{\citeyear}{\cite}

\makeatletter
\@ifundefined{argmax}{\DeclareMathOperator*{\argmax}{arg\,max}}{}
\@ifundefined{argmin}{}{}
\@ifundefined{diam}{}{}
\@ifundefined{esssup}{\DeclareMathOperator*{\esssup}{ess\,sup}}{}
\@ifundefined{essinf}{}{}
\@ifundefined{Hcond}{}{}
\@ifundefined{rank}{}{}
\@ifundefined{sign}{}{}
\@ifundefined{Tr}{}{}
\@ifundefined{conjecture}{}{}
\@ifundefined{problem}{}{}
\@ifundefined{assumption}{}{}
\@ifundefined{condition}{}{}
\@ifundefined{question}{}{}
\makeatother

\providecommand{\cF}{\mathcal{F}}

\providecommand{\cO}{\mathcal{O}}

\providecommand{\cS}{\mathcal{S}}

\allowdisplaybreaks[2]
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}%
}

\makeatletter
\def\bvapx@title{}
\AtBeginDocument{\providecommand{\phantomsection}{}}
\let\bvapx@maketitle\maketitle
\def\maketitle{\global\let\bvapx@title\@title\bvapx@maketitle}
\newcommand{\appendixtitle}{%
  \clearpage
  \suppressfloats[t]%
  \phantomsection
  \begin{center}
    {\LARGE\bfseries Appendices\ifx\bvapx@title\@empty\else\space to ``\bvapx@title''\fi\par}%
  \end{center}
  \vspace{1.5\baselineskip}%
}
\makeatother

\newcommand{\appendixstatementnumbers}{\counterwithin{theorem}{subsection}\renewcommand{\theHtheorem}{\theHsubsection.\arabic{theorem}}}

\makeatletter
\newcommand{\appendixletterskipI}{\renewcommand{\thesection}{\ifnum\value{section}>8 \@Alph{\numexpr\value{section}+1\relax}\else\@Alph{\value{section}}\fi}}
\makeatother

\graphicspath{{figures/}}
\usepackage{longtable}
\newcommand{\rowrule}{\noalign{\vskip\aboverulesep\hrule height\lightrulewidth\nobreak\vskip\belowrulesep\nobreak}}
\usepackage{tikz}
\makeatletter\@beginparpenalty=10000\makeatother 

\providecommand{\akshay}[1]{}\renewcommand{\akshay}[1]{}\providecommand{\vac}[1]{}\renewcommand{\vac}[1]{}
\begin{document}
\maketitle\enlargethispage{\baselineskip}

\begin{abstract}
Doob's optional stopping theorem keeps a bounded fair game fair at every stopping time, a time decided by the past alone.
Results are often reported at other times: the look with the most evidence, the last visit above a level, the step before a loss.
We set out the theory at every finite random time in discrete time, with Doob's theorem as the case of a stopping time.
The conditional law of the time given the information at each step determines a clock and a nonnegative martingale $M$ with $M_0=1$.
This pair gives the expectation of every adapted process integrable at the time.
Doob's bound for a nonnegative supermartingale $N$ holds at the time for $N/M$, from the start and from every interim look.
His equality holds for every bounded martingale exactly when $M\equiv1$, as at every stopping time.
The expected logarithm of $M$ at the time is the price of anticipation: the largest expected log-wealth of a bet placed without knowledge of the time and cashed there.
It is below one nat for every random time, but no smaller bound holds.
With finitely many steps and paths, the mutual information between the time and the path is the sum of this price, a revision by the later path and a clock alignment.
The revision vanishes exactly when Doob's equality also holds given the information at the time.
The price and the revision add up to the divergence from the nearest randomized stopping time.
We classify the common random times and price the reporting rules in use.
\end{abstract}

\section{Introduction}\label{sec:intro}

Sequential tests, confidence sequences and online experiments rest on Doob's optional stopping theorem~\cite{doob1953stochastic}: a nonnegative supermartingale started at one, such as the wealth of a bettor at fair odds, has mean at most one at every stopping time, a time decided by the past alone~\cite{ramdas2025hypothesis}.
Many reports come at other times: the look with the most evidence, the last look above a threshold, the look before a loss.
The theorem is silent about these times, at which its conclusion can fail.

Bet one unit on a fair coin tossed between two looks: the wealth is $1$ at the first look and $2$ or $0$ at the second.
Its mean is one at every stopping time.
Reported at the second look after a win and at the first after a loss, it averages $3/2$.
This excess can be divided out.
Before the toss the report waits for the second look with probability $\tfrac12$, which a win raises to $1$.
The new value is $2$ times the old, so the wealth $2$ divided by $2$ is $1$, the wealth reported after a loss.
Every random time has such a ratio at each step.
The product of the ratios up to a step is the \emph{factor} $M$.

Doob's theorem has a form at every random time $\tau$.
At step $t$, let $H_t$ be the conditional probability, given the information at $t$ and no earlier report, that the report comes now.
Stopping with these probabilities is a randomized stopping rule.
The \emph{clock} $\Clk_t$ is the probability, given the path, that this rule has stopped by step $t$.
The rule and the report differ by a weight on the paths, the factor, a nonnegative martingale with $M_0=1$: once each path is weighted by $M_t$, a stop of the rule at step $t$ is as likely as a report there, whatever has happened by then.
In the coin bet the rule stops at the second look after a win with probability $\tfrac12$, the report comes there for certain, and the factor is $2$.
Every adapted process $V$ with $\E|V_\tau|<\infty$ and every nonnegative supermartingale $N$ then satisfy
\begin{equation}\label{eq:intro-main}
  \E[V_\tau]=\E\Bigl[\sum_{t\ge1}V_t\,M_t\,(\Clk_t-\Clk_{t-1})\Bigr],
  \qquad
  \E\Bigl[\frac{N_\tau}{M_\tau}\Bigr]\le\E[N_0]
\end{equation}
and the inequality holds from every interim look: at a stopping time $\sigma$, given the information at $\sigma$ and no earlier report, the conditional mean of $N_\tau/M_\tau$ is at most $N_\sigma/M_\sigma$ (Theorem~\ref{thm:main}).
The clock and the factor determine the joint law of $\tau$ and the path up to $\tau$, and with it the law of $V_\tau$ for every adapted process $V$.
When $\tau$ is itself a stopping time, the factor is identically one, the clock jumps from zero to one at $\tau$, and the inequality is Doob's.
Table~\ref{tab:doob} sets each statement for stopping times beside its form at every random time.

For a bounded martingale $B$ with limit $B_\infty$ Doob's theorem is an equality, in two forms.
In the mean it reads $\E[B_\tau]=\E[B_0]$, which holds for every such $B$ if and only if $M\equiv1$; the times with $M\equiv1$ are the pseudo-stopping times of~\cite{NY05}.
Given the information $\cF_\tau$ it reads $\E[B_\infty\mid\cF_\tau]=B_\tau$, which holds for every such $B$ if and only if $\tau$ is a randomized stopping time, one that reads nothing later than itself (Theorem~\ref{thm:conditional}).
Every randomized stopping time is also a pseudo-stopping time.
The last time at which an adapted event holds keeps neither form, unless it is a stopping time (Section~\ref{sec:honest}).

At a time with $M\not\equiv1$ the factor sets a price.
Among all bets placed without knowledge of $\tau$ and cashed there, the factor itself has the largest expected log-wealth.
This value $\E[\log M_\tau]$, the average logarithm of the factor at the report, is the price of anticipation, the \emph{anticipation debt} of the time.
In the coin bet it is $\tfrac12\log2\approx0.347$ in nats, the unit of natural logarithms.
For every random time in discrete time it is below one nat, a factor of $e$ in the geometric mean of the wealth, and no smaller bound holds (Section~\ref{sec:debt}).
Expected wealth has no such bound and can be infinite.

The debt matters where evidence is reported.
An \emph{e-value} is a nonnegative statistic with mean at most one under the null hypothesis.
Averages of e-values draw their guarantee from this bound, while products draw theirs from the same bound given the earlier values.
At a time with $M\not\equiv1$ the mean of a bettor's wealth can exceed one, so these guarantees are lost.
Two rules restore the bound without knowledge of the law of the time: divide the reported value by the number of looks planned in advance, or report one less than the square root of the largest value so far (Section~\ref{sec:evidence}, Table~\ref{tab:report}).
A test that rejects when the wealth reaches $1/\delta$ needs no correction, because Ville's inequality~\cite{ville1939b} bounds the whole path.
A $p$-value recomputed at each look has no such protection, even at a stopping time (Section~\ref{sec:reporting-rules}).

The debt is also one of three parts of the information that the time shares with the path.
At a finite horizon on a finite path space, the mutual information between the two is the sum of the debt, a revision and a clock alignment (Section~\ref{sec:ledger}).
The revision measures the information that the path after the report adds about when it came.
The alignment measures the information that the clock reads from the path up to the report.
In the coin bet the three are $\tfrac12\log2$, $\tfrac12\log2$ and $0$.
The debt vanishes exactly when Doob's theorem holds in the mean, while the revision vanishes exactly when it holds conditionally.
Their sum is the divergence from $\tau$ to the nearest randomized stopping time.
At a stopping time the clock alignment is the whole information.

Figure~\ref{fig:typology} sorts the common families of random times by the form of Doob's theorem kept by each, and shows the debt of common reports.
We compute the debt for reporting rules in use and for model searches that report the first model with the best score, and we compare a report at a stopping time with reports at the most significant look on semi-synthetic click streams built from online experiments (Section~\ref{sec:experiments}).
Choosing which analysis to report has a debt of its own, which adds to that of the time (Section~\ref{sec:choose-analysis}).
A guide on page~\pageref{app:guide} lists every formal result, sorted by question, with an example and its pages.

The clock and the factor are the discrete form of the canonical pair of~\cite{kardaras2015stochastic}, whose num\'eraire property is the inequality in~\eqref{eq:intro-main}.
In discrete time the index of Section~\ref{sec:index}, the sum of the probabilities $P(\tau=t\mid\cF_t)$ along a path, is in~\cite{blanchetscalliet2019enlargement}, with the expectation formula for bounded processes in terms of its summands.
The pair, the same formula in terms of the pair, and the debt as a relative entropy (Section~\ref{sec:best-bet}) are in our earlier preprint~\cite{balsubramani2026trajectories}.
The one-nat bound is the bound of~\cite{dawid2011insuring} on functions of the largest value of a fair bet, taken at the logarithm.
In continuous time, \cite{nikeghbali2007nonstopping} asks what Doob's theorem becomes at a random time.
This paper states the theory for discrete time in one theorem and one table.
It adds a ledger of the information between the time and the path, the nearest randomized stopping time and the debts of the common reporting rules.
Time is discrete. A first time that may never come is cut at the horizon, except where a mean is taken over the runs with a report (Proposition~\ref{prop:report-covariance}).
Continuous time enters only through honest times, the last times at which an adapted event holds.

\section{Optional stopping at every random time}
\label{sec:objects}

Time runs in steps $t=0,1,2,\ldots$, such as the looks at a data set or the rounds of a game.
The setting is a filtered probability space $(\Omega, \cF, (\cF_t)_{t\ge0},P)$, in which $\cF_t$ is the information at step $t$, the events decided by then, with the $P$-null sets in each $\cF_t$, and with $\cF_0$ trivial unless stated otherwise.
With a coin flipped between one look and the next, $\cF_t$ records the flips made before look $t$.
The walk of Figure~\ref{fig:two-look}(b) steps between the looks in the same way.
In the other examples on a walk or a sequence of signs, step $t$ shows the $t$-th sign, and $\cF_t$ includes that sign.
A process is \emph{adapted} when its value at each step is known at that step.
A \emph{martingale} is an adapted process whose expected next value, given the information so far, is its present value, as for the wealth of a bettor at fair odds.
For a \emph{supermartingale} the expected next value is at most the present one.
Logarithms are natural.

A \emph{random time} $\tau$ takes values in $\{1,2,\ldots\}$ almost surely and may depend on the whole path, that is, on all of $\cF_\infty:=\sigma(\bigcup_t\cF_t)$, and on further randomness.
We read it as the time of a report and say that the report comes at $\tau$.
It is a \emph{stopping time} if $\{\tau\le t\}\in\cF_t$ for every $t$: at each step it is known whether the report has come.
A time that can equal $0$ is moved one step later (Appendix~\ref{app:vanishing}).
At a finite horizon $\tau\le T$ almost surely.
A \emph{finite path space} has finitely many paths, the atoms of $\cF_T$ with positive probability, which together have probability one, and nothing is learned after the horizon, $\cF_t=\cF_T$ for $t\ge T$.
Table~\ref{tab:symbols} in Appendix~\ref{app:guide} lists the main symbols of the paper, with their values in the coin bet.

\subsection{A two-look report by hand}\label{sec:two-step}

The bet of the introduction shows every object of the theory (Figure~\ref{fig:two-look}(a)).
A fair coin is tossed between two looks.
The wealth is $1$ at look $1$; at look $2$ it is $2$ after a win and $0$ after a loss.
The report comes at the look with the larger wealth, so $\tau=2$ after a win and $\tau=1$ after a loss.
At look $1$ nobody knows if this is the look to report, so $\tau$ is not a stopping time.

A randomized stopping rule can imitate the report without foreknowledge of the toss.
At look $1$ the report comes now with probability $\tfrac12$, and the rule stops there with probability $\tfrac12$.
After a win the report comes at look $2$, and a rule that is still waiting stops there.
After a loss the report has passed, and a rule that is still waiting never stops.
The clock is the probability that the rule has stopped: $\Clk_1=\tfrac12$ at look $1$; at look $2$ it is $\Clk_2=1$ after a win and $\Clk_2=\tfrac12$ after a loss.

The factor records the information that the toss reveals about the report.
Before the toss, the probability that no report came at look $1$ is $\tfrac12$.
The toss moves it to $1$ after a win and to $0$ after a loss.
The factor is the ratio of the new value to the old: $M_2=2$ after a win and $M_2=0$ after a loss, with $M_1=1$ at look $1$, where nothing has been revealed.
Here it is the fair bet itself.
The factor makes up the difference between the rule and the report.
After a win the report always comes at look $2$ while the rule stops there with probability $\tfrac12$, and $2\cdot\tfrac12=1$.

The mean reported wealth is $\tfrac12\cdot2+\tfrac12\cdot1=\tfrac32$, while the reported wealth divided by the factor is $1$ on both paths.
The logarithm of the factor at the report is $\log2$ after a win and $0$ after a loss.
Its mean, $\tfrac12\log2\approx0.347$ nats, is the debt of this report.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{clock_and_factor.pdf}
\caption{\textbf{A clock and a factor turn a report into a stopping rule under a change of weights.}
(a) The two-look report.
Each node shows the wealth, the clock $\Clk$ and the factor $M$ at a look, and an orange frame marks the nodes at which the report comes on some path.
On both paths the reported wealth divided by the factor is $1$.
(b) Three looks at a walk with a fair step of $+1$ or $-1$ between them.
The report comes at the last look at which the walk is highest, named at the right of each path.
At the step into a look, the factor rises if the step raises the probability that no report has come before that look, and falls if the step lowers this probability.}
\label{fig:two-look}
\end{figure}

\subsection{The clock and the factor}

For any random time, the clock and the factor come from the conditional law of the time given the information so far.
The \emph{density field} $\alpha_t(\theta):=\PP(\tau=\theta\mid\cF_t)$ is a nonnegative martingale in $t$ for each $\theta\ge1$, with initial value $\alpha_0(\theta)=\PP(\tau=\theta)$.
Given the information at $t$, let $S_t$ be the probability that the report comes after $t$, and $\widetilde S_t$ that it has not come before $t$.
\begin{equation}
  S_t := \PP(\tau > t \mid \cF_t) = \sum_{\theta > t} \alpha_t(\theta),
  \qquad
  \widetilde S_t := \PP(\tau \ge t \mid \cF_t) = \sum_{\theta \ge t} \alpha_t(\theta)
  \label{eq:surv-tail}
\end{equation}
The information that arrives at step $t$ moves the probability that the report has not come before $t$ from $S_{t-1}$ to $\widetilde S_t$.
Removing from $\widetilde S_t$ the probability $\alpha_t(t)$ of a report at $t$ leaves $S_t$.
These are Az\'ema's two supermartingales of $\tau$~\cite{aksamit2017enlargement}.

The \emph{optional hazard}, the \emph{hazard clock} and the \emph{martingale factor} are
\begin{equation}
\label{eq:coords}
  H_t := \frac{\alpha_t(t)}{\widetilde S_t}, \qquad
  \Clk_t := 1 - \prod_{s \le t}(1 - H_s), \qquad
  M_t := \prod_{s \le t} \frac{\widetilde S_s}{\PP(\tau \ge s \mid \cF_{s-1})}
\end{equation}
with $\Clk_0 := 0$, $M_0 := 1$ and $\Delta \Clk_t := \Clk_t - \Clk_{t-1}$.
The denominator in the factor is $S_{s-1}$.
The ratio $0/0$ is read as $0$ in the hazard and as $1$ in the factor, so that the clock and the factor stand still once no report is left.
The pair $(\Clk, M)$ is the \emph{survival pair}, the discrete form of the canonical pair of~\cite[Theorem~1.1]{kardaras2015stochastic}.
The clock accumulates the hazard of the time given the information at each step.
The factor accumulates the update that each step's information makes to the probability of no report before that step.

Figure~\ref{fig:two-look}(b) shows the pair on three looks at a walk that starts at $0$.
The report comes at the last of these looks at which the walk is highest.
At look $1$ the report comes now with probability $\tfrac14$, when both steps go down, so the clock starts at $\tfrac14$.
A first step up raises the probability that no report has come before look $2$ from $\tfrac34$ to $1$, and the factor from $1$ to $\tfrac43$.
A first step down lowers this probability to $\tfrac12$ and the factor to $\tfrac23$.
After the step up the report comes now with probability $\tfrac12$, so the clock moves half of the way that it has left, to $\tfrac58$.
After the step down no report can come now, so the clock stands still.
The clock rises only where a report can come now, that is, where the walk stands at its maximum so far.
After a first step up, a second step up raises the probability that no report has come before look $3$ from $\tfrac12$ to $1$, and the factor doubles to $\tfrac83$.

The next proposition splits the conditional probability that the report is still to come into two parts, what the clock has left and the factor.

\begin{proposition}[Survival factorization]
\label{prop:factorization}
For every random time $\tau$ and every $t \ge 1$:
\begin{enumerate}[nosep]
\item[(i)] $M_t \,(1 - \Clk_{t-1}) = \widetilde S_t$;
\item[(ii)] $S_t = (1 - \Clk_t)\, M_t$;
\item[(iii)] $\alpha_t(t) = M_t \,(\Clk_t - \Clk_{t-1})$;
\item[(iv)] $M$ is a nonnegative $\cF$-martingale with $M_0 = 1$.
\end{enumerate}
\end{proposition}

The proposition takes its name from identity~(ii), which is satisfied by other pairs too; the pair is always the one of~\eqref{eq:coords} (Appendix~\ref{app:objects}).
Identity~(iii) is the \emph{diagonal identity}.
At look $3$ after two steps up, identity~(iii) reads $1=\tfrac83\,(1-\tfrac58)$.
The clock is not $P(\tau\le t\mid\cF_t)$, which by~(ii) is $1-(1-\Clk_t)M_t$; the two agree when $M\equiv1$.
Proposition~\ref{prop:factorization} is proved on page~\pageref{pf:factorization}.

The pair describes a stopping rule and a change of law.
Stop at step $t$ with probability $H_t$, given the path and no earlier stop.
This rule stops at $t$ with probability $\Delta \Clk_t$ given the path, and never with probability $1-\Clk_\infty$, where $\Clk_\infty:=\lim_t\Clk_t$.
By the diagonal identity $P(G\cap\{\tau=t\})=\E[\ind_G\,M_t\,\Delta \Clk_t]$ for every $G\in\cF_t$: on events known by step $t$, a report at $t$ is as likely as a stop of this rule once each path is weighted by $M_t$.

\subsection{The theorem}

One more quantity measures how far a mean is off at the report.
Along a path, add up the probabilities of a report at each step, each given the information up to that step.
The sum is the \emph{anticipation index}~\cite[eq.~(7.12)]{balsubramani2026trajectories}, the discrete form~\cite{blanchetscalliet2019enlargement} of a classical quantity (Section~\ref{sec:related}).
\begin{equation}
  \Aix \;:=\; \sum_{t \ge 1} \alpha_t(t) \;=\; \sum_{t \ge 1} P(\tau = t \mid \cF_t)
  \label{eq:index}
\end{equation}
At a stopping time the summands are indicators and the index is one.
In the two-look report the index is $\tfrac12+1=\tfrac32$ after a win and $\tfrac12+0=\tfrac12$ after a loss.

The theorem also applies to an analyst who has seen part of the path and no report yet.
An almost surely finite stopping time $\sigma$ is an \emph{interim look}.
Where the report may still be to come, that is, where $P(\tau\ge\sigma\mid\cF_\sigma)>0$, let
\begin{equation}\label{eq:interim}
  \E[X\mid\cF_\sigma,\tau\ge\sigma]:=\frac{\E[X\,\ind\{\tau\ge\sigma\}\mid\cF_\sigma]}{P(\tau\ge\sigma\mid\cF_\sigma)},
  \qquad
  \Aix_{\ge\sigma}:=\sum_{t\ge\sigma}\frac{P(\tau=t\mid\cF_t)}{P(\tau\ge\sigma\mid\cF_\sigma)}
\end{equation}
be the mean of $X$ given the information at the look and no earlier report, and the index from the look on.
At $\sigma=0$ they are the mean and the index $\Aix$.

The theorem is read first at $\sigma=0$, where the conditions drop out.
Part~(i) computes any mean at the report from the pair, by the diagonal identity at each step.
Part~(ii) is Doob's bound for the wealth divided by the factor.
Part~(iii) gives the exact amount by which the mean of a bounded fair game is off, while part~(iv) gives the case in which it is not off.

\begin{theorem}[Optional stopping at every random time]\label{thm:main}
Let $\tau$ be a random time with clock $\Clk$ and factor $M$, and let $\sigma$ be an almost surely finite stopping time.
\begin{enumerate}[label=(\roman*),nosep]
\item Every adapted process $V$ that is nonnegative or has $\E|V_\tau|<\infty$ satisfies $\E[V_\tau]=\E\bigl[\sum_{t\ge1}V_t\,M_t\,(\Clk_t-\Clk_{t-1})\bigr]$.
\item Every nonnegative supermartingale $N$ satisfies $\E[N_\tau/M_\tau\mid\cF_\sigma,\tau\ge\sigma]\le N_\sigma/M_\sigma$.
\item Every bounded martingale $B$ satisfies $\E[B_\tau\mid\cF_\sigma,\tau\ge\sigma]=B_\sigma+\Cov(B_\infty,\Aix_{\ge\sigma}\mid\cF_\sigma)$.
\item If $M\equiv1$, every uniformly integrable martingale $B$ satisfies $\E[B_\tau\mid\cF_\sigma,\tau\ge\sigma]=B_\sigma$.
\end{enumerate}
Parts~(ii) to~(iv) hold almost surely where $P(\tau\ge\sigma\mid\cF_\sigma)>0$.
\end{theorem}

At a stopping time $\tau$ the factor is identically one, so parts~(ii) and~(iv) are Doob's optional sampling theorem for nonnegative supermartingales and for uniformly integrable martingales.
At any other random time, part~(ii) keeps the inequality once the wealth is divided by the factor, while part~(iii) gives the exact defect of the equality.
Part~(i) for nonnegative processes is the defining formula of the canonical pair~\cite[Theorem~1.1]{kardaras2015stochastic}; for integrable processes it is~\cite[Theorem~7.2]{balsubramani2026trajectories}, restated as Theorem~\ref{thm:rep}.
Part~(ii) is the discrete form of~\cite[Proposition~2.7]{acciaio2016arbitrage}, by which $N/M$ stopped at $\tau$ is a supermartingale in the filtration enlarged to make $\tau$ a stopping time, and its case $\sigma=0$ is the num\'eraire property of~\cite[Proposition~1.12]{kardaras2015stochastic}.
At $\sigma=0$ the covariance in part~(iii) is the mean total drift of $B$ stopped at~$\tau$ in that filtration; the drift at each step is given in discrete time in~\cite[Theorem~3.1]{choulli2017noarbitrage} and~\cite{blanchetscalliet2019enlargement}.
Part~(iv) is the discrete form of~\cite[Theorem~1]{NY05}, by which a local martingale stopped at a pseudo-stopping time is a local martingale in that filtration; in discrete time the martingale case is in~\cite{blanchetscalliet2019enlargement}.
Theorem~\ref{thm:main} is proved on page~\pageref{pf:main}.

For the wealth of the two-look report, part~(i) adds two terms.
At look $1$ the wealth $1$ times the factor $1$ times the clock's step $\tfrac12$ gives $\tfrac12$ on both paths; at look $2$ a win gives $2\cdot2\cdot\tfrac12=2$.
The mean is $\tfrac12+\tfrac12\cdot2=\tfrac32$.
Part~(iii) returns the same number as $1$ plus $\tfrac12$, the covariance of the final wealth with the index; part~(ii) holds with equality.

From an interim look, take the walk of Figure~\ref{fig:two-look}(b) at look $2$ after a step up.
The walk stands at $1$, with no earlier report.
A second step up brings the report at look $3$, where the walk is at $2$, and a step down leaves the report at look $2$, where it is at $1$.
The mean at the report is $\tfrac32$, above the present value by $\tfrac12$, the covariance of part~(iii).

\subsection{The anticipation index}\label{sec:index}

The index measures the defect of Doob's equality for the mean of a bounded martingale.
Along a path it adds up the probabilities of a report now, each set with the information of its own step and left unchanged when more arrives.
Given the whole path, the probabilities of a report at the different steps add up to one, while the sum of the terms of the index can be above or below one.
A bounded fair game gains at the report exactly when its final value correlates positively with the index.

\begin{proposition}[The anticipation index]
\label{prop:index}
Let $\tau$ be a random time with anticipation index $\Aix$.
\begin{enumerate}[label=(\roman*),nosep]
\item $\Aix > 0$ almost surely and $\E[\Aix] = 1$.
\item Every bounded $\cF$-martingale $B$, with almost sure limit $B_\infty$, satisfies $\E[B_\tau] = \E[B_\infty\,\Aix]$.
If $\tau \le T$ almost surely, every nonnegative $\cF$-martingale $(N_t)_{t \le T}$ satisfies $\E[N_\tau] = \E[N_T\,\Aix]$.
\item The index process $\Aix_t := \E[\Aix \mid \cF_t]$ is an $\cF$-martingale with $\Aix_0 = 1$ that converges to $\Aix$ almost surely, and for every $t \ge 1$
\[
  \Aix_t = \sum_{s=1}^{t-1} \alpha_s(s) + \widetilde S_t,
  \qquad
  \Aix_t - \Aix_{t-1} = \widetilde S_t - P(\tau \ge t \mid \cF_{t-1})
\]
\end{enumerate}
\end{proposition}

By the diagonal identity the index is $\Aix = \sum_{t \ge 1} M_t\,\Delta \Clk_t$.
Proposition~\ref{prop:index} is proved on page~\pageref{pf:index}.
Appendix~\ref{app:objects} continues this section with the formula for the mean of any adapted process at the time and with the outcome read at the report.

\section{Times at which Doob's theorem holds}
\label{sec:b-boundary}

At a stopping time a bounded fair game keeps its mean.
Its expected final value given the information at the time is also its value there.
A random time can keep both properties, only the first, or neither.

\subsection{Times that keep the mean}

A random time at which every bounded $\cF$-martingale $B$ keeps its mean, $\E[B_\tau]=\E[B_0]$, is a \emph{pseudo-stopping time}~\cite{NY05}.
These are the times at which Doob's theorem holds in the mean.
The next theorem recognizes them by the index and by the factor.
They are also exactly the times for which the information of a step never changes the probability that the report has not come before that step.
An explicit pseudo-stopping time of Brownian motion that is not a stopping time is due to Williams~\cite{williams2002nonstoppingtime}.

\begin{theorem}[Characterization of pseudo-stopping times~{\cite{NY05,blanchetscalliet2019enlargement}}]\label{thm:pseudo-char}
Let $\tau$ be a random time.
The following are equivalent:
\begin{enumerate}[label=(\roman*),nosep]
\item $\tau$ is a pseudo-stopping time;
\item $\Aix=1$ almost surely;
\item $M_t=1$ almost surely for every $t$;
\item $P(\tau\ge t\mid\cF_t)=P(\tau\ge t\mid\cF_{t-1})$ almost surely for every $t\ge1$.
\end{enumerate}
\end{theorem}

\emph{Proof idea.}
By Proposition~\ref{prop:index}, $\E[B_\tau]-\E[B_0]=\E[B_\infty(\Aix-1)]$.
Take the bounded martingale with limit $\ind\{\Aix>1\}-\ind\{\Aix<1\}$, which ends at $1$ where the index exceeds one and at $-1$ where it is below one.
Its mean at the time is off by $\E|\Aix-1|$, so it is kept only if the index is one.
Condition~(iv) says that every increment of the index process vanishes.
The $t$-th term of the product $M$ is the ratio of the two tails in~(iv) (full proof on page~\pageref{pf:pseudo-char}).

A report at look $1$ or at look $2$ according to a coin of its own keeps every mean, since its index is $\tfrac12+\tfrac12=1$.
The index of the two-look report of Section~\ref{sec:two-step} is never one, so all four conditions fail.

A random time is a stopping time if and only if its clock is degenerate, $\Clk_\tau=1$ and $\Clk_{\tau-1}=0$ almost surely (Theorem~\ref{thm:stop-char}): the clock stands at zero until the report and jumps to one there.

\subsection{Times that keep the conditional form}

Optional stopping also has a conditional form: at a stopping time, $\E[B_\infty\mid\cF_\tau]=B_\tau$ for every bounded martingale $B$.
For a random time, let $\cF_\tau:=\sigma(V_\tau:V\text{ adapted})$ be the information in the values of adapted processes at the time, namely the time itself and the path up to then.
A weight compares the probability of a report at $t$ given the whole path with its probability given the path up to $t$.

\begin{theorem}[Optional stopping given the information at the time]\label{thm:conditional}
Let $\tau$ be a random time and $\rho_t:=P(\tau=t\mid\cF_\infty)/P(\tau=t\mid\cF_t)$, with $0/0:=1$.
\begin{enumerate}[label=(\roman*),nosep]
\item Every bounded martingale $B$ satisfies $\E[B_\infty\mid\cF_\tau]=\E[B_\infty\,\rho_t\mid\cF_t]\big|_{t=\tau}$.
\item $\E[B_\infty\mid\cF_\tau]=B_\tau$ for every bounded martingale $B$ if and only if $\rho_t=1$ almost surely for every $t\ge1$.
\item If $\rho_t=1$ almost surely for every $t$, then $\tau$ is a pseudo-stopping time, and it is a stopping time if it is also $\cF_\infty$-measurable.
\end{enumerate}
\end{theorem}

In the two-look report a report at look $1$ reveals the loss: the wealth there is $1$, while the final wealth is $0$.
The weight at look $1$ is $\rho_1=1/\tfrac12=2$ after a loss and $0$ after a win.

For times that use no randomness outside the path (the $\cF_\infty$-measurable times), the equivalence of the conditional form with being a stopping time is the characterization of Knight and Maisonneuve~\cite{knight1994characterization}, recalled in~\cite{nikeghbali2007nonstopping}.
Theorem~\ref{thm:conditional} is proved on page~\pageref{pf:conditional}.
The times with $\rho\equiv1$ are the \emph{randomized stopping times}: given the whole path, the probability of a report at $t$ depends only on the path up to $t$.
Equivalently, $P(\tau\le t\mid\cF_\infty)=P(\tau\le t\mid\cF_t)$ for every $t$, the \emph{immersion property} or hypothesis~(H) of enlargement theory: every martingale stays a martingale once the filtration is enlarged to make $\tau$ a stopping time~\cite{NY05,aksamit2016projections,blanchetscalliet2019enlargement}.
The ``if'' half of Theorem~\ref{thm:conditional}(ii) is then Doob's theorem in the larger filtration.

The randomized stopping times lie strictly between the stopping times and the pseudo-stopping times.
A time drawn independently of the path is a randomized stopping time.
Some pseudo-stopping times keep the mean and lose the conditional form.
On three fair signs, let $\tau$ be $1$, $2$ or $3$ with probabilities $\tfrac34,0,\tfrac14$ when the third sign is up and $\tfrac14,\tfrac12,\tfrac14$ when it is down.
This time is built to separate the pseudo-stopping times from the randomized stopping times.
On every path the tails $P(\tau\ge t\mid\cF_t)$ are $1$, $\tfrac12$ and $\tfrac14$ at $t=1,2,3$, each known a step in advance, so $M\equiv1$, and no bet placed without knowledge of the time gains in the mean.
Given $\tau=1$ the third sign is up with probability $\tfrac34$, so an even bet on an up sign gains once the report at $1$ is known.
This is the \emph{late-information time} of Appendix~\ref{sec:worked}.

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{Optional stopping at a stopping time and at every random time.}
$\Clk$ and $M$ are the clock and factor of~\eqref{eq:coords} and $\Aix$ the index of~\eqref{eq:index}.
The pseudo-stopping times are those with $M\equiv1$; the randomized stopping times are those that read nothing later than themselves (Section~\ref{sec:b-boundary}).
Here $V$ is an adapted process integrable at $\tau$, $N$ a nonnegative supermartingale started at one, $\sigma$ an interim look with the conditional mean of~\eqref{eq:interim}, $B$ a bounded martingale with limit $B_\infty$, and $\delta\in(0,1)$.
In the row ``Martingale, given $\cF_\tau$'', $\cF_\tau:=\sigma(V_\tau:V\text{ adapted})$ and $\rho_t:=P(\tau=t\mid\cF_\infty)/P(\tau=t\mid\cF_t)$ with $0/0:=1$.
The last column names the random times at which the statement for stopping times holds for all such processes.}
\label{tab:doob}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{5.4cm}>{\raggedright\arraybackslash}p{4.0cm}@{}}
\toprule
 & At a stopping time & At every random time & Stopping-time form holds exactly at \\
\midrule
Adapted process (Theorem~\ref{thm:main}(i)) & $\E[V_\tau]=\E[\sum_tV_t\,\Delta \Clk_t]$ & $\E[V_\tau]=\E[\sum_tV_t\,M_t\,\Delta \Clk_t]$ & pseudo-stopping times, $M\equiv1$ \\
\midrule
Supermartingale (\ref{thm:main}(ii)) & $\E[N_\tau]\le1$ & $\E[N_\tau/M_\tau]\le1$ & pseudo-stopping times \\
\midrule
Supermartingale, from an interim look (\ref{thm:main}(ii)) & $\E[N_\tau\mid\cF_\sigma,\tau\ge\sigma]\le N_\sigma$ & $\E[N_\tau/M_\tau\mid\cF_\sigma,\tau\ge\sigma]\le N_\sigma/M_\sigma$ & pseudo-stopping times \\
\midrule
Log-wealth (\eqref{eq:price}, Corollary~\ref{cor:ceiling-attainment}) & $\E[\log N_\tau]\le0$ & $\E[\log N_\tau]\le\E[\log M_\tau]<1$ & pseudo-stopping times \\
\midrule
Martingale, mean (\ref{thm:main}(iii), (iv)) & $\E[B_\tau]=\E[B_0]$ & $\E[B_\tau]=\E[B_0]+\Cov(B_\infty,\Aix)$ & pseudo-stopping times \\
\midrule
Martingale, given $\cF_\tau$ (Theorem~\ref{thm:conditional}) & $\E[B_\infty\mid\cF_\tau]=B_\tau$ & $\E[B_\infty\mid\cF_\tau]=\E[B_\infty\,\rho_t\mid\cF_t]|_{t=\tau}$ & randomized stopping times \\
\midrule
Threshold (Section~\ref{sec:evidence}) & $P(N_\tau\ge1/\delta)\le\delta$ & $P(N_\tau\ge1/\delta)\le\delta$ & every random time \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Honest times}\label{sec:honest}

A random time $\tau$ is \emph{honest} if it is the ``last time'' some adapted event holds: there is a sequence of events $(\Gamma_t)$ with $\Gamma_t\in\cF_t$ for every $t$ and $\tau = \sup\{t : \omega \in \Gamma_t\}$.
Equivalently, once $\tau$ has passed, the path so far says when it was: there is an adapted process $(Y_t)$ with $\tau = Y_t$ on $\{\tau \le t\}$, for every $t$~\cite{jeulin1980semimartingales}.
Whether it has passed yet may still be open.
The last visit of a walk to $0$ before the horizon is an example.
At a visit with two or more steps still to go, nobody can say whether another follows, while at any later step the path shows when the latest visit was.
The last look above a threshold and the look with the most evidence are honest for the same reason.
An honest time is a pseudo-stopping time if and only if it is a stopping time (Proposition~\ref{prop:honest-boundary}), the discrete case of~\cite[Proposition~1]{aksamit2016projections}.
Proposition~\ref{prop:honest-boundary} is proved on page~\pageref{pf:honest-boundary}.

\section{The price of anticipation}\label{sec:debt}

A bet is a nonnegative $\cF$-martingale $N$ with $N_0=1$, placed without knowing the time and worth $N_\tau$ at the report.
By Theorem~\ref{thm:main}(ii) with $\sigma=0$ and Jensen's inequality,
\begin{equation}\label{eq:price}
  \E[\log N_\tau]\;\le\;\E[\log M_\tau]
\end{equation}
with equality at $N=M$, so the factor is the best bet.
Its expected log-wealth $\E[\log M_\tau]$ is the \emph{anticipation debt} of the time, the price of anticipation.
A random time with $M\not\equiv1$ is \emph{anticipatory}.

\subsection{The best bet}\label{sec:best-bet}

The best bet has a plain rule: at every step, bet as if the report had not come before.
By Bayes' rule, $M_t/M_{t-1}$ is the probability of what happens at step $t$ given the past and no earlier report, divided by its probability given the past alone.
A bettor at fair odds who spreads the stake over the possible outcomes of the step, in proportion to their probabilities given the past and no earlier report, therefore multiplies the wealth by $M_t/M_{t-1}$.
Every step up to the report counts and no later one does, so the assumption of no earlier report is true at every step that counts.

In the two-look report, no report at look $1$ means a win, and the best bet puts everything on a win.
A report at look $2$ then has log-wealth $\log2$.
A report at look $1$ comes before the toss and has log-wealth $0$.
The debt is $\E[\log M_\tau]=\tfrac12\log 2\approx 0.347$ nats.
A time can read later data and still have zero debt, as the late-information time of Section~\ref{sec:b-boundary} does.

The debt also compares the report with the stopping rule of its clock.
In the two-look report both put probability $\tfrac12$ on look $1$.
The report puts probability $\tfrac12$ on a win at look $2$, and the rule $\tfrac14$, because with probability $\tfrac12$ the rule has already stopped at look $1$.
Averaged over the report, the logarithms of the ratios, $1$ at look $1$ and $2$ at look $2$, give $\tfrac12\log1+\tfrac12\log2$, the debt again.
In general, an event $G$ known at step $t$ has the mass $P(G\cap\{\tau=t\})$ under the report and $\E[\ind_G\,\Delta\Clk_t]$ under the rule.
The debt is the \emph{relative entropy}, or divergence, of the first measure against the second: the mean, under the first, of the logarithm of their ratio (Proposition~\ref{prop:debt-divergence}).
The rule has total mass $\E[\Clk_\infty]$, the probability that it ever stops, so Jensen's inequality gives
\[
  \E[\log M_\tau]\;\ge\;-\log\E[\Clk_\infty]\;\ge\;0
\]
In the two-look report this mass is $\tfrac34$, so the lower bound is $\log\tfrac43\approx0.288$.
The debt vanishes exactly at pseudo-stopping times, so a report time drawn independently of the path costs nothing.
At a finite horizon on a finite path space, the gap $\E[\log M_\tau]-\E[\log N_\tau]$ of any other bet is also a relative entropy when $N_\tau>0$ almost surely (Corollary~\ref{cor:numeraire}).

\subsection{At most one nat}

The debt is at most one nat whatever the time, because a bet started at one is seldom large.
By Ville's inequality it ever reaches the level $x$ with probability at most $1/x$, so even its largest value has expected logarithm at most one.

\begin{corollary}[Unconditional one-nat ceiling]\label{cor:one-nat-ceiling}
Let $N$ be a nonnegative supermartingale with $N_0=1$.  Then for every random time $\tau$ on the same space,
\[
  \E[\log N_\tau]\;\le\;\E\Bigl[\log\sup_t N_t\Bigr]\;\le\;1
\]
\end{corollary}
Applied to the factor, $N=M$ (Proposition~\ref{prop:factorization}(iv)), it caps the debt of every random time at one nat; the debt is also at most $\log\esssup\Aix$ (Corollary~\ref{cor:debt-bridge}).

\emph{Proof idea.}
The first inequality is pointwise.
For the second, the layer-cake formula with Ville's inequality gives $\E[\log\sup_tN_t]=\int_1^\infty P(\sup_tN_t\ge x)\,\dd x/x\le\int_1^\infty x^{-2}\,\dd x=1$ (page~\pageref{pf:one-nat-ceiling}).

For a bet that moves without jumps and ends at zero, the expected logarithm of the largest value is exactly one nat, since the bet reaches every level $x\ge1$ with probability exactly $1/x$.
A bet in discrete time that ends at zero jumps over almost every level, and its overshoots at the levels make up exactly the part missing from one nat (Proposition~\ref{prop:max-debt-exact}).
Figure~\ref{fig:one-nat-area} shows both as areas on a logarithmic axis: one nat is the area under $1/x$; the area under the staircase below this curve is the debt of the report one step before the loss in double or nothing, the case $r=2$ of the next game.

\begin{figure}[t]
\centering
\includegraphics[width=0.77\textwidth]{one_nat_area.pdf}
\caption{\textbf{The debt of one step before the loss is an area.}
The jumps of the stake make up the part missing from one nat.
The probability that the stake ever reaches the level $x$, on a logarithmic axis, for (a) double or nothing and (b) odds $r=1.1$.
The dotted curve is $1/x$, the bound of Ville's inequality.
The dark area is the expected logarithm of the largest stake, which is the debt, and the light area is the integral of Proposition~\ref{prop:max-debt-exact}.
The printed areas are those over all levels $x\ge1$.}
\label{fig:one-nat-area}
\end{figure}

In discrete time every random time satisfies $\E[\log M_\tau]<1$, and no smaller constant serves (Corollary~\ref{cor:ceiling-attainment}).
Take a game that at each round multiplies the stake by $r>1$ with probability $1/r$ and loses it otherwise.
The report comes at the last look before the loss.
If the loss comes in round $\ell$, the stake and the factor at that look are both $r^{\ell-1}$.
The debt is $(\log r)/(r-1)$ nats: $0.693$ for double or nothing and $0.953$ at $r=1.1$.
It rises to one as $r\downarrow1$, when many small gains come before the loss.
Appendix~\ref{sec:doubling} works this game out.

In continuous time the bound is attained.
Write (CA) for two conditions: the time equals no stopping time with positive probability, and every martingale of the filtration is continuous, as on a Brownian path (Appendix~\ref{app:ct-hypotheses}).
The clock is then a continuous nondecreasing process and the factor a local martingale, with $P(\tau>t\mid\cF_t)=(1-\Clk_t)\,M_t$.
Under~(CA), let $N$ be a continuous nonnegative local martingale with $N_0=1$ and $N_t\to 0$ a.s., such as a bet on a Brownian path that ends at zero, and let $g$ be the last time at which $N$ stands at its running maximum.
This honest time has the clock $\Clk_t=1-1/\sup_{s\le t}N_s$ and the factor $M=N$.
Its debt $\E[\log M_g]$ is exactly one nat.
Under~(CA) every honest time is almost surely such a time (Theorem~\ref{thm:honest-normal-form} and the argument after the theorem).
Corollary~\ref{cor:ceiling-attainment} is proved on page~\pageref{pf:ceiling-attainment}.

\subsection{One step before a loss}

A report just before an event uses one step of foresight.
Its debt is the mean of a sum with one term for each step that the path has survived, the logarithm of one over the conditional probability of surviving that step.

\begin{proposition}[One step before an event]\label{prop:one-step-peek}
Let $\sigma\ge2$ be an almost surely finite stopping time and $\tau=\sigma-1$.
Then
\[
  M_\tau=\prod_{t=1}^{\sigma-1}\frac1{P(\sigma>t\mid\cF_{t-1})}
  \qquad\text{and}\qquad
  \E[\log M_\tau]=\E\Bigl[\sum_{t<\sigma}\log\frac1{P(\sigma>t\mid\cF_{t-1})}\Bigr]
\]
\end{proposition}

The debt is zero when each step announces whether the event comes next, since $\tau$ is then a stopping time.
The game above is the case of a constant hazard: a round is survived with probability $1/r$, so each survived round adds $\log r$, and $1/(r-1)$ rounds are survived on average.
Proposition~\ref{prop:one-step-peek} is proved on page~\pageref{pf:one-step-peek}.

\section{The debt of common reports}\label{sec:taxonomy}

\subsection{Families of random times}

Random times can be sorted by the form of Doob's theorem that they keep.
Stopping times and the other randomized stopping times keep it in the mean and conditionally.
The remaining pseudo-stopping times keep it in the mean only.
Every other random time is anticipatory and has a positive debt.
Honest times meet the pseudo-stopping class exactly at stopping times (Proposition~\ref{prop:honest-boundary}).
The \emph{look-ahead times} are the anticipatory times outside the honest class.
Figure~\ref{fig:typology} draws the classes with one example in each cell and places common reports by their debt, and Table~\ref{tab:times} in Appendix~\ref{app:b-honest} lists the families with their definitions.

The class of a time does not fix its debt.
The last look before the loss in the game of Section~\ref{sec:debt} is honest, being the last at which the stake is alive, and its debt takes every value in $(0,1)$ as $r$ varies.
On the walk of Figure~\ref{fig:typology}, the look-ahead time four steps before the first passage to $1$ has a lower debt than the honest time one step before that passage.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{taxonomy_typology.pdf}
\caption{\textbf{In discrete time the class of a report says only whether its debt is zero.}
The debt of a report lies between zero and one nat.
(a) The random times in five cells, each with one example and the form of Doob's theorem kept by its times: the mean, both forms or neither.
The brackets name the classes.
(b) The anticipation debt $\E[\log M_\tau]$; the dotted line is one nat.
Blue, pink and green are the colors of (a), vermillion marks a maximum and amber the step before a loss.
The walk is fair with horizon $8$, its $t$-th step is known at time $t$, and its times are read in $\{1,\dots,8\}$.
Four steps before the first passage to $1$ the debt is $0.11$ nats and one step before that passage it is $0.16$; a time that would fall before step $1$ is read as $1$.
The horizon stands for the passage on paths that never reach $1$.
The debt is $0.35$ at the last visit to $0$, or the horizon on paths that never return, and $0.62$ at the last maximum, where it rises to $0.74$ by horizon $20$.
The best of $K$ i.i.d.\ continuous scores costs $\tfrac14$ nat at $K=2$ and about $0.457$ in the limit (Proposition~\ref{prop:maxsel-debt}).
One step before a loss at odds $r$ costs $(\log r)/(r-1)$, a value that runs through $(0,1)$.
The debts of look-ahead times fill $(0,1)$ too (Appendix~\ref{sec:type-lookahead}).
In continuous time under~(CA) the last maximum of a bet that ends at zero costs one nat.}
\label{fig:typology}
\end{figure}

\subsection{The best of $K$}\label{sec:best-of-k}

Data snooping, reporting the best of $K$ candidate models on validation data, is anticipatory whenever a later evaluation can still change the winner.
Score the models one at a time, so that step $t$ is the $t$-th score, and report at the best score.
This is a time of maximum, honest and not a stopping time.

\begin{proposition}[The debt of a best-of-$K$ selection]\leavevmode\label{prop:maxsel-debt}%
Let $V_1,\dots,V_K$ be independent with a common continuous law, let $\cF_t=\sigma(V_1,\dots,V_t)$, and let $\hat\tau=\argmax_{k\le K}V_k$.  Then
\begin{equation}\label{eq:maxsel-debt}
  \E[\log M_{\hat\tau}]
  =\sum_{j=1}^{K-1}\frac{K-j}{jK}
    \left(\psi\!\left(2+\frac{j}{K-j}\right)-\psi(2)\right)
\end{equation}
with $\psi$ the digamma function.
The right side of~\eqref{eq:maxsel-debt} increases strictly in $K$ and is below its limit $1-\sum_{n\ge2}\log n/(n(n-1)^2)$ at every $K$.
That limit is less than $0.46$.
\end{proposition}

Each term is a series, $\psi(2+x)-\psi(2)=\sum_{n\ge2}\bigl(\frac1n-\frac1{n+x}\bigr)$.
Two scores show the calculation.
Only their order matters, so take them uniform on $(0,1)$.
After a first score $v$ the second is higher with probability $1-v$.
If it is higher the factor moves from $1$ to $1/(1-v)$ and the report comes at the second evaluation; otherwise the report has come at the first, with factor $1$.
The debt is $\int_0^1(1-v)\log\frac1{1-v}\,\dd v=\tfrac14$ nat.

The value is $\tfrac14$ at $K=2$, $0.4122$ at $K=8$ and $0.4557$ at $K=256$, and the limit is about $0.457$.
This is the debt of the time alone: it caps the expected log-wealth of any one bet that follows the search and is cashed at the winner.
The choice of the model whose evidence is reported has a debt of its own, the search debt, at most $\log K$ when the candidates are weighted equally in advance (Section~\ref{sec:choose-analysis}).
For three models the debt of the time is $0.326$ nats and the search debt is $\log3\approx1.099$.
A search that quotes the winner's own e-value pays the search debt: if each model's e-value has mean at most one where it is read, the largest divided by $K$ is at most their average, whose mean is at most one.
Neither debt says how far the winning validation score overstates the model.

\emph{Proof idea of Proposition~\ref{prop:maxsel-debt}.}
The selection reads only the order of the scores, so take them uniform; with $m:=\max_{s<t}V_s$, $P(\hat\tau\ge t\mid\cF_t)=\ind\{V_t>m\}+\ind\{V_t<m\}(1-m^{K-t})$, and integrating $\log M_{\hat\tau}$ against the law of $m$ gives Beta-function integrals (full proof on page~\pageref{pf:maxsel-debt}).

\section{Evidence at a random time}\label{sec:evidence}

An e-process is a nonnegative process dominated by a nonnegative supermartingale started at one, so its value at a stopping time is an \emph{e-value}, a nonnegative statistic with mean at most one~\cite{ramdas2025hypothesis}.
At another random time each use of the evidence needs its own guarantee.
Table~\ref{tab:report} lists the uses for an analyst who looks at an e-process 10 times and shows the best look.

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{At the best look a threshold keeps its guarantee; an e-value needs a correction.}
The example is an e-process $E$ with $E_0=1$, looked at 10 times, with the value $40$ at the best look; $\delta$ is the level of the test, $T$ the number of looks and $K$ the number of analyses.}
\label{tab:report}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.32\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}@{}}
\toprule
Report & Guarantee at every random time & Example & Statement \\
\midrule
Reject when $E$ reaches $1/\delta$ & false rejection with probability at most $\delta$ & $40\ge20$: reject at $\delta=0.05$ & Ville's inequality \\
\midrule
The largest value itself & none on its mean, which can exceed one & $40$ is no e-value & Proposition~\ref{prop:peek-one-time} \\
\midrule
The value divided by the factor $M$ & mean at most one; $M$ needs the law of the time given the information at each step & $40/M$; the two-look report gives $2/2$ and $1/1$ & Theorem~\ref{thm:main}(ii) \\
\midrule
The value divided by $T$, for looks planned in advance & mean at most one & $40/10=4$ & Proposition~\ref{prop:declared-report} \\
\midrule
$\sqrt{\max E}-1$ & mean at most one & $\sqrt{40}-1\approx5.3$ & adjuster~\cite{dawid2011insuring} \\
\midrule
The best of $K$ analyses at the best of $T$ planned looks, divided by $TK$ & mean at most one & $40/50=0.8$ for $K=5$ & Section~\ref{sec:choose-analysis} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Guarantees that survive, and one that does not}

A threshold survives.
By Ville's inequality an e-process $E$ satisfies $P(E_\tau\ge1/\delta)\le\delta$ for every $\delta\in(0,1)$ at every random time.
Any time-uniform bound on a sequence of events holds there likewise~\cite[Lemma~3]{howard2020b}.
A test that rejects when $E$ reaches $1/\delta$ may therefore report any look.

The mean does not survive.
Averages of e-values, post-hoc Markov bounds and the reading of an e-value as wealth all rest on the bound $\E[E_\tau]\le1$, and products of e-values need still more (Section~\ref{sec:several-reports}).
The bound holds for every e-process if and only if $\tau$ is a pseudo-stopping time.
Outside that class the choice $E=M$ has a mean above one.
The supremum of $\E[E_\tau]$ over nonnegative supermartingales $E$ started at one is $\esssup\Aix$ when $\cF_0$ is trivial and $\tau$ is bounded (Proposition~\ref{prop:peek-one-time}); in the two-look report it is $\tfrac32$, attained by the wealth.
At an unbounded time the mean can be infinite (Proposition~\ref{prop:infinite-peek}): at the last look before a loss in double or nothing, each round adds $\tfrac12$ to the mean.

The expected logarithm survives up to a constant.
At a stopping time the expected log-evidence $\E[\log E_\tau]$ is at most zero.
At a random time it is at most the debt, which is below one nat.
This bound is of use over many reports.
Let independent studies of one design each report an e-process at a look chosen by one rule, whatever the rule.
If the null hypothesis holds in every study, the average of the logarithms of the reported values tends to its mean, which is below one nat.
An average that stays above one nat is therefore not explained by the choice of the looks.
A single report is not corrected by dividing it by $e$, since its mean can still exceed one.
On a walk of seven independent steps, each $-1$, $0$ or $+1$ with probabilities $0.35$, $0.3$ and $0.35$, the factor at the first maximum already has mean $2.740>e$ (Appendix~\ref{sec:exact-checks}).

\subsection{Corrections for the choice of the look}

Where the conditional law of the time given the information at each step is known, $E_\tau/M_\tau$ is an e-value.
With no such knowledge, the mean is restored by an adjuster or by a report kernel, each fixed before the data are seen.

An \emph{adjuster} is applied to the largest value so far of an e-process with $E_0=1$~\cite{dawid2011insuring}.
By Ville's inequality this value exceeds $x$ with probability at most $1/x$, so for an increasing $h:[1,\infty]\to[0,\infty]$ with $\int_1^\infty h(x)\,x^{-2}\,\dd x\le1$ the adjusted value satisfies $\E[h(\sup_{s\le\tau}E_s)]\le1$ at every random time, with no number of looks planned.
The choice $h(x)=\sqrt x-1$, for which the integral is $2-1=1$, keeps about half of the log-evidence, and some sharper adjusters divide the evidence only by a power of its logarithm~\cite{choe2024combining}.

A \emph{report kernel} is a rule, declared in advance, that gives each look a weight computed from the data so far.
For adapted $\kappa_t\ge0$ with $\sum_{t\le T}\kappa_t=1$, every report time $\tau\le T$ satisfies $\E[E_\tau\,\kappa_\tau]\le1$, so the kernel certifies the report at the charge $\log(1/\kappa_\tau)$ (Proposition~\ref{prop:declared-report}).
The bound holds because $E_\tau\kappa_\tau$ is one term of the weighted average $\sum_tE_t\kappa_t$, whose mean is at most one.
With $T$ looks planned and equal weights, $E_\tau/T$ is an e-value at every report time $\tau\le T$: with 10 looks the analyst divides the report by 10.
For 10 looks the adjuster $\sqrt x-1$ gives the larger corrected value when the best look shows between $1.3$ and $78$, and division by 10 when it shows $79$ or more.
The analyst settles in advance on one of the two or on their average; the larger of the two is no e-value (Appendix~\ref{sec:which-correction}).

\subsection{Corrections for the choice of the analysis}\label{sec:choose-analysis}

A report may also choose which of several e-processes to show.
Let $\pi$ be a prior over the choices, the \emph{audit prior}, fixed in advance, and $q$ the conditional law of the choice $\hat a$ given $\cF_\tau$.
The log-ratio $\log(q(\hat a)/\pi(\hat a))$, a number on each path, is the \emph{search debt}, at most $\log K$ for $K$ choices weighted equally.
When the data at the report determine the choice, as they do for the best value shown, $q(\hat a)=1$ and the search debt is $\log(1/\pi(\hat a))$, which is $\log K$ for equal weights.
The corrections for the choice of the look and of the analysis compose: when each $E^a$ is a nonnegative supermartingale started at one,
\[
  \E\Bigl[\frac{E^{\hat a}_\tau}{M_\tau}\,\frac{\pi(\hat a)}{q(\hat a)}\Bigr]\le1
\]
at every random time (Proposition~\ref{prop:combined-rn}).
By Jensen's inequality, the mean log-evidence of the chosen analysis at the report, $\E[\log E^{\hat a}_\tau]$, is at most the mean search debt plus the anticipation debt.
With equal weights and no knowledge of $M$ or $q$, the best value over $K$ analyses and $T$ planned looks is divided by $TK$, since the $TK$ values each have mean at most one and the largest divided by $TK$ is at most their average.
Appendix~\ref{app:b-deferred-branch} develops the search debt, and Appendix~\ref{sec:exp-registries} reads it from leaderboards and trial registries.

\subsection{Several reports in a row}\label{sec:several-reports}

The evidence of several reports is often multiplied.
Reports of independent experiments allow this when the time and the analysis of each report depend only on its own experiment and coins of its own.
The corrected values are then independent, so the mean of their product is the product of their means.
For reports made one after another at stopping times, the product of the corrected values has mean at most one when the evidence of each report starts afresh at the report before and each choice uses only the data up to its report and fresh randomness (Theorem~\ref{thm:cumulative-balance}).
Without the last condition the mean of the product can exceed one although each corrected value is an e-value.
Let each of two reports choose a bet on heads or tails of its own fair toss, and let one hidden fair coin make both choose the winner, worth $2$, or the loser, worth $0$.
With equal weights the correction is one, so each value is $2$ or $0$, with mean $1$, while their product is $4$ or $0$, with mean $2$.

\section{The information in a report time}\label{sec:ledger}

The time of a report and the path say something about each other.
The mutual information between a random time $\tau\le T$ and the terminal information is $I(\tau;\cF_T) := \E[\log(\alpha_T(\tau)/\alpha_0(\tau))]$, the entropy $-\E[\log\alpha_0(\tau)]$ of the time's law less the entropy $-\E[\log\alpha_T(\tau)]$ left once the path is known.
It is at most $\log T$ and is zero exactly when the time is independent of $\cF_T$.

\subsection{The parts of the information}

On each path, the probability of the time that occurs moves from $\alpha_0(\tau)$ at the start to $\alpha_T(\tau)$ once the whole path is known.
The ratio of the two is a product of three terms.
\begin{equation}\label{eq:pathwise-ledger}
  \frac{\alpha_T(\tau)}{\alpha_0(\tau)}
  \;=\; M_\tau\cdot\frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}\cdot\frac{\Clk_\tau-\Clk_{\tau-1}}{\alpha_0(\tau)}
\end{equation}
The first is the factor.
The second compares the probability of the time given the whole path with its probability at the report.
It measures the information added by the path after the report about when the report came.
The mean of its logarithm is the \emph{revision}.
The third compares the probability that the rule of the clock stops at the report, given the path so far, with the time's probability at the start.
It measures the information read by the clock from the path up to the report.
The mean of its logarithm is the \emph{clock alignment}.

In the two-look report the ratio is $2$ on both paths.
A win comes before the report and doubles the probability that the report is still to come, so the split is $2\cdot1\cdot1$.
A loss comes after the report and confirms that the report came at look $1$, so the split is $1\cdot2\cdot1$.
The debt and the revision are $\tfrac12\log2$ each, the alignment is zero, and together they are $\log2$, the entropy of a fair coin.
On the walk of Figure~\ref{fig:two-look}(b), the path up and then down has its report at look $2$ and the split $4=\tfrac43\cdot2\cdot\tfrac32$.

\begin{theorem}[Mutual-information ledger]
\label{thm:ledger}
Let $\tau \le T$ be a random time on a finite path space.
Then
\begin{equation}
\label{eq:ledger}
  I(\tau; \cF_T)
  \;=\;
  \E[\log M_\tau]
  \;+\;
  \E\!\left[\log \frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}\right]
  \;+\;
  \E\!\left[\log \frac{\Clk_\tau - \Clk_{\tau-1}}{\alpha_0(\tau)}\right]
\end{equation}
and every term is nonnegative:
\begin{enumerate}[nosep]
\item[(i)] the debt $\E[\log M_\tau]$ vanishes exactly when $\tau$ is a pseudo-stopping time;
\item[(ii)] the post-time revision $\E[\log(\alpha_T(\tau)/\alpha_\tau(\tau))]$ vanishes exactly when $\alpha_T(\theta) = \alpha_\theta(\theta)$ almost surely for every $\theta$, that is, when $\tau$ is a randomized stopping time;
\item[(iii)] the clock alignment $\E[\log(\Delta \Clk_\tau / \alpha_0(\tau))]$ vanishes exactly when $\Delta \Clk_\tau = \alpha_0(\tau)$ almost surely.
\end{enumerate}
\end{theorem}

\emph{Proof idea.}
Take logarithms and means in~\eqref{eq:pathwise-ledger}, which holds by the diagonal identity $\alpha_\tau(\tau)=M_\tau\,\Delta \Clk_\tau$.
Each term is the relative entropy of one measure on pairs of a path and a step against another, named in Proposition~\ref{prop:ledger-divergences}.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{instance_ledger.pdf}
\caption{\textbf{The ledger separates five times: the stopping time's information is all clock alignment, the late-information time's all revision.}
Bars stack debt, revision and alignment to $I(\tau;\cF_3)$ for five times on three fair signs; a pentagon marks the anticipation distance $\mathcal{D}(\tau)$ of~\eqref{eq:distance}.
The first-success time is the first up sign, or $3$ if there is none, and the argmax time is the last time at which the running sum is largest.
The positive-field time is $1$, $2$ or $3$ with probabilities $\tfrac12,\tfrac14,\tfrac14$ when the third sign is up and $\tfrac14,\tfrac14,\tfrac12$ when it is down, the late-information time is that of Section~\ref{sec:b-boundary}, and the randomized look-ahead reads the last two signs and a further draw (Table~\ref{tab:five-times}).
The right column prints the exact terms, their sum and the distance in nats, each rounded separately, so printed terms can miss the printed sum in the last digit.
The argmax distance is $\log 2$.
The mutual information of the first-success time is $\tfrac32\log 2$, the entropy of its law, and that of the late-information time is $\tfrac18\log\tfrac{27}{4}$.
The inset magnifies the positive-field time.}
\label{fig:ledger}
\end{figure}

The revision is at least $-\E[\log \Aix] \ge 0$.
This floor is zero if and only if $\Aix=1$ almost surely (Corollary~\ref{cor:revision-bridge}).
In the two-look report the revision $\tfrac12\log2\approx0.347$ lies above the floor $\tfrac12\log\tfrac43\approx0.144$.
The proofs of Theorem~\ref{thm:ledger} and of Corollary~\ref{cor:revision-bridge} start on page~\pageref{pf:ledger}.

The debt and the revision say which form of Doob's theorem the time keeps: the mean when the debt is zero (Theorem~\ref{thm:pseudo-char}), and the conditional form as well when the revision is zero (Theorem~\ref{thm:conditional}).
At a stopping time both vanish and the information is all alignment, the entropy of the time's law: the rule reads the path only up to the time.
The alignment vanishes when the clock's step at the report equals the time's probability at the start, as for an independent time.

\subsection{The nearest randomized stopping rule}

Keep the law of the path and draw the time anew, by any rule that at each step reads only the path so far and coins of its own.
Write $\cS$ for the set of joint laws $\mu_Q$ of the path and a time obtained in this way.
The least divergence from the joint law $\mu_P$ of the path and $\tau$ to a law in $\cS$ is the debt plus the revision,
\begin{equation}\label{eq:nearest-rule}
  \min_{Q\in\cS}\KL(\mu_P\,\|\,\mu_Q)=\E[\log M_\tau]+\E\!\left[\log\frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}\right]
\end{equation}
attained by the rule that stops with the hazard $H_t$ of $\tau$ and at the horizon with what remains (Theorem~\ref{thm:ladder}(iii)).
For the two-look report this is the rule of Section~\ref{sec:two-step}, stopped at look $2$ if it is still waiting there.

If the redrawn time may also read the later path and only has to be a pseudo-stopping time, the least divergence from $\mu_P$ is the \emph{anticipation distance} $\mathcal{D}(\tau)$ of~\eqref{eq:distance}.
It lies between the debt and the debt plus the revision, so
\[
  \E[\log M_\tau]\;\le\;\mathcal{D}(\tau)\;\le\;\E[\log M_\tau]+\E\!\left[\log\frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}\right]\;\le\;I(\tau;\cF_T)
\]
Figure~\ref{fig:ledger} shows these quantities for five times on three fair signs $\xi_1,\xi_2,\xi_3$.
The argmax time is the last $t\in\{1,2,3\}$ at which $\xi_1+\cdots+\xi_t$ is largest; the first sign plays no role, so it is the time of Figure~\ref{fig:two-look}(b).
Its debt is $0.389$, its distance $\log2\approx0.693$, its debt plus its revision $0.909$ and its mutual information $1.040$ (Appendix~\ref{sec:worked}).
Appendix~\ref{app:b-deferred-ledger} gives the cases of equality of the first and last inequalities and reads each of these four quantities as the best growth of a class of bets.

\section{Experiments}\label{sec:b-readings}\label{sec:experiments}

Exact enumeration gives the debts of reporting rules in use.
Trained models give the debt of reporting the best of many models.
Semi-synthetic click streams compare a report at a stopping time with reports at the most significant look.
Appendix~\ref{sec:exact-checks} checks the bound $\E[E_\tau]\le1$ for e-processes exactly at six times on an enumerated walk, where it holds at the two times with $M\equiv1$ and fails at the four others.

\subsection{Five reporting rules}\label{sec:reporting-rules}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{reporting_rules.pdf}
\caption{\textbf{Stopping and oblivious reporting rules have zero debt, zero revision and zero distance, while argmax rules have every ledger term positive and inflate reported wealth.}
Horizon $8$, independent fair signs $\xi_s=\pm1$, wealth e-process $E_t = \prod_{s \le t}(1+\xi_s/2)$.
The threshold rule reports when the wealth first reaches $2$, or else at the horizon; the windowed argmax reports the last round of maximal wealth among the first four.
Each bar stacks the anticipation debt, the post-time revision and the clock alignment to $I(\tau;\cF_8)$, with $\mathcal{D}(\tau)$ marked by a pentagon.
The column on the right prints the three terms, their sum and the distance in nats, and the reported-wealth mean $\E[E_\tau]$.
The ledger terms are exact, while $\mathcal{D}(\tau)$ is the value of the convex program~\eqref{eq:distance}.}
\label{fig:eval-rules}
\end{figure}

A bettor stakes half the wealth on each of eight fair signs $\xi_s=\pm1$, so the wealth after round $t$ is $E_t=\prod_{s\le t}(1+\xi_s/2)$.
The rules report at a fixed time, at the first crossing of $2$ with the horizon as fallback, at an independent uniform time (the \emph{oblivious} rule), or at the maximal wealth over all eight or the first four rounds (Figure~\ref{fig:eval-rules}).
The stopping rules and the oblivious rule have no debt and no revision, so any information that they share with the path is alignment.
Among these five rules the debt is positive exactly at those whose reported wealth has mean above one: the full argmax report has a debt of $0.703$ and multiplies expected reported wealth by $2.16$.
In a trial, picking the interim look with the largest e-value is the full argmax rule, while stopping by a rule declared in advance costs nothing (Appendix~\ref{sec:p-hacking}).
On daily stock returns with random signs, as on simulated normal data, a naive test that stops at the first apparent significance stops at a stopping time and so has zero debt, yet its type-I error grows with the number of looks (Figure~\ref{fig:peeking-dichotomy}, Appendix~\ref{app:b-deferred-evidence}).
A bet that needs only fair signs stays under its level on both, while a mixture e-process built for normal data does so only on normal data.
The debt concerns the wealth of bets and e-values, and a $p$-value recomputed at each look is neither.

\subsection{The hot hand}\label{sec:hot-hand}

A basketball player with a hot hand would hit more often after a run of hits.
The natural estimate is the hit rate of the shots that follow such a run.
On a fair coin this estimate is too low on average~\cite{miller2018econometricab}.

In $n$ independent fair flips, call a position a streak position when the $k$ flips before it are hits.
Given at least one, choose uniformly among the streak positions using a selector independent of the flips and hidden from the filtration $\cF_t$ of the first $t$ flips.
Three flips and streaks of one hit show the bias (Table~\ref{tab:three-flips}).
The six sequences with a streak position have post-streak hit rates $1$ (HHH), $\tfrac12$ (HHM), $0$ (HMH), $0$ (HMM), $1$ (MHH) and $0$ (MHM), of mean $\tfrac5{12}$.
A hit at a streak position before the last flip makes the next flip a streak position as well, and the two share the weight of the sequence; a miss there adds none.
Hits therefore count for less than misses.
The mean is $\tfrac5{12}$ at $n=k+2$ for every $k$.
Over all sequences, with no report where no flip follows a streak, the bias is the sum over the flips of the covariance between the flip and the probability of its report given the flips so far, divided by the probability of a report (Proposition~\ref{prop:report-covariance}, Corollary~\ref{cor:hot-hand-covariance}).

The debt does not measure this bias, since it prices the wealth of a bet at the report and not the outcome of the flip that is reported.
In an unending sequence of flips, the first miss is a stopping time: the flip there is always a miss, though no bet gains in the mean.
Through $n=k+2$ the time of the chosen flip has factor one and is a randomized stopping time (Proposition~\ref{prop:hot-hand-boundary}(ii)).
It keeps both forms of Doob's theorem for the martingales of the law given a streak position.
From $n=k+3$ the factor is nontrivial (Proposition~\ref{prop:hot-hand-boundary}).
The exact rate then dips and returns toward $\tfrac12$ (Figure~\ref{fig:hot-hand-bias}, Proposition~\ref{prop:hot-hand-rate}).
For $k=3$ and $n=99$, near the design target of $100$ shots per player in the study reanalyzed in~\cite{miller2018econometricab}, the exact rate is $0.460$ and the debt is $0.137$ nats.

\subsection{Model search on five real tasks}\label{sec:exp-model-search}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{eval_model_search.pdf}
\caption{\textbf{On five model-selection tasks the anticipation debt of the best of $K$ models stays between $0.24$ and $0.44$ nats, while the search debt of the winning model grows as $\log K$.}
(a) The anticipation debt $\E[\log M_{\hat\tau}]$ of each task beside the search debt $\log K$ of a uniform audit prior, for $K=2,4,8,\dots,256$.
(b) The anticipation debts alone, beside those of a pool of $512$ scores without ties and of i.i.d.\ continuous scores (Proposition~\ref{prop:maxsel-debt}).
Four of the tasks follow the pool without ties.
Adult, whose best $32$ scores take $3$ values, departs from the pool without ties.
A model's score is its validation accuracy.}
\label{fig:eval-data-snooping-scaling}
\end{figure}

On each of five classification tasks (adult, covertype, higgs, electricity and MiniBooNE) a pool of $512$ configurations has been trained and scored.
The search draws $K$ of them in random order and reports the first with the best validation score.
The known pool gives the anticipation debt exactly, ties included (Appendix~\ref{app:b-exp-model-search}).
With $K$ from $2$ to $256$ this debt stays between $0.24$ and $0.44$ nats, while the search debt of the winning model grows to $\log 256\approx5.5$ nats (Figure~\ref{fig:eval-data-snooping-scaling}).
The two debts answer different questions, one about a bet that follows the whole search and one about the winner's own e-value (Section~\ref{sec:best-of-k}).

Here the scores in the pool are known from the start, though not their order.
On a pool without ties the anticipation debt is $0.43$ at $K=32$, its largest value over $K=2,4,8,\dots,256$, and falls for larger $K$: a search through the whole pool recognizes the best score when it comes, so at $K=512$ the first maximum is a stopping time and the debt is zero.
When the scores are unknown, independent draws from one continuous law, the debt rises with $K$ toward $0.457$ (Proposition~\ref{prop:maxsel-debt}).

\subsection{Estimating the factor from records}\label{sec:estimating}

The law of a report is often unknown while many independent records of paths and reports are at hand.
The factor can then be estimated by counting (Appendix~\ref{sec:estimator}).
Let record $i$ have the report time $\hat\tau^{(i)}$, and let $\gamma_t$ be a state statistic of the history up to step $t$, such as the current e-value and its running maximum.
At each step the records with the same value of $\gamma_t$ form a group.
At step $s$, record $i$ has two shares of records with no report before $s$, in its groups at $s$ and $s-1$,
\begin{equation}\label{eq:shares}
  \hat S^{+,(i)}_s=\frac{\#\{j:\hat\tau^{(j)}\ge s,\ \gamma^{(j)}_s=\gamma^{(i)}_s\}}{\#\{j:\gamma^{(j)}_s=\gamma^{(i)}_s\}},
  \qquad
  \hat S^{-,(i)}_s=\frac{\#\{j:\hat\tau^{(j)}\ge s,\ \gamma^{(j)}_{s-1}=\gamma^{(i)}_{s-1}\}}{\#\{j:\gamma^{(j)}_{s-1}=\gamma^{(i)}_{s-1}\}}
\end{equation}
Their ratio is the empirical form of the ratio in~\eqref{eq:coords}, so $\hat M^{(i)}_t=\prod_{s\le t}\hat S^{+,(i)}_s/\hat S^{-,(i)}_s$ estimates the factor.
The debt estimate is the average of $\log\hat M^{(i)}_{\hat\tau^{(i)}}$ over the records.

Take eight coin bets of Section~\ref{sec:two-step}, four won and reported at look $2$ and four lost and reported at look $1$, and group them by wealth.
At look $1$ all eight form one group, and half of them have $\hat\tau\ge2$.
At look $2$ the four won bets form a group in which all have $\hat\tau\ge2$, so their factor is $1/\tfrac12=2$.
The lost bets are read at look $1$, with factor $1$.
The estimate is $\tfrac12\log2$, the exact debt.
If the groups ignore the wealth, both shares at look $2$ are one half and the estimate is zero.

The correctness of the estimate depends on the grouping.
For a statistic with finitely many values, the estimator converges to the factor when $\gamma_t$ is \emph{sufficient}, that is, when $P(\tau\ge t\mid\cF_t)$ is a function of $\gamma_t$ and $P(\tau\ge t\mid\cF_{t-1})$ of $\gamma_{t-1}$ for every $t$.
If a statistic with finitely many values is not sufficient, the estimator converges instead to the product that defines $M$ in~\eqref{eq:coords}, with $\gamma_t$ in place of $\cF_t$.
This limit is in general neither $M$ nor a function of $M$.
On the $256$ paths of Section~\ref{sec:reporting-rules}, grouping by the wealth and its earlier maximum returns the exact debt $0.703$ of the full argmax rule, while the wealth alone returns $0.422$ (Appendix~\ref{sec:estimator}).
Permuting the reporting times across records makes the true factor one, so the mean estimate over the permutations, the \emph{permutation floor}, is the offset of the estimator on that many records when the time is independent of the path.
An estimated factor is a diagnostic.
A value divided by it need not be an e-value.
The same groups estimate each trajectory's index~\eqref{eq:index} as the sum over $t$ of the within-group frequency of a report at $t$.

\subsection{Semi-synthetic click streams}\label{sec:exp-click-streams}

The Upworthy Research Archive~\cite{matias2021upworthy} logs randomized tests that compare several packages, each a headline with an image for one story.
In each test used here, among the packages with at least $1{,}000$ impressions (the browser sessions assigned to each package), the one created first serves as the control and the others as treatment arms.
Semi-synthetic click streams over $40$ equal looks per arm are built from the archive's impressions and from its realized lifts, each arm's click rate divided by its control's (Appendix~\ref{app:b-exp-upworthy}).
Each treatment arm has a wealth against its control, which a click on the arm multiplies by $1+\eta$ and a click on the control by $1-\eta$, averaged over the stake $\eta$; its value is the arm's e-value.
The control receives as many impressions as the arm at every look, so under independent clicks the wealth is an e-process for the null that the arm's click rate is at most its control's.
Eight streams per arm are drawn under each of two \emph{unit models}, one with independent clicks and one with clicks drawn without replacement from finite pools.
This gives $116{,}408$ trajectories under each unit model.

The click rates behind every stream are known, so the factor can be computed.
The cumulative click counts of an arm and of its control form a Markov chain over the looks.
A backward recursion on the two counts gives the probability that a later look reaches the present maximum.
A report at the most significant interim look, the last look where the e-value attains its maximum, has a debt of $0.725$ nats with independent clicks and $0.673$ without replacement.
At the first such look the debt is $0.659$ and $0.595$ nats (Table~\ref{tab:upworthy-timing}).

The same trajectories test the estimator of Section~\ref{sec:estimating}.
They are grouped by bins of the current e-value and of its maximum at the earlier looks, both with an edge at $20$, and by whether the current value is below, at or above that maximum (Appendix~\ref{app:b-exp-upworthy}).
The discovery report, at the first look where the e-value reaches $20$ or else the last, is a stopping time, and no group straddles $20$.
The grouping is therefore sufficient for this time, its estimated debt is exactly $0$, and its estimated index is $1$ on every trajectory.
At the two \emph{maximum reports}, those at the last and at the first look where the e-value attains its maximum, the estimates are more than $800$ times their permutation floors and lie above the exact debts by $0.07$ to $0.15$ nats.
The grouping is not sufficient there, since it does not hold the arm or its two counts.

\section{Related work}\label{sec:related}

In continuous time, \cite{nikeghbali2007nonstopping} gives $\E[B_\tau]=\E[B_\infty A^\tau_\infty]$, with $A^\tau$ the dual optional projection of $\ind\{\tau\le t\}$.
In discrete time $A^\tau_\infty$ is the anticipation index, so Proposition~\ref{prop:index}(ii) is the discrete form; for bounded martingales it is also in~\cite{blanchetscalliet2019enlargement}.
The canonical pair of~\cite{kardaras2015stochastic} replaces a random time by a randomized stopping time under a second measure.
Its recursions for a finite horizon in discrete time are printed there~\cite[Section~3.1]{kardaras2015stochastic}.
Theorem~\ref{thm:pseudo-char} is the discrete form of the characterization of pseudo-stopping times in~\cite{NY05}, which is stated in discrete time in~\cite{blanchetscalliet2019enlargement}.
Our earlier preprint~\cite{balsubramani2026trajectories} (arXiv version~1) also has that characterization in discrete time, the supremum of the mean at the time over nonnegative supermartingales started at one, and the Brownian one-nat case.
Theorem~\ref{thm:main}(ii) and Corollary~\ref{cor:numeraire} are the discrete forms of the supermartingale property and of the exact optional-stopping deficit in~\cite{acciaio2016arbitrage}.
If $P(\tau\ge t\mid\cF_t)$ and $P(\tau\ge t\mid\cF_{t-1})$ vanish together at every~$t$, then for every martingale~$B$ the process $B/M$ stopped at~$\tau$ is a martingale in the filtration enlarged to make~$\tau$ a stopping time; this is stated in discrete time in~\cite[Corollary~3.8]{choulli2017noarbitrage} and~\cite{blanchetscalliet2019enlargement}.

The debt and the ledger have forms in the study of insiders.
In continuous time, under positive survival and up to a fixed horizon, the debt is the \emph{information premium} in the maximal expected logarithmic utility of a market stopped at the time, a relative entropy that vanishes exactly when the time is pseudo-stopping~\cite{choulli2022logoptimal}.
The density field is the purely atomic counterpart of the conditional-density approach~\cite{elkaroui2010what}.
Mutual information bounds the bias of an adaptively selected statistic~\cite{russo2016controlling}; in Theorem~\ref{thm:ladder} it caps a distance between couplings.
In a complete market the additional logarithmic utility of an insider with fixed extra knowledge is the Shannon information of that knowledge~\cite{amendinger1998additional,ankirchner2006shannon}.
The mutual information has this form with the time as the extra knowledge, while the debt is the largest growth of bets placed without knowledge of the time.
The ledger refines the conservation law of mutual and directed information~\cite{massey2005conservation}.
The alignment is the directed information from the path to the indicator process of the time, whereas the debt plus the revision is that from this process, delayed by one step, to the path (Proposition~\ref{prop:directed-split}).
The weight $\pi(\hat a)/q(\hat a)$ on the chosen analysis is that of anytime-valid off-policy evaluation~\cite{waudbysmith2024anytime}.
At a stopping time the bound $\E[E^{\hat a}_\tau\,\pi(\hat a)/q(\hat a)]\le1$ of Section~\ref{sec:evidence} is the PAC-Bayes inequality for a single draw from the posterior $q$, in expectation form~\cite{catoni2007pacbayesian}.
Its high-probability form is Theorem~1(i) of~\cite{rivasplata2020pacbayes}.
A high-probability bound for the same single draw is also given by Occam's hammer~\cite[Theorem~1]{blanchard2006occams}, at a level set by the audit prior and by a further prior over the inverse posterior density.
The post-streak selection of Proposition~\ref{prop:hot-hand-boundary} is that of~\cite{miller2018econometricab}.

\section{Conclusion}\label{sec:conclusion}
Doob's theorem describes one class of random times.
At every other random time its inequality for nonnegative supermartingales holds after division by one factor.
The defect of its equality for means is computed from the anticipation index, and that of its equality given the information at the time from the weights of Theorem~\ref{thm:conditional}.
The rule of the clock takes the place of a stopping time.
The factor at each step is the density of the report against that rule on the events known by then.
The factor is identically one exactly where every bounded fair game keeps its mean.
Elsewhere its expected logarithm is the anticipation debt, below one nat in discrete time.
At a finite horizon on a finite path space, the information that the time shares with the path is the sum of this debt, the post-time revision and the clock alignment.
An analyst who reports at a random time can therefore keep a threshold on an e-process at any look, divide by the factor where the conditional law of the time at each step is known, and use an adjuster or declared weights where it is not.
Choosing which of $K$ analyses to report adds a debt of its own, at most $\log K$ when they are weighted equally in advance.

\section*{Acknowledgments}
We acknowledge the use of large language models in preparing this work.

\bibliographystyle{plainnat}
\bibliography{information_random_time_arxiv}

\begin{thebibliography}{68}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Acciaio et~al.(2016)Acciaio, Fontana, and
  Kardaras]{acciaio2016arbitrage}
Beatrice Acciaio, Claudio Fontana, and Constantinos Kardaras.
\newblock Arbitrage of the first kind and filtration enlargements in
  semimartingale financial models.
\newblock \emph{Stochastic Processes and their Applications}, 126\penalty0
  (6):\penalty0 1761--1784, 2016.
\newblock \doi{10.1016/j.spa.2015.12.004}.

\bibitem[Agrawal et~al.(2018)Agrawal, Verschueren, Diamond, and
  Boyd]{agrawal2018rewriting}
Akshay Agrawal, Robin Verschueren, Steven Diamond, and Stephen Boyd.
\newblock A rewriting system for convex optimization problems.
\newblock \emph{Journal of Control and Decision}, 5\penalty0 (1):\penalty0
  42--60, 2018.
\newblock \doi{10.1080/23307706.2017.1397554}.

\bibitem[Aksamit(2026)]{aksamit2026entropy}
Anna Aksamit.
\newblock Entropy and additional utility of a discrete information disclosed
  progressively in time.
\newblock \emph{arXiv preprint arXiv:2603.24266}, 2026.

\bibitem[Aksamit and Jeanblanc(2017)]{aksamit2017enlargement}
Anna Aksamit and Monique Jeanblanc.
\newblock \emph{Enlargement of Filtration with Finance in View}.
\newblock SpringerBriefs in Quantitative Finance. Springer, Cham, 2017.
\newblock \doi{10.1007/978-3-319-41255-9}.

\bibitem[Aksamit and Li(2016)]{aksamit2016projections}
Anna Aksamit and Libo Li.
\newblock Projections, pseudo-stopping times and the immersion property.
\newblock In \emph{S{\'e}minaire de Probabilit{\'e}s XLVIII}, Lecture Notes in
  Mathematics, pages 459--467. Springer, 2016.
\newblock \doi{10.1007/978-3-319-44465-9_17}.

\bibitem[Altschul et~al.(1997)Altschul, Madden, Sch{\"a}ffer, Zhang, Zhang,
  Miller, and Lipman]{altschul1997gapped}
Stephen~F. Altschul, Thomas~L. Madden, Alejandro~A. Sch{\"a}ffer, Jinghui
  Zhang, Zheng Zhang, Webb Miller, and David~J. Lipman.
\newblock Gapped {BLAST} and {PSI-BLAST}: a new generation of protein database
  search programs.
\newblock \emph{Nucleic Acids Research}, 25\penalty0 (17):\penalty0 3389--3402,
  1997.
\newblock \doi{10.1093/nar/25.17.3389}.

\bibitem[Amendinger et~al.(1998)Amendinger, Imkeller, and
  Schweizer]{amendinger1998additional}
J{\"u}rgen Amendinger, Peter Imkeller, and Martin Schweizer.
\newblock Additional logarithmic utility of an insider.
\newblock \emph{Stochastic Processes and their Applications}, 75\penalty0
  (2):\penalty0 263--286, 1998.
\newblock \doi{10.1016/s0304-4149(98)00014-3}.

\bibitem[Ankirchner et~al.(2006)Ankirchner, Dereich, and
  Imkeller]{ankirchner2006shannon}
Stefan Ankirchner, Steffen Dereich, and Peter Imkeller.
\newblock The {S}hannon information of filtrations and the additional
  logarithmic utility of insiders.
\newblock \emph{The Annals of Probability}, 34\penalty0 (2):\penalty0 743--778,
  2006.
\newblock \doi{10.1214/009117905000000648}.

\bibitem[Baldi et~al.(2014)Baldi, Sadowski, and Whiteson]{baldi2014searching}
Pierre Baldi, Peter Sadowski, and Daniel Whiteson.
\newblock Searching for exotic particles in high-energy physics with deep
  learning.
\newblock \emph{Nature Communications}, 5\penalty0 (1):\penalty0 4308, 2014.

\bibitem[Balsubramani(2026)]{balsubramani2026trajectories}
Akshay Balsubramani.
\newblock Information on trajectories: martingales and random times.
\newblock \emph{arXiv preprint arXiv:2608.20337}, 2026.

\bibitem[Becker and Kohavi(1996)]{becker1996adult}
Barry Becker and Ronny Kohavi.
\newblock Adult.
\newblock UCI Machine Learning Repository, 1996.

\bibitem[Blackard and Dean(1999)]{blackard1999comparative}
Jock~A Blackard and Denis~J Dean.
\newblock Comparative accuracies of artificial neural networks and discriminant
  analysis in predicting forest cover types from cartographic variables.
\newblock \emph{Computers and Electronics in Agriculture}, 24\penalty0
  (3):\penalty0 131--151, 1999.

\bibitem[Blanchard and Fleuret(2006)]{blanchard2006occams}
Gilles Blanchard and Fran{\c{c}}ois Fleuret.
\newblock Occam's hammer: a link between randomized learning and multiple
  testing {FDR} control.
\newblock \emph{arXiv preprint arXiv:math/0608713}, 2006.

\bibitem[Blanchet-Scalliet et~al.(2019)Blanchet-Scalliet, Jeanblanc, and
  Romo~Romero]{blanchetscalliet2019enlargement}
Christophette Blanchet-Scalliet, Monique Jeanblanc, and Ricardo Romo~Romero.
\newblock Enlargement of filtration in discrete time.
\newblock In \emph{Risk and Stochastics: Ragnar Norberg}, pages 99--126. World
  Scientific, 2019.
\newblock \doi{10.1142/9781786341952_0007}.
\newblock Preprint: HAL hal-01253214.

\bibitem[Bowden and Trippa(2017)]{bowden2017unbiased}
Jack Bowden and Lorenzo Trippa.
\newblock Unbiased estimation for response adaptive clinical trials.
\newblock \emph{Statistical Methods in Medical Research}, 26\penalty0
  (5):\penalty0 2376--2388, 2017.

\bibitem[Catoni(2007)]{catoni2007pacbayesian}
Olivier Catoni.
\newblock \emph{{PAC}-{B}ayesian Supervised Classification: The Thermodynamics
  of Statistical Learning}, volume~56 of \emph{Institute of Mathematical
  Statistics Lecture Notes--Monograph Series}.
\newblock Institute of Mathematical Statistics, Beachwood, OH, 2007.

\bibitem[Choe and Ramdas(2026)]{choe2024combining}
Yo~Joong Choe and Aaditya Ramdas.
\newblock Combining evidence across filtrations.
\newblock \emph{Journal of the Royal Statistical Society Series B: Statistical
  Methodology}, 88\penalty0 (4):\penalty0 1492--1514, 2026.
\newblock \doi{10.1093/jrsssb/qkag058}.

\bibitem[Choulli and Deng(2017)]{choulli2017noarbitrage}
Tahir Choulli and Jun Deng.
\newblock No-arbitrage for informational discrete time market models.
\newblock \emph{Stochastics}, 89\penalty0 (3-4):\penalty0 628--653, 2017.
\newblock \doi{10.1080/17442508.2016.1276907}.

\bibitem[Choulli and Yansori(2022)]{choulli2022logoptimal}
Tahir Choulli and Sina Yansori.
\newblock Log-optimal and num{\'e}raire portfolios for market models stopped at
  a random time.
\newblock \emph{Finance and Stochastics}, 26\penalty0 (3):\penalty0 535--585,
  2022.
\newblock \doi{10.1007/s00780-022-00477-8}.

\bibitem[Dawid et~al.(2011)Dawid, de~Rooij, Shafer, Shen, Vereshchagin, and
  Vovk]{dawid2011insuring}
A.~Philip Dawid, Steven de~Rooij, Glenn Shafer, Alexander Shen, Nikolai
  Vereshchagin, and Vladimir Vovk.
\newblock Insuring against loss of evidence in game-theoretic probability.
\newblock \emph{Statistics \& Probability Letters}, 81\penalty0 (1):\penalty0
  157--162, 2011.
\newblock \doi{10.1016/j.spl.2010.10.013}.

\bibitem[de~la Pe{\~n}a et~al.(2026{\natexlab{a}})de~la Pe{\~n}a, Klass, de~la
  Pe{\~n}a, Ly, Neishloss, and Lin]{delapena2026exact}
Victor~H. de~la Pe{\~n}a, Michael~J. Klass, Victor~K. de~la Pe{\~n}a, Alexander
  Ly, Logan Neishloss, and Fangyuan Lin.
\newblock The exact {V}ille identity with applications to {E}-values.
\newblock \emph{arXiv preprint arXiv:2607.04620}, 2026{\natexlab{a}}.

\bibitem[de~la Pe{\~n}a et~al.(2026{\natexlab{b}})de~la Pe{\~n}a, Lin,
  Alemayehu, and de~la Pe{\~n}a]{delapena2026winners}
Victor~K. de~la Pe{\~n}a, Fangyuan Lin, Demissie Alemayehu, and Victor~H. de~la
  Pe{\~n}a.
\newblock Mitigating the winner's curse while controlling multiplicity:
  e-process methods for anytime-valid inference in dose-ranging trials.
\newblock \emph{arXiv preprint arXiv:2607.07699}, 2026{\natexlab{b}}.

\bibitem[Diamond and Boyd(2016)]{diamond2016cvxpy}
Steven Diamond and Stephen Boyd.
\newblock {CVXPY}: A {Python}-embedded modeling language for convex
  optimization.
\newblock \emph{Journal of Machine Learning Research}, 17\penalty0
  (83):\penalty0 1--5, 2016.

\bibitem[Doob(1953)]{doob1953stochastic}
Joseph~L. Doob.
\newblock \emph{Stochastic Processes}.
\newblock John Wiley \& Sons, New York, 1953.

\bibitem[El~Karoui et~al.(2010)El~Karoui, Jeanblanc, and
  Jiao]{elkaroui2010what}
Nicole El~Karoui, Monique Jeanblanc, and Ying Jiao.
\newblock What happens after a default: the conditional density approach.
\newblock \emph{Stochastic Processes and their Applications}, 120\penalty0
  (7):\penalty0 1011--1032, 2010.
\newblock \doi{10.1016/j.spa.2010.02.003}.

\bibitem[Goldacre et~al.(2019)Goldacre, Drysdale, Dale, Milosevic, Slade,
  Hartley, Marston, Powell-Smith, Heneghan, and Mahtani]{goldacre2019compare}
Ben Goldacre, Henry Drysdale, Aaron Dale, Ioan Milosevic, Eirion Slade, Philip
  Hartley, Cicely Marston, Anna Powell-Smith, Carl Heneghan, and Kamal~R.
  Mahtani.
\newblock {COMPare}: a prospective cohort study correcting and monitoring 58
  misreported trials in real time.
\newblock \emph{Trials}, 20\penalty0 (1):\penalty0 118, 2019.
\newblock \doi{10.1186/s13063-019-3173-2}.

\bibitem[Goulart and Chen(2026)]{goulart2026clarabel}
Paul~J. Goulart and Yuwen Chen.
\newblock Clarabel: An interior-point solver for conic programs with quadratic
  objectives.
\newblock \emph{Mathematical Programming Computation}, 18\penalty0
  (4):\penalty0 1279--1361, 2026.
\newblock \doi{10.1007/s12532-026-00320-7}.

\bibitem[Gr\"unwald et~al.(2024)Gr\"unwald, de~Heide, and
  Koolen]{heide2024safe}
Peter Gr\"unwald, Rianne de~Heide, and Wouter Koolen.
\newblock Safe testing.
\newblock \emph{Journal of the Royal Statistical Society Series B: Statistical
  Methodology}, 86\penalty0 (5):\penalty0 1091--1128, 2024.
\newblock \doi{10.1093/jrsssb/qkae011}.

\bibitem[Harries(1999)]{harries1999splice2}
Michael Harries.
\newblock {Splice-2} comparative evaluation: Electricity pricing.
\newblock Technical Report UNSW-CSE-TR-9905, School of Computer Science and
  Engineering, University of New South Wales, 1999.

\bibitem[Howard et~al.(2021)Howard, Ramdas, McAuliffe, and Sekhon]{howard2020b}
Steven~R. Howard, Aaditya Ramdas, Jon McAuliffe, and Jasjeet Sekhon.
\newblock Time-uniform, nonparametric, nonasymptotic confidence sequences.
\newblock \emph{The Annals of Statistics}, 49\penalty0 (2):\penalty0
  1055--1080, 2021.
\newblock \doi{10.1214/20-AOS1991}.

\bibitem[Jeulin(1980)]{jeulin1980semimartingales}
Thierry Jeulin.
\newblock \emph{Semi-martingales et grossissement d'une filtration}, volume 833
  of \emph{Lecture Notes in Mathematics}.
\newblock Springer, Berlin, 1980.
\newblock \doi{10.1007/BFb0093539}.

\bibitem[{J.P. Morgan/Reuters}(1996)]{longerstaey1996riskmetricstmtechnical}
{J.P. Morgan/Reuters}.
\newblock \emph{{RiskMetrics}---Technical Document}.
\newblock New York, fourth edition, December 1996.

\bibitem[Kaplan and Meier(1958)]{kaplan1958nonparametric}
Edward~L. Kaplan and Paul Meier.
\newblock Nonparametric estimation from incomplete observations.
\newblock \emph{Journal of the American Statistical Association}, 53\penalty0
  (282):\penalty0 457--481, 1958.
\newblock \doi{10.1080/01621459.1958.10501452}.

\bibitem[Kardaras(2015)]{kardaras2015stochastic}
Constantinos Kardaras.
\newblock On the stochastic behaviour of optional processes up to random times.
\newblock \emph{The Annals of Applied Probability}, 25\penalty0 (2):\penalty0
  429--464, 2015.
\newblock \doi{10.1214/13-AAP976}.

\bibitem[Karlin and Altschul(1990)]{karlin1990methods}
S.~Karlin and S.~F. Altschul.
\newblock Methods for assessing the statistical significance of molecular
  sequence features by using general scoring schemes.
\newblock \emph{Proceedings of the National Academy of Sciences}, 87\penalty0
  (6):\penalty0 2264--2268, 1990.
\newblock \doi{10.1073/pnas.87.6.2264}.

\bibitem[Knight and Maisonneuve(1994)]{knight1994characterization}
Frank~B Knight and Bernard Maisonneuve.
\newblock A characterization of stopping times.
\newblock \emph{The Annals of Probability}, 22\penalty0 (3):\penalty0
  1600--1606, 1994.

\bibitem[Koolen and Gr{\"u}nwald(2022)]{koolen2024int}
Wouter~M. Koolen and Peter Gr{\"u}nwald.
\newblock Log-optimal anytime-valid {$E$}-values.
\newblock \emph{International Journal of Approximate Reasoning}, 141:\penalty0
  69--82, 2022.
\newblock \doi{10.1016/j.ijar.2021.09.010}.

\bibitem[Kramer(1998)]{kramer1998directed}
Gerhard Kramer.
\newblock \emph{Directed information for channels with feedback}, volume~11 of
  \emph{ETH Series in Information Processing}.
\newblock Hartung-Gorre, Konstanz, Germany, 1998.

\bibitem[Larsson et~al.(2025)Larsson, Ramdas, and Ruf]{larsson2025numeraire}
Martin Larsson, Aaditya Ramdas, and Johannes Ruf.
\newblock The numeraire e-variable and reverse information projection.
\newblock \emph{The Annals of Statistics}, 53\penalty0 (3):\penalty0
  1015--1043, 2025.
\newblock \doi{10.1214/24-AOS2487}.

\bibitem[Levin and Peres(2017)]{levin2017}
David~A. Levin and Yuval Peres.
\newblock \emph{Markov Chains and Mixing Times}.
\newblock American Mathematical Society, second edition, 2017.
\newblock ISBN 978-1-4704-2962-1.

\bibitem[Li(2022)]{li2022characterisation}
Libo Li.
\newblock Characterisation of honest times and optional semimartingales of
  class-({$\Sigma$}).
\newblock \emph{Journal of Theoretical Probability}, 35\penalty0 (4):\penalty0
  2145--2175, 2022.
\newblock \doi{10.1007/s10959-021-01154-w}.

\bibitem[Li and Rutkowski(2012)]{li2012multiplicative}
Libo Li and Marek Rutkowski.
\newblock Random times and multiplicative systems.
\newblock \emph{Stochastic Processes and their Applications}, 122\penalty0
  (5):\penalty0 2053--2077, 2012.
\newblock \doi{10.1016/j.spa.2012.02.011}.

\bibitem[Massey(1990)]{massey1990causality}
James~L. Massey.
\newblock Causality, feedback and directed information.
\newblock In \emph{Proceedings of the International Symposium on Information
  Theory and its Applications (ISITA-90)}, pages 303--305, 1990.

\bibitem[Massey and Massey(2005)]{massey2005conservation}
James~L. Massey and Peter~C. Massey.
\newblock Conservation of mutual and directed information.
\newblock In \emph{Proceedings of the 2005 IEEE International Symposium on
  Information Theory}, pages 157--158. IEEE, 2005.
\newblock \doi{10.1109/ISIT.2005.1523313}.

\bibitem[Matias et~al.(2021)Matias, Munger, Le~Quere, and
  Ebersole]{matias2021upworthy}
J.~Nathan Matias, Kevin Munger, Marianne~Aubin Le~Quere, and Charles Ebersole.
\newblock The {Upworthy} {Research} {Archive}, a time series of 32,487
  experiments in {U.S.} media.
\newblock \emph{Scientific Data}, 8\penalty0 (1):\penalty0 195, 2021.
\newblock \doi{10.1038/s41597-021-00934-7}.

\bibitem[Miller and Sanjurjo(2018)]{miller2018econometricab}
Joshua~B. Miller and Adam Sanjurjo.
\newblock Surprised by the hot hand fallacy? {A} truth in the law of small
  numbers.
\newblock \emph{Econometrica}, 86\penalty0 (6):\penalty0 2019--2047, 2018.
\newblock \doi{10.3982/ECTA14943}.

\bibitem[Nikeghbali(2006)]{Nikeghbali2006essay}
Ashkan Nikeghbali.
\newblock An essay on the general theory of stochastic processes.
\newblock \emph{Probability Surveys}, 3:\penalty0 345--412, 2006.
\newblock \doi{10.1214/154957806000000104}.

\bibitem[Nikeghbali(2007)]{nikeghbali2007nonstopping}
Ashkan Nikeghbali.
\newblock Non-stopping times and stopping theorems.
\newblock \emph{Stochastic Processes and their Applications}, 117\penalty0
  (4):\penalty0 457--475, 2007.

\bibitem[Nikeghbali and Yor(2005)]{NY05}
Ashkan Nikeghbali and Marc Yor.
\newblock A definition and some characteristic properties of pseudo-stopping
  times.
\newblock \emph{The Annals of Probability}, 33\penalty0 (5):\penalty0
  1804--1824, 2005.
\newblock \doi{10.1214/009117905000000297}.

\bibitem[Nikeghbali and Yor(2006)]{nikeghbali2006doobs}
Ashkan Nikeghbali and Marc Yor.
\newblock Doob's maximal identity, multiplicative decompositions and
  enlargements of filtrations.
\newblock \emph{Illinois Journal of Mathematics}, 50\penalty0 (1-4):\penalty0
  791--814, 2006.
\newblock \doi{10.1215/ijm/1258059492}.

\bibitem[Park et~al.(2012)Park, Sheetlin, Ma, Madden, and Spouge]{park2012new}
Yonil Park, Sergey Sheetlin, Ning Ma, Thomas~L Madden, and John~L Spouge.
\newblock New finite-size correction for local alignment score distributions.
\newblock \emph{BMC research notes}, 5\penalty0 (1):\penalty0 286, 2012.

\bibitem[Permuter et~al.(2011)Permuter, Kim, and
  Weissman]{permuter2011interpretations}
Haim~H. Permuter, Young-Han Kim, and Tsachy Weissman.
\newblock Interpretations of directed information in portfolio theory, data
  compression, and hypothesis testing.
\newblock \emph{IEEE Transactions on Information Theory}, 57\penalty0
  (6):\penalty0 3248--3259, 2011.
\newblock \doi{10.1109/TIT.2011.2136270}.

\bibitem[Price(1970)]{price1970selection}
George~R Price.
\newblock Selection and covariance.
\newblock \emph{Nature}, 227\penalty0 (5257):\penalty0 520--521, 1970.
\newblock \doi{10.1038/227520a0}.

\bibitem[Ramagopalan et~al.(2014)Ramagopalan, Skingsley, Handunnetthi, Klingel,
  Magnus, Pakpoor, and Goldacre]{ramagopalan2014prevalence}
Sreeram~V. Ramagopalan, Andrew~P. Skingsley, Lahiru Handunnetthi, Michelle
  Klingel, Daniel Magnus, Julia Pakpoor, and Ben Goldacre.
\newblock Prevalence of primary outcome changes in clinical trials registered
  on {ClinicalTrials.gov}: a cross-sectional study.
\newblock \emph{F1000Research}, 3:\penalty0 77, 2014.
\newblock \doi{10.12688/f1000research.3784.1}.

\bibitem[Ramdas and Wang(2025)]{ramdas2025hypothesis}
Aaditya Ramdas and Ruodu Wang.
\newblock Hypothesis testing with e-values.
\newblock \emph{Foundations and Trends{\textregistered} in Statistics},
  1\penalty0 (1-2):\penalty0 1--390, 2025.
\newblock \doi{10.1561/3600000002}.

\bibitem[Ramdas et~al.(2020)Ramdas, Ruf, Larsson, and
  Koolen]{ramdas2020admissible}
Aaditya Ramdas, Johannes Ruf, Martin Larsson, and Wouter Koolen.
\newblock Admissible anytime-valid sequential inference must rely on
  nonnegative martingales.
\newblock \emph{arXiv preprint arXiv:2009.03167}, 2020.

\bibitem[Rivasplata et~al.(2020)Rivasplata, Kuzborskij, Szepesv{\'a}ri, and
  Shawe-Taylor]{rivasplata2020pacbayes}
Omar Rivasplata, Ilja Kuzborskij, Csaba Szepesv{\'a}ri, and John Shawe-Taylor.
\newblock {PAC-Bayes} analysis beyond the usual bounds.
\newblock \emph{Advances in Neural Information Processing Systems},
  33:\penalty0 16833--16845, 2020.

\bibitem[Robbins(1970)]{herbert1970statistical}
Herbert Robbins.
\newblock Statistical methods related to the law of the iterated logarithm.
\newblock \emph{The Annals of Mathematical Statistics}, 41\penalty0
  (5):\penalty0 1397--1409, 1970.
\newblock \doi{10.1214/aoms/1177696786}.

\bibitem[Roe et~al.(2005)Roe, Yang, Zhu, Liu, Stancu, and
  McGregor]{roe2005boosted}
Byron~P Roe, Hai-Jun Yang, Ji~Zhu, Yong Liu, Ion Stancu, and Gordon McGregor.
\newblock Boosted decision trees as an alternative to artificial neural
  networks for particle identification.
\newblock \emph{Nuclear Instruments and Methods in Physics Research Section A:
  Accelerators, Spectrometers, Detectors and Associated Equipment},
  543\penalty0 (2-3):\penalty0 577--584, 2005.

\bibitem[Russo and Zou(2016)]{russo2016controlling}
Daniel Russo and James Zou.
\newblock Controlling bias in adaptive data analysis using information theory.
\newblock In \emph{Artificial Intelligence and Statistics (AISTATS)}, volume~51
  of \emph{Proceedings of Machine Learning Research}, pages 1232--1240, 2016.

\bibitem[Shin et~al.(2019)Shin, Ramdas, and Rinaldo]{shin2019sample}
Jaehyeok Shin, Aaditya Ramdas, and Alessandro Rinaldo.
\newblock Are sample means in multi-armed bandits positively or negatively
  biased?
\newblock \emph{Advances in Neural Information Processing Systems},
  32:\penalty0 7102--7111, 2019.

\bibitem[Solan et~al.(2012)Solan, Tsirelson, and Vieille]{solan2012random}
Eilon Solan, Boris Tsirelson, and Nicolas Vieille.
\newblock Random stopping times in stopping problems and stopping games.
\newblock \emph{arXiv preprint arXiv:1211.5802}, 2012.

\bibitem[{U.S. National Library of Medicine}(2026)]{clinicaltrialsgov2026}
{U.S. National Library of Medicine}.
\newblock {ClinicalTrials.gov}: A database of privately and publicly funded
  clinical studies conducted around the world.
\newblock \url{https://clinicaltrials.gov}, 2026.
\newblock Trial records and results database.

\bibitem[Vanschoren et~al.(2014)Vanschoren, van Rijn, Bischl, and
  Torgo]{vanschoren2014openml}
Joaquin Vanschoren, Jan~N van Rijn, Bernd Bischl, and Luis Torgo.
\newblock {OpenML}: networked science in machine learning.
\newblock \emph{ACM SIGKDD Explorations Newsletter}, 15\penalty0 (2):\penalty0
  49--60, 2014.

\bibitem[Ville(1939)]{ville1939b}
Jean Ville.
\newblock \emph{{\'E}tude critique de la notion de collectif}.
\newblock Number 218 in Th{\`e}ses de l'entre-deux-guerres. Gauthier-Villars,
  Paris, 1939.

\bibitem[Vovk and Wang(2021)]{vovk2021evalues}
Vladimir Vovk and Ruodu Wang.
\newblock E-values: Calibration, combination and applications.
\newblock \emph{The Annals of Statistics}, 49\penalty0 (3):\penalty0
  1736--1754, 2021.

\bibitem[Waudby-Smith et~al.(2024)Waudby-Smith, Wu, Ramdas, Karampatziakis, and
  Mineiro]{waudbysmith2024anytime}
Ian Waudby-Smith, Lili Wu, Aaditya Ramdas, Nikos Karampatziakis, and Paul
  Mineiro.
\newblock Anytime-valid off-policy inference for contextual bandits.
\newblock \emph{ACM/IMS Journal of Data Science}, 1\penalty0 (3):\penalty0
  1--42, 2024.
\newblock \doi{10.1145/3643693}.

\bibitem[Williams(2002)]{williams2002nonstoppingtime}
David Williams.
\newblock A `non-stopping' time with the optional-stopping property.
\newblock \emph{Bulletin of the London Mathematical Society}, 34\penalty0
  (5):\penalty0 610--612, 2002.

\end{thebibliography}

\appendix
\appendixletterskipI
\appendixstatementnumbers
\appendixtitle

\section{Guide to the results}\label{app:guide}

Table~\ref{tab:guide} lists the formal results of the paper by the question that each one answers.
Every row states the result in words, gives its value on a small example, and ends with the page of the statement and, for a result proved here, the page of the proof.
The proofs stand together at the end, in Appendix~\ref{app:proofs}.
In this guide a \emph{fair game} is a martingale; a \emph{bet} is a nonnegative fair game that starts at one.
The example is the two-look report of Section~\ref{sec:two-step} unless the row names another.
A fair coin is tossed between two looks, the wealth is $1$ at look $1$ and $2$ or $0$ at look $2$, and the report comes at the look with the larger wealth.
Table~\ref{tab:symbols} lists the main symbols with their values on this report.

\begingroup\footnotesize\let\midrule\rowrule
\setlength{\tabcolsep}{4pt}
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{6.8cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{1.1cm}@{}}
\caption{\textbf{The results by the question that they answer.}
The last column gives the page of the statement and the page of the proof; two results rest on their cited source.}\label{tab:guide}\\
\toprule
Result & In words & On an example & Pages \\
\endfirsthead
\toprule
Result & In words & On an example & Pages \\[\aboverulesep]
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
\midrule
\multicolumn{4}{@{}l}{\emph{Computing at the time of a report (Section~\ref{sec:objects}, Appendix~\ref{app:objects})}} \\*
\midrule
Proposition~\ref{prop:factorization}, survival factorization & The probability that no report has come yet is the remaining part of the clock times the factor. The probability of a report now is the clock's step times the factor. & After a win the clock steps by $\tfrac12$ and the factor is $2$, so the report comes for sure. & \pageref{prop:factorization}, \pageref{pf:factorization} \\
\midrule
Theorem~\ref{thm:main}, optional stopping at every random time & Any mean at the report is the mean of a weighted sum along the path. A bet divided by the factor has mean at most one, and, given the information at an interim look and no earlier report, mean at most its value there. A bounded fair game gains the covariance of its final value with the index. & The mean wealth is $\tfrac32=1+\tfrac12$, and the wealth divided by the factor is $1$. & \pageref{thm:main}, \pageref{pf:main} \\
\midrule
Proposition~\ref{prop:index}, anticipation index & The index has mean one. The mean of a bounded fair game at the report is the mean of its final value weighted by the index. & The index is $\tfrac32$ after a win and $\tfrac12$ after a loss, and $\tfrac12\cdot2\cdot\tfrac32=\tfrac32$. & \pageref{prop:index}, \pageref{pf:index} \\
\midrule
Theorem~\ref{thm:rep}, expectation at a random time & When an adapted process is integrable at the report, its mean there is the mean of a sum over the steps. Each value in the sum is weighted by the probability of a report at its step, given the information there, or by the factor times the clock's step. & $\tfrac12$ from look $1$ and $\tfrac12\cdot2$ from look $2$ add up to $\tfrac32$. & \pageref{thm:rep}, \pageref{pf:rep} \\
\midrule
Proposition~\ref{prop:report-covariance}, the outcome at the report & The mean outcome at the report differs from its usual mean by the covariances, step by step, between the outcome and the probability of a report now, added up and divided by the probability of a report. An outcome that has its usual mean given the past also has it at the report when the probability of a report now is settled one step ahead. One part of each covariance comes from the clock and one from the factor. & At the first miss of a fair coin the covariances $-\tfrac14,-\tfrac18,\dots$ add up to $-\tfrac12$, and the reported flip is always a miss. & \pageref{prop:report-covariance}, \pageref{pf:report-covariance} \\
\midrule
Lemma~\ref{lem:positivity}, positivity at the report & At the report itself the factor and the clock's step are positive, so their logarithms are finite. & The factor is $0$ only after a loss, when the report has already come. & \pageref{lem:positivity}, \pageref{pf:positivity} \\
\midrule
Lemma~\ref{lem:zeros}, zeros of the factor & Where the factor is zero the clock stands still. The mean of one over the factor at the report is the probability that the clock's rule ever stops. & Both are $\tfrac12\cdot\tfrac12+\tfrac12\cdot1=\tfrac34$. & \pageref{lem:zeros}, \pageref{pf:zeros} \\
\midrule
\multicolumn{4}{@{}l}{\emph{Times at which Doob's theorem holds (Section~\ref{sec:b-boundary}, Appendix~\ref{app:b-honest})}} \\*
\midrule
Theorem~\ref{thm:pseudo-char}, pseudo-stopping times & Bounded fair games keep their means exactly when the index is one, when the factor is one, and when the information of a step never changes the probability that no report has come before that step. & A look chosen by a separate coin has index $\tfrac12+\tfrac12=1$. & \pageref{thm:pseudo-char}, \pageref{pf:pseudo-char} \\
\midrule
Theorem~\ref{thm:conditional}, the conditional form & Given all that is known at the report, the final value of every bounded fair game is on average its present value exactly when the report reads nothing later than itself. & A report at look $1$ reveals the loss: the wealth is $1$ there and $0$ at the end. & \pageref{thm:conditional}, \pageref{pf:conditional} \\
\midrule
Theorem~\ref{thm:stop-char}, stopping times & A stopping time is a time whose clock jumps from zero to one at the report. & The clock stands at $\tfrac12$ at look $1$, so the two-look report is no stopping time. & \pageref{thm:stop-char}, \pageref{pf:stop-char} \\
\midrule
Proposition~\ref{prop:honest-boundary}, honest times & The last time at which an adapted event holds keeps the means of bounded fair games only if it is a stopping time. & The two-look report is the time of the maximum, and its factor is $2$ or $0$ at look $2$. & \pageref{prop:honest-boundary}, \pageref{pf:honest-boundary} \\
\midrule
Proposition~\ref{prop:honest-pair}, honesty on the pair & A time is honest exactly when no step leaves open both that the report comes now and that it has come already. & With a separate coin both have probability $\tfrac12$ at look $2$, so this time is not honest. & \pageref{prop:honest-pair}, \pageref{pf:honest-pair} \\
\midrule
Theorem~\ref{thm:honest-normal-form}, honest times in continuous time & Under~(CA), every honest time is the last time at which some game, a nonnegative local martingale from one to zero, stands at its running maximum. The time is still ahead with probability equal to the present value over that maximum. & At the value $1.5$, after a maximum of $3$, the probability is $\tfrac12$. & \pageref{thm:honest-normal-form}, \pageref{pf:honest-normal-form} \\
\midrule
Proposition~\ref{prop:honest-identification}, their clock and factor & The factor is the game itself, and the clock is one less the reciprocal of its maximum so far. & At the value $1.5$, after a maximum of $3$, the factor is $1.5$ and the clock $\tfrac23$. & \pageref{prop:honest-identification}, \pageref{pf:honest-identification} \\
\midrule
Proposition~\ref{prop:honest-clock-law}, the final clock & The final value of that clock is uniform on $(0,1)$. & It exceeds $\tfrac34$ when the game exceeds $4$, with probability $\tfrac14$. & \pageref{prop:honest-clock-law}, \pageref{pf:honest-clock-law} \\
\midrule
\multicolumn{4}{@{}l}{\emph{The price of anticipation (Sections~\ref{sec:debt} and~\ref{sec:taxonomy}, Appendix~\ref{app:debt})}} \\*
\midrule
Proposition~\ref{prop:debt-divergence}, the debt as a divergence & The debt is the relative entropy of the report against its clock, and it is zero only at times that keep the mean. & It is $\tfrac12\log2\approx0.347$, above the lower bound $-\log\E[\Clk_\infty]=\log\tfrac43\approx0.288$. & \pageref{prop:debt-divergence}, \pageref{pf:debt-divergence} \\
\midrule
Corollary~\ref{cor:numeraire}, the best bet & The debt is the largest expected log-wealth of a bet at the report. Another bet falls short of the debt by a relative entropy. & Half the stake on a win gives $\tfrac12\log\tfrac32\approx0.203$. & \pageref{cor:numeraire}, \pageref{pf:numeraire} \\
\midrule
Corollary~\ref{cor:debt-bridge}, a bound by the index & The debt is at most the logarithm of the largest value of the index. & $0.347\le\log\tfrac32\approx0.405$. & \pageref{cor:debt-bridge}, \pageref{pf:debt-bridge} \\
\midrule
Corollary~\ref{cor:one-nat-ceiling}, one nat & The expected logarithm of the largest value of a bet is at most one, and so is the debt of every random time. & Double or nothing until the first loss gives $\log2\approx0.693$. & \pageref{cor:one-nat-ceiling}, \pageref{pf:one-nat-ceiling} \\
\midrule
Corollary~\ref{cor:ceiling-attainment}, how near one nat & In discrete time the debt is below one nat and comes as near as one likes. In continuous time under~(CA), the last maximum of a bet that ends at zero costs one nat. & One step before the loss in a game at odds $r$, the debt is $0.693$ at $r=2$ and $0.953$ at $r=1.1$ (Appendix~\ref{sec:doubling}). & \pageref{cor:ceiling-attainment}, \pageref{pf:ceiling-attainment} \\
\midrule
Theorem~\ref{thm:ville-tight}, the largest value of a fair game & A bet that ends at zero reaches a level $x\ge1$ with probability $1/x$, less a term for the jump over the level. & Double or nothing reaches the level $3$ with probability $\tfrac13(1-\tfrac14)=\tfrac14$. & \pageref{thm:ville-tight}, \pageref{pf:ville-tight} \\
\midrule
Proposition~\ref{prop:max-debt-exact}, its expected logarithm & The expected logarithm of the largest value is one nat less a mean of the jumps over all levels. & For double or nothing the jumps take $0.307$ and leave $0.693$. & \pageref{prop:max-debt-exact}, \pageref{pf:max-debt-exact} \\
\midrule
Proposition~\ref{prop:one-step-peek}, one step before an event & One step before a stopping time, the debt is the mean of a sum over the steps survived. Each term is the logarithm of one over the conditional probability of surviving that step. & After a win the report has survived one step of probability $\tfrac12$, which adds $\log2$. & \pageref{prop:one-step-peek}, \pageref{pf:one-step-peek} \\
\midrule
Proposition~\ref{prop:maxsel-debt}, the best of $K$ scores & The debt of reporting the best of $K$ independent scores with a common continuous law has a closed form. It rises with $K$ and stays below $0.46$ nats. & It is $\tfrac14$ at $K=2$ and $0.4557$ at $K=256$. & \pageref{prop:maxsel-debt}, \pageref{pf:maxsel-debt} \\
\midrule
\multicolumn{4}{@{}l}{\emph{Evidence at a random time (Section~\ref{sec:evidence}, Appendix~\ref{app:b-deferred-evidence})}} \\*
\midrule
Proposition~\ref{prop:peek-one-time}, the largest mean & The largest mean that a bet can have at the report is the largest value of the index. & It is $\tfrac32$, and the wealth itself has this mean. & \pageref{prop:peek-one-time}, cited \\
\midrule
Proposition~\ref{prop:infinite-peek}, an infinite mean & Without a horizon the mean at the best look can be infinite, so no constant divisor restores the guarantee. & Under double or nothing each round adds $\tfrac12$ to the mean. & \pageref{prop:infinite-peek}, cited \\
\midrule
Proposition~\ref{prop:peeking-selection}, the best of $k$ times & The mean of the largest of $k$ reported values is the sum of their means less their overlap. When each value is an e-value, the logarithm of this mean is at most $\log k$. & Reports at look $1$ and at look $2$ have the overlap $\tfrac12$, and $1+1-\tfrac12=\tfrac32$. & \pageref{prop:peeking-selection}, \pageref{pf:peeking-selection} \\
\midrule
\multicolumn{4}{@{}l}{\emph{Choosing the analysis (Section~\ref{sec:choose-analysis}, Appendix~\ref{app:b-deferred-branch})}} \\*
\midrule
Theorem~\ref{thm:branch-correction}, one choice & At a stopping time, the chosen e-value times its prior weight over the conditional probability of choosing it, given what is known at the report, is again an e-value. & The best of five equally weighted analyses, shown at $40$, counts as $\tfrac{40}5=8$. & \pageref{thm:branch-correction}, \pageref{pf:branch-correction} \\
\midrule
Theorem~\ref{thm:cumulative-balance}, a chain of choices & The corrected values of reports made one after another at stopping times multiply to an e-value when each report starts its evidence afresh and each choice uses only the data up to its report and fresh randomness. & A reused coin breaks the bound: one hidden fair coin picks the winning or the losing bet at both reports, and the product is $4$ or $0$, of mean $2$. & \pageref{thm:cumulative-balance}, \pageref{pf:cumulative-balance} \\
\midrule
Proposition~\ref{prop:combined-rn}, both corrections & At any random time, the value of the chosen analysis, corrected for the choice and divided by the factor, has mean at most one. & With a tails bet of equal weight and the winning bet shown, a win in the two-look report counts as $2\cdot\tfrac12/2=\tfrac12$. & \pageref{prop:combined-rn}, \pageref{pf:combined-rn} \\
\midrule
Proposition~\ref{prop:declared-report}, weights declared in advance & Weights over the looks and the analyses that are declared in advance correct a report without the law of its time. & With weights $\tfrac12$ on each look the corrected mean is $\tfrac34$. & \pageref{prop:declared-report}, \pageref{pf:declared-report} \\
\midrule
\multicolumn{4}{@{}l}{\emph{The information in a report time, at a finite horizon on a finite path space (Section~\ref{sec:ledger}, Appendix~\ref{app:b-deferred-ledger})}} \\*
\midrule
Theorem~\ref{thm:ledger}, the ledger & The information between the time and the path is the sum of the debt, the revision and the clock alignment. On each path the ratio $\alpha_T(\tau)/\alpha_0(\tau)$ behind it is a product of three terms. & $\log2=\tfrac12\log2+\tfrac12\log2+0$. & \pageref{thm:ledger}, \pageref{pf:ledger} \\
\midrule
Proposition~\ref{prop:ledger-divergences}, its terms as divergences & Each term is the relative entropy of a law of a path and a step against a measure of mass at most one, so none is negative. & The report has mass $\tfrac12$ on a win at look $2$, and the clock's rule $\tfrac14$. & \pageref{prop:ledger-divergences}, \pageref{pf:ledger-divergences} \\
\midrule
Corollary~\ref{cor:revision-bridge}, a floor under the revision & The revision is at least the mean of minus the logarithm of the index, which is positive unless the index is one. & $0.347\ge\tfrac12\log\tfrac43\approx0.144$. & \pageref{cor:revision-bridge}, \pageref{pf:revision-bridge} \\
\midrule
Theorem~\ref{thm:ladder}, the nearest rules & The nearest rule that reads only the past and coins of its own is at the distance of the debt plus the revision. The distance to the nearest pseudo-stopping time lies between the debt and this sum. & Both distances are $\log2$, to a look drawn by a separate fair coin. & \pageref{thm:ladder}, \pageref{pf:ladder} \\
\midrule
Corollary~\ref{cor:grow}, the best bet against all of them & The distance to the nearest pseudo-stopping time is the best growth of a payoff whose mean is at most one at every pseudo-stopping time. & Pay $2$ when the better look is reported and $0$ otherwise: the growth is $\log2$. & \pageref{cor:grow}, \pageref{pf:grow} \\
\midrule
Theorem~\ref{thm:recouple}, independence & An independent draw of the time is at the distance of the whole information. A weight on path and time can make them independent and keep the law of each exactly when no path rules out a possible value of the time. & The toss rules out one of the looks, and $\alpha_0(\tau)/\alpha_T(\tau)$ has mean only $\tfrac12$. & \pageref{thm:recouple}, \pageref{pf:recouple} \\
\midrule
Proposition~\ref{prop:directed-split}, flows of information & The alignment is the information that flows from the path to the report. The debt plus the revision is the flow back from a report heard one step late. & The flows are $0$ and $\log2$. & \pageref{prop:directed-split}, \pageref{pf:directed-split} \\
\midrule
\multicolumn{4}{@{}l}{\emph{Selection biases (Section~\ref{sec:experiments}, Appendix~\ref{app:b-deferred-applications})}} \\*
\midrule
Corollary~\ref{cor:hot-hand-covariance}, the bias after a streak & At every hit probability strictly between $0$ and $1$, each position that a streak can precede, except the last, adds a negative term to the bias. With two flips beyond the streak length the bias has a closed form that does not contain that length. & With three fair flips and streaks of one hit the one term is $-\tfrac1{16}$, and the bias $-\tfrac1{16}\big/\tfrac34=-\tfrac1{12}$ lowers the hit rate from $\tfrac12$ to $\tfrac5{12}$. & \pageref{cor:hot-hand-covariance}, \pageref{pf:hot-hand-covariance} \\
\midrule
Proposition~\ref{prop:hot-hand-boundary}, the hot hand and Doob's theorem & A flip picked among those that follow $k$ hits in a row keeps Doob's theorem, for martingales of the law given that such a flip exists, in sequences of up to $k+2$ flips and in no longer ones. & With $k=2$ and five flips, after three opening hits the fourth flip moves the factor from $1$ to $\tfrac87$ (a hit) or $\tfrac67$ (a miss). & \pageref{prop:hot-hand-boundary}, \pageref{pf:hot-hand-boundary} \\
\midrule
Proposition~\ref{prop:hot-hand-rate}, the post-streak rate & A recursion, with a closed form at $k=1$, gives the expected hit rate of a fair coin after a streak. & It is $\tfrac5{12}$ for every $k$ in sequences of $k+2$ flips. & \pageref{prop:hot-hand-rate}, \pageref{pf:hot-hand-rate} \\
\midrule
Corollary~\ref{cor:close-games}, the next point of a close game & Between equal sides, among games that stay close, the side ahead takes the next point less often than half of the time, unless too few points are left for the lead to leave the band. The rate in games that stay close for long does not depend on the abilities. & One ahead with two points to play, in a band of two, the rate is $\tfrac13$. & \pageref{cor:close-games}, \pageref{pf:close-games} \\
\end{longtable}
\endgroup

\subsection{Results inside the text}

Some facts stand in the text, beside the statement that they extend.
\begin{itemize}[leftmargin=1.4em,itemsep=0.2em]
\item Appendix~\ref{app:examples} (page~\pageref{app:examples}) works out by hand the two trees of Figure~\ref{fig:two-look}, the report one step before a loss, and the correction needed by a report.
It works out by enumeration the times of Figures~\ref{fig:ledger}, \ref{fig:horizon-scaling}, \ref{fig:eval-e-inflation} and~\ref{fig:eval-rules}.
\item Appendix~\ref{app:objects} (page~\pageref{app:objects}) separates the quantities determined by the pair from those left open, reads the covariance at the report as Price's identity, shows that the choice of one analysis among several has the same form, and shifts a report that may come at time $0$.
The proof of Theorem~\ref{thm:main} (page~\pageref{pf:main}) adds that the index from an interim look on has mean one, and that the clock of a pseudo-stopping time reaches one.
\item Appendix~\ref{app:b-honest} (page~\pageref{app:b-honest}) reads the index as the terminal value of the classical dual optional projection, gives a fair game with values in $[-1,1]$ that attains the largest gain at a random time, shows that first and last maxima are honest, and gives a look-ahead time.
\item Appendix~\ref{app:debt} (page~\pageref{app:debt}) shows that in discrete time Ville's bound is strict at almost every level, and gives the rate at which the debt of the best of $K$ scores approaches its limit.
\item Appendix~\ref{app:b-deferred-evidence} (page~\pageref{app:b-deferred-evidence}) shows that a threshold keeps its guarantee at every random time, that dividing by $k$ is sharp for the largest of $k$ e-values, and that on one e-process the logarithm of the mean of the largest value over $k\ge2$ stopping times stays below $\log k$.
\item Appendix~\ref{app:b-deferred-branch} (page~\pageref{app:b-deferred-branch}) bounds the mean log-evidence at a stopping time by the mean search debt, compares weights on the leaves and on the branches of a tree of choices, and gives conditions under which a corrected mean equals one.
\item Appendix~\ref{app:b-deferred-ledger} (page~\pageref{app:b-deferred-ledger}) puts a floor under the post-time revision and gives in closed form the best bet against all rules that read only the past.
The proof of Theorem~\ref{thm:ledger} (page~\pageref{pf:ledger}) adds a floor under the clock alignment.
The proof of Corollary~\ref{cor:revision-bridge} (page~\pageref{pf:revision-bridge}) adds the exact gap above the floor of the revision.
\item Appendix~\ref{app:b-deferred-applications} (page~\pageref{app:b-deferred-applications}) treats p-hacking and the choice of the best of $K$ arms, where sizing by a flat charge of $\log K$ understates the samples needed by the simulated procedure.
\item Appendix~\ref{app:b-experiments} (page~\pageref{app:b-experiments}) describes the groupings sufficient for the estimator, reads the anticipation debt of the maximum reports on semi-synthetic click streams, describes the stock returns behind the repeated looks, reads the search debt on clinical trials and on leaderboards, and gives the details of the model searches.
\end{itemize}

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{The main symbols and their values on the two-look report.}
Where two values are given, the first is after a win and the second after a loss.}
\label{tab:symbols}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{8.9cm}>{\raggedright\arraybackslash}p{4.2cm}@{}}
\toprule
Symbol & Meaning & On the two-look report \\
\midrule
$\tau$ & the report time, a random time & $2$ after a win, $1$ after a loss \\
\midrule
$\cF_t$, $\cF_\infty$ & the information at step $t$, and from the whole path & the toss is known from look $2$ on \\
\midrule
$\alpha_t(\theta)$ & the \emph{density field}, the probability given $\cF_t$ that the report comes at $\theta$ & $\alpha_1(1)=\alpha_1(2)=\tfrac12$ \\
\midrule
$\widetilde S_t$, $S_t$ & the probability given $\cF_t$ that the report comes at $t$ or later, and after $t$ & $\widetilde S_2=1$ after a win, $0$ after a loss \\
\midrule
$H_t$ & the \emph{hazard} $\alpha_t(t)/\widetilde S_t$, the probability of a report now if none has come & $H_1=\tfrac12$ \\
\midrule
$\Clk_t$ & the \emph{clock}, the probability, given the path, that a rule with these hazards has stopped by $t$ & $\Clk_1=\tfrac12$; $\Clk_2=1$ or $\tfrac12$ \\
\midrule
$M_t$ & the \emph{factor}, the product of the updates that each step's information makes to the probability of no report before that step & $M_1=1$; $M_2=2$ or $0$ \\
\midrule
$\Aix$ & the \emph{anticipation index} $\sum_t\alpha_t(t)$ & $\tfrac32$ or $\tfrac12$ \\
\midrule
$\E[\log M_\tau]$ & the \emph{anticipation debt}, the price of anticipation & $\tfrac12\log2$ \\
\midrule
$\E[\log(\alpha_T(\tau)/\alpha_\tau(\tau))]$ & the \emph{revision}, what the path after the report adds about its time & $\tfrac12\log2$ \\
\midrule
$\E[\log(\Delta \Clk_\tau/\alpha_0(\tau))]$ & the \emph{clock alignment}, what the clock reads from the path & $0$ \\
\midrule
$I(\tau;\cF_T)$ & the mutual information between the time and the path, the sum of these three & $\log2$ \\
\midrule
$\mathcal D(\tau)$ & the \emph{anticipation distance}, the least divergence to a pseudo-stopping time & $\log2$ \\
\midrule
$R$, $\widehat P$ & the measures of path and step under the report and under its clock & $\widehat P$ has mass $\tfrac34$ \\
\midrule
$\cS$, $\cPS$ & the joint laws of the path and a time redrawn by a rule that reads only the past, and of the path and any pseudo-stopping time & equal at horizon $2$ \\
\midrule
$\sigma$ & an \emph{interim look}, an almost surely finite stopping time; a mean taken there is given that no report has come before & look $2$ \\
\midrule
$E$, $h$, $\kappa_t$ & an e-process, an adjuster and a report kernel & the wealth, $\sqrt x-1$, $\tfrac12$ on each look \\
\midrule
$\hat a$, $\pi$, $q$ & the analysis chosen, the weights over the analyses fixed in advance and the law of the choice given $\cF_\tau$ & one analysis, $\pi=q=1$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Worked examples}\label{app:examples}

This appendix works through examples of the body.
The first four can be checked by hand, while the others are enumerated exactly.

\subsection{The two-look report in full}\label{sec:two-look-full}

A fair coin is tossed between two looks, the wealth is $1$ at look $1$ and $2$ or $0$ at look $2$, and the report comes at the look with the larger wealth.
Table~\ref{tab:two-look} lists the wealth, the conditional probabilities of the report, the survival pair and the running sum of the index at each look.

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{The survival pair and the probabilities behind it on the two-look report.}
The report comes at look $2$ after a win and at look $1$ after a loss.
After a loss no report is left at look $2$, so the hazard there is $0/0$, read as $0$.}
\label{tab:two-look}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llccc@{}}
\toprule
& & Look $1$ & Look $2$, win & Look $2$, loss \\
\midrule
Wealth & $W_t$ & $1$ & $2$ & $0$ \\
Probability of a report now & $\alpha_t(t)$ & $\tfrac12$ & $1$ & $0$ \\
Probability of no report before & $\widetilde S_t$ & $1$ & $1$ & $0$ \\
Probability of a report later & $S_t$ & $\tfrac12$ & $0$ & $0$ \\
Hazard, $\alpha_t(t)/\widetilde S_t$ & $H_t$ & $\tfrac12$ & $1$ & $0$ \\
Clock & $\Clk_t$ & $\tfrac12$ & $1$ & $\tfrac12$ \\
Factor & $M_t$ & $1$ & $2$ & $0$ \\
Sum of $\alpha_s(s)$ over $s\le t$ & & $\tfrac12$ & $\tfrac32$ & $\tfrac12$ \\
\bottomrule
\end{tabular}
\end{table}

The mean reported wealth is $\E[W_\tau]=\tfrac12\cdot2+\tfrac12\cdot1=\tfrac32$, and $W_\tau/M_\tau=1$ on both paths.
The last row ends at the index $\Aix$, which is $\tfrac32$ after a win and $\tfrac12$ after a loss, so $\Cov(W_2,\Aix)=\tfrac12\cdot2\cdot\tfrac32-1=\tfrac12$ is the excess of $\E[W_\tau]$ over $1$.
No nonnegative supermartingale started at one has a larger mean at this report than $\esssup\Aix=\tfrac32$.
The debt is $\E[\log M_\tau]=\tfrac12\log2\approx0.347$, with floor $-\log\E[\Clk_2]=\log\tfrac43\approx0.288$.
The revision is $\tfrac12\log2$, with floor $-\E[\log\Aix]=\tfrac12\log\tfrac43\approx0.144$, and the alignment is $0$.
The three terms sum to $\log2$, the mutual information, which is also the anticipation distance.
Weights of $\tfrac12$ on each look bring the mean of the corrected report to $\tfrac34$, and the adjuster $\sqrt x-1$, applied to the largest wealth so far, brings it to $\tfrac12(\sqrt2-1)\approx0.207$.

Table~\ref{tab:two-look-masses} shows where the debt and the revision come from.
At look $1$ the toss is not known and the two paths count together: the report has mass $\tfrac12$ there and so does the rule of the clock, a ratio of $1$.
At look $2$ after a win the masses are $\tfrac12$ and $\tfrac14$, a ratio of $2$.
Averaged over the report, the logarithms of the two ratios give the debt $\tfrac12\log2$.
Once the toss is known the ratio is $2$ on both paths, so the divergence of the report from the nearest rule is $\log2$, the debt plus the revision.

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{The two-look report, the rule of its clock and the nearest rule.}
Each column gives the probability of a path together with a look.
After a loss the rule of the clock never stops if it is still waiting at look $2$, and the nearest rule stops there.}
\label{tab:two-look-masses}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lccc@{}}
\toprule
Path and look & Report & Rule of the clock & Nearest rule \\
\midrule
Win, look $1$ & $0$ & $\tfrac{1}{4}$ & $\tfrac{1}{4}$ \\
Win, look $2$ & $\tfrac{1}{2}$ & $\tfrac{1}{4}$ & $\tfrac{1}{4}$ \\
Loss, look $1$ & $\tfrac{1}{2}$ & $\tfrac{1}{4}$ & $\tfrac{1}{4}$ \\
Loss, look $2$ & $0$ & $0$ & $\tfrac{1}{4}$ \\
Loss, never & $0$ & $\tfrac{1}{4}$ & $0$ \\
\bottomrule
\end{tabular}

\end{table}

A report that comes at look $1$ or look $2$ according to a coin of its own, hidden from the filtration, has the same law and none of these effects.
Its clock is $\tfrac12$ at look $1$ and $1$ at look $2$ on both paths, its factor and its index are one, and the mean reported wealth is $1$.

\subsection{The walk of three looks in full}\label{sec:three-look-walk}

The walk of Figure~\ref{fig:two-look}(b) stands at $0$ at look $1$ and takes a fair step of $+1$ or $-1$ before each of the next two looks.
The report comes at the last look at which the walk is highest: at look $3$ after two steps up or after a step down and a step up, at look $2$ after a step up and a step down, and at look $1$ after two steps down.
Table~\ref{tab:walk-nodes} computes the pair at every node of the tree.

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{The survival pair at every node of the three-look walk.}
U is a step up and D a step down.
A column follows from the first two probabilities at its node and from the column of the node before.}
\label{tab:walk-nodes}
\small
\renewcommand{\arraystretch}{1.5}
\begin{tabular}{@{}llccccccc@{}}
\toprule
& & Look $1$ & \multicolumn{2}{c}{Look $2$} & \multicolumn{4}{c@{}}{Look $3$} \\
\cmidrule(lr){3-3}\cmidrule(lr){4-5}\cmidrule(l){6-9}
& & start & U & D & UU & UD & DU & DD \\
\midrule
Walk &  & $0$ & $1$ & $-1$ & $2$ & $0$ & $0$ & $-2$ \\
Probability of a report now & $\alpha_t(t)$ & $\tfrac{1}{4}$ & $\tfrac{1}{2}$ & $0$ & $1$ & $0$ & $1$ & $0$ \\
Probability of no report before & $\widetilde S_t$ & $1$ & $1$ & $\tfrac{1}{2}$ & $1$ & $0$ & $1$ & $0$ \\
Probability of a report later & $S_t$ & $\tfrac{3}{4}$ & $\tfrac{1}{2}$ & $\tfrac{1}{2}$ & $0$ & $0$ & $0$ & $0$ \\
Hazard, $\alpha_t(t)/\widetilde S_t$ & $H_t$ & $\tfrac{1}{4}$ & $\tfrac{1}{2}$ & $0$ & $1$ & $0$ & $1$ & $0$ \\
Clock & $C_t$ & $\tfrac{1}{4}$ & $\tfrac{5}{8}$ & $\tfrac{1}{4}$ & $1$ & $\tfrac{5}{8}$ & $1$ & $\tfrac{1}{4}$ \\
Update, $\widetilde S_t/S_{t-1}$ &  & $1$ & $\tfrac{4}{3}$ & $\tfrac{2}{3}$ & $2$ & $0$ & $2$ & $0$ \\
Factor & $M_t$ & $1$ & $\tfrac{4}{3}$ & $\tfrac{2}{3}$ & $\tfrac{8}{3}$ & $0$ & $\tfrac{4}{3}$ & $0$ \\
Sum of $\alpha_s(s)$ over $s\le t$ &  & $\tfrac{1}{4}$ & $\tfrac{3}{4}$ & $\tfrac{1}{4}$ & $\tfrac{7}{4}$ & $\tfrac{3}{4}$ & $\tfrac{5}{4}$ & $\tfrac{1}{4}$ \\
\bottomrule
\end{tabular}

\end{table}

A column is filled as follows.
\begin{enumerate}[nosep]
\item Among the paths through the node, take the share on which the report comes now and the share on which it has not come before.
These are $\alpha_t(t)$ and $\widetilde S_t$.
Their difference is $S_t$.
\item The hazard is the ratio of the two shares, and the clock moves by this part of the way that it has left.
From $\tfrac14$ at look $1$ it moves half of the remaining $\tfrac34$ after a step up, to $\tfrac58$.
\item The factor is multiplied by the update, the probability of no report before this look divided by the probability, at the node before, of a report later.
After a first step up the update is $1/\tfrac34=\tfrac43$.
\end{enumerate}
The factor at the report is $\tfrac83$, $\tfrac43$, $\tfrac43$ and $1$ on the paths UU, UD, DU and DD.
The debt is the mean of its logarithm.
\[
  \E[\log M_\tau]=\tfrac14\Bigl(\log\tfrac83+\log\tfrac43+\log\tfrac43+\log1\Bigr)=\tfrac14\log\tfrac{128}{27}\approx0.389
\]
The last row of the table ends at the index on each path, and the mean of the four values is one.

Table~\ref{tab:argmax-paths} splits the information of this time path by path, as in~\eqref{eq:pathwise-ledger}.
Its rows name the two steps, which are the last two of the three signs of Appendix~\ref{sec:worked}.

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{The information of the argmax time, path by path.}
In each row the ratio is the product of the next three terms.
The last row is the mean of the logarithms, in nats: the mutual information, the debt, the revision and the alignment.}
\label{tab:argmax-paths}
\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Last two signs & Report $\tau$ & $\alpha_3(\tau)/\alpha_0(\tau)$ & $M_\tau$ & $\alpha_3(\tau)/\alpha_\tau(\tau)$ & $\Delta C_\tau/\alpha_0(\tau)$ & Index $\mathcal A$ \\
\midrule
up, up & $3$ & $2$ & $\tfrac{8}{3}$ & $1$ & $\tfrac{3}{4}$ & $\tfrac{7}{4}$ \\
up, down & $2$ & $4$ & $\tfrac{4}{3}$ & $2$ & $\tfrac{3}{2}$ & $\tfrac{3}{4}$ \\
down, up & $3$ & $2$ & $\tfrac{4}{3}$ & $1$ & $\tfrac{3}{2}$ & $\tfrac{5}{4}$ \\
down, down & $1$ & $4$ & $1$ & $4$ & $1$ & $\tfrac{1}{4}$ \\
\midrule
Mean logarithm & & $1.040$ & $0.389$ & $0.520$ & $0.131$ & \\
\bottomrule
\end{tabular}

\end{table}

The walk also shows an interim look at which a report may already have come.
At look $2$ after a step down the walk stands at $-1$.
There a report has come at look $1$ with probability $\tfrac12$, when the next step is down as well.
Given no earlier report, the next step is up and the report comes at look $3$, where the walk is at $0$.
The mean at the report is above the present value by $1$, the covariance of Theorem~\ref{thm:main}(iii).

\subsection{One step before the loss}\label{sec:doubling}

Fix odds $r>1$.
At each round the stake is multiplied by $r$ with probability $1/r$ and lost otherwise, a fair game.
The report comes at the last look before the loss.
Look $1$ is the start, with stake $1$, and look $t$ follows round $t-1$.
If the loss comes in round $\ell$, the report comes at look $\ell$, where the stake is $r^{\ell-1}$.

While the stake is alive, the report comes now with probability $1-1/r$, the probability that the next round is lost.
Up to the loss, a stopping rule with this hazard has the clock $\Clk_t=1-r^{-t}$.
Surviving round $t-1$ moves the probability of no report before look $t$ from $1/r$ to $1$, so the factor is multiplied by $r$ and equals the stake.
The debt is $\log r$ times the mean number of rounds survived.
\[
  \E[\log M_\tau]=\log r\,\sum_{\ell\ge1}(\ell-1)\,r^{-(\ell-1)}\Bigl(1-\frac1r\Bigr)=\frac{\log r}{r-1}
\]
It is $0.256$ nats at $r=10$, $0.693$ at $r=2$, $0.953$ at $r=1.1$ and $0.995$ at $r=1.01$.

The mean reported stake is infinite at every $r$, since each term $r^{\ell-1}\cdot r^{-(\ell-1)}(1-1/r)$ of its sum is $1-1/r$.
The reported stake can thus have an infinite mean while its expected logarithm stays below one nat.
For $r=2$ the largest stake is at least $3$ exactly when it is at least $4$, with probability $\tfrac14$, below the $\tfrac13$ of Ville's inequality.
The stake jumps over the levels between the powers of two.
These jumps make up the whole gap between $\log2$ and one nat (Proposition~\ref{prop:max-debt-exact}).

\subsection{The correction for a report}\label{sec:which-correction}

Figure~\ref{fig:which-correction} finds the correction of a report by these questions: what the data chose, whether a test or an e-value is wanted, and what was known in advance.
Take an experiment whose e-process is looked at 10 times and stands at $40$ at its best look.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
  ask/.style={draw=black!55,rounded corners=2pt,align=center,inner sep=4pt},
  result/.style={anchor=west,align=left,inner sep=2pt},
  link/.style={draw=black!55,rounded corners=2pt},
  lead/.style={draw=black!30,densely dotted}]
\node[ask,text width=1.7cm] (root) at (0,-3.0) {What did the data choose?};
\node[ask,text width=2.6cm] (none) at (3.0,0) {nothing, or a\\declared rule stopped};
\node[ask,text width=2.6cm] (look) at (3.0,-2.2) {the look};
\node[ask,text width=2.6cm] (branch) at (3.0,-5.0) {the analysis, one of $K$};
\node[ask,text width=2.6cm] (both) at (3.0,-6.1) {both};
\node[ask,text width=1.9cm] (test) at (6.1,-1.1) {a test at level $\delta$};
\node[ask,text width=1.9cm] (evalue) at (6.1,-3.0) {an e-value};
\node[ask,text width=2.3cm] (law) at (9.2,-2.0) {the law of $\tau$ given $\cF_t$};
\node[ask,text width=2.3cm] (looks) at (9.2,-3.0) {the number $T$ of looks};
\node[ask,text width=2.3cm] (free) at (9.2,-4.0) {nothing};
\foreach \n in {none,look,branch,both} \draw[link] (root.east) -- ++(0.35,0) |- (\n.west);
\foreach \n in {test,evalue} \draw[link] (look.east) -- ++(0.35,0) |- (\n.west);
\foreach \n in {law,looks,free} \draw[link] (evalue.east) -- ++(0.35,0) |- (\n.west);
\node[result] (o1) at (10.9,0) {the value itself};
\node[result] (o2) at (10.9,-1.1) {reject when the largest\\value reaches $1/\delta$};
\node[result] (o3) at (10.9,-2.0) {the value over the factor $M$};
\node[result] (o4) at (10.9,-3.0) {the value over $T$};
\node[result] (o5) at (10.9,-4.0) {$\sqrt{\text{largest value}}-1$};
\node[result] (o6) at (10.9,-5.0) {the largest value over $K$};
\node[result] (o7) at (10.9,-6.1) {the largest value over $TK$};
\foreach \n/\m in {none/o1,test/o2,law/o3,looks/o4,free/o5,branch/o6,both/o7} \draw[lead] (\n.east) -- (\m.west);
\node[result] at (14.6,0) {$40$};
\node[result] at (14.6,-1.1) {reject};
\node[result] at (14.6,-2.0) {$40/M$};
\node[result] at (14.6,-3.0) {$4$};
\node[result] at (14.6,-4.0) {$5.3$};
\node[result] at (14.6,-5.0) {$8$};
\node[result] at (14.6,-6.1) {$0.8$};
\node[anchor=base] at (3.0,0.85) {\emph{chosen by the data}};
\node[anchor=base] at (6.1,0.85) {\emph{wanted}};
\node[anchor=base] at (9.2,0.85) {\emph{known in advance}};
\node[anchor=base west,inner sep=2pt] at (10.9,0.85) {\emph{report}};
\node[anchor=base west,inner sep=2pt] at (14.6,0.85) {\emph{at $40$}};
\end{tikzpicture}
\caption{\textbf{A report needs a correction for each choice made by the data, except that a threshold test needs none for the choice of the look.}
Apart from the test, every entry in the column headed \emph{report} has mean at most one under the null hypothesis.
The divisors $T$ and $K$ count looks and analyses that are fixed in advance.
The last column takes the value $40$, a test at level $0.05$, $T=10$ looks and $K=5$ analyses.}
\label{fig:which-correction}
\end{figure}

A test at level $0.05$ may reject, because the e-process has reached $20$.
Ville's inequality covers all looks together, so the choice of the look costs nothing.

As an e-value the $40$ has to be corrected, because the data chose the look.
With 10 looks planned it counts as $40/10=4$.
The adjuster gives $\sqrt{40}-1\approx5.3$ and uses no plan, so it also covers monitoring without a planned end.
The analyst settles in advance on one of the two or on their average, here about $4.7$, which is an e-value as well.
The larger of the two is not: for a stake that each round multiplies by 10 with probability $\tfrac1{10}$ and loses otherwise, looked at 10 times, it has mean $1.015$ at the best look.
Sharper adjusters exist for large values: $(x-1-\log x)/(\log x)^2$, the average of the adjusters $\kappa x^{1-\kappa}$ over $\kappa\in(0,1)$, exceeds $\sqrt x-1$ once $x$ is above about $5{,}260$.

If the data chose among five analyses at a look fixed in advance, the best value $40$ counts as $40/5=8$.
If they chose the analysis and the look, it counts as $40/50=0.8$, or as $5.3/5\approx1.1$ with the adjuster applied to each analysis.

If two independent experiments have the corrected values $4$ and $5.3$, the product of these values, about $21$, is again an e-value.

Division by the factor needs the law of the time given the information at each step, which is known for the two-look report and seldom for an experiment on real data.
Without that law the debt still bounds an average: under the null hypothesis, over many independent studies of one design that choose their looks by one rule, the logarithms of the reported values average to less than one nat in the long run, whatever the rule (Section~\ref{sec:evidence}).

\subsection{Five times on three fair signs}\label{sec:worked}

Table~\ref{tab:five-times} defines the five times of Figure~\ref{fig:ledger}.
Three fair signs $\xi_1,\xi_2,\xi_3$ generate the filtration $(\cF_t)_{t\le3}$, and the walk is $X_t=\xi_1+\cdots+\xi_t$.
An independent uniform draw $u\in\{0,1,2,3\}$ supplies the randomness of the last three times, so the model has $32$ equally likely atoms over $8$ paths.

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{Five times on three fair signs that split their information in different ways.}
The index takes the listed values on the eight paths.}
\label{tab:five-times}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{7.2cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
Time & Rule & Index $\Aix$ & Parts of its information \\
\midrule
First success & the first $t$ with $\xi_t=+1$, or $3$ if there is none; a stopping time & $1$ & alignment \\
\midrule
Argmax & the last $t$ at which $X_t$ is largest, which is the last $t$ with $\xi_t=+1$, or $1$ if there is none & $\tfrac14$, $\tfrac34$, $\tfrac54$ or $\tfrac74$ & debt, revision and alignment \\
\midrule
Randomized look-ahead & $1$ if $\xi_3=+1$ and $u\le1$, otherwise $2$ if $\xi_2=\xi_3$ and $3$ if not & $\tfrac12$, $\tfrac34$, $\tfrac54$ or $\tfrac32$ & debt, revision and alignment \\
\midrule
Positive field & $1,2,3$ with probabilities $\tfrac12,\tfrac14,\tfrac14$ if $\xi_3=+1$ and $\tfrac14,\tfrac14,\tfrac12$ if not, drawn through $u$ & $\tfrac78$ or $\tfrac98$ & debt and revision \\
\midrule
Late information & $1,2,3$ with probabilities $\tfrac34,0,\tfrac14$ if $\xi_3=+1$ and $\tfrac14,\tfrac12,\tfrac14$ if not, drawn through $u$ & $1$ & revision \\
\bottomrule
\end{tabular}
\end{table}

The first-success time and the late-information time have index one on every path, as Theorem~\ref{thm:pseudo-char} requires of pseudo-stopping times.
At the late-information time the last sign moves mass only between $1$ and $2$, so the tails are predictable and the time is pseudo-stopping, though not a stopping time.
Its $\tfrac18\log\tfrac{27}{4}$ nats are all revision.

The first sign plays no role at the argmax time, whose pair and whose information are those of the walk of three looks (Appendix~\ref{sec:three-look-walk}).
The distance of the argmax time can be found by hand.
A \emph{recoupling} keeps the law of the path and draws the time anew (Appendix~\ref{app:b-deferred-ledger}).
A pseudo-stopping recoupling gives the value $3$ the same probability after either last sign, while the argmax is $3$ exactly when the last sign is up.
The recoupled time therefore equals the argmax with probability at most $\tfrac12$, so Jensen's inequality gives $\mathcal{D}(\tau)\ge\log2$.
Drawing $3$ with probability $\tfrac12$, and otherwise $1$ if $\xi_2=\xi_3$ and $2$ if not, attains the bound.
The time so drawn equals the argmax with probability $\tfrac12$ on every path.
It is pseudo-stopping, with the constant tails $\mu_Q(\tau\ge2\mid\cF_2)=\tfrac34$ and $\mu_Q(\tau\ge3\mid\cF_3)=\tfrac12$.
The rule read off the clock of the argmax time stops by the horizon with probability only $\E[\Clk_T]=0.71875$, so the debt floor is $0.330$, below the debt $0.389$.

The positive-field time is the only one of the five whose dependence on the path is removable by an equivalent change of measure inside the model (Theorem~\ref{thm:recouple}(ii)), since every value stays possible to the end.
Its alignment vanishes because the increments of its clock reproduce its marginal law.
Its clock reaches one, $\E[\Clk_T]=1$, and yet its distance exceeds its debt, $0.0338$ against $0.0212$.
Weighting the model by $1/M_\tau$ gives a probability law, but this law moves the probability of a path from $1/8$ by up to $1/64$, so it is no recoupling.

The probabilities behind Figure~\ref{fig:ledger} are computed in exact rational arithmetic and the distances by Clarabel~\cite{goulart2026clarabel} through CVXPY~\cite{diamond2016cvxpy,agrawal2018rewriting}.

\subsection{The argmax time across horizons}\label{sec:horizons}

For the argmax time of a fair walk, the last $t\in\{1,\dots,T\}$ with $X_t=\max_{1\le s\le T}X_s$, every ledger quantity is computed exactly at horizons $T = 2$ through $12$, with the distance solved through $T = 9$.
Figure~\ref{fig:horizon-scaling} plots these quantities against $T$.
At long horizons the debt is a smaller share of the argmax time's information than at short ones.
The mutual information gains more than the debt at every step.
The ratio of the debt to the mutual information falls from $0.500$ at $T=2$ to $0.289$ at $T=12$, rising only at the step from $T=3$ to $T=4$.
From $T=3$ onward the post-time revision is the largest of the three terms, reaching $1.27$ of the $2.35$ total nats at $T=12$.

\begin{figure}[t]
\centering
\includegraphics[width=0.72\textwidth]{argmax_horizon_scaling.pdf}
\caption{\textbf{The mutual information of the argmax time grows with the horizon faster than the anticipation debt.}
From $T=3$ on, the post-time revision is the largest of the three ledger terms.
Exact ledger terms for the argmax time of a fair walk at horizons $2$ through $12$ (distance through $9$); the dotted curve is the lower bound $-\log \E[\Clk_T]$ on the debt.
Every quantity is in nats; ledger terms are exact, while the distance is the convex-program value.}
\label{fig:horizon-scaling}
\end{figure}

The distance runs from $\log 2$ at $T=2$ and $T=3$ to $0.882$ at $T=9$.
It equals the mutual information at $T=2$, where the clock alignment vanishes.
From $T=3$ through $T=9$ it lies strictly between the debt and the debt plus the post-time revision, the bounds of Theorem~\ref{thm:ladder}.
The debt floor $-\log \E[\Clk_T]$ tracks the debt at a ratio between $0.796$ and $0.849$ throughout.
The distance does not grow monotonically in the horizon.
Its increments alternate with the parity of $T$: large from odd to even, near zero or negative from even to odd.
The step from $T=6$ to $T=7$ accordingly lowers it from $0.852$ to $0.849$.
The alternation comes from the parity of the walk itself, since the time reads the walk's argmax.
At $T=2$ the argmax time is the two-look report of Section~\ref{sec:two-step}.
At $T=3$ it is the argmax time of Section~\ref{sec:ledger}.

\subsection{Six times on an enumerated walk}\label{sec:exact-checks}

On a walk with steps $-1$, $0$ and $+1$ and horizon $7$, the guarantee $\E[E_\tau]\le1$ for e-processes $E$ holds at the two times with $M\equiv1$.
One is a stopping time, the walk's first passage to $2$, and the other is oblivious, the first step at which a coin hidden from the filtration shows $1$.
It fails at the four others: the last visit to $0$, the last time at or above $0$, the interval argmin, which is the first minimum of the walk over the first five steps, and the first argmax over the whole horizon.
Figure~\ref{fig:eval-e-inflation} sets $19$ e-processes chosen without the time beside the factor $E=M$, which uses the conditional law of the time and is called the \emph{oracle witness}.
At one of the four anticipatory times, the last visit to $0$, every one of these e-processes has $\E[E_\tau]$ below one, so a family fixed in advance can miss the inflation of $E=M$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{eval_e_process_ledger.pdf}
\caption{\textbf{The expectation guarantee holds at the two times with $M\equiv1$ and fails at the four others.}
At each of these four the best of the e-processes built without the time stays below the oracle witness.
(a) The exact value $\E[E_\tau]$ at the six times, for horizon $T=7$.
The diamond is the oracle witness $E=M$, whose value is $\E[M_\tau]$.
The ticks are the $19$ e-processes of the family and the bar spans them, with the infimum printed at its left end and the supremum under its right end.
The dotted line marks the bound $1$ on $\E[E_\tau]$.
(b) Anticipation debt $\E[\log M_\tau]$ in nats, with the one-nat ceiling dotted.
(c) Largest deviation of the factor from one, $\max_{t,\omega}|M_t-1|$, over all steps and paths, on a scale that shows how far a single path can move $M$.
It is zero at the two times with $M\equiv 1$.
The horizontal rule separates those two times from the four with $M\not\equiv 1$.}
\label{fig:eval-e-inflation}
\end{figure}

The instance of Figure~\ref{fig:eval-e-inflation} is a finite probability space whose per-step symbol pairs the increment $\xi_t\in\{-1,0,+1\}$ of a walk $X_t:=\xi_1+\cdots+\xi_t$ with a stop-coin in $\{0,1\}$, the coin hidden from $\cF_t$.
Each $\xi_t$ is $0$ with probability $0.3$ and $\pm1$ with probability $0.35$ each, the coin shows $1$ with probability $0.3$ at each step, and all of these draws are independent.
At $T=7$ its $6^7=279{,}936$ paths are enumerated exhaustively, so every conditional probability given $\cF_t$ is an exact probability-weighted average over the paths that share the walk's first $t$ steps.

Two of the six times have $M\equiv1$.
One is the first passage of the walk to $2$, set to $T$ on the paths that never reach $2$.
The other is the first step at which the hidden coin shows $1$, set to $T$ when the coin never shows $1$: an oblivious time, with $M\equiv1$ and a non-degenerate clock.
The remaining four are the last visit to $0$, the last time at or above $0$, the interval argmin and the first argmax.
The last visit to $0$ is set to $1$ on the paths that never return to $0$.
The last time at or above $0$ is taken over $\{1,\dots,T\}$ and set to $1$ when there is none.
The interval argmin is the first time the walk attains its minimum over $\{1,\dots,5\}$.
The first argmax is the first time the walk attains its maximum over $\{0,\dots,T\}$, read as $1$ when that time is $0$.

The family of e-processes in Figure~\ref{fig:eval-e-inflation} has $19$ members.
The betting products $\prod_{s\le t}(1+\lambda\xi_s)$ make $10$ of them, at $\lambda=\pm0.2$, $\pm0.4$, $\pm0.6$, $\pm0.8$ and $\pm0.95$.
Their uniform average, a method-of-mixtures average~\cite{howard2020b}, makes one more.
A plug-in bet starts at $\lambda_1=0$ and then sets $\lambda_s$ to the ratio of the running mean of the past increments to their running variance, with the variance floored at $10^{-3}$ and the ratio clipped to $[-0.6,0.6]$.
The exponential tilts $\exp(\theta X_t)/\kappa(\theta)^t$ of the state at $\theta\in\{\pm0.25,\pm0.5,\pm1\}$, with $\kappa(\theta):=\E[e^{\theta\xi_1}]$, make six more.
The last member is the betting product at $\lambda=0.6$ damped by $0.9^t$, a strict supermartingale.
The \emph{oracle witness} $E=M$ is scored separately.
The factor is itself a nonnegative unit-mean martingale, hence an e-process.
When $M\not\equiv1$ it witnesses an excess, though it presupposes $\tau$ and so cannot be run from the data alone.

At the two times with $M\equiv1$ every martingale member of the family returns $\E[E_\tau]=1$.
The damped supermartingale returns $0.667$ and $0.740$ there, below one as the guarantee permits.
At each of the four times with $M\not\equiv1$ the oracle witness is inflated, from $1.528$ at the last time at or above $0$ to $2.740$ at the first argmax.
The first argmax also attains the largest family supremum.
At the last visit to $0$ the factor's largest deviation from one is $\max_{t,\omega}|M_t-1|=31.6$, yet the family supremum of $\E[E_\tau]$ is $0.957$, below one.
The supremum of $\E[E_\tau]$ over all e-processes, $\esssup\Aix$ (Proposition~\ref{prop:peek-one-time}), can exceed the mean of every member of a fixed family.
At every anticipatory time the same family also contains a deflated member, with a family infimum between $0.320$ and $0.561$ across the four times.
The excess in~\eqref{eq:e-excess} depends on the e-process and the clock as well as on the factor.

\subsection{Five reporting rules}\label{sec:rules-detail}

Of the reporting rules of Figure~\ref{fig:eval-rules}, the stopping and oblivious rules have expected reported wealth equal to the initial capital.
Reported wealth and debt are different functionals of the same rule, one an expectation of wealth and the other an expectation of a logarithm.
The expected logarithm of wealth is bounded by the debt, because the wealth process is one of the martingale bets of Corollary~\ref{cor:numeraire}.
At the reported time it is $0.394$ against a debt of $0.703$ for the full argmax report and $0.226$ against $0.554$ for the windowed one.
For the stopping and oblivious rules the expected logarithm of reported wealth is negative.
Halving the argmax window lowers every term.
For every rule the distance lies between the debt and the debt plus the post-time revision (Theorem~\ref{thm:ladder}).
The ledger terms and the distance are computed from the known law of the protocol.
A real record lacks that law; the estimator of Appendix~\ref{sec:estimator} reads the debt from an ensemble of records, under a grouping sufficient for the time.

\section{Computing at a random time}\label{app:objects}

This appendix extends Section~\ref{sec:objects}.
It shows how the clock and the factor are fixed, how a mean at the time is computed from them, why the index measures the defect of Doob's equality for means, and how the choice of the step moves the mean of the outcome that is read there.

\subsection{The choice of the pair}

Adapted decompositions $S_t=(1-\Clk_t)M_t$ with a nondecreasing $\Clk$ and a nonnegative unit-mean martingale $M$ are not unique: with $S_1\in\{\tfrac14,\tfrac34\}$ equiprobable, both $(1-\Clk_1,M_1)=(S_1,1)$ and $(\tfrac12,2S_1)$ extend to such pairs.
The first is the pair of~\eqref{eq:coords}, whose factor starts at $M_1=1$ because no report comes before step $1$.
Where $\widetilde S$ stays positive, identity~(i) of Proposition~\ref{prop:factorization} is its unique multiplicative decomposition, into $1-\Clk_{t-1}$, known at step $t-1$, and the martingale~$M$~\cite{blanchetscalliet2019enlargement}.
Throughout, \emph{the} factorization is the one of~\eqref{eq:coords}, which makes the dichotomy $M\equiv 1$ against $M\not\equiv 1$ well posed.
Parts (ii)--(iv) of Proposition~\ref{prop:factorization} are parts (iii), (v) and (ii) of~\cite[Theorem~7.1]{balsubramani2026trajectories}.
Parts (iii) and (iv) of the proposition are the discrete forms of requirements (3) and (2) in the definition of the canonical pair~\cite[Theorem~1.1 and Definition~1.2]{kardaras2015stochastic}.
Requirement (4) is met as well, so the pair is the canonical one: where $\Clk_{t-1}=1$ the $t$-th term of the product $M$ in~\eqref{eq:coords} is $0/0$, read as $1$, so $M$ does not move, and where $M_t=0$ the tail $\widetilde S_t=(1-\Clk_{t-1})M_t$ vanishes, so $H_t=0$ and $\Clk$ does not move.

The $t$-th term of the product $M$ is $0/0$ exactly where $P(\tau\ge t\mid\cF_{t-1})=0$, that is, where it is known at time $t-1$ that $\tau$ has occurred.
There the only constant reading that keeps the unit mean of Proposition~\ref{prop:factorization}(iv) is $1$.
At a stopping time $M\equiv 1$, while $M_t\neq M_{t-1}$ wherever the information arriving at $t$ revises the survival to $t$, $P(\tau\ge t\mid\cF_t)\neq P(\tau\ge t\mid\cF_{t-1})$.

The divisions of the theory are safe.
A report never comes at a step at which the path so far has ruled it out, so the factor and the step of the clock are positive at the report.
Once the factor is zero no report is left to come, and the clock stands still.

\begin{lemma}[Positivity on the diagonal]
\label{lem:positivity}
For every $t \ge 0$ and $\theta$, $\alpha_t(\theta) > 0$ almost surely on $\{\tau = \theta\}$.
Consequently $M_\theta \ge \alpha_\theta(\theta) > 0$ and $\Clk_\theta - \Clk_{\theta - 1} > 0$ almost surely on $\{\tau = \theta\}$.
\end{lemma}

\begin{lemma}[Zeros of the factor inside zeros of the clock increment]
\label{lem:zeros}
Let $\tau \le T$ almost surely.
For every $\theta$, $\{M_\theta = 0\} \subseteq \{\Clk_\theta - \Clk_{\theta-1} = 0\}$ up to null sets, and
\begin{equation}
\label{eq:invM}
  \E\!\left[\frac{1}{M_\tau}\right] = \E[\Clk_T],
  \qquad
  \E\!\left[\frac{\alpha_0(\tau)}{\Delta \Clk_\tau}\right]
  = \sum_\theta \alpha_0(\theta)\,\E\big[M_\theta \ind\{\Delta \Clk_\theta > 0\}\big]
  \;\le\; 1
\end{equation}
\end{lemma}

The first identity says that $1/M_\tau$ has the mean $\E[\Clk_T]$, the probability that the rule of Section~\ref{sec:objects} ever stops.
In the two-look report both are $\tfrac34$.

\subsection{Means at the time}

The next formula turns a mean at the report into a sum over the steps, in which each step has as its weight the probability of a report now.
With $V_t=t$ it gives the mean of the time itself: in the two-look report $\E[\tau]=\E[1\cdot\tfrac12+2\cdot\alpha_2(2)]=\tfrac12+1=\tfrac32$.

\begin{theorem}[Expectation at a random time~{\cite[Theorem~7.2]{balsubramani2026trajectories}}]\label{thm:rep}
For any adapted process $(V_t)$ with $\E[\sum_t |V_t| P(\tau = t \mid \cF_t)] < \infty$:
\begin{equation}\label{eq:rep}
  \E[V_\tau] = \sum_{t\ge1}\E\big[V_t\,\alpha_t(t)\big]
             = \E\Big[\sum_{t\ge1}V_t\,M_t\,(\Clk_t-\Clk_{t-1})\Big]
\end{equation}
\end{theorem}

For nonnegative $V$ the formula is property~(3) of the canonical pair~\cite[Theorem~1.1]{kardaras2015stochastic}.
For bounded $V$ its first equality is the defining property of the dual optional projection of $\ind\{\tau\le t\}$, stated in discrete time in~\cite{blanchetscalliet2019enlargement}.
The pair $(\Clk, M)$ returns every diagonal mass $P(\tau=t\mid\cF_t)$, by Proposition~\ref{prop:factorization}(iii), and leaves $\tau$ itself undetermined.

The clock accumulates $\cF_t$-conditional hazards, so it is adapted but not in general predictable.

Theorem~\ref{thm:main}(i) is formula~\eqref{eq:rep}.
The proofs of the other parts apply it to processes that vanish before the interim look~$\sigma$.

These proofs yield facts that stand on their own.
At an interim look $\sigma$ the probability that the report has not come before is $M_\sigma(1-\Clk_{\sigma-1})$, by~\eqref{eq:look-survival}, so a factor above one makes a report still to come likelier than the clock alone says.
The index counted from an interim look on has mean one given the information there.
At a pseudo-stopping time the clock reaches one, so the rule of Section~\ref{sec:objects} stops almost surely.
The converse fails: the clock of the positive-field time of Appendix~\ref{sec:worked} reaches one as well, but its factor is not one.

\subsection{The index as a density}

The index is the density by which the time reweights the law of the path.
By Proposition~\ref{prop:index}(i), $\Aix \cdot P$ is a probability law equivalent to $P$, and by part~(ii) a bounded martingale sampled at the time has the mean of its limit under that law.
By Proposition~\ref{prop:index}(iii), the innovation of the tail equals the innovation of the index process.
Since $\E[\Aix]=1$, the optional-stopping defect of a bounded martingale is a covariance, $\E[B_\tau]-\E[B_0]=\Cov(B_\infty,\Aix)$, so this defect depends on the time only through the index.
For a nonnegative martingale $E$ with $E_0=1$ and $\tau\le T$ almost surely, Proposition~\ref{prop:index}(ii) and $\E[\Aix]=1$ give $\E[E_\tau]-1=\Cov(E_T,\Aix)$.

\subsection{The outcome read at the report}\label{sec:report-outcome}

A report fixes a step, and with it the outcome read at that step: a flip, a shot or a return.
Every outcome can have the same mean while the one read at the report has another.
When a report is certain, the difference is the sum over the steps of the covariance between the outcome of the step and the probability, given the information then, that the report comes now.

For example, report the first miss of a coin with hit probability $p<1$.
At flip $t$ the report comes now with probability one when flip $t$ is a miss after $t-1$ hits, and with probability zero otherwise.
The covariance of flip $t$ with this probability is $-p\cdot p^{t-1}(1-p)$, which sums to $-p$ over the flips.
So the mean of the reported flip is $p-p=0$, as it must be for a flip that is always a miss.

\begin{proposition}[The covariance at the report]\label{prop:report-covariance}
Let $\tau$ take values in $\{1,2,\dots\}\cup\{\infty\}$, where $\infty$ means that no report is made, with $P(\tau<\infty)>0$, and write $\alpha_t(t)=P(\tau=t\mid\cF_t)$.
Let $(V_t)_{t\ge1}$ be adapted with $\E[V_t]=v$ for every $t$ and $\E[|V_\tau|\,\ind\{\tau<\infty\}]<\infty$.
\begin{enumerate}[label=(\roman*)]
\item The outcome at the report has the mean
\begin{equation}\label{eq:report-covariance}
  \E[V_\tau\mid\tau<\infty]=v+\frac{1}{P(\tau<\infty)}\sum_{t\ge1}\Cov\big(V_t,\alpha_t(t)\big)
\end{equation}
\item If $\E[V_t\mid\cF_{t-1}]=v$ for every $t$, then $\Cov(V_t,\alpha_t(t))=\E\big[\Cov(V_t,\alpha_t(t)\mid\cF_{t-1})\big]$ for every $t$, and $\E[V_\tau\mid\tau<\infty]=v$ whenever $\alpha_t(t)$ is $\cF_{t-1}$-measurable for every $t$.
\item If $V_t\in\{0,1\}$ and $P(V_t=1\mid\cF_{t-1})=p\in(0,1)$, then
\[
  \Cov\big(V_t,\alpha_t(t)\mid\cF_{t-1}\big)=p(1-p)\,\Big(P\big(\tau=t\mid\cF_{t-1},V_t=1\big)-P\big(\tau=t\mid\cF_{t-1},V_t=0\big)\Big)
\]
\item With the clock and the factor given by~\eqref{eq:coords}, for every $t$,
\[
  \Cov\big(V_t,\alpha_t(t)\big)=\Cov\big(V_t,\Delta \Clk_t\big)+\E\big[(V_t-v)\,(M_t-1)\,\Delta \Clk_t\big]
\]
\end{enumerate}
\end{proposition}

By part~(ii) an outcome that has the mean $v$ given the past also has it at the report when the chance of a report now is settled one step ahead.
By part~(iii) the reported outcome leans toward hits where a hit makes a report now likelier than a miss does, and toward misses in the opposite case.

Part~(iv) separates the contribution of the clock from that of the factor.
The first miss is a stopping time, so its factor is one and its whole bias comes from the clock.
For a bias that comes wholly from the factor, take two fair flips and report flip $1$ half of the times that flip $2$ is a hit, and flip $2$ otherwise.
The clock then moves by $\tfrac14$ and by $\tfrac34$ on every path, so the first term is zero at both flips.
The factor at flip $2$ is $\tfrac23$ after a hit and $\tfrac43$ after a miss.
The second term therefore lowers the mean of the reported flip from $\tfrac12$ to $\tfrac38$.

At the first miss the index is one, and no bounded fair game gains there.
A game adds up the outcomes of all the steps up to the report, so the hits before the first miss make up for the miss.
The outcome at the report is the last of them alone.
For a bounded martingale $B$ in the place of $V$ and a report that surely comes, the sum in~\eqref{eq:report-covariance} is $\Cov(B_\infty,\Aix)$, the covariance of Theorem~\ref{thm:main}(iii).

At a single step the identity is that of Price~\cite{price1970selection}, by which selection changes the mean of a trait by the covariance of the trait with fitness, divided by the mean fitness.
The bias of an arm's sample mean under adaptive sampling is a covariance too: minus that of the mean with the arm's number of samples, divided by the expected number.
The formula holds with a fixed total over the arms~\cite[Section~3]{bowden2017unbiased} and at any stopping time at which the expected number is finite~\cite[Proposition~5]{shin2019sample}.
The choice of one analysis among several has the form of~\eqref{eq:report-covariance}.
If estimates $Z_1,\dots,Z_K$ have the common mean $v$ and analysis $\hat a$ is reported, then $\E[Z_{\hat a}]=v+\sum_a\Cov(Z_a,\ind\{\hat a=a\})$.
The larger of two jointly normal estimates with means zero, variances one and correlation $\rho$ has the mean $\sqrt{(1-\rho)/\pi}$, the sum of two equal covariances, which falls as the analyses overlap.
For $k$ e-values of mean one, the largest of them reported, the covariances add up to $k-1$ less the selection overlap of Proposition~\ref{prop:peeking-selection}.
Appendix~\ref{app:b-deferred-applications} applies the proposition to the shot after a streak and to the next point of a close game.

\subsection{Times that can equal zero}\label{app:vanishing}

A few of the times in the paper can equal $0$: a last exit time is the supremum of a set that can be empty; an argmax can be attained at the origin of time.
For such a time the definitions~\eqref{eq:surv-tail} and~\eqref{eq:coords} are unchanged, with the survival starting at $S_0=P(\tau>0\mid\cF_0)$.
The time $\tau+1$ on the delayed filtration $\cF^{\mathrm d}_t:=\cF_{(t-1)\vee 0}$ takes values in $\{1,2,\dots\}$.
Its factor is the shifted $M^{\mathrm d}_{t+1}=M_t$, its clock satisfies $1-\Clk^{\mathrm d}_{t+1}=S_0\,(1-\Clk_t)$ with the initial jump $\Clk^{\mathrm d}_1=1-S_0$, and its debt is $\E[\log M_\tau]$ unchanged.
The shift also preserves the stopping, honest and pseudo-stopping properties.
The body's statements apply to the shifted time, which meets the standing hypothesis.
For example, take the last maximizer over $\{0,1,2\}$ of the fair walk that starts at $0$ at time $0$.
After the shift it is the argmax time of three fair signs, the first of which plays no role, and its debt is $\tfrac14\log\tfrac{128}{27}\approx0.389$.
The last maximizer over $\{1,2\}$ alone is the two-look report, with debt $\tfrac12\log2\approx0.347$.

\section{Times that keep Doob's theorem}\label{app:b-honest}\label{app:b-deferred-pseudo}

This appendix extends Section~\ref{sec:b-boundary}.
It places stopping times, honest times, look-ahead times and clairvoyant times among the classes characterized there, and gives the form of honest times in continuous time.
Table~\ref{tab:times} collects the families of random times used in the paper.

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{The families of random times, each with its debt and the part of Doob's theorem kept by its times.}
\emph{Mean} is $\E[B_\tau]=\E[B_0]$ and \emph{conditional} is $\E[B_\infty\mid\cF_\tau]=B_\tau$, for every bounded martingale $B$.}
\label{tab:times}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{4.4cm}@{}}
\toprule
Time & Definition & Doob's theorem & Debt $\E[\log M_\tau]$ \\
\midrule
Stopping & $\{\tau\le t\}\in\cF_t$ for every $t$ & mean and conditional & $0$ \\
\midrule
Randomized stopping & $P(\tau=t\mid\cF_\infty)$ is $\cF_t$-measurable for every $t$ & mean and conditional & $0$ \\
\midrule
Oblivious & independent of $\cF_\infty$ & mean and conditional & $0$ \\
\midrule
Randomized hazard & stops at step $t$ by a draw independent of $\cF_\infty$, with a probability known at time $t-1$ & mean and conditional & $0$ \\
\midrule
Late information & the time on three fair signs of Section~\ref{sec:b-boundary}, where the third sign moves probability only between times $1$ and $2$ & mean only & $0$ \\
\midrule
Honest & the last time an adapted event holds & mean and conditional if a stopping time, neither otherwise (Proposition~\ref{prop:honest-boundary}) & $0$ at stopping times, positive otherwise; one nat in continuous time under (CA) \\
\midrule
Last passage $\lambda_y$ & $\sup\{t\ge0:L_t\ge y\}$, $0<y\le1$, for a martingale $L\ge0$ with $L_0=1$ and $L_t\to0$ & neither & fills $(0,1)$ (Corollary~\ref{cor:ceiling-attainment}(i)) \\
\midrule
Last maximum & last time an adapted process attains its maximum & as for honest times & as for honest times \\
\midrule
One step before & $\sigma-1$ for a stopping time $\sigma\ge2$ & mean and conditional if each step announces whether the event comes next, neither otherwise & $-\E\sum_{t<\sigma}\log P(\sigma>t\mid\cF_{t-1})$ (Proposition~\ref{prop:one-step-peek}) \\
\midrule
Look-ahead & $M\not\equiv1$ and not honest & neither & positive, below one nat in discrete time \\
\midrule
Clairvoyant & last maximizer over $t\ge0$ of a martingale $N\ge0$ with $N_0>0$ and $N_t\to0$, the time $g$ of Corollary~\ref{cor:ceiling-attainment}(ii) & neither & one nat in continuous time under (CA) \\
\midrule
Best of $K$ & $\argmax_{k\le K}V_k$ for i.i.d.\ continuous scores $V_k$, $K\ge2$ & neither & increasing in $K$, below $0.46$ nats (Proposition~\ref{prop:maxsel-debt}) \\
\midrule
Full argmax report & the round of maximal wealth over eight rounds of fair signs (Section~\ref{sec:reporting-rules}) & neither & $0.703$ nats \\
\midrule
Post-streak shot & uniform among the positions after a streak of $k$ hits in $n$ fair flips, given at least one such position & mean and conditional for $n\le k+2$, neither from $n=k+3$ & $0$ for $n\le k+2$, positive from $n=k+3$ (Proposition~\ref{prop:hot-hand-boundary}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Times that keep the mean}

The fair game in the proof of Theorem~\ref{thm:pseudo-char} is also the one that the time distorts most.
Among the bounded martingales with values in $[-1,1]$, the largest gain $\E[B_\tau]-\E[B_0]$ is $\E|\Aix-1|$, reached by the game that ends at $1$ where the index exceeds one and at $-1$ where it is below one.
In the two-look report this game ends at $1$ after a win and at $-1$ after a loss.
At the report the game is worth $1$ after a win and $0$ after a loss, so its mean there is $\tfrac12=\E|\Aix-1|$.

Theorem~\ref{thm:pseudo-char} is the discrete form of~\cite[Theorem~1]{NY05}: in discrete time the dual optional projection $A^\tau$ of $\ind\{\tau\le t\}$ is the sum $A^\tau_t=\sum_{s\le t}\alpha_s(s)$, so the condition there, a terminal value of one, is condition~(ii).
In discrete time the equivalence of~(i), (ii) and~(iv) is in~\cite{blanchetscalliet2019enlargement}, where the index enters as that terminal value; the condition there on the index process, $\Aix_t=1$ for every~$t$, is the additive form of~(iii).
The predictable-tails form is due to~\cite[Theorem~1]{aksamit2016projections}.
Condition~(ii) is stated in the present notation in~\cite[Corollary~7.13]{balsubramani2026trajectories}.
For bounded martingales, Proposition~\ref{prop:index}(ii) is the discrete form of the projection identity $\E[B_\tau]=\E[B_\infty A^\tau_\infty]$, used in the proof of~\cite[Theorem~1]{NY05}, and is also in~\cite{blanchetscalliet2019enlargement}.
The first formula of Proposition~\ref{prop:index}(iii) is the discrete form of the decomposition $\E[A^\tau_\infty\mid\cF_t]=A^\tau_t+P(\tau>t\mid\cF_t)$, recalled in~\cite[Section~2]{NY05}.
In discrete time this identity is in~\cite{blanchetscalliet2019enlargement}, where its two sides are the martingale part in the Doob decomposition of~$\widetilde S$, which gives the second formula.
The right side of the identity is also shown to be a martingale in~\cite[Lemma~2.3]{choulli2017noarbitrage}.

\subsection{Stopping times and other pseudo-stopping times}\label{sec:stopping}

A stopping time is recognized by its clock alone, which stands at zero until the report and jumps to one there.

\begin{theorem}[Characterization of stopping times]\label{thm:stop-char}
$\tau$ is a stopping time if and only if the clock is degenerate:
$\Clk_{\tau} = 1$ and $\Clk_{\tau-1} = 0$ a.s.
\end{theorem}

At a stopping time the tails $P(\tau\ge t\mid\cF_t)=\ind\{\tau\ge t\}$ are predictable, so $\tau$ is a pseudo-stopping time, $M\equiv1$ and $S_t=1-\Clk_t$ (Theorem~\ref{thm:pseudo-char}, Proposition~\ref{prop:factorization}(ii)).
The canonical instance is an almost surely finite first passage time $\tau=\inf\{t\ge1:X_t\ge c\}$ of an adapted process $(X_t)$ at a constant threshold $c$.

A pseudo-stopping time need not be a stopping time, since its clock $\Clk$ can be non-degenerate.
A \emph{randomized-hazard time}, the discrete form of the Cox construction, stops at each step $t$, by a draw independent of $\cF_\infty$ and of the earlier draws, with a probability $H_t$ that is known at time $t-1$ and bounded away from $0$ and $1$.
Then $P(\tau>t\mid\cF_\infty)=\prod_{s\le t}(1-H_s)$ is $\cF_{t-1}$-measurable, so $\tau$ is a pseudo-stopping time (Theorem~\ref{thm:pseudo-char}), and so is an \emph{oblivious} time, one independent of $\cF_\infty$, whose tails are deterministic.

\subsection{Honest times}

The definition of Section~\ref{sec:honest} needs $\tau=Y_t$ on $\{\tau\le t\}$ at every $t$: asked only at $t=\tau$, it is met by $Y_t:=t$ for every random time.
An honest time can be pseudo-stopping, $M\equiv1$, or anticipatory, $M\not\equiv1$.

\begin{proposition}[Honest pseudo-stopping times are stopping times]\label{prop:honest-boundary}
An honest time is a pseudo-stopping time if and only if it is a stopping time.
\end{proposition}

Every honest time that is not a stopping time is therefore anticipatory, the clairvoyant times below among them.
Likewise, a non-stopping pseudo-stopping time, such as the randomized-hazard time, is not honest.
Under~(CA) an honest time is never pseudo-stopping~\cite[Proposition~6]{NY05}, because it avoids the stopping times and its factor is the nonconstant normal-form martingale of Theorem~\ref{thm:honest-normal-form}.

Many of the random times in this paper are honest.
\begin{itemize}[leftmargin=1.4em,itemsep=0.2em]
\item The last zero $\sup\{t\le T:X_t=0\}$ of a random walk is honest, with $\Gamma_t=\{X_t=0\}$ for $t\le T$, $\Gamma_t=\emptyset$ after, and $Y_t=\max\{s\le t\wedge T:X_s=0\}$.
\item A last passage time $\lambda_y=\sup\{t\ge0:L_t\ge y\}$ of Table~\ref{tab:times} is honest because the sets $\{L_t\ge y\}$ are adapted.
The time $\tau_r$ of Corollary~\ref{cor:ceiling-attainment}(i) is a last passage at level $1$.
A last passage time is never bounded, since a martingale started at one cannot stay below $y\le1$ from a fixed step on, so the last zero of the walk, which is at most $T$, is honest without being of that form.
\item Every \emph{maximum time}, the first or the last time an adapted process attains its maximum, is honest, since the path up to $t$ shows it once it has passed.
The argmax of a walk, a trial's most significant interim analysis and the time $g$ of Corollary~\ref{cor:ceiling-attainment}(ii) are last maxima.
The time at which the model search of Section~\ref{sec:exp-model-search} first reaches its best validation score is a first maximum.
\item The two-look report of Section~\ref{sec:two-step} is the time of the larger wealth, and its factor is not one, as Proposition~\ref{prop:honest-boundary} requires.
\end{itemize}
The argmax of the walk in Figure~\ref{fig:typology}, which takes the later maximizer in a tie, and the full argmax report of Section~\ref{sec:reporting-rules}, which takes the round of maximal wealth, are different times, with debts $0.62$ and $0.703$ at horizon $8$.

The proof of Proposition~\ref{prop:honest-boundary} reads honesty off the pair.

One criterion for honesty is a condition on the conditional-distribution field $P(\tau\le u\mid\cF_t)$.
A random time is honest exactly when it is $\cF_\infty$-measurable and the normalized field $r_{u,t}:=P(\tau\le u\mid\cF_t)/P(\tau\le t\mid\cF_t)$, with $0/0:=0$, is multiplicative, $r_{u,s}\,r_{s,t}=r_{u,t}$ for $u\le s\le t$, the proportionality hypothesis~(HP) of the multiplicative-system theory~\cite{li2012multiplicative}.
That test reads the whole field.
A second criterion uses only the diagonal and the first off-diagonal of the field, the two lines read by the survival pair.

\begin{proposition}[Honesty is a condition on the pair]\label{prop:honest-pair}
A random time $\tau$ with survival pair $(\Clk,M)$ is honest if and only if $M_t\,\Delta \Clk_t\,\bigl(1-(1-\Clk_{t-1})M_t\bigr)=0$ a.s.\ for every $t\ge 1$.
\end{proposition}

The product $M_t\,\Delta \Clk_t$ is $P(\tau=t\mid\cF_t)$ and $1-(1-\Clk_{t-1})M_t$ is $P(\tau<t\mid\cF_t)$, so an honest time is one for which the information at $t$ never leaves open both that the time is $t$ and that it has already passed.
The criterion is the discrete-time form of the classical one, $\widetilde S_\tau=1$~\cite{jeulin1980semimartingales}; see~\cite[Appendix]{li2022characterisation}, and~\cite{blanchetscalliet2019enlargement} for discrete time.
On the pair, $\widetilde S_t=(1-\Clk_{t-1})M_t$.

In the two-look report the criterion holds at both looks: at look $1$ the report cannot have passed, and at look $2$ the toss says whether it has.

\subsection{Look-ahead times}\label{sec:type-lookahead}

A random time $\tau$ is a \emph{look-ahead time} if $M\not\equiv 1$ in the survival factorization and $\tau$ is not an honest time.
For independent fair signs $\xi_t$, let $\sigma$ be the first time $\xi_t=+1$, and read it two steps early, $\tau:=(\sigma-2)\vee1$.
For $t\ge2$ the paths with $\sigma=t+1$ and $\sigma=t+2$ agree through $t$ and have different values $\tau\le t$, so $\tau$ is not honest.
For these $t$ its survival ratio $\widetilde S_t/P(\tau\ge t\mid\cF_{t-1})$ is $2\cdot\ind\{\xi_t=-1\}$ on the paths that reach $t$ with no $+1$ before $t$, so the time is a look-ahead time.
Read one step early, $(\sigma-1)\vee1$ is honest with the same nontrivial ratio.
On the walk of Figure~\ref{fig:typology}, the factor at the report stays below two for the look-ahead time four steps before the first passage to $1$, and is one, two, four or eight for the honest time one step before that passage.
In the game of Section~\ref{sec:debt}, let the report come one look earlier than the last look before the loss, or at look $1$ if there is no earlier look.
This time is not honest, its factor is the stake, and its debt $(\log r)/(r(r-1))$ takes every value in $(0,1)$ as $r$ varies.

\subsection{Clairvoyant times}\label{sec:type-clairvoyant}

The \emph{clairvoyant time} for a nonnegative martingale $(N_t)$ with $N_0>0$ and $N_t \to 0$ is
\begin{equation}\label{eq:clairvoyant}
  \tau^* := \arg\max_{t \geq 0}\; N_t
\end{equation}
read as the \emph{last} maximizer where the maximum is attained more than once.
It is a.s.\ finite and honest, the end of the record set $\{N=\overline N\}$ of the running maximum, and on $\{N_t>0\}$ it exceeds $t$ with positive conditional probability, since $N$ would otherwise stay bounded after $t$ and give $N_t=\E[\lim_sN_s\mid\cF_t]=0$.
In continuous time, for a strictly positive $N$ with no positive jumps, that probability is $N_t/\overline N_t$~\cite[Proposition~2.2]{nikeghbali2006doobs}.

\subsection{Honest times in continuous time}\label{app:honest-normal-form}\label{app:ct-hypotheses}

The following hypotheses recur, stated for a random time $\tau$ on a filtered space $(\Omega,\cF,(\cF_t)_{t\ge0},P)$ satisfying the usual conditions:
\begin{itemize}[nosep]
\item \emph{Condition~(A)}: $\tau$ avoids $(\cF_t)$-stopping times, that is,
  $P(\tau=\sigma)=0$ for every $(\cF_t)$-stopping time $\sigma$.
\item \emph{Condition~(C)}: every $(\cF_t)$-martingale is continuous.
\end{itemize}
The conjunction of the two is written~(CA).
Under~(A) the dual optional and dual predictable projections of $\ind\{\tau\le t\}$ coincide and are continuous, while under~(C) they coincide and are predictable; under~(CA) the Az\'ema supermartingale $P(\tau>t\mid\cF_t)$ is continuous~\cite{Nikeghbali2006essay}.
Condition~(A) is the customary standing hypothesis in the continuous-time study of random times that are not stopping times.

Theorem~\ref{thm:honest-normal-form}, Proposition~\ref{prop:honest-clock-law} and Corollary~\ref{cor:ceiling-attainment}(ii) assume both, and Proposition~\ref{prop:honest-identification} assumes~(C).
In discrete time~(A) cannot be met, since a deterministic time is a stopping time and~(A) would give $P(\tau=t_0)=0$ for every $t_0$.
Condition~(C) is met there only when every martingale is constant.
For a time that avoids every stopping time~\cite[Remark~1.6]{kardaras2015stochastic}, the continuous-time counterpart of the factorization is the multiplicative decomposition of the Az\'ema supermartingale $S_t=P(\tau>t\mid\cF_t)$; for an arbitrary random time it is the canonical pair of~\cite[Theorem~1.1]{kardaras2015stochastic}.

In continuous time, under~(A) and~(C), the honest class admits a complete normal form, with a single functional parameter.
Every honest time is the last time at which some game, a nonnegative local martingale from one to zero, stands at its running maximum.

\begin{theorem}[Normal form of honest Az\'ema
supermartingales~\cite{Nikeghbali2006essay}]\label{thm:honest-normal-form}
Work in continuous time under (CA), and for a continuous nonnegative local martingale $N$ write $\overline N_t:=\sup_{s\le t}N_s$ and $\overline N_\infty:=\sup_{t\ge 0}N_t$.
\begin{enumerate}[label=(\roman*),nosep]
\item If $\tau$ is an honest time, there is a continuous nonnegative local martingale $N$ with $N_0=1$ and $\lim_{t\to\infty}N_t=0$ such that
  \begin{equation}\label{eq:honest-normal-form}
    S_t=P(\tau>t\mid\cF_t)=\frac{N_t}{\overline N_t}
  \end{equation}
  for every $t\ge 0$.
\item Conversely, for every continuous nonnegative local martingale $N$ with $N_0=1$ and $\lim_{t\to\infty}N_t=0$, the time $g:=\sup\{t\ge 0:N_t=\overline N_t\}$ is honest, and its Az\'ema supermartingale is $N/\overline N$.
\end{enumerate}
\end{theorem}

Part~(i) is~\cite[Theorem~4.1]{nikeghbali2006doobs}.
For a strictly positive $N$, part~(ii) is~\cite[Proposition~2.2 and Corollary~2.4]{nikeghbali2006doobs}.
Parts~(i) and~(ii) together identify the family of Az\'ema supermartingales of honest times, under (CA), with the family $\{N/\overline N\}$ indexed by the continuous nonnegative local martingales $N$ that start at $1$ and vanish at infinity.
The identification also fixes the time: a random time whose Az\'ema supermartingale is $N/\overline N$ for such an $N$ equals $g=\sup\{t:N_t=\overline N_t\}$ almost surely, and so is honest.
The increasing part $\log\overline N$ of the additive decomposition of $S$ is the dual predictable projection of $\ind\{\tau\le t\}$ and grows only on $\{N=\overline N\}$, so the defining property of that projection, applied to $\ind\{N\ne\overline N\}$, gives $N_\tau=\overline N_\tau$ and $\tau\le g$ almost surely; since $P(\tau>t)=\E[N_t/\overline N_t]=P(g>t)$ for every $t$, the two are equal.
The continuous-time factorization is the multiplicative decomposition $S=(1-\Clk)M$, with $1-\Clk=e^{-\Lambda}$ the continuous nonincreasing clock complement generated by the cumulative hazard $\Lambda$ and $M=S/(1-\Clk)$ a local martingale.
It is unique under~(C) while $S>0$ and is read off by inspection on the normal form.

The clock and the factor of an honest time can be read off its normal form: the factor is the game $N$ itself, and the clock is one minus the reciprocal of its running maximum.

\begin{proposition}[Uniqueness of the multiplicative decomposition and its
value on the normal form]\label{prop:honest-identification}
Work in continuous time under (C).
Let $S$ be a positive continuous supermartingale with $S_0=1$, and suppose $S=D\,M$ with $D$ continuous nonincreasing, $D_0=1$, and $M$ a continuous local martingale with $M_0=1$.
Then the pair $(D,M)$ is unique.
If in addition $S=N/\overline N$ for a continuous nonnegative local martingale $N$ with $N_0=1$, then
\begin{equation}\label{eq:honest-identification}
  1-\Clk_t=D_t=\frac{1}{\overline N_t},\qquad M_t=N_t
\end{equation}
\end{proposition}

On the normal form this identification is~\cite[Proposition~3.3]{kardaras2015stochastic}.
The hypothesis $S>0$ confines Proposition~\ref{prop:honest-identification} to times before $T_0:=\inf\{t:N_t=0\}$, which costs nothing: the honest time $g$ of Theorem~\ref{thm:honest-normal-form}(ii) satisfies $g<T_0$ on $\{T_0<\infty\}$, because $N$ is absorbed at $0$ while $\overline
N_\infty\ge N_0=1$.  Beyond $T_0$ both sides
of~\eqref{eq:honest-normal-form} vanish and the factorization is degenerate.

The clock of the normal form has an exact terminal law.
The clock stops accumulating at the honest time, at $\Clk_\infty<1$ a.s.

\begin{proposition}[Exact terminal law of the honest clock in continuous
time]\label{prop:honest-clock-law}
Work in continuous time under (CA), and let $\tau$ be an honest time with normal form~\eqref{eq:honest-normal-form}.  Then $\Clk_\tau=\Clk_\infty$ and
\begin{equation}\label{eq:honest-clock-exp}
  -\log(1-\Clk_\infty)=\log\overline N_\infty\sim\mathrm{Exp}(1)
\end{equation}
In particular $\E[-\log(1-\Clk_\infty)]=1$.
\end{proposition}

The law is Doob's maximal identity~\cite[Lemma~2.1]{nikeghbali2006doobs}; it is also Az\'ema's theorem for the compensator $\log\overline N$ of $S$~\cite{Nikeghbali2006essay}, and the uniform law of the first component of the canonical pair $(1-1/\overline N,N)$ at a time that avoids stopping times~\cite[Propositions~1.11 and~3.3]{kardaras2015stochastic}.
The additive and multiplicative decompositions of $S$ share their increasing part, $\Lambda=\log\overline N$, and differ in their martingale parts, $\E[\log\overline N_\infty\mid\cF_t]$ against $N_t$~\cite{Nikeghbali2006essay}.

\section{The price of anticipation}\label{app:debt}\label{app:b-deferred-debt}

This appendix extends Sections~\ref{sec:debt} and~\ref{sec:taxonomy}.
It reads the debt as a divergence and as the value of the best bet, and bounds it by the index and by one nat.
It also relates the largest value of a bet that ends at zero to its jumps over each level, and gives the rate at which the debt of the best of $K$ scores approaches its limit.

\subsection{The debt as a divergence}

A report and the rule of Section~\ref{sec:objects} both spread mass over pairs of a path and a step.
The report puts its mass at the step where it comes, and the rule puts its mass where its clock moves.
The factor is the ratio of the first to the second, so the debt is the relative entropy between them.

The divergence form of the debt reads the time's survival pair, two processes, as two measures on the path-time space.
The identity is~\cite[Proposition~7.11]{balsubramani2026trajectories}, with the density of its Lemma~7.4; the equality case, added here, is the discrete form of a result in~\cite{choulli2022logoptimal} for continuous time and positive survival.
For a finite measure $\nu$ that dominates a probability measure $R$, write $\KL(R\,\|\,\nu):=\int\log(\dd R/\dd\nu)\,\dd R$.
This is the relative entropy against $\nu/|\nu|$ plus $\log(1/|\nu|)$, where $|\nu|$ is the mass of $\nu$.

\begin{proposition}[The anticipation debt is a relative entropy against the finite clock measure]\label{prop:debt-divergence}
Let $\tau$ be a random time with survival pair $(\Clk,M)$, let $\widehat\Omega:=\Omega\times\N$ have the $\sigma$-field $\cO$ generated by the sets $G\times\{t\}$ with $G\in\cF_t$, and define
\[
  R(G\times\{t\}):=P\bigl(G\cap\{\tau=t\}\bigr),
  \qquad
  \widehat P(G\times\{t\}):=\E\bigl[\ind_G\,(\Clk_t-\Clk_{t-1})\bigr]
\]
Then $R$ is a probability measure, $\widehat P(\widehat\Omega)=\E[\Clk_\infty]\le 1$, the density is the martingale factor, $\dd R/\dd\widehat P=M_t$, and
\begin{equation}\label{eq:debt-divergence}
  \E[\log M_\tau]=\KL\bigl(R\,\big\|\,\widehat P\bigr)
  \;\ge\;-\log\E[\Clk_\infty]\;\ge\;0
\end{equation}
with equality throughout if and only if $M_\tau=1$ almost surely, equivalently if and only if $\tau$ is a pseudo-stopping time.
The time marginals of $R$ and $\widehat P$ are the law $p(t):=P(\tau=t)$ of the time and $p^{\Clk}(t):=\E[\Clk_t-\Clk_{t-1}]$, and $\E[\log M_\tau]\ge \KL\bigl(p\,\|\,p^{\Clk}\bigr)$.
\end{proposition}

In the two-look report, $R$ has mass $\tfrac12$ at look $1$ and $\tfrac12$ at look $2$ after a win, while $\widehat P$ has $\tfrac12$ and $\tfrac14$ there.
The divergence is $\tfrac12\log1+\tfrac12\log2$, the debt.

The clock measure $\widehat P$ and its time marginal $p^{\Clk}$ have mass $\E[\Clk_\infty]$, below one unless $\Clk_\infty=1$ almost surely.
The comparison of $p$ with $p^{\Clk}$ is the debt's data-processed image, which loses the information in $R$ and $\widehat P$ on the path up to the time.

\subsection{The debt as the value of the best bet}

The debt is the largest expected log-wealth that any bet on the path has at the report.
The gap between the debt and the expected log-wealth of another bet that is positive at the report is again a relative entropy.
For such a bet $N$ the entropy is taken against the measure $N\Delta\Clk\cdot\PP$, which gives each set $G\times\{t\}$ with $G\in\cF_t$ the mass $\E[\ind_G\,N_t(\Clk_t-\Clk_{t-1})]$.

\begin{corollary}[The debt as the best logarithmic growth at the time]
\label{cor:numeraire}
Let $\tau \le T$ be a random time on a finite path space and let $N$ be a nonnegative $\cF$-martingale with $N_0 = 1$.
Then $\E[N_\tau/M_\tau] = \E[N_T \Clk_T] \le 1$, and if $N_\tau > 0$ almost surely,
\begin{equation}
\label{eq:numeraire}
  \E[\log M_\tau] - \E[\log N_\tau] \;=\; \KL\big(R\,\big\|\,N \Delta \Clk \cdot \PP\big) \;\ge\; \log\frac{1}{\E[N_T \Clk_T]} \;\ge\; 0
\end{equation}
In particular $\E[\log M_\tau] = \max_N \E[\log N_\tau]$, attained at $N = M$.
\end{corollary}

In the two-look report a bettor who stakes half the wealth on a win has $\tfrac32$ at a report at look $2$ and $1$ at a report at look $1$, an expected log-wealth of $\tfrac12\log\tfrac32\approx0.203$ against the debt $0.347$.

The constant bet $N\equiv 1$ returns Proposition~\ref{prop:debt-divergence}.

\subsection{A bound by the index}

The largest value of the index bounds the debt, so a time whose index is never far above one has a small debt.

\begin{corollary}[An index bound on the anticipation debt]\label{cor:debt-bridge}
Let $\tau$ be almost surely finite and let $\cF_0$ be trivial.
Then
\[
  \E[\log M_\tau]\;\le\;\log\E[M_\tau]\;\le\;\log\esssup\Aix
\]
\end{corollary}

The first inequality is Jensen's, an equality exactly when $M_\tau$ is almost surely constant.
At a finite horizon $\E[M_\tau]=\E[M_T\Aix]$ (Proposition~\ref{prop:index}(ii) with $N=M$).
The second inequality is the case $E=M$ of the upper bound in~\eqref{eq:peek-one-time}, valid for every almost surely finite time.
On a pseudo-stopping time all three terms vanish (Theorem~\ref{thm:pseudo-char}).
In the two-look report the second inequality is an equality, $\E[M_\tau]=\tfrac32=\esssup\Aix$, while the debt $\tfrac12\log2\approx0.347$ falls below $\log\tfrac32\approx0.405$.

\subsection{At most one nat}

The second inequality of Corollary~\ref{cor:one-nat-ceiling} is the adjuster bound~\cite[Theorem~1]{dawid2011insuring} of Appendix~\ref{sec:defects} at $h=\log$, an adjuster since $x^{-2}\log x$ integrates to $1$ over $[1,\infty)$.
The resulting cap on the debt needs no hypothesis on the factor's behavior at infinity.

The bound is reached only by games whose first passage above almost every level lands on the level.
A game in discrete time passes almost every level only by a jump, so a time whose factor is such a game has a debt below one nat.
In the game of Section~\ref{sec:debt} the jumps shrink as $r$ falls to $1$, so the debt rises to one nat.

\begin{corollary}[Attainment of the one-nat ceiling]\label{cor:ceiling-attainment}%
\csname hyper@anchor\endcsname{\csname @currentHref\endcsname}%
\begin{enumerate}[label=(\roman*),nosep]
\item In discrete time every random time with $P(\tau<\infty)=1$ satisfies $\E[\log M_\tau]<1$.
No smaller constant serves: for $r>1$, the time $\tau_r:=\sigma-1$, one step before the absorption time $\sigma$ of the martingale that multiplies by $r$ with probability $1/r$ and is absorbed at $0$ otherwise, equals $0$ on $\{\sigma=1\}$, is read there through Appendix~\ref{app:vanishing}, and satisfies
\[
  \E[\log M_{\tau_r}]=\frac{\log r}{r-1}\;\uparrow\;1\qquad\text{as }r\downarrow 1
\]
\item In continuous time under~(CA), with the multiplicative decomposition of Proposition~\ref{prop:honest-identification}: for every continuous nonnegative local martingale $N$ with $N_0=1$ and $N_t\to 0$ a.s., the honest time $g=\sup\{t:N_t=\overline N_t\}$ has factor $M=N$, value $N_g=\overline N_\infty$ at the time, and $\E[\log M_g]=1$ exactly.
\end{enumerate}
\end{corollary}

In discrete time the times $\tau_r$ of part~(i), whose debt approaches the ceiling as $r\downarrow1$, are last-maximum times of martingales that are absorbed late.
By Theorem~4.6 of~\cite{balsubramani2026trajectories}, a discrete-time nonnegative martingale with $N_0=1$ and $N_t\to0$ almost surely cannot have $P(\sup_t N_t\ge x)=1/x$ at every level $x\ge1$.
With Ville's inequality and the left-continuity of that tail in $x$, the theorem gives $\E[\log\sup_t N_t]<1$ for such a martingale.
Part~(i) covers the factor of every random time, vanishing at infinity or not.

The martingale of part~(i) is the capital of a bettor who stakes everything, round after round, on an outcome of probability $1/r$ at fair odds.
The proof of the only-if half of part~1 of~\cite[Theorem~1]{dawid2011insuring} uses the same capital process over finitely many rounds.
That proof applies to $c\log$ for every $c>1$ and shows that no constant below one bounds $\E[\log\sup_t N_t]$ over discrete-time nonnegative martingales started at one.

In a Brownian filtration Corollary~\ref{cor:ceiling-attainment}(ii) is in~\cite[Appendix~E.2]{balsubramani2026trajectories}; the pair $(\Clk,M)=(1-1/\overline N,\,N)$ of a time of maximum and the Pareto law of $N_g=\overline N_\infty$ are Proposition~3.3 and Remark~3.6 of~\cite{kardaras2015stochastic}, the law being Doob's maximal identity~\cite[Lemma~2.1]{nikeghbali2006doobs}.
The clairvoyant time $\tau^*=\arg\max_t N_t$ is the time $g$ itself, since the record set $\{N=\overline N\}$ is closed and nothing after its last point sets a new record, so the clairvoyant time's anticipation debt is one nat under the hypotheses of part~(ii).
A discrete-time martingale can jump over a level without landing there, so the discrete form of the maximal identity keeps the overshoot as a named term (Theorem~\ref{thm:ville-tight}).

\subsection{The largest value of a fair game}\label{app:ville-tight}

A bet that ends at zero reaches a level $x\ge1$ with probability $1/x$, less a term for the jumps over that level.

The law behind the attained ceiling is Doob's maximal identity, the overshoot-free case of the next theorem.

\begin{theorem}[Doob's maximal identity and its exact discrete-time defect]\label{thm:ville-tight}
Let $(N_t)$ be a nonnegative martingale with $N_0=1$ and $N_t\to 0$ a.s., in discrete time or with right-continuous paths whose supremum is attained, and write $N_{\tau^*}:=\max_t N_t$.
For $x\ge 1$ put $\sigma_x:=\inf\{t:N_t\ge x\}$ and, on $\{\sigma_x<\infty\}$, let $O_x:=N_{\sigma_x}-x\ge 0$ be the overshoot at the crossing.
Then
\begin{equation}\label{eq:ville-mass}
  \E\bigl[N_{\sigma_x}\ind\{\sigma_x<\infty\}\bigr]=1
\end{equation}
and the first-passage probability is
\begin{equation}\label{eq:ville-tight}
  P\bigl(N_{\tau^*}\ge x\bigr)=P(\sigma_x<\infty)
    =\frac1x\Bigl(1-\E\bigl[O_x\ind\{\sigma_x<\infty\}\bigr]\Bigr),
    \qquad x\ge 1
\end{equation}
The Pareto tail $P(N_{\tau^*}\ge x)=1/x$ is the overshoot-free case $O_x=0$ a.s., which holds when the paths are continuous or the level is crossed without an upward jump.
\end{theorem}

In double or nothing, the stake first exceeds the level $3$ at the value $4$.
The overshoot is $1$, on an event of probability $\tfrac14$, and~\eqref{eq:ville-tight} gives $\tfrac13(1-\tfrac14)=\tfrac14$.

In discrete time the identity is Theorem~4.7 of~\cite{balsubramani2026trajectories}.
Its overshoot-free case is the equality case of Doob's maximal inequality~\cite{doob1953stochastic}, named Doob's maximal identity by Nikeghbali and Yor~\cite[Lemma~2.1]{nikeghbali2006doobs}.
De la Pe\~na et al.~\cite[Theorems~3.1 and~6.2]{delapena2026exact} prove the identity in the wider supermartingale setting, in discrete and in continuous time, with two further terms that vanish for a martingale tending to zero.
Integrating the tail~\eqref{eq:ville-tight} against $\dd x/x$ turns the maximal identity into an accounting of the largest expected log-value that a time on the space can sample from $N$.

\begin{proposition}[Exact expected log-maximum]\label{prop:max-debt-exact}
Under the hypotheses of Theorem~\ref{thm:ville-tight},
\begin{equation}\label{eq:max-debt-exact}
  \E[\log N_{\tau^*}]=\E\Bigl[\log\sup_t N_t\Bigr]
    =1-\int_1^\infty\E\bigl[O_x\ind\{\sigma_x<\infty\}\bigr]\,\frac{\dd x}{x^2}
\end{equation}
\end{proposition}

The expected log-maximum is thus one nat minus the overshoot integral, one nat exactly in the overshoot-free case and strictly less otherwise, which sharpens the second inequality of Corollary~\ref{cor:one-nat-ceiling} under the hypotheses of Theorem~\ref{thm:ville-tight}.
The deficit is not a small correction in general: for the martingale that doubles with probability $\tfrac12$ and is absorbed at $0$ otherwise, every level between consecutive powers of two is crossed by a jump, and the integral evaluates to $1-\log 2$, leaving $\E[\log\sup_t N_t]=\log 2\approx 0.693$ nats, short of one.

\subsection{The best of $K$ scores}

The proof of Proposition~\ref{prop:maxsel-debt} sums the debt over the evaluations.
It also gives the rate at which the debt $a_K$ of the best of $K$ approaches its limit $a_\infty$.
\[
  \frac{\pi^2/6-1}{2K}<a_\infty-a_K\le\frac{\pi^2/6-1}{K}
\]

\section{Evidence at a random time}\label{app:b-deferred-evidence}

This appendix extends Section~\ref{sec:evidence}.
It says how far the mean of an e-process can be inflated at a random time, compares a running e-process with a repeated test, and prices the choice of the reported time among several.

\subsection{The inflation of the mean}\label{sec:defects}

Let $(E_t)$ be an e-process with $E_0=1$ (Section~\ref{sec:evidence}): a nonnegative supermartingale, or more generally a nonnegative process dominated by one that starts at $1$, so that $E_\tau$ is an \emph{e-value}, $\E[E_\tau]\le 1$, at every \emph{stopping} time $\tau$.
At another random time the mean can exceed one.
Its supremum over the nonnegative supermartingales has a closed form in the index.

\begin{proposition}[The e-process supremum at a given random time~{\cite[Theorem~7.12]{balsubramani2026trajectories}}]\label{prop:peek-one-time}
Let $\cF_0$ be trivial and let $\tau$ satisfy $P(\tau\le T)=1$.
Then
\begin{equation}\label{eq:peek-one-time}
  \sup_{E}\ \E[E_\tau]=\esssup \Aix
\end{equation}
the supremum running over nonnegative supermartingales $E$ with $E_0=1$.
\end{proposition}

The upper bound in~\eqref{eq:peek-one-time} holds for every almost surely finite time~\cite[Theorem~7.12]{balsubramani2026trajectories}.
The lower bound uses the witness $E_t=P(G\mid\cF_t)/P(G)$ with $G=\{\Aix>\esssup\Aix-\varepsilon\}$ for $\varepsilon>0$, which starts at $1$ because $\cF_0$ is trivial.
The supremum is at least $\E[\Aix]=1$, with equality exactly when $\Aix$ is almost surely constant, the pseudo-stopping case.
It is $\tfrac32$ in the two-look report of Section~\ref{sec:two-step}.
On the time in $\{1,\dots,T\}$ at which a fair walk attains its maximum, taking the later time in a tie, it is $\tfrac74$ at $T=3$ and $2$ at $T=4$.
Without a finite horizon the supremum in~\eqref{eq:peek-one-time} can be infinite.

\begin{proposition}[A clairvoyant time has infinite evidence inflation~{\cite[Proposition~7.9]{balsubramani2026trajectories}}]\label{prop:infinite-peek}
Let $N$ be a nonnegative martingale with $N_0=1$ and $N_t\to0$ almost surely, and let $\tau^\dagger$ be the first time $t\ge1$ at which $N$ attains its supremum over $t\ge1$.
Then $\E[N_{\tau^\dagger}]=\infty$.
\end{proposition}

In double or nothing, $\tau^\dagger$ is the time of the report at the largest stake, and each round adds $\tfrac12$ to the mean of the reported stake.

Since the mean in Proposition~\ref{prop:infinite-peek} is infinite, no finite scalar $c>0$ satisfies $\E[N_{\tau^\dagger}/c]\le1$.
The value $N_{\tau^\dagger}$ is the same at every maximizer over $t\ge1$, and the clairvoyant time $\tau^*$ of~\eqref{eq:clairvoyant} maximizes over $t\ge0$, so $N_{\tau^*}=\max(1,N_{\tau^\dagger})\ge N_{\tau^\dagger}$ and the statement holds for $\tau^*$.

Only the expectation property is lost: the time-uniform threshold guarantee survives every random time $\tau$, since $P(E_\tau\ge 1/\delta)\le P(\sup_t E_t\ge 1/\delta)\le\delta$ for every $\delta\in(0,1)$ by Ville's inequality.
The expectation property is restored by an adjuster~\cite{dawid2011insuring}, at a logarithmic cost in evidence~\cite{choe2024combining}.
For an increasing $h:[1,\infty]\to[0,\infty]$ with $\int_1^\infty h(e)\,e^{-2}\,\dd e\le 1$, the adjusted running maximum $h(\sup_{s\le t}E_s)$ is an e-process in every filtration that contains $(\cF_t)$ and has a trivial initial $\sigma$-field, so $\E[h(\sup_{s\le\tau}E_s)]\le 1$ at every random time $\tau$.

For an arbitrary random time the expectation formula~\eqref{eq:rep}, in its form for nonnegative processes~\cite[Lemma~7.4]{balsubramani2026trajectories}, evaluates $\E[E_\tau]$ through the factor $M$:
\begin{equation}\label{eq:e-excess}
  \E[E_\tau] = \E\!\left[\sum_t E_t \, M_t \, (\Clk_t - \Clk_{t-1})\right]
\end{equation}
When $M\equiv 1$, the pseudo-stopping case (Theorem~\ref{thm:pseudo-char}), the num\'eraire bound $\E[E_\tau/M_\tau]\le 1$ of Theorem~\ref{thm:main}(ii)~\cite[Proposition~1.12]{kardaras2015stochastic} gives $\E[E_\tau]\le E_0=1$ for every nonnegative supermartingale, whether or not the clock is predictable.
When $M\not\equiv 1$ the factor opens an excess, which~\eqref{eq:e-excess} evaluates jointly with the e-process and the clock increments; $M\equiv 1$ is exactly the case in which no e-process has an excess.

One e-process keeps the bound $\E[E_\tau]\le1$ at all random times at once if and only if $\E[\sup_{t\ge1}E_t]\le1$~\cite[Lemma~3]{ramdas2020admissible}.
Such an e-process with $\E[E_1]=1$ never exceeds its first value $E_1$, so no later look can add evidence.

\subsection{Stopping early on a running test}\label{sec:peeking}

An analyst who stops adaptively at a stopping time incurs no anticipation debt (Theorem~\ref{thm:pseudo-char}).
An analyst who monitors a naive fixed-sample statistic and stops at the first apparent significance also stops at a stopping time, so the inflation that follows is not anticipation debt: it comes from reading a statistic that is not an e-process.
On the martingale side, the exponential Brownian martingale has mean one at bounded stopping times and an infinite mean at its all-time maximum (Theorem~\ref{thm:ville-tight}).
The frequentist side is the rate of false alarms, the type-I error rate, when there is nothing to find.
It is measured here for a repeated test, a normal mixture and a capped bet, on real data and on simulated data, at the same looks and the same nominal levels.

\begin{itemize}
\item \emph{Stock returns.}
The real data are the daily log returns of $524$ US-listed stocks and exchange-traded funds (Appendix~\ref{app:b-exp-returns}).
They are cut into $3{,}646$ blocks of $1{,}000$ consecutive trading days between December 1973 and July 2025.
Each return is centered by the mean of its series outside the block and divided by a scale computed from the earlier returns.
Then every day gets a fair random sign.
The signs remove every drift, so there is nothing to find, and they leave the size of every scaled move as it was, with the jumps and extremes not predicted by the scale.
Each block gets 100 draws of the signs, which gives $364{,}600$ trials.
\item \emph{Normal data.}
The simulated data are independent standard normal observations, in $20{,}000$ trials for each level and number of looks.
\end{itemize}

Write $X_1,X_2,\dots$ for the observations of a trial, $S_n$ for the sum of the first $n$ and $s_n$ for their sample standard deviation, with divisor $n-1$.
Three procedures watch each trial.
\begin{itemize}
\item \emph{The repeated test} raises an alarm at the first look with $|Z_n|\ge z_{\alpha/2}$, where $Z_n=S_n/(s_n\sqrt n)$ is the standardized mean.
\item \emph{The normal mixture} is the e-process of Robbins~\cite{herbert1970statistical},
\[
E_n = \frac{1}{\sqrt{1 + n g}}\,
      \exp\!\Big(\frac{g\, S_n^2}{2\,(1 + n g)}\Big)
\qquad\text{with } g=1
\]
It averages the Gaussian likelihood ratio of the first $n$ observations over a mean drawn from $\mathcal N(0, g)$.
It is a martingale with $E_0=1$ when the observations are independent and standard normal.
\item \emph{The capped bet} is the wealth of a gambler who stakes half of the current wealth on every observation, where the gain and the loss are capped at the stake,
\[
W_n=\prod_{i\le n}\Big(1+\tfrac12\min\big\{1,\max\{-1,X_i\}\big\}\Big)
\]
A step multiplies the wealth by at least $\tfrac12$ and at most $\tfrac32$.
The wealth is a martingale with $W_0=1$ whenever the signs of the observations are fair coins, independent of each other and of the sizes.
\end{itemize}
An e-process raises an alarm at the first look at which its value reaches $1/\alpha$.
On the data for which it is a martingale, Ville's inequality gives $\PP(\sup_nE_n\ge x)\le1/x$ for every $x\ge1$, whatever the rule for reporting.
The probability of an alarm is then at most $\alpha$ for every number of looks, with no asymptotics.

The number of looks is $k\in\{1, 2, 5, 10, 20, 50, 100\}$.
The looks are spaced geometrically from $n=10$ to $n=1000$ and rounded to integers.
Where rounding merges two looks, the smallest unused sample sizes from $n=10$ up replace them.
At $k=1$ the single look is at $n=1000$.
Figure~\ref{fig:peeking-dichotomy} and Table~\ref{tab:peeking-rates} show the results.
\begin{enumerate}
\item The repeated test fails, almost equally on both kinds of data.
At level $0.05$, one look gives false alarms in $0.050$ of the trials on the returns and $0.050$ on normal data, two looks give $0.120$ and $0.132$, and 100 looks give $0.454$ and $0.467$.
At either level the two rates differ by at most $0.016$, whatever the number of looks.
\item The capped bet keeps its level on both.
After 100 looks its rate is $0.039$ on the returns and $0.042$ on normal data at level $0.05$, and $0.007$ and $0.007$ at level $0.01$.
\item The normal mixture keeps its level only on the data for which it is built.
After 100 looks its rate on normal data is $0.018$ at level $0.05$ and $0.004$ at level $0.01$.
Both rates sit well below their levels, as the looks are discrete and confined to $10\le n\le1000$.
On the returns the rate is $0.055$ and $0.021$, above both levels.
The standardized returns are not normal.
Their mean square is $1.17$, above one, so the mixture is no supermartingale on them and Ville's inequality does not apply.
\end{enumerate}

The climb of the repeated test has two sources, the looks and the estimated standard deviation.
From five looks on, the looks are the larger one.
On normal data with the standard deviation known, $S_n/\sqrt n$ is standard normal at every $n$, so each look on its own is an exact level-$\alpha$ test.
The rate at level $0.05$ is then $0.050$ at one look, already $0.0985$ at two looks, and $0.416$ at 100.
The excess over the level comes from the repeated looks alone.
The estimate $s_n$ adds the remainder of the climb: it is rough at the first looks, so a look at 10 observations gives more false alarms than its level.
Under the null the law of the iterated logarithm implies that the boundary is crossed almost surely as the monitoring horizon grows; on the horizon used here the rate rises with $k$ but stays below one.
Each procedure thresholds its own statistic.
The gap between the test and an e-process therefore combines the gain from anytime validity with the e-process's conservativeness.
At a finite number of looks an alpha-spending boundary corrects the inflation of the test.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{peeking-dichotomy.pdf}
\caption{\textbf{Repeated looks inflate the test almost as much on stock returns as on simulated data; an e-process keeps its level on the data for which it is built.}
The rate of false alarms by the number of looks $k$ when there is nothing to find, at levels $\alpha = 0.05$ (left) and $\alpha = 0.01$ (right).
Colors mark the procedures: the repeated test (vermillion), the normal mixture (green) and the capped bet (blue).
Solid lines with filled marks are the stock returns with random signs.
Dashed lines with open marks are the simulated normal data.
The two series of the capped bet nearly coincide, so its filled marks cover the open ones.
The dotted line is the level.
The normal mixture goes above the level on the returns, which are not normal, and stays below it on normal data.
Shaded bands are $95\%$ intervals: Wilson score intervals on normal data and, on the returns, $1.96$ standard errors of the draws of the signs, with the blocks held fixed.}
\label{fig:peeking-dichotomy}
\end{figure}

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{The rates of false alarms in Figure~\ref{fig:peeking-dichotomy}, and those of the test with a known variance.}
Each rate is a share of the trials.
The standard errors are at most $0.0009$ on the stock returns, where they measure the draws of the signs with the blocks held fixed, and at most $0.0036$ on normal data.}
\label{tab:peeking-rates}
\small
\begin{tabular}{@{}llccccccc@{}}
\toprule
 & & \multicolumn{7}{c@{}}{Number of looks} \\
\cmidrule(l){3-9}
Procedure & Data & $1$ & $2$ & $5$ & $10$ & $20$ & $50$ & $100$ \\
\midrule
\multicolumn{9}{@{}l}{Level $\alpha=0.05$} \\
Repeated test & stock returns & $0.0497$ & $0.1200$ & $0.2180$ & $0.2961$ & $0.3605$ & $0.4231$ & $0.4538$ \\
 & normal data & $0.0501$ & $0.1320$ & $0.2288$ & $0.3077$ & $0.3681$ & $0.4332$ & $0.4669$ \\
 & normal data, variance known & $0.0498$ & $0.0985$ & $0.1953$ & $0.2668$ & $0.3270$ & $0.3878$ & $0.4157$ \\
Normal mixture & stock returns & $0.0010$ & $0.0177$ & $0.0248$ & $0.0332$ & $0.0422$ & $0.0511$ & $0.0552$ \\
 & normal data & $0.0003$ & $0.0022$ & $0.0062$ & $0.0097$ & $0.0146$ & $0.0190$ & $0.0183$ \\
Capped bet & stock returns & $0$ & $0.0002$ & $0.0106$ & $0.0186$ & $0.0258$ & $0.0342$ & $0.0394$ \\
 & normal data & $0$ & $0.0002$ & $0.0103$ & $0.0185$ & $0.0256$ & $0.0338$ & $0.0415$ \\
\midrule
\multicolumn{9}{@{}l}{Level $\alpha=0.01$} \\
Repeated test & stock returns & $0.0099$ & $0.0337$ & $0.0589$ & $0.0860$ & $0.1125$ & $0.1413$ & $0.1557$ \\
 & normal data & $0.0126$ & $0.0394$ & $0.0673$ & $0.0962$ & $0.1238$ & $0.1564$ & $0.1663$ \\
 & normal data, variance known & $0.0120$ & $0.0203$ & $0.0411$ & $0.0643$ & $0.0878$ & $0.1103$ & $0.1216$ \\
Normal mixture & stock returns & $0.0003$ & $0.0081$ & $0.0100$ & $0.0130$ & $0.0159$ & $0.0194$ & $0.0207$ \\
 & normal data & $0.0001$ & $0.0005$ & $0.0009$ & $0.0018$ & $0.0019$ & $0.0036$ & $0.0040$ \\
Capped bet & stock returns & $0$ & $0$ & $0.0016$ & $0.0029$ & $0.0045$ & $0.0062$ & $0.0073$ \\
 & normal data & $0$ & $0$ & $0.0016$ & $0.0032$ & $0.0036$ & $0.0059$ & $0.0072$ \\
\bottomrule
\end{tabular}

\end{table}

\FloatBarrier
\subsection{Choosing the reported time among several}\label{app:b-deferred-selection}

An analyst with a family of times can pick the member after seeing the realization.
Choosing among $k$ random times suggests a complexity growing like $\log k$, the search debt of the best of $k$ branches under a uniform prior (Appendix~\ref{sec:branch-axis}).
At a fixed e-process the expected reported value has an exact expression.
In this subsection the \emph{log-inflation} is the logarithm of that expected value.
The one-nat ceiling (Corollary~\ref{cor:one-nat-ceiling}) bounds the expected logarithm instead, so the log-inflation can exceed one nat.
At full budget, when every member has $\E[E_{\tau_j}]=1$, the correction to the $\log k$ guess is the family's own redundancy.

Take two members whose reported values each have mean one.
If the two values are always equal, choosing between them gains nothing.
If on every path exactly one of them is positive, the larger is their sum, and the mean doubles.
The selection overlap measures where a family stands between these cases.

\begin{proposition}[Selection at a fixed $E$ has an exact overlap-corrected value]\label{prop:peeking-selection}
Fix a nonnegative supermartingale $E$ with $E_0=1$ and an indexed family $\mathcal T_k=(\tau_1,\dots,\tau_k)$ of random times, repetitions allowed, and let the reported time be whichever member maximizes the evaluation, $\tau_\star:=\tau_{\hat\jmath}$ with $\hat\jmath\in\arg\max_j E_{\tau_j}$.
Write $W_j:=E_{\tau_j}\ge0$ and $a_j:=\E[W_j]$, suppose every $a_j$ is finite, and define the family's \emph{selection overlap}
\begin{equation}\label{eq:class-overlap}
  \mathcal V_k(E) \;:=\; \E\Bigl[\sum_{j\le k}W_j-\max_{j\le k}W_j\Bigr]\;\ge\;0
\end{equation}
Then, at that $E$, the reported value satisfies the exact identity
\begin{equation}\label{eq:peeking-selection}
  \log\E[E_{\tau_\star}]\;=\;\log\Bigl(\sum_{j\le k}a_j-\mathcal V_k\Bigr)
\end{equation}
and when every $\tau_j$ is a stopping or pseudo-stopping time, so that $a_j\le 1$,
\begin{equation}\label{eq:peeking-logk}
  \log\E[E_{\tau_\star}]\;\le\;\log k+\log\bigl(1-\mathcal V_k/k\bigr),
  \qquad \mathcal V_k/k\in[0,\,1-1/k]
\end{equation}
with equality exactly when every $a_j=1$.
\end{proposition}

Under the same hypothesis each member alone keeps $\E[E_{\tau_j}]\le1$, so all of the inflation comes from choosing among the members; for a family of arbitrary random times a single member can already exceed one.
With $\mathcal V_k\ge0$ and every $a_j\le1$, \eqref{eq:peeking-selection} gives $\E[\max_jW_j]\le k$: the largest of the $k$ e-values $W_j$, divided by $k$, is again an e-value.
The map $\max/k$ is shown to be a precise e-merging function in~\cite[Section~6]{vovk2021evalues}: no smaller divisor is valid for every family of $k$ e-values.

The exact statement is~\eqref{eq:peeking-selection}, which is $\log k$ corrected by the family's average redundancy only at full budget: the constant that the $\log k$ guess leaves unspecified is $\log(1-\mathcal V_k/k)$ when every $a_j=1$, and $\log\bigl(\sum_j a_j/k-\mathcal V_k/k\bigr)$ otherwise.
At full budget the constant vanishes exactly when the selection overlap $\mathcal V_k$ is zero.
The log-inflation at full budget lies between two extremes.
\begin{itemize}[leftmargin=1.4em,itemsep=0.2em]
\item The lowest, $0$, is attained: a degenerate full-budget family, all of whose members return the same evaluation, has $\mathcal V_k/k=1-1/k$, since $k$ relabelings of one evaluation yield nothing.
\item The highest, $\log k$, needs a \emph{disjointly supported} family, in which no two $W_j$ are positive at once.
Such a family has $\mathcal V_k=0$ and gives $\log\sum_j a_j$ at that $E$, which is $\log k$ when every member also runs at full budget ($a_j=1$), the full cost of choosing among $k$ different random times.
\end{itemize}

The highest value separates anticipatory members from stopping members.
Anticipatory members can attain both conditions, disjoint support and full budget.
Take an independent fair $k$-label and a process that, for $2(k-1)$ steps, doubles with probability $\tfrac12$ and is otherwise absorbed at $0$, and is then killed: a nonnegative supermartingale.
The member for label $j$ samples, on its label event, at the last time the process is positive, and at the kill itself elsewhere; the $W_j$ are then disjoint with $a_j=1$ exactly.
Stopping members never attain both: disjointness places every other member's evaluation at a zero of $E$, where a nonnegative supermartingale is absorbed, so $E$ sampled at $\min_j\tau_j$ collects every $W_j$, and optional stopping caps its mean at $1<k$.
At $k=1$ there is nothing to select and the identity returns $\log a_1$, which is zero exactly when $a_1=1$; letting a disjoint full-budget family grow sends the log-inflation $\log k$ to infinity.

The reported value therefore depends on the members and the e-process as well as on $k$.
For a nested family, first- or last-passage times of $k$ increasing levels on one path, any redundancy of the members enters the identity as the selection overlap $\mathcal V_k$.

\subsection{The cost of the choice on two classes of looks}\label{sec:overlap-classes}

The log-inflation of Proposition~\ref{prop:peeking-selection} is now measured on a nested class and a disjoint class, each made of stopping times.
\begin{itemize}[leftmargin=1.4em,itemsep=0.2em]
\item The \emph{nested} class is first passage to $k$ increasing levels, truncated at the horizon, so that reaching a high level entails reaching every lower one.
\item The \emph{disjoint} class is $k$ deterministic looks, the integers spread evenly from $1$ to $T$ (disjoint in time, with overlapping supports), which is the classical schedule of $k$ interim analyses.
\end{itemize}
A constant time is a stopping time and a truncated first passage is a bounded one, so optional stopping applies exactly to every member of both.

Each class is read on two arms, one exact and one simulated.
\begin{itemize}[leftmargin=1.4em,itemsep=0.2em]
\item The exact arm enumerates $3^9=19{,}683$ ternary paths under the step law of Appendix~\ref{sec:exact-checks} and computes every expectation as a dot product with exact path probabilities, for $k\in\{1,2,3,4,6,9\}$.
The levels are the same integers as the looks, so the $k$ nested members are distinct.
The e-processes are betting products $\prod_{s\le t}(1+\lambda\xi_s)$ in the ternary increments $\xi_s$ at $\lambda=\pm0.6$, an exponential tilt at $\theta=0.5$ and the uniform average of the $10$ betting products used for Figure~\ref{fig:eval-e-inflation}.
\item The Gaussian arm, shown in Figure~\ref{fig:eval-overlap-staircase}, runs $100{,}000$ walks at $T=256$ for $k\in\{1,2,4,8,16,32,64\}$.
It extends $k$ out to $64$, which the exact arm cannot, since $k$ distinct deterministic looks require $T\ge k$.
The levels are $k$ values spread evenly from $0.25$ to $3$.
The e-processes are the Wald martingale $\exp(\lambda X_t-\lambda^2t/2)$ at $\lambda=\pm0.1$ and its mixture over $\lambda\sim\mathcal N(0,0.1^2)$.
\end{itemize}
Each arm adds a damped strict supermartingale, the control on which the bound should go slack.
On the exact arm it is the betting product at $\lambda=0.6$ damped by $0.9^t$, and on the Gaussian arm the Wald martingale at $\lambda=0.1$ damped by $0.995^t$.

Under the martingale e-processes every member keeps the guarantee $\E[E_{\tau_j}]\le 1$ with equality, by optional stopping.
Yet under the betting e-process at $\lambda=0.6$ a class of two already costs $0.408$ nats when nested and $0.443$ when disjoint.
The smallest log-inflation under a martingale e-process at any $k\ge 2$ on the exact arm is $0.119$ nats.

Redundancy caps the log-inflation.
Under the Wald e-process at $\lambda=0.1$ the disjoint class climbs steadily with $k$, while the nested class settles at $0.160$ by $k=4$ and moves by under $0.003$ over the next four doublings, ending at $0.162$, so $64$ redundant levels cost as much as four.
The mixture of panel~(b) has the same shape: flat for the nested class and climbing for the disjoint one.
The nested class has the lower log-inflation, and so the larger selection overlap, at all $27$ comparisons under a martingale e-process at $k\ge 4$ across both arms.
Under the damped control at the same $k$ the nested log-inflation is still the lower one at all eight comparisons.
There the nested selection overlap is the smaller one at the three comparisons on the exact arm.
By~\eqref{eq:peeking-selection} the selection overlap is $\sum_j a_j$ less the expected reported value.
At those three comparisons the nested members' $\sum_j a_j$ falls below the disjoint members' by more than the two expected reported values differ.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{overlap_staircase.pdf}
\caption{\textbf{At large $k$, choosing the reported time among $k$ stopping times inflates the Wald e-process and its mixture by a fraction of the $\log k$ of a union bound.}
Log-inflation $\log\E[E_{\tau_\star}]$ against the class size $k$ for (a) the Wald e-process at $\lambda=0.1$ and (b) its mixture over $\lambda\sim\mathcal N(0,0.1^2)$, estimated on $100{,}000$ Gaussian walks at $T=256$.
The time $\tau_\star$ is the member of the class at which the e-process is largest.
The $95\%$ bootstrap intervals are narrower than the lines.
Filled circles are $k$ disjoint looks and open squares $k$ nested first-passage levels; the dotted line is $\log k$.
The nested class is flat from $k=4$ on, so $64$ redundant levels inflate it as much as four; the disjoint class rises throughout.}
\label{fig:eval-overlap-staircase}
\end{figure}

A union bound charges $\log k$ and ignores the selection overlap.
The resulting overstatement grows with $k$: at $k=64$ under the Wald e-process at $\lambda=0.1$ the charge $\log k$ is $4.2$ times the disjoint log-inflation and $25.6$ times the nested one.
The shortfall $\log k-\log\E[E_{\tau_\star}]$ increases monotonically in $k$ for every class and e-process tested on the two arms.
A Bonferroni correction charges the same $\log k$ and inherits the same overstatement, while pre-committing to a single member returns a log-inflation of zero under a martingale e-process, by optional stopping.
Under the damped control the single-member log-inflation is negative.
The shortfall below $\log k$ depends on the e-process.
Over all e-processes the log-inflation of $k$ stopping times is at most $\log k$ by~\eqref{eq:peeking-logk}.

A strict supermartingale leaves slack in the bound.
Under the damped control on the exact arm the smallest $a_j$ is $0.9^9=0.387$, at the look $t=9$, and the slack in~\eqref{eq:peeking-logk} reaches $1.55$ nats.
On the Gaussian arm the smallest $a_j$ is $0.995^{256}=0.277$, at the look $t=256$, and the slack reaches $2.87$ nats.
The e-process's shortfall from a martingale at the members controls the size of the slack.

\section{Choosing the analysis}\label{app:b-deferred-branch}\label{sec:branch-axis}

This appendix extends Section~\ref{sec:choose-analysis}.
It prices the choice of what to report at a stopping time, at a chain of stopping times and at any random time, and it gives the weights that restore the mean.

A model search picks a winner among $K$ candidates and an evaluation at which to report the winning score.
The choice of the evaluation is a random time, with its anticipation debt.
The choice of the winner has a debt of its own, even at a stopping time.

\subsection{One report at a stopping time}

\phantomsection\label{sec:branch-objects}%
The $k$th report of a sequential analysis occurs at a random time $\tau_k$ and selects an analysis branch $\hat a_k$, such as an outcome or a specification, from a library $\Lib_k$.
Each candidate branch $a\in\Lib_k$ has a \emph{branch evidence process} $(E^a_t)_{t\ge0}$, a nonnegative $(\cF_t,P_0)$-supermartingale with $E^a_0\le1$ (hence an \emph{e-process}), where $P_0$ is the reference law and $\E_0$ its expectation.
An \emph{audit prior} $\pi_k$ on $\Lib_k$, fixed before any data are seen and so $\cF_0$-measurable, mixes them into $\bar E^{(k)}_t:=\sum_{a\in\Lib_k}\pi_k(a)E^a_t$, again a nonnegative supermartingale, as a convex combination of such processes.
The \emph{selection posterior} is $q_k(a):=P_0(\hat a_k=a\mid\cF_{\tau_k})$, with $\cF_{\tau_k}$ the information at the time (Section~\ref{sec:b-boundary}).
For a choice determined by that information, the posterior puts all its mass on the selected branch.
The analyst reports branch $\hat a_k$ at $\tau_k$ and weights its score by the prior against the posterior,
\begin{equation}
\label{eq:adjusted-e}
\widehat E_k := E^{\hat a_k}_{\tau_k}\,\frac{\pi_k(\hat a_k)}{q_k(\hat a_k)}
\end{equation}

The weight corrects for the choice.
Given the information at the report, the weighted score averages over the choice to at most the prior's average of all the scores, and at a stopping time that average is an e-value.

\begin{theorem}[Branch-selection correction]
\label{thm:branch-correction}
Assume $\tau_k$ is a stopping time for $\cF_t$, each $(E^a_t)$ is a nonnegative $(\cF_t,P_0)$-supermartingale with $E^a_0\le1$, and the audit prior $\pi_k$ is $\cF_0$-measurable. Then $\E_0[\widehat E_k]\le1$, and the selected branch's apparent log-evidence decomposes pathwise as
\begin{equation}
\label{eq:pathwise-branch-decomp}
\log E^{\hat a_k}_{\tau_k} = \log \widehat E_k + K_k,
\qquad
K_k := \log\frac{q_k(\hat a_k)}{\pi_k(\hat a_k)}
\end{equation}
on every path where $\pi_k(\hat a_k)$ and $q_k(\hat a_k)$ are positive. The random variable $K_k$ is the \emph{search debt}.
\end{theorem}

An analyst who weights five analyses equally and shows the best one, as determined by the data, has $q_k=1$ and $\pi_k=\tfrac15$ there.
An e-value of $40$ is then reported as $8$, with search debt $\log5\approx1.61$.

At a stopping time, Jensen's inequality bounds the mean log-evidence by zero for a branch fixed in advance and by the mean search debt for the chosen one, $\E_0[\log E^{\hat a_k}_{\tau_k}]\le\E_0[K_k]$.
For the best of $K$ candidates under a uniform prior the second bound is at most $\log K$, a value attained by bets on $K$ mutually exclusive outcomes of probability $1/K$, each paying $K$ on its own outcome.

\subsection{Search debt}

The decomposition~\eqref{eq:pathwise-branch-decomp} of Theorem~\ref{thm:branch-correction} is definitional; the hypotheses deliver $\E_0[\widehat E_k]\le1$, which calibrates the certified evidence of Appendix~\ref{sec:accounts}.
In the PAC-Bayes reading of Section~\ref{sec:related}, $K_k$ is the disintegrated relative entropy, the log-density of the posterior against the prior at the drawn branch~\cite[Section~1.2.4]{catoni2007pacbayesian}.
The debt is small if $\hat a_k$ was likely under the audit prior and large if the analyst searched broadly and kept the luckiest branch; under a uniform prior a deterministic report of the best of $m$ branches has $K_k=\log m$.

In best-arm selection, Appendix~\ref{app:app-best-arm} compares the required sample size with the size suggested by the charge $\log K$.
With a prior uniform over the branches at each level of a tree of choices, the debt of a deterministic report depends on the realized path when the product of the numbers of branches differs across paths (Figure~\ref{fig:structured-search-debt}).
Choosing the best of $k$ stopping times on a fixed e-process can raise its log expected value by at most $\log k$, with a reduction for overlapping choices (Proposition~\ref{prop:peeking-selection}, Figure~\ref{fig:eval-overlap-staircase}).
Combining successive scores on one stream requires conditional control: even mean-one scores can give an invalid product at a stopping time (Appendix~\ref{sec:combining-looks}).

A sequence-database search is an instance of~\eqref{eq:pathwise-branch-decomp}.
Let $\lambda_{\mathrm{KA}}$ and $\kappa_{\mathrm{KA}}$ be the scale and the Karlin--Altschul constant of a substitution matrix.
For a query of length $\ell_q$ and a database of length $\ell_d$, the expected number of distinct local alignments that reach the score $S_{\mathrm{al}}$ by chance is approximated by the E-value~\cite{altschul1997gapped,karlin1990methods}
\[
  \mathcal E=\kappa_{\mathrm{KA}}\,\ell_q\ell_d\,e^{-\lambda_{\mathrm{KA}} S_{\mathrm{al}}}
\]
A uniform audit prior over the $\ell_q\ell_d$ start positions and a deterministic report of the best one make $K_k=\log(\ell_q\ell_d)$. Taking negative logarithms books the bit score pathwise,
\begin{equation}\label{eq:blast-ledger}
\underbrace{\lambda_{\mathrm{KA}} S_{\mathrm{al}}-\log \kappa_{\mathrm{KA}}}_{\text{bit score (nats)}} \;=\; \underbrace{(-\log \mathcal E)}_{\text{negative log E-value}} \;+\; \underbrace{\log(\ell_q\ell_d)}_{K_k,\ \text{search debt}}
\end{equation}
so the E-value's search-space correction is exactly the search debt of a prior spread over the start positions.
The evidence of a start position, the exponential of its bit score, fails the hypotheses of Theorem~\ref{thm:branch-correction}, since it starts above one when $\kappa_{\mathrm{KA}}<1$ and the end of its best alignment is not a stopping time; the decomposition holds for it while the bound does not.
In the protein search of BLAST+, blastp, the product $\ell_q\ell_d$ is replaced by default with a finite-size corrected area that depends on the alignment score and the scoring system~\cite{park2012new}.

\subsection{Choices that form a tree}

A single-cell workflow presents a tree of choices in place of a list of specifications: a clustering resolution, then a cluster within it, then a cell type called inside that cluster, then a differentially expressed gene, then a pathway containing the gene.
The analyst walks one root-to-leaf path interactively, makes each choice after seeing what the previous one produced, and reports the leaf.
The audit prior can be declared over the leaves or over the branches.
A flat prior over $L$ leaves assigns $K_{\mathrm{flat}}=\log L$ to every deterministic report.
A structured prior, uniform over the branches available at each level, assigns $K_{\mathrm{struct}}=\sum_j\log b_j$ to a deterministic report on the realized path, with $b_j$ the branching actually faced.
The two agree exactly when every root-to-leaf path faces the same product of branchings $\prod_jb_j$.
Otherwise the structured debt is path-dependent: cheaper down a cluster that resolves into one cell type, dearer down a cluster that resolves into five.

Let the analyst's walk be driven by the data, so that the report is deterministic and its leaf has law $p$.
With $\pi_{\mathrm{s}}$ the structured prior over leaves and $u$ the flat one, the leaf-averaged debts differ by
\begin{equation}\label{eq:struct-excess}
\E_p[K_{\mathrm{struct}}]-K_{\mathrm{flat}}=\KL(p\|\pi_{\mathrm{s}})-\KL(p\|u)
\end{equation}
which is $\KL(u\|\pi_{\mathrm{s}})\ge0$ under a uniform walk over leaves and $-\KL(\pi_{\mathrm{s}}\|u)\le0$ under a walk whose leaf law is $\pi_{\mathrm{s}}$, each inequality strict exactly when the branching products differ across paths.
The structured prior redistributes the debt across paths.
It assigns more on average whenever the analyst's leaf law is further from $\pi_{\mathrm{s}}$ than from the uniform law over leaves.

The tree of Figure~\ref{fig:structured-search-debt} has five levels of choice: a clustering resolution, a cluster, a cell type, a differentially expressed gene and a pathway.
The root branches into $3$ resolutions.
Each resolution, cluster, cell type and gene then draws its number of children once, uniformly from a list for its level: $(4,6,9,12)$ clusters per resolution, $(1,1,2,3,5)$ cell types per cluster, $(2,4,8,15,30)$ genes per cell type and $(1,2,3,6)$ pathways per gene.
One draw from this scheme, at a fixed seed, gives the tree of $2448$ leaves at depth five.
Every root-to-leaf path is enumerated with its branchings $b_1,\dots,b_5$, so nothing is sampled.
On this tree the flat debt is $7.80$ nats on every path.
The structured debt ranges over $[4.28,10.39]$.
The leaf-averaged excess is $+0.83$ nats under a uniform walk over leaves and $+1.81$ under a width-seeking walk.
The width-seeking walk reaches each leaf with probability proportional to the product of the branchings on its path.
The structured prior assigns less debt than the flat one on the narrow branches and more on the wide ones, so following the richest cluster is the expensive path by construction.

\begin{figure}[t]
\centering
\includegraphics[width=0.78\textwidth]{structured-search-debt.pdf}
\caption{\textbf{With a prior declared branch by branch on an unbalanced tree, search debt is path-dependent.}
An unbalanced analysis tree with $2448$ leaves at depth five.
For a deterministic report, the flat prior assigns $\log 2448 = 7.80$ nats to every path, and the structured prior assigns a path-dependent debt between $4.28$ and $10.39$ nats.
The leaf-averaged excess is $+0.83$ nats under a uniform walk over leaves and $+1.81$ under a width-seeking walk, which reaches each leaf with probability proportional to the product of the branchings on its path.
The arrows run from the flat debt, the dashed line, to the mean structured debt under each walk.
The bars give the law of the structured debt under each walk, and ticks under them mark the distinct path debts.}
\label{fig:structured-search-debt}
\end{figure}

\subsection{Several looks at one stream}\label{sec:combining-looks}

E-values from successive looks at one stream cannot simply be multiplied.
For such looks, let $e_t\ge0$ be $\cF_t$-measurable with $\E_0[e_t]=1$, and let $\bar e_t:=\E_0[e_t\mid\cF_{t-1}]$.
The product of the looks satisfies
\[
  \E_0\Big[\prod_{s\le t}e_s\,\Big|\,\cF_{t-1}\Big]=\bar e_t\prod_{s<t}e_s
\]
The product is a nonnegative supermartingale started at one when $\bar e_t\le1$ wherever $\prod_{s<t}e_s>0$ for every $t$.
Equality there gives a martingale.
A product can have mean at most one at the last look and fail the bound at a stopping time.
For an example in which the product fails, let $X_1$ be a fair coin, let $X_2$ equal $X_1$ with probability $0.8$, let $\cF_t=\sigma(X_1,\dots,X_t)$, and let $e_1:=1$ and $e_2:=1.4$ when $X_2=1$, $e_2:=0.6$ otherwise.
Then $\E_0[e_1e_2]=1$, but $\bar e_2=1.24$ on $\{X_1=1\}$, and stopping after the first look when $X_1=0$ and after the second otherwise gives the stopped product a mean of $1.12$.
The cumulative balance of Appendix~\ref{sec:cumulative} instead composes the reports \emph{conditionally}.
Under the hypotheses of Theorem~\ref{thm:cumulative-balance}, among them a mixture for report $k$ that is at most one at report $k-1$, each $\widehat E_k$ has conditional mean at most one given the earlier reports.
Their product is then a supermartingale in $k$ and stays valid where the product of the looks can fail.

\subsection{The accounts}\label{sec:accounts}

A \emph{dashboard} decomposes log-evidence into an adjusted score, the search debt and the log-factor where the last two are finite.
\[
  \log E^{\hat a_k}_{\tau_k}=\text{adjusted score}_k+K_k+\log M_{\tau_k}
\]
Here $K_k$ is search debt and $M$ is the factor of $\tau_k$ under $P_0$. The dashboard uses the realized log-factor, whose expectation is the anticipation debt.
The log-factor vanishes at pseudo-stopping times (Theorem~\ref{thm:pseudo-char}).
The dashboard prices the wealth of a bet at the report.
An outcome read there, such as a hit rate, has its own correction, the covariance of Proposition~\ref{prop:report-covariance}, which can be nonzero where the log-factor is zero.
The cumulative balance of the first $J$ reports is $\mathcal B_J:=\sum_{k\le J}(\log E^{\hat a_k}_{\tau_k}-K_k-\log M_{\tau_k})$.
A declared report kernel, adapted weights $\kappa_t\ge0$ with $\sum_{t\le T}\kappa_t=1$, certifies a report at any random time up to a fixed horizon at the charge $\log(1/\kappa_\tau)$, which is $\log T$ for the uniform kernel on $\{1,\dots,T\}$ (Proposition~\ref{prop:declared-report}).
This charge takes the place of the log-factor on the dashboard.
The charge is valid because $\E_0[\widehat E_k\mid\cF_{\tau_k}]\le\bar E^{(k)}_{\tau_k}$ and $\bar E^{(k)}$ is a supermartingale, so $\E_0[\widehat E_k\,\kappa_{\tau_k}]\le\E_0\big[\sum_{t\le T}\kappa_t\,\bar E^{(k)}_t\big]\le1$.
The one-nat ceiling cannot serve as such a charge, because it bounds an expected logarithm while the expected evidence can exceed $e$ within a fixed horizon (Appendix~\ref{sec:exact-checks}).

In the \emph{stopping-time-safe} regime, where $\tau_k$ is a stopping time of the filtration in which the reported e-processes are supermartingales, the adjusted score is the \emph{certified log-evidence} $\log E^{\hat a_k}_{\tau_k}-K_k=\log\widehat E_k$, calibrated under $P_0$ by Theorem~\ref{thm:branch-correction}, since $\widehat E_k$ is an e-value.
Off that regime and with no report kernel declared, the adjusted score is the \emph{audited score} $\log E^{\hat a_k}_{\tau_k}-K_k-\log M_{\tau_k}$, an uncertified diagnostic when the recorded data do not determine $M_{\tau_k}$ and an estimate takes its place.
At a clairvoyant report no finite scalar can stand in for the factor (Proposition~\ref{prop:infinite-peek}).
The dashboard assumes an honestly declared filtration, and a branch library and audit prior that reflect the real degrees of freedom reasonably well.

\subsection{A chain of reports}\label{sec:cumulative}

At increasing stopping times, when each report starts its evidence afresh and each choice uses only the data up to its report and fresh randomness, the corrected values of a chain of reports multiply to an e-value.

At stopping times every $\log M_{\tau_k}$ vanishes, so the cumulative balance $\mathcal B_J$ of Appendix~\ref{sec:accounts} is the logarithm of the density in the next theorem, and under that theorem's hypotheses $\E_0[e^{\mathcal B_J}]\le1$.

\begin{theorem}[Cumulative balance as a log-density]\leavevmode\label{thm:cumulative-balance}%
For $k=1,\dots,J$ write $\hat a_{<k}:=(\hat a_1,\dots,\hat a_{k-1})$ and $\mathcal I_k:=\F_{\tau_k}\vee\sigma(\hat a_1,\dots,\hat a_k)$. Assume that
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.15em]
\item the conditions of Theorem~\ref{thm:branch-correction} hold at every report $k=1,\dots,J$;
\item the reporting times $\tau_1<\dots<\tau_J$ are all $\F_t$-stopping times;
\item for every $k\ge 2$ the mixture of report $k$ satisfies $\bar E^{(k)}_{\tau_{k-1}}\le 1$ a.s.; and
\item for every $k$, $\hat a_k$ is conditionally independent of $\F_\infty\vee\sigma(\hat a_{<k})$ given $\F_{\tau_k}$.
\end{enumerate}
Let $\widehat E_k$ and $K_k$ be as in \eqref{eq:adjusted-e} and \eqref{eq:pathwise-branch-decomp}, and define the measure $Q_J$ on $\mathcal I_J$ by
\[
\frac{\dd Q_J}{\dd P_0}\bigg|_{\mathcal I_J} := \prod_{k=1}^J \widehat E_k
\]
Then $Q_J$ is a sub-probability measure on $\mathcal I_J$, i.e.
$Q_J(\Omega)\le 1$, and
\begin{equation}
\label{eq:cumulative-identity}
\log\frac{\dd Q_J}{\dd P_0} = \sum_{k=1}^J \log\widehat E_k
= \sum_{k=1}^J \big(\log E^{\hat a_k}_{\tau_k} - K_k\big)
\end{equation}
Suppose in addition that $\E_0[\bar E^{(k)}_{\tau_k}\mid\F_{\tau_{k-1}}]=1$ a.s.\ for every $k$, with $\tau_0:=0$, and that $q_k(a)>0$ a.s.\ on $\{\pi_k(a)E^a_{\tau_k}>0\}$ for every $k$ and $a\in\Lib_k$. Then $Q_J$ is a probability measure.
\end{theorem}

Under the additional hypotheses the cumulative balance is the log-likelihood ratio of $Q_J$ against the reference $P_0$.
Hypothesis~(iii) \emph{resets} the mixture of each report to at most $1$ at the previous one, as when the processes of report $k$ start from a likelihood ratio of $1$ on the shifted filtration $(\F_{\tau_{k-1}+t})_{t\ge 0}$.
Hypothesis~(iv) draws each selection from the data up to its report and fresh randomness, as a deterministic rule does; without it the bound can fail, since a rule that looks ahead at later data, or reuses the coin behind an earlier selection, can push $\E_0[\prod_k\widehat E_k]$ above $1$.
Section~\ref{sec:several-reports} gives an example with one coin reused.

\subsection{A report at any random time}

At a report that need not be a stopping time, dividing by the factor as well composes the reweighting of \emph{what} is reported, the branch, with that of \emph{when}, the time.

\begin{proposition}[The combined change of measure is a sub-probability]
\label{prop:combined-rn}
Let each $(E^a_t)$ be a nonnegative $(\F_t,P_0)$-supermartingale with $E^a_0\le1$, let the audit prior $\pi_k$ be $\F_0$-measurable, and let $\tau_k$ be an almost surely finite random time, with $\F_{\tau_k}$ as in Appendix~\ref{sec:branch-objects} and $M$ the martingale factor of $\tau_k$ under $P_0$ (Proposition~\ref{prop:factorization}).
With $\widehat E_k$ as in~\eqref{eq:adjusted-e}, define the measure $Q$ on $\F_{\tau_k}\vee\sigma(\hat a_k)$ by
\[
\frac{\dd Q}{\dd P_0}\Big|_{\F_{\tau_k}\vee\sigma(\hat a_k)}:=\frac{\widehat E_k}{M_{\tau_k}}
\]
Then $Q$ is a sub-probability measure: $\E_0[\widehat E_k/M_{\tau_k}]\le1$.
\end{proposition}

In the stopping-time-safe regime $M_{\tau_k}=1$ (Theorem~\ref{thm:pseudo-char}) and the density is $\widehat E_k$, the density of~\eqref{eq:cumulative-identity} for a single report.
The logarithm of the combined density is the audited score of Appendix~\ref{sec:accounts}, so the proposition bounds the mean of the exponential of that score by one.
At the clairvoyant time of a continuous nonnegative martingale that starts at one and tends to zero, the factor is the reported e-process itself (Appendix~\ref{sec:p-hacking}), so dividing by it cancels the whole reported log-evidence.

\subsection{Weights declared in advance}

The combined density corrects for the choice of branch once, at the report, and for the time by the factor $M_{\tau_k}$.
Both corrections can instead be declared in advance, with weights on the branches at every step and one report kernel for the time.

\begin{proposition}[A declared report kernel with a branch chosen at every step]
\label{prop:declared-report}
Let $\tau\le T$ be a random time.
At each step $t=1,\dots,T$ data $X_t$ arrive, the analyst selects a branch $\hat a_t$ from a finite library $\Lib$, and the evidence is multiplied by $e_t(\hat a_t)$, where each $e_t(a)\ge0$ is a function of the past and of $X_t$ with $\E_0[e_t(a)\mid\F_{t-1}]\le1$.
Here $\F_t$ is generated by the data and the selected branches through step $t$, the law of the data may depend on earlier selections, and the diagonal $\alpha_t(t)=P_0(\tau=t\mid\F_t)$ and the factor $M$ are computed in that filtration.
Write $q_t(a):=P_0(\hat a_t=a\mid\F_{t-1}\vee\sigma(X_t))$ for the selection law of step $t$, fix an $\F_{t-1}$-measurable audit kernel $\pi_t$ on $\Lib$, and write
\[
\widehat W_t:=\prod_{s\le t}e_s(\hat a_s)\,\frac{\pi_s(\hat a_s)}{q_s(\hat a_s)}
\]
for the certified evidence.
Let $\kappa_t\ge0$ be $\F_t$-measurable with $\sum_{t\le T}\kappa_t=1$, a declared report kernel.
Then
\begin{equation}
\label{eq:declared-report}
\E_0\Big[\widehat W_\tau\,\frac{\kappa_\tau}{\alpha_\tau(\tau)}\Big]\le1
\end{equation}
with equality when every $e_t(a)$ has conditional mean one, every $q_t$ gives every branch positive probability and $\alpha_t(t)>0$ wherever $\kappa_t>0$.
Also, $\E_0[\widehat W_\tau\kappa_\tau]\le1$.
\end{proposition}

For 10 planned looks with weights $\kappa_t=\tfrac1{10}$ and one analysis, the last bound says that a tenth of the evidence at any chosen look is an e-value.

A declared report kernel is that of a randomized stopping time~\cite[Definition~1]{solan2012random}, at which an anytime-valid e-value keeps its bound by linearity~\cite[Section~2]{koolen2024int}.
On a finite path space the joint law of the path and such a time, with $\kappa_t$ the probability of the time $t$ given the path, lies in the class $\cS$ of Section~\ref{sec:ledger}.
With one branch and the clock's own weights, $\kappa_t=\Delta \Clk_t$ for $t<T$ and $\kappa_T=1-\Clk_{T-1}$, \eqref{eq:declared-report} is the num\'eraire bound $\E[N_\tau/M_\tau]\le1$ of Theorem~\ref{thm:main}(ii) with $N=\widehat W$.
Unlike Theorem~\ref{thm:cumulative-balance}, the audit kernel may read the past and the data may respond to earlier selections; unlike Proposition~\ref{prop:combined-rn}, no $\sigma$-field at the random time is needed.
The report term $\kappa_\tau/\alpha_\tau(\tau)$, like the log-factor, needs the law of the reporting rule.
It is one at a stopping time declared as $\kappa_t=\ind\{\tau=t\}$.
The last bound needs no such law, since $\widehat W_\tau\kappa_\tau\le\sum_{t\le T}\kappa_t\widehat W_t$ on every path.
The mean of the right side is at most one by the proof of Proposition~\ref{prop:declared-report}.
For a kernel fixed in advance the right side is the time-mixture e-process of~\cite[Section~7.9]{ramdas2025hypothesis} at the horizon; a kernel that reads the data needs $\widehat W$ to be an e-process, a consequence of its supermartingale property.
The kernel alone certifies the report at the charge $\log(1/\kappa_\tau)$, which is at least the first bound's charge $\log(\alpha_\tau(\tau)/\kappa_\tau)$.

\section{The information ledger}\label{app:b-deferred-ledger}

This appendix extends Section~\ref{sec:ledger}.
It writes each term of the ledger as a relative entropy, puts a floor under the post-time revision, and places the distance to the nearest pseudo-stopping time among the terms.
It reads the debt, the distance, the debt plus the revision and the mutual information as the best growth of nested classes of bets, and the terms of the ledger as flows of information.

\subsection{The parts of the information}

The split of Theorem~\ref{thm:ledger} holds path by path, by~\eqref{eq:pathwise-ledger}.
The next proposition writes each of its means as a relative entropy between measures on the path-time space $\Omega\times\{1,\dots,T\}$.
For $\tau\le T$, write $\mu_P$ for the law of $(\omega,\tau)$ on $\cF_T\otimes 2^{\{1,\dots,T\}}$, and let $\cO$, $R$ and $\widehat\PP$ be as in Proposition~\ref{prop:debt-divergence}.
A nonnegative adapted weight $w$ with $\E[\sum_t w_t]<\infty$ defines the measure $(w\cdot\PP)(G\times\{t\}):=\E[\ind_G w_t]$ on $\cO$, of mass $\E[\sum_t w_t]$; with $\alpha^\diamond_t:=\alpha_t(t)$, $R=\alpha^\diamond\cdot\PP$ and $\widehat\PP=\Delta \Clk\cdot\PP$.
The restriction of $\mu_P$ to $\cO$ is $R$, the clock measure $\widehat\PP$ has mass $\E[\Clk_T]$, and $\alpha_0\cdot\PP$ is the law of $(\omega,\tau)$ under independence of the time and the path, restricted to $\cO$.

\begin{proposition}[The terms of the ledger as relative entropies]\label{prop:ledger-divergences}
Let $\tau \le T$ be a random time on a finite path space.
\begin{enumerate}
\item[(i)] The debt is $\E[\log M_\tau] = \KL(R\,\|\,\widehat\PP) \ge -\log \E[\Clk_T] \ge 0$.
\item[(ii)] The post-time revision is $\E[\log(\alpha_T(\tau)/\alpha_\tau(\tau))] = \KL(\mu_P\,\|\,\mu_{\mathrm{rev}})$, where $\mu_{\mathrm{rev}}(G \times \{\theta\}) := \E[\ind_G\, \alpha_\theta(\theta)]$ for $G \in \cF_T$ is a probability law that agrees with $\mu_P$ on $\cO$, and the revision vanishes exactly when $\alpha_T(\theta) = \alpha_\theta(\theta)$ almost surely for every $\theta$.
\item[(iii)] The clock alignment is $\E[\log(\Delta \Clk_\tau / \alpha_0(\tau))] = \KL(R\,\|\,\lambda)$ for the measure $\lambda := M \alpha_0 \ind\{\Delta \Clk > 0\} \cdot \PP$, of mass $|\lambda| = \sum_\theta \alpha_0(\theta)\, \E[M_\theta \ind\{\Delta \Clk_\theta > 0\}] \le 1$, and the alignment vanishes exactly when $\Delta \Clk_\tau = \alpha_0(\tau)$ almost surely.
\end{enumerate}
\end{proposition}

In the two-look report $\mu_{\mathrm{rev}}$ gives the report at look $1$ probability $\tfrac14$ on each path, since at look $1$ nothing tells a win from a loss, while under $\mu_P$ only the losing path has a report at look $1$.
The debt floor $-\log\E[\Clk_T]$, where $\E[\Clk_T]=\E[1/M_\tau]$ by Lemma~\ref{lem:zeros}, is positive exactly when the factor can reach zero before the clock reaches one.
By~\cite[Theorem~3.9]{choulli2017noarbitrage}, that happens exactly when some martingale stopped at~$\tau$ admits an arbitrage in the filtration enlarged to make~$\tau$ a stopping time.
The ledger is the chain rule of relative entropy at the time.
On the full product $\sigma$-field the measure $\alpha_0 \cdot \PP$ extends to the product law $\PP \otimes \alpha_0$.
The relative entropy of $\mu_P$ against this law is $I(\tau;\cF_T)$ (Theorem~\ref{thm:recouple}), and splitting that divergence along $\cO$ gives
\begin{equation}
\label{eq:chain}
  I(\tau;\cF_T) \;=\; \KL(R\,\|\,\alpha_0 \cdot \PP) \;+\; \KL(\mu_P\,\|\,\mu_{\mathrm{rev}}),
  \qquad
  \KL(R\,\|\,\alpha_0 \cdot \PP) \;=\; \E[\log M_\tau] + \E\!\left[\log \frac{\Delta \Clk_\tau}{\alpha_0(\tau)}\right]
\end{equation}
The first term is the information about the time available when it arrives, the second the information supplied by the path only afterwards.
The entropy of a thin random time, used in~\cite[equation~(1.1)]{aksamit2026entropy} to measure the information of a progressive enlargement, is $-\E[\log\alpha_\tau(\tau)]$ for an integer-valued time, the entropy of the law of the time less that first term.

The anticipation index sets a floor under the post-time revision.
Where the index is not one, the probabilities of a report stated along the way do not add up to one, and the path after the time has to correct them.

\begin{corollary}[A floor on the post-time revision]
\label{cor:revision-bridge}
Let $\tau \le T$ be a random time on a finite path space.
Then the path marginal of $\mu_{\mathrm{rev}}$ has density $\Aix$ against $\PP$ on $\cF_T$, and
\[
  \E\!\left[\log \frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}\right] \;\ge\; -\E[\log \Aix] \;\ge\; 0
\]
with equality in the second inequality if and only if $\Aix = 1$ almost surely.
\end{corollary}

The floor is the relative entropy from $\PP$ to the path marginal of $\mu_{\mathrm{rev}}$; by Theorem~\ref{thm:pseudo-char} it vanishes exactly on the pseudo-stopping times, so off that class, part of the information arrives only after the time.

A time independent of $\cF_T$ has every term zero, a stopping time has all its information in the alignment, and a pseudo-stopping time has zero debt while all its information can lie in the revision, undetected by any martingale bet cashed at the time.
The debt never exceeds the mutual information.

\subsection{The distance to the nearest pseudo-stopping time}

The anticipation distance measures how far a report is from a time that keeps Doob's theorem in the mean, when the law of the path is left alone and only the assignment of times to paths may change.

A \emph{recoupling} keeps the path law $\PP$ on $\cF_T$ and changes how a time is assigned to each path.
For $\tau\le T$ it is a law $\mu_Q:=\PP\otimes\kappa$ on $\Omega\times\{1,\dots,T\}$, for a transition kernel $\kappa$ from $(\Omega,\cF_T)$ to $\{1,\dots,T\}$, with field $\alpha^Q_t(\theta):=\E[\kappa(\theta)\mid\cF_t]$.
The model is $\mu_P=\PP\otimes\alpha_T(\cdot)$.
The \emph{independent recoupling} $\mu_{Q^*}:=\PP\otimes\alpha_0(\cdot)$ has $\KL(\mu_P\,\|\,\mu_{Q^*})=I(\tau;\cF_T)$ (Theorem~\ref{thm:recouple}).
Under $\mu_Q$ the map $(\omega,\theta)\mapsto\theta$ is a random time for the path filtration, with anticipation index $\Aix^Q:=\sum_{t\le T}\alpha^Q_t(t)$.
The recoupling is \emph{pseudo-stopping} if that time is, which by Theorem~\ref{thm:pseudo-char} holds exactly when $\Aix^Q=1$ almost surely, and exactly when $\mu_Q(\tau\ge t\mid\cF_t)=\mu_Q(\tau\ge t\mid\cF_{t-1})$ for every $t$.
With $\cPS$ the set of pseudo-stopping recouplings, the \emph{anticipation distance} is
\begin{equation}
\label{eq:distance}
  \mathcal{D}(\tau) \;:=\; \min_{Q \in \cPS}\; \KL(\mu_P \,\|\, \mu_Q)
\end{equation}
For $\tau\le T$ on a finite path space, $\mathcal{D}(\tau)$ sits in the four-rung ladder of Theorem~\ref{thm:ladder}.
The divergence $\KL(\mu_P\,\|\,\mu_Q)$ is at least the debt for every pseudo-stopping recoupling $Q$. The debt plus revision is the minimum divergence over the \emph{randomized stopping} recouplings $\cS$, those whose kernel $\kappa(\theta)$ is $\cF_\theta$-measurable for every $\theta$, the laws of randomized stopping times.

The \emph{argmax time} of three fair signs, the last $t\in\{1,2,3\}$ with $X_t=\max_{1\le s\le3}X_s$ for $X_t=\xi_1+\cdots+\xi_t$, separates the four rungs (Figure~\ref{fig:ledger}, Appendix~\ref{sec:worked}): debt $0.389$, distance $\log 2$, debt plus revision $0.909$, and a mutual information higher by the alignment, $0.131$.
The density of $\mu_P$ against a minimizer in~\eqref{eq:distance} is the num\'eraire e-value of~\cite{larsson2025numeraire} for the polytope null $\cPS$, a nonnegative statistic with mean at most one under every $Q\in\cPS$, growth-rate optimal in the sense of safe testing~\cite{heide2024safe} (Corollary~\ref{cor:grow}).

Appendix~\ref{sec:horizons} computes the ledger terms exactly for the argmax time across horizons, and the distance by a convex program.
Section~\ref{sec:reporting-rules} computes both for five reporting rules.

The clock recoupling $Q^{\Clk}\in\cS$ uses $\kappa^{\Clk}(\theta):=\Delta \Clk_\theta$ for $\theta<T$ and $\kappa^{\Clk}(T):=1-\Clk_{T-1}$.
Since a recoupling keeps the path law, an $\cF$-martingale under $\PP$ is one under $\mu_Q$, and by Proposition~\ref{prop:index}(ii) the index $\Aix^Q$ of the recoupling satisfies
\begin{equation}
\label{eq:recoupling-index}
  \E_{\mu_Q}[N_\tau] \;=\; \E[N_T\, \Aix^Q]
\end{equation}
for every nonnegative or bounded $\cF$-martingale $(N_t)_{t \le T}$ under $\PP$.

The theorem puts the debt lowest, then the distance, then the debt plus the revision, which is the divergence from the nearest randomized stopping time, and the mutual information highest.

\begin{theorem}[Four-rung ladder]
\label{thm:ladder}
Let $\tau \le T$ be a random time on a finite path space.
\begin{enumerate}
\item[(i)] The class $\cPS$ is a nonempty compact convex polytope, the class $\cS$ contains the independent recoupling, $\cS \subseteq \cPS$, and the minimum in \eqref{eq:distance} is attained.
\item[(ii)] For every $Q \in \cPS$ with $\mu_P \ll \mu_Q$, the measure $M_\tau \cdot \mu_Q$ with density $M_\tau$ against $\mu_Q$ is a probability law, and
\begin{equation}
\label{eq:sandwich-identity}
  \KL(\mu_P \,\|\, \mu_Q) \;=\; \E[\log M_\tau] \;+\; \KL(\mu_P \,\|\, M_\tau \cdot \mu_Q)
\end{equation}
\item[(iii)] The density $E^{\Clk} := \dd\mu_P / \dd\mu_{Q^{\Clk}}$ on the support of $\mu_P$, with $E^{\Clk} := 0$ elsewhere, satisfies $\E_{\mu_Q}[E^{\Clk}] \le 1$ for every $Q \in \cS$, and
\begin{equation}
\label{eq:third-rung}
  \min_{Q \in \cS}\, \KL(\mu_P \,\|\, \mu_Q)
  \;=\; \KL(\mu_P \,\|\, \mu_{Q^{\Clk}})
  \;=\; \E[\log M_\tau] \;+\; \E\!\left[\log \frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}\right]
\end{equation}
\item[(iv)] Consequently
\begin{equation}
\label{eq:ladder}
  \E[\log M_\tau] \;\le\; \mathcal{D}(\tau) \;\le\; \E[\log M_\tau] + \E\!\left[\log \frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}\right] \;\le\; I(\tau; \cF_T)
\end{equation}
The first inequality is an equality if and only if $M \equiv 1$, in which case both of its sides vanish.
The last is an equality if and only if the clock alignment $\E[\log(\Delta \Clk_\tau/\alpha_0(\tau))]$ vanishes, that is, if and only if $\Delta \Clk_\tau = \alpha_0(\tau)$ almost surely.
\end{enumerate}
\end{theorem}

The first inequality follows from~\eqref{eq:sandwich-identity}, since by~\eqref{eq:recoupling-index} the factor sampled at the time integrates to one under every pseudo-stopping recoupling.
Equality there needs $M_\tau\cdot\mu_Q=\mu_P$, which makes the reciprocal tilt $\mu_P/M_\tau$, of mass $\E[1/M_\tau]=\E[\Clk_T]$ (Lemma~\ref{lem:zeros}), the natural candidate.
A tilt of mass one still moves the path marginal off $\PP$ when $M\not\equiv1$, since otherwise the tilt, whose index is $\Clk_T=1$, would lie in $\cPS$ and attain the debt, which part~(iv) allows only at $M\equiv1$.
The logarithm of the density $E^{\Clk}=M_\tau\,\alpha_T(\tau)/\alpha_\tau(\tau)$ splits the third rung into the debt and the revision.
The last rung, the divergence to the independent recoupling (Theorem~\ref{thm:recouple}), exceeds the third by the alignment.
The middle inequality is an equality in the two-look report, where the upper three rungs all equal $\log 2$: at horizon two every pseudo-stopping recoupling is a randomized stopping one.
It is strict at the argmax time of three fair signs.

For $Q\in\cS$ with kernel $\kappa$,
\[
  \KL(\mu_P\,\|\,\mu_Q)\;=\;\KL(R\,\|\,\kappa\cdot\PP)\;+\;\E\!\left[\log\frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}\right]
\]
so part~(iii) also reads $\min_{Q\in\cS}\KL(R\,\|\,\kappa\cdot\PP)=\E[\log M_\tau]$: the time's own clock, with its slack placed at $T$, is a reverse information projection of $R$ onto the clock measures of $\cS$.
Through the strong duality of~\cite[Theorem~3.6]{larsson2025numeraire}, this minimum is the dual of the maximum in Corollary~\ref{cor:numeraire}.

\subsection{Four classes of bets}

A bettor who may place more kinds of bets gains at least as much from a report as one with fewer kinds.
The best bet against every pseudo-stopping time at once comes first.

\begin{corollary}[Growth-optimal detection of anticipation]
\label{cor:grow}
Let $\tau \le T$ be a random time on a finite path space.
Let $Q^\circ$ attain \eqref{eq:distance} and set $E^\circ := \dd\mu_P / \dd\mu_{Q^\circ}$ on the support of $\mu_P$, $E^\circ := 0$ elsewhere.
Then $\E_{\mu_Q}[E^\circ] \le 1$ for every $Q \in \cPS$, with equality at $Q^\circ$, and $\E_{\mu_P}[\log E^\circ] = \mathcal{D}(\tau)$.
\end{corollary}

The four rungs are the best growth rates of nested classes of bets, listed from the smallest class to the largest.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=0.2em]
\item The values $N_\tau$ of the martingale bets.
For a nonnegative $\cF$-martingale normalized to $N_0 = 1$, the identity \eqref{eq:recoupling-index} with $\Aix^Q = 1$ gives $\E_{\mu_Q}[N_\tau] = 1$ at every $Q \in \cPS$, so these values form a subclass of the e-values in~(2).
Their best growth is the debt by Corollary~\ref{cor:numeraire}.
\item The e-values $E$ for $\cPS$.
Their best growth is the distance, since $\E_{\mu_P}[\log E] - \mathcal{D}(\tau) = \E_{\mu_P}[\log(E/E^\circ)] \le \log \E_{\mu_P}[E/E^\circ] \le \log \E_{\mu_{Q^\circ}}[E] \le 0$, by Jensen's inequality, the density form of $E^\circ$ and the e-value property of $E$.
This is the duality of~\cite[Theorem~1]{heide2024safe} and~\cite[Theorem~3.6]{larsson2025numeraire} on the polytope.
\item The e-values for $\cS$, a larger class since $\cS \subseteq \cPS$.
Their best growth is the debt plus the post-time revision.
The same chain, with $E^{\Clk}$ and $Q^{\Clk}$ in place of $E^\circ$ and $Q^\circ$, bounds that growth, which $E^{\Clk}$ attains by Theorem~\ref{thm:ladder}(iii).
\item The e-values for the independent recoupling alone, the largest class since the independent recoupling lies in $\cS$.
Their best growth is that of the likelihood ratio, $I(\tau;\cF_T)$.
\end{enumerate}
By Proposition~\ref{prop:directed-split}(ii) the growth in~(3) is the directed information from the delayed indicator process $(\ind\{\tau<t\})_{t\le T}$ to the path, the second sum in~\eqref{eq:directed}.
It is therefore the gain in optimal growth given by the delayed indicator process, as causal side information, revealed one step at a time, to a gambler who bets on each step of the path as on a horse race, spreading the stake over its possible outcomes~\cite{permuter2011interpretations}.

\subsection{Recoupling to independence}\label{sec:recouple}\label{app:b-recouple}

An independent draw from the law of the time removes every term of the ledger.
The divergence of the report from this draw is the whole mutual information.

Recouplings $\mu_Q$, their fields $\alpha^Q$, the model $\mu_P$, the independent recoupling $\mu_{Q^*}$ and the index $\Aix^Q$ are as above; the field $\alpha^Q$ defines $M^Q$ as in~\eqref{eq:coords}.

\begin{theorem}[Recoupling to independence]
\label{thm:recouple}
Let $\tau \le T$ be a random time.
\begin{enumerate}
\item[(i)] Under the independent recoupling the field is frozen, $\alpha^{Q^*}_t(\theta) = \alpha_0(\theta)$ for every $t$ and $\theta$; consequently $M^{Q^*} \equiv 1$ and every term in \eqref{eq:ledger} vanishes.
Moreover $\mu_P \ll \mu_{Q^*}$ always, and
\[
  \KL(\mu_P \,\|\, \mu_{Q^*}) \;=\; I(\tau; \cF_T)
\]
\item[(ii)] The reverse domination $\mu_{Q^*} \ll \mu_P$ holds if and only if $\alpha_T(\theta) > 0$ almost surely for every $\theta$ with $\alpha_0(\theta) > 0$.
In that case $Z := \alpha_0(\tau)/\alpha_T(\tau)$ satisfies $\E[Z] = 1$, the measure $Z \cdot \PP$ agrees with $\PP$ on $\cF_T$, and under it the field is frozen at $\alpha_0$ for $t\le T$.
In general
\[
  \E\!\left[\frac{\alpha_0(\tau)}{\alpha_T(\tau)}\right]
  \;=\; \sum_{\theta} \alpha_0(\theta)\, \PP\big(\alpha_T(\theta) > 0\big) \;\le\; 1
\]
with equality exactly under the stated positivity.
\end{enumerate}
\end{theorem}

The positivity in~(ii) is the discrete form of Jacod's equivalence hypothesis: no path rules out a possible value of the time.
Under it $Z$ is the discrete form of the density that decouples an initial enlargement~\cite[Theorem~4.37]{aksamit2017enlargement}.

\subsection{The ledger as directed information}\label{app:b-directed}

The terms of the ledger are also flows of information between the path and the report.
The clock alignment is the flow from the path to the report.
The debt and the revision together are the flow back to the path from a report that is heard one step late.

In this subsection $\tau \le T$ and the path space is finite.
The third rung and the clock alignment are each a directed information~\cite{massey1990causality}.
Read the time through its indicator process $\chi_t := \ind\{\tau\le t\}$, and the path as the sequence of its atoms in $\cF_1,\dots,\cF_T$.
Write $\chi^t := (\chi_1,\dots,\chi_t)$ for the indicator history, with $\chi^0$ constant.
The indicator process delayed by one step is $\chi^-_t := \ind\{\tau < t\}$, whose history up to $t$ is $\chi^{t-1}$ preceded by the constant $\chi^-_1 = 0$.
The directed information from the path to the indicator process and the directed information from the delayed indicator process to the path are the sums of conditional mutual informations under $\PP$
\begin{equation}
\label{eq:directed}
  I(\cF \to \chi) \;:=\; \sum_{t \le T} I(\cF_t;\, \chi_t \mid \chi^{t-1}),
  \qquad
  I(\chi^- \to \cF) \;:=\; \sum_{t \le T} I(\chi^{t-1};\, \cF_t \mid \cF_{t-1})
\end{equation}
The law of the indicator process causally conditioned on the path~\cite{kramer1998directed} is the product over $t \le T$ of the conditional laws of $\chi_t$ given $\chi^{t-1}$ and $\cF_t$.
Given $\chi^{t-1} = 0$, that is on $\{\tau \ge t\}$, the conditional probability of $\{\chi_t = 1\}$ is the hazard $H_t = \alpha_t(t)/\widetilde S_t$, fixed only on $\{\widetilde S_t > 0\}$.
A version of that law supported on the possible values of $\chi$, the nondecreasing sequences in $\{0,1\}^T$ that end at $1$, is a kernel $\kappa^\beta$ from $(\Omega, \cF_T)$ to $\{1,\dots,T\}$,
\[
  \kappa^\beta(\theta) \;:=\; \beta_\theta \prod_{s < \theta} (1 - \beta_s) \quad (\theta < T),
  \qquad
  \kappa^\beta(T) \;:=\; \prod_{s < T} (1 - \beta_s)
\]
where each $\beta_t$ is $\cF_t$-measurable with values in $[0,1]$ and equals $H_t$ on $\{\widetilde S_t > 0\}$.
The version $\beta = H$ is fixed by the convention $0/0 := 0$ of the hazard.
Since $1 - \Clk_t = \prod_{s \le t}(1 - H_s)$ by \eqref{eq:coords}, that version is $\kappa^H = \kappa^{\Clk}$, so the clock recoupling draws the time from the law of the indicator process causally conditioned on the path.

\begin{proposition}[Directed-information split]
\label{prop:directed-split}
Let $\tau \le T$ be a random time on a finite path space.
\begin{enumerate}
\item[(i)] $I(\cF \to \chi) = \E[\log(\Delta \Clk_\tau / \alpha_0(\tau))]$.
\item[(ii)] For every $t \le T$,
\[
  I(\chi^{t-1};\, \cF_t \mid \cF_{t-1})
  \;=\; \E\!\left[\ind\{\tau \ge t\} \log \frac{M_t}{M_{t-1}}\right]
  \;+\; \E\!\left[\ind\{\tau < t\} \log \frac{\alpha_t(\tau)}{\alpha_{t-1}(\tau)}\right]
\]
and
\[
  I(\chi^- \to \cF)
  \;=\; \E[\log M_\tau] \;+\; \E\!\left[\log \frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}\right]
  \;=\; \min_{Q \in \cS}\, \KL(\mu_P \,\|\, \mu_Q)
\]
\item[(iii)] $I(\cF \to \chi) + I(\chi^- \to \cF) = I(\tau; \cF_T)$.
\item[(iv)] Every version $\kappa^\beta$ satisfies $\kappa^\beta(\tau) = \kappa^{\Clk}(\tau)$ almost surely.
Each $\PP \otimes \kappa^\beta$ is a member of $\cS$ and attains the minimum in \eqref{eq:third-rung}.
Every version equals $\kappa^{\Clk}$ almost surely if and only if, for every $t < T$, $M_t > 0$ almost surely on $\{\Clk_{t-1} < 1\}$.
\end{enumerate}
\end{proposition}

Since $\chi^T$ is a one-to-one function of $\tau$, part~(iii) is the conservation law of mutual and directed information~\cite{massey2005conservation} for the two processes.
The ledger~\eqref{eq:ledger} is therefore that conservation law, with the delayed directed information split into the debt and the post-time revision.
On $\{\tau \ge t\}$ the delayed indicator process reports only that the time has not come before $t$.
By Bayes' rule, that report multiplies the conditional probability of the realized step of the path at $t$, given the path up to $t-1$, by $M_t/M_{t-1}$.
On $\{\tau < t\}$ the delayed process names the time, so the multiplier becomes $\alpha_t(\tau)/\alpha_{t-1}(\tau)$.
Summed over $t$, the logarithms of the first multipliers give $\log M_\tau$ and those of the second give $\log(\alpha_T(\tau)/\alpha_\tau(\tau))$, whose means are the debt and the post-time revision.

\section{Selection biases}\label{app:b-deferred-applications}

This appendix extends Section~\ref{sec:experiments} to selections known from practice: the choice of a look, the choice of an arm, the choice of a shot and the choice of a close game.

\subsection{Reporting rules and p-hacking}\label{sec:p-hacking}

Like the stopping and oblivious rules of Section~\ref{sec:reporting-rules}, a randomized-hazard time (Appendix~\ref{sec:stopping}) has $M\equiv1$.
Rejecting when the reported wealth reaches $1/\delta$ keeps the false-positive rate at most $\delta$ under all five rules of Figure~\ref{fig:eval-rules}, by Ville's inequality (Appendix~\ref{sec:defects}), but products and averages of reported values inherit the inflation of the two argmax rules.

Analysts who watch the same e-process $E_t$ can report it differently.
\begin{itemize}[leftmargin=1.4em,itemsep=0.2em]
\item A rule declared in advance that stops once $E_t\ge20$, or at a fixed horizon, is a stopping time, so continuous monitoring is harmless: with one branch its search debt and log-factor vanish on every path (Theorem~\ref{thm:pseudo-char}).
\item Reporting instead the last time at which $E_t$ attains its maximum is clairvoyant: in continuous time, when $E$ is a continuous nonnegative martingale with $E_0=1$ and $E_t\to0$ almost surely, that time's factor is $E$ itself~\cite[Proposition~3.3]{kardaras2015stochastic} and the reported evidence has infinite mean, by its Pareto tail $1/x$ (Theorem~\ref{thm:ville-tight}).
\end{itemize}
For a general e-process the log-factor is finite but not determined by the recorded data.
Without a fixed horizon no universal finite scalar correction replaces the log-factor; over $T$ looks a uniform report kernel certifies the report at the charge $\log T$ (Section~\ref{sec:evidence}, Proposition~\ref{prop:declared-report}).

\subsection{The best of $K$ arms}\label{app:app-best-arm}

A practitioner who chooses the best of $K$ arms and reports that arm faces several separate costs.
\begin{itemize}[leftmargin=1.4em,itemsep=0.2em]
\item The arms are branches, so the pick is booked as search debt, $\log K$ under a uniform audit prior (Appendix~\ref{sec:branch-axis}).
\item The measurement, or assay, sets a rate: an assay that separates the best arm from its nearest rival by $r$ nats per sample delivers no more, so a noisier assay delivers less per sample however many samples are taken.
\item Compute sets the sample count, so $n$ samples supply $nr$ nats.
\end{itemize}
Certifying at level $\alpha$ then appears to need $n\ge(\log(1/\alpha)+\log K)/r$.
Halving the assay rate doubles the samples, adding arms raises the cost logarithmically, and dividing $\alpha$ by $10$ raises the samples by $\log 10/r$.

This sizing understates the samples needed by the procedure simulated here.
Figure~\ref{fig:best-arm-budget} measures how far above the sizing the procedure sits, in the simulation specified below.
The sizing takes the true gap between the arms as its input, but no recorded test gives that gap, so the arms are simulated.
The realized median runs $1.3$ to $3.7$ times the sizing.
The procedure's statistic compares two estimated means and gains $r/2$ nats per sample, so without noise it crosses at twice the sizing.
The shortfall grows with the arm count at every assay rate.
From $K=4$ on, the ratio's largest change across the $16$-fold range of rates is $5\%$.

The runner-up is itself the maximum of $K-1$ arms, a selection left unpriced by the $\log K$ term.
With one fixed rival in its place, the same simulated paths give a median of $1.3$ to $1.8$ times the sizing.
Selecting the runner-up therefore multiplies the samples by $1.6$ to $1.7$ at $K=4$ and by $2.1$ to $2.2$ at $K=32$.

The same threshold also fails on the time axis.
Under a null with all arms equal and a look after every sample to $n=20{,}000$, it certifies falsely at $0.187$ $[0.185,0.190]$ at $K=2$, against a nominal $0.05$, and at $0.005$ at $K=4$.
With fewer looks the rates are lower.
The simulated procedure, with its flat charge of $\log K$, is therefore miscalibrated at both arm counts, above the nominal level at $K=2$ and below it at $K=4$.

A correction that accounts for the arms still in contention is available on the effect scale~\cite{delapena2026winners}.
Before each update the expected one-step gain from choosing the leader again after the update is computable from the observed state of the arms.
Accumulated and divided by the sample size, that gain gives a predictable correction that is largest when several arms are tied and decays once a single arm separates from the field.
A flat $\log K$ has no such state dependence.
The same correction composes with a mixture boundary, so the arm term and the monitoring term appear separately in one anytime-valid rule.

The simulation behind Figure~\ref{fig:best-arm-budget} and the false-certification rates above has the following parts.
\begin{itemize}[leftmargin=1.4em,itemsep=0.2em]
\item \emph{Arms.} There are $K$ Gaussian arms of unit variance, with $K\in\{2,4,8,16,32\}$.
One arm has mean $g$ and the other $K-1$ have mean $0$, with $g\in\{0.15,0.25,0.40,0.60\}$, so the assay rate $r=g^2/2$ is $0.01125$, $0.03125$, $0.08$ or $0.18$ nats per sample.
A sample draws one observation from every arm, and a look follows every sample.
\item \emph{Procedure.} After $n$ samples, let $\hat\mu_{(1)}$ and $\hat\mu_{(2)}$ be the largest and the second-largest sample means, those of the leader and the runner-up.
The procedure certifies the leader at the first $n$ at which the generalized log-likelihood ratio on the difference of the two means, $n(\hat\mu_{(1)}-\hat\mu_{(2)})^2/4$, reaches $\log(1/\alpha)+\log K$, with $\alpha=0.05$.
\item \emph{Control.} The fixed-rival control applies the same statistic and threshold, on the same paths, to the arm of mean $g$ and one fixed arm of mean $0$; at $K=2$ it coincides with the procedure.
\item \emph{Runs.} Each of the $20$ configurations of $K$ and $g$ runs $100{,}000$ paths to a horizon of $20{,}000$ samples, and every path certifies within the horizon.
The median number of samples to certification in each configuration has the distribution-free $95\%$ interval between two order statistics.
\item \emph{Null.} The null sets every mean to $0$, so that every certification is false.
With a look after every sample it runs $100{,}000$ paths to $20{,}000$ samples at $K=2$ and at $K=4$.
With $19$ geometric looks, at $n=8$, then at $\max(n+8,\lfloor1.4n\rfloor)$ after a look at $n$, and last at $n=4{,}000$, it runs $4{,}000$ paths at each $K$, and its false-certification rates are $0.071$ $[0.064,0.080]$ at $K=2$ and $0.001$ or below for $K\ge4$.
A false-certification rate's interval is the Wilson $95\%$ score interval.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{best-arm-budget.pdf}
\caption{\textbf{The simulated procedure needs more samples than the sizing that charges $\log K$ for choosing among $K$ arms, by a factor that grows with $K$.}
Gaussian arms, $\alpha=0.05$, a look after every sample.
\textbf{Left:} measured median samples to certify (solid) against the sizing $(\log(1/\alpha)+\log K)/r$ (dashed), for four assay rates $r$, the smallest at the top and the largest at the bottom.
\textbf{Right:} the ratio (solid), which grows with the arm count at every rate, beside the same ratio with one fixed rival in place of the runner-up (dotted).
On the right, the dashed lines mark the sizing and twice the sizing, where the procedure's statistic, a generalized log-likelihood ratio on the difference of two estimated means that gains $r/2$ nats per sample, crosses without noise.
Error bars, shorter than a marker, are $95\%$ order-statistic intervals.}
\label{fig:best-arm-budget}
\end{figure}

\subsection{The hot hand}\label{app:hot-hand}

Conditioning on a streak of $k$ consecutive hits selects a location using the surrounding sequence, so the location need not be a stopping time.
The expected post-streak rate is the hit probability at a trial drawn uniformly from those immediately following a streak~\cite[Appendix~A.1]{miller2018econometricab}; its bias is negative at every horizon $n\ge k+2$ and vanishes as $n$ grows~\cite[Theorem~1 and Appendix~A.2]{miller2018econometricab}.

Proposition~\ref{prop:report-covariance} splits this bias over the flips.
Every term has the same sign.
A hit at a streak position before the last flip makes the next flip a streak position as well, so the reported position is drawn from more candidates and the position of that hit is drawn less often.
The sign of the bias is proved by the same comparison in~\cite[Appendix~A.1]{miller2018econometricab}.

For example, take three fair flips and streaks of one hit.
Only flip $2$ contributes.
It is reported with probability $\tfrac12$ when the first two flips are hits, but with probability one when a hit is followed by a miss.
Its covariance with this probability is $-\tfrac1{16}$.
Division of this covariance by the probability $\tfrac34$ of a report gives the bias $-\tfrac1{12}$, so the post-streak rate falls from $\tfrac12$ to $\tfrac5{12}$.

\begin{corollary}[The bias after a streak, flip by flip]\label{cor:hot-hand-covariance}
Let $k\ge1$ and $n\ge k+1$ be integers, let $X_1,\dots,X_n$ be independent flips in $\{0,1\}$ with $P(X_t=1)=p\in(0,1)$, and let $\cF_t=\sigma(X_1,\dots,X_{t\wedge n})$.
Call $t\in\{k+1,\dots,n\}$ a streak position when $X_{t-k}=\cdots=X_{t-1}=1$, and let $J$ count the streak positions.
On $\{J\ge1\}$ let $\tau$ be drawn uniformly from the streak positions by a selector independent of the flips, and let $\tau=\infty$ on $\{J=0\}$.
Then
\[
  \E[X_\tau\mid J\ge1]=p+\frac{1}{P(J\ge1)}\sum_{t=k+1}^{n-1}\Cov\big(X_t,\alpha_t(t)\big)
\]
and every term of the sum is negative.
The bias is zero at $n=k+1$, it is $-\frac{p(1-p)}{2(2-p)}$ at $n=k+2$ for every $k$, and it is negative for every $n\ge k+2$.
\end{corollary}

At $n=k+2$ the sum has one term, at flip $k+1$, which is reported with probability $\tfrac12$ after $k$ hits and one more hit, and with probability one after $k$ hits and a miss.
The term is $-\tfrac12p^{k+1}(1-p)$ and a report has the probability $p^k(2-p)$, so $p^k$ cancels and the bias does not depend on the streak length.
The probabilities in the corollary are those of all sequences, with no report where there is no streak position.

Given a streak position, the flips are no longer independent fair flips.
Under this conditional law the time of the selected flip is a pseudo-stopping time when at most two flips lie beyond the streak length.
With three or more, the choice of the flip depends on later flips, and the time is not a pseudo-stopping time.

\begin{proposition}[Factor and boundary of the hot-hand selection]\label{prop:hot-hand-boundary}
Let $k\ge 1$ and $n\ge k+1$ be integers, let $X_1,\dots,X_n$ be i.i.d.\ fair-coin flips in $\{0,1\}$, and let $\cF_t=\sigma(X_1,\dots,X_{t\wedge n})$.
Call $t\in\{k+1,\dots,n\}$ a streak position when $X_{t-k}=\cdots=X_{t-1}=1$, and let $J$ and $J_{<t}$ count the streak positions and those before $t$.
Under the conditional law $P$ given $\{J\ge 1\}$, let $\tau$ be drawn uniformly from the streak positions by a selector independent of $\cF_n$ that does not enter the filtration, and let $M$ be its martingale factor~\eqref{eq:coords}.
\begin{enumerate}[label=(\roman*)]
\item For every $t\ge 1$, $P(\tau\ge t\mid\cF_t)=1-J_{<t}\,\E[J^{-1}\mid\cF_t]$ and $P(\tau\ge t\mid\cF_{t-1})=1-J_{<t}\,\E[J^{-1}\mid\cF_{t-1}]$, so that
\[
  M_t=\prod_{s\le t}\frac{1-J_{<s}\,\E[J^{-1}\mid\cF_s]}{1-J_{<s}\,\E[J^{-1}\mid\cF_{s-1}]}
\]
\item If $n\le k+2$, then $M\equiv 1$ and $\tau$ is a randomized stopping time.
\item If $n\ge k+3$, then on the event $\mathcal{H}=\{X_1=\cdots=X_{k+1}=1\}$
\[
  M_{k+2}=\frac{2\,v_{X_{k+2}}}{v_0+v_1},
  \qquad
  v_x:=1-\E\bigl[J^{-1}\bigm| \mathcal{H}\cap\{X_{k+2}=x\}\bigr]
\]
with $v_0<v_1$, so $M\not\equiv 1$.
At $n=k+3$, $v_1=2/3$ and $v_0=1/2$, so $M_{k+2}\in\{8/7,6/7\}$ on $\mathcal{H}$.
\item If $k\ge 2$ and $n=k+3$, then $M_t=1$ for every $t$ off $\mathcal{H}$, and $\max_t|M_t-1|=1/7$ on $\mathcal{H}$.
\end{enumerate}
\end{proposition}

By part~(ii), $\tau$ keeps both forms of Doob's theorem for the martingales of $P$ when $n\le k+2$.
The wealth of a bet at even odds on the first flip is not one of them, since under $P$ that flip is more often a hit than a miss.
At $n=k+2$, after $k$ opening hits, the clock's increment at $k+1$ is $1$ when flip $k+1$ is a miss and $\tfrac12$ when it is a hit.

Part~(i) computes the debt reported in Section~\ref{sec:hot-hand}; part~(iv) needs $k\ge2$, since at $(k,n)=(1,4)$ the factor $M_3$ is $0$ or $2$ on $\{X_1=1,\,X_2=0\}$, off $\mathcal{H}$.

The magnitude of the bias is computed exactly in~\cite[Supplemental Material, Appendix~E.1]{miller2018econometricab}, by a recursion over the trials that builds the joint law of the hits and the misses at the streak positions, and in closed form at $k=1$ in~\cite[Theorem~2]{miller2018econometricab}.
Proposition~\ref{prop:hot-hand-rate} states such a recursion and the closed form for a fair coin, with the value at $n=k+2$ for every $k$.

\begin{proposition}[Exact value of the hot-hand rate]\label{prop:hot-hand-rate}
Let $k\ge 1$ and $n\ge k+1$ be integers, let $X_1,\dots,X_n$ be i.i.d.\ fair-coin flips in $\{0,1\}$, call $t\in\{k+1,\dots,n\}$ a streak position when $X_{t-k}=\cdots=X_{t-1}=1$, and let $J$ count the streak positions.
On $\{J\ge 1\}$ let $\hat p_k$ be the share of the streak positions $t$ with $X_t=1$.
Write $\E[\hat p_k]:=\E[\hat p_k\mid J\ge 1]$.
\begin{enumerate}[label=(\roman*)]
\item If $\tau$ is drawn uniformly from the streak positions on $\{J\ge 1\}$ by a selector independent of $X_1,\dots,X_n$, then $\E[X_\tau\mid J\ge 1]=\E[\hat p_k]$.
\item Let $\nu_0$ be the unit mass at $(0,0,0)$, and for $1\le t\le n$ obtain $\nu_t$ from $\nu_{t-1}$ by sending half of the mass at each state $(r,m,h)$ to each of the two states
\[
  \bigl(0,\;m+\ind\{r=k\},\;h\bigr)
  \qquad\text{and}\qquad
  \bigl(\min(r+1,k),\;m+\ind\{r=k\},\;h+\ind\{r=k\}\bigr)
\]
Then $\nu_t(r,m,h)$ is the probability that the number of consecutive hits ending at flip $t$, capped at $k$, equals $r$ and that $m$ of the positions $1,\dots,t$ are streak positions, $h$ of them with a hit, and
\[
  \E[\hat p_k]=\frac{\sum_{r,h}\sum_{m\ge 1}(h/m)\,\nu_n(r,m,h)}{\sum_{r,h}\sum_{m\ge 1}\nu_n(r,m,h)}
\]
\item If $k=1$, then $\E[\hat p_1]=\dfrac{2^{n-1}(n-2)+1}{(n-1)(2^n-2)}$.
\item If $n=k+2$, then $\E[\hat p_k]=\tfrac{5}{12}$.
\end{enumerate}
\end{proposition}

For $k=1$ and $n=3$ part~(iii) gives $(4\cdot1+1)/(2\cdot6)=\tfrac5{12}$, the mean over the six sequences listed in Section~\ref{sec:hot-hand}.
Table~\ref{tab:three-flips} shows where the bias comes from.
Eight flips in it follow a hit, and four of the eight are hits, as expected of a fair coin.
The mean of the rates weighs the sequences equally, so a flip counts for half in HHH and in HHM, where two flips follow a hit, and in full elsewhere.
These two sequences hold three of the four hits and one of the four misses, which brings the mean down to $\tfrac16\bigl(1+\tfrac12+0+0+1+0\bigr)=\tfrac5{12}$.

\begin{table}[b]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{Three fair flips and the flips that follow a hit.}
H is a hit and M a miss.
The rate is the share of hits among the flips that follow a hit.}
\label{tab:three-flips}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Sequence & Positions after a hit & Flips there & Rate \\
\midrule
HHH & $2$, $3$ & H, H & $1$ \\
HHM & $2$, $3$ & H, M & $\tfrac{1}{2}$ \\
HMH & $2$ & M & $0$ \\
HMM & $2$ & M & $0$ \\
MHH & $3$ & H & $1$ \\
MHM & $3$ & M & $0$ \\
MMH, MMM & none & none & none \\
\bottomrule
\end{tabular}

\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=0.8\textwidth]{hot_hand_exact.pdf}
\caption{\textbf{The exact post-streak hit rate of a fair coin dips below $1/2$ at every streak length and returns toward $1/2$ as the sequence lengthens.}
Expected post-streak hit rate $\E[\hat p_k]$, the share of hits among the positions that follow a streak of $k$ hits, given at least one such position, against the sequence length $n$ for streak lengths $k=1,\dots,5$; the dotted line is the no-bias value $1/2$.
Up to $n=100$ the curves are those of~\cite[Figure~1]{miller2018econometricab} at hit probability $1/2$.
Open circles mark $n=k+1$, where the rate is exactly $1/2$.
Diamonds mark $n=k+2$, the last length at which a uniformly drawn post-streak position is a pseudo-stopping time; the rate there is $5/12$ for every $k$.}
\label{fig:hot-hand-bias}
\end{figure}

Since $2^t\nu_t$ counts sequences, the recursion of part~(ii) gives the curves of Figure~\ref{fig:hot-hand-bias} in exact integer arithmetic.
The exact rate is $1/2$ at $n=k+1$, where only the last shot can follow a streak of $k$ hits, and $5/12$ at $n=k+2$ for every $k$.
These are the two lengths at which the selection is a pseudo-stopping time (Proposition~\ref{prop:hot-hand-boundary}(ii)).
The rate then dips to a minimum at moderate $n$ and returns toward $1/2$.
The minimum deepens and moves later as the streak lengthens, from $0.405$ at $n=4$ for $k=1$ to $0.330$ at $n=26$ for $k=5$.

\FloatBarrier
\subsection{Close games}\label{app:close-games}

Statistics on play under pressure read the last points of games that stay close.
Those points affect whether a game stays close, so choosing them uses their outcomes.

For example, two equal sides have two points left to play, and a game counts as close while the lead is at most two.
The home side leads by one.
If it takes both points, the lead grows to three and the game is dropped.
The three other continuations keep the game close until the end.
Only one of them begins with a point for the home side.
Among the games that stay close, a side that leads by one therefore takes the next point at the rate $\tfrac13$, and a side that trails by one at the rate $\tfrac23$, although every point is a fair flip.

\begin{corollary}[The next point of a game that stays close]\label{cor:close-games}
Let a lead $D_s$ move at each step by $+1$ with probability $p\in(0,1)$ and by $-1$ otherwise, independently of the past, and let $X_t=\ind\{D_t-D_{t-1}=1\}$.
Let $\delta\ge1$ and $1\le t\le n$ be integers, let $A=\{|D_s|\le\delta\text{ for every }s\in\{t,\dots,n\}\}$ and $j=n-t$, and let $q_j(d)$ be the probability that a lead that starts at $d$ stays within $[-\delta,\delta]$ at the start and over the next $j$ steps.
For every $d$ with $P(A\mid D_{t-1}=d)>0$,
\begin{equation}\label{eq:close-games}
  P(X_t=1\mid A,\,D_{t-1}=d)-p=p(1-p)\,\frac{q_j(d+1)-q_j(d-1)}{p\,q_j(d+1)+(1-p)\,q_j(d-1)}
\end{equation}
If $p=\tfrac12$, the difference is an odd function of $d$, and for $1\le d\le\delta$ it is negative when $d+1+j>\delta$ and zero otherwise.
For every $p$ and every $d$ with $|d|\le\delta$, as $j\to\infty$,
\begin{equation}\label{eq:close-games-limit}
  P(X_t=1\mid A,\,D_{t-1}=d)\;\longrightarrow\;\frac12\Big(1-\tan\frac{\pi d}{2\delta+2}\,\tan\frac{\pi}{2\delta+2}\Big)
\end{equation}
\end{corollary}

Given that a game stays close, its lead follows a Doob transform of the walk~\cite[Section~17.6.1]{levin2017}, in which the probability of a step is weighted by that of staying close after the step.
The numerator of~\eqref{eq:close-games} is the covariance of Proposition~\ref{prop:report-covariance}(iii), where the report is made at step $t$ when the game stays close, and the denominator is the probability of a report.
In the example $q_1(2)=\tfrac12$ and $q_1(0)=1$, so the difference is $\tfrac14\cdot(-\tfrac12)\big/\tfrac34=-\tfrac16$.
Between equal sides that start level, the differences at $d$ and at $-d$ cancel, so the rate over all close games is $\tfrac12$ and hides them both.

The limit does not contain $p$.
The longer a game has to stay close, the less its next point says about the sides.
In a band of two, a side that leads by one takes the next point at a rate near $\tfrac13$ in all games that stay close for long, whether it is the stronger side or the weaker one.

\section{Experiment details}\label{app:b-experiments}

This appendix extends Section~\ref{sec:experiments}.
It develops the estimator of the factor and gives the data, the constructions and the readings behind the figures.

The anticipation debt is read by the timing panel of Appendix~\ref{sec:timing-panel} on semi-synthetic click streams built on the Upworthy archive (Appendix~\ref{app:b-exp-upworthy}).
The search debt is read on real data, on two clinical-trial corpora (Appendices~\ref{app:b-exp-registry} and~\ref{app:b-exp-compare}) and across machine-learning leaderboards (Appendix~\ref{app:b-exp-leaderboards}).
Appendix~\ref{sec:exp-registries} summarizes the registry and leaderboard readings.
Appendix~\ref{app:b-exp-returns} describes the stock returns on which Appendix~\ref{sec:peeking} counts false alarms under repeated looks.
A last section computes the exact anticipation debt of best-of-$K$ model search on five tasks (Appendix~\ref{app:b-exp-model-search}).

\subsection{Estimating the factor from trajectories}\label{sec:estimator}

The factor is read off independent trajectories, the records of Section~\ref{sec:estimating}, and their reported times $\hat\tau^{(i)}$.
The reading has to condition on the history: with the counts $n_t=\#\{i:\hat\tau^{(i)}\ge t\}$ and $d_t=\#\{i:\hat\tau^{(i)}=t\}$, the empirical hazard $\hat H_t=d_t/n_t$ has $n_t-d_t=n_{t+1}$ identically, so the product limit telescopes,
\begin{equation}\label{eq:km-degenerate}
  1-\hat \Clk_t=\prod_{s\le t}\frac{n_s-d_s}{n_s}=\frac{n_{t+1}}{n_1}=\hat S_t
\end{equation}
and the unconditional Kaplan--Meier clock~\cite{kaplan1958nonparametric} reproduces the empirical survival, so $\hat S_t/(1-\hat \Clk_t)=1$ at every $t$ before the largest report.
Both terms are read off the marginal law of $\hat\tau$, while the factor depends on the conditioning on $\cF_t$.
The estimator therefore reads the two conditional survivals of~\eqref{eq:coords} within groups sharing a state statistic $\gamma_t$ of the history.

With $\gamma^{(i)}_t$ the value of the statistic on trajectory $i$, the shares of~\eqref{eq:shares} are the empirical forms of $P(\tau\ge s\mid\cF_s)$ and $P(\tau\ge s\mid\cF_{s-1})$, and $\hat M^{(i)}_t=\prod_{s\le t}\hat S^{+,(i)}_s/\hat S^{-,(i)}_s$.
Let $\hat H^{(i)}_s$ be the share reporting at~$s$ among the members of trajectory~$i$'s group at~$s$ with $\hat\tau\ge s$, and let $1-\hat \Clk^{(i)}_t=\prod_{s\le t}(1-\hat H^{(i)}_s)$.
Up to the report, $(1-\hat \Clk^{(i)}_t)\,\hat M^{(i)}_t$ is the share of trajectory~$i$'s group at step~$t$ that reports after~$t$.
The debt estimate is the average of $\log\hat M^{(i)}_{\hat\tau^{(i)}}$.

The estimated factor converges to the factor when $\gamma_t$ takes finitely many values and is sufficient for the time at the survival level, in the sense of Section~\ref{sec:estimating}.
On a finite path space the whole history suffices, but its groups fill slowly.
The current value suffices for the last visit of a Markov process to a set but not for a first passage, whose survival depends on the running maximum.
Under an insufficient grouping the limit, the product of the coarse survival ratios, is computable from the model and can give a stopping time nonzero debt.
The $256$ paths of the eight-round protocol of Section~\ref{sec:reporting-rules}, each taken once, show the effect of the grouping.
Grouped at round~$t$ by $E_t$ and by the largest of $E_1,\dots,E_{t-1}$, the estimator returns the exact debts, $0.703$ for the full argmax report, $0.554$ for the windowed one and $0$ for the threshold rule.
Grouped by the wealth alone it returns $0.422$, $0.269$ and $-0.252$, and with a single group it returns $0$ for all three.

\subsection{The timing panel}\label{sec:timing-panel}

The \emph{timing panel} reads each report's estimated debt by its excess over the permutation floor of Section~\ref{sec:estimating} (Table~\ref{tab:upworthy-timing} gives the estimates and the floors); the permutations keep both marginal laws, so the floor measures the estimator's finite-sample offset when the time is independent of the trajectory.
The index estimate of Section~\ref{sec:estimating} has mean one by construction.
Its spread is read against further permutations of the same kind, under which the true index is identically one.
A report at a stopping time calibrates the panel: under a sufficient grouping its estimated debt is zero, so a material departure of either sign calls for a richer grouping.
A zero excess is consistent with pseudo-stopping; stopping also needs the degenerate clock of Theorem~\ref{thm:stop-char}.

\subsection{The timing panel on semi-synthetic click streams}\label{app:b-exp-upworthy}

The timing panel of Appendix~\ref{sec:timing-panel} is read on the Upworthy Research Archive~\cite{matias2021upworthy}, whose randomized tests compare several packages as traffic arrives.
The archive's exploratory file has $22{,}666$ packages in $4{,}873$ tests.
Tests that the archive flags for a possible failure of the randomization ($1{,}050$) are dropped, as are packages with fewer than $1{,}000$ impressions, tests left with fewer than two packages ($3$) and tests whose control has no clicks ($1$).
In each test the kept package created first is taken as the control and the others as treatment arms.
That leaves $14{,}551$ treatment arms in $3{,}819$ tests over $22$ months.

Impressions, realized lifts and their order are the archive's.
Each arm's click rate is its realized lift over its own control times the median control rate of its month.
The per-look click stream is constructed from those rates, so every reading below is semi-synthetic.
An arm's impressions are split into $40$ equal looks, and its control receives the same number of impressions at each look, with clicks at the month's median control rate.
At each look the clicks are drawn under one of two \emph{unit models}, independently for each impression or without replacement from two finite pools, the arm's and its control's, each of as many impressions as the arm has.
The number of clicks in the arm's pool is its click rate times the number of impressions, while the number in the control's pool is the median control rate times the same number of impressions, each rounded.
Each arm has a two-sample mixture wealth against its control, whose value at a look we call its e-value: a treatment click multiplies the wealth by $1+\eta$ and a control click by $1-\eta$, with the wealth mixed over $\eta\sim\mathrm{Beta}(\tfrac12,\tfrac12)$ on a $64$-node quadrature.
With independent clicks the wealth is an e-process for the null that the arm's click rate is at most its control's.
Without replacement its value at each fixed look is still an e-value for that null, because drawing without replacement never raises the mean of a convex function of a count.
Eight replicate click streams per arm give, under each unit model, $116{,}408$ trajectories of the log e-value at the $40$ looks.

The discovery report is the first look at which the e-value reaches $20$, or the last look if it never does; it is a stopping time.
The last-maximum and the first-maximum report are the last and the first look at which the e-value attains its maximum over the $40$ looks.
The estimator of Appendix~\ref{sec:estimator} groups the trajectories at each look by $20$ percentile bins of the current log e-value crossed with $20$ percentile bins of its running maximum before the look.
Both sets of bins are computed at that look over all trajectories, with the discovery level $\log 20$ added as a bin edge in both.
The groups are further split by whether the current value is below, equal to or strictly above that running maximum.
The estimated debt, its permutation floor and the estimated index are those of Section~\ref{sec:estimating} and Appendix~\ref{sec:estimator}, with $200$ permutations of the reporting times for the floor of the debt and $200$ further ones for the spread of the index.
Table~\ref{tab:upworthy-timing} sets the estimates and their floors beside the exact values.

\begin{table}[t]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{The maximum reports have debts between $0.59$ and $0.73$ nats.}
The estimates from groups lie above these debts.
The debt columns give, in nats, the exact debt (the mean of $\log M_\tau$ over the trajectories) with its standard error (se), its estimate from groups, and the mean and standard deviation (sd) of this estimate over permutations of the reporting times.
The index columns give the sd of the exact anticipation index~\eqref{eq:index} and that of its estimate, with the mean of the latter over further permutations in parentheses.
The values come from $116{,}408$ semi-synthetic trajectories per unit model.
The sd of the exact index is zero exactly at pseudo-stopping times.
The discovery report is the first look at which the e-value reaches $20$, or else the last look; the maximum reports are the last and the first look at which it attains its maximum.
The unit models draw the clicks independently, or without replacement from finite pools.}
\label{tab:upworthy-timing}
\small
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
 & & \multicolumn{3}{c}{Debt} & \multicolumn{2}{c}{Index sd} \\
\cmidrule(lr){3-5}\cmidrule(l){6-7}
Report & Unit model & Exact (se) & Estimate & Permuted (sd) & Exact & Estimate (perm.) \\
\midrule
Discovery (stopping time) & independent & $0$ & $0$ & $1.37\times10^{-5}$ ($2.16\times10^{-5}$) & $0$ & $0$ ($0.024$) \\
 & without replacement & $0$ & $0$ & $5.39\times10^{-6}$ ($1.70\times10^{-5}$) & $0$ & $0$ ($0.021$) \\
Last maximum & independent & $0.725$ ($0.003$) & $0.791$ & $7.57\times10^{-4}$ ($2.29\times10^{-4}$) & $0.761$ & $0.800$ ($0.043$) \\
 & without replacement & $0.673$ ($0.003$) & $0.789$ & $7.12\times10^{-4}$ ($2.41\times10^{-4}$) & $0.713$ & $0.794$ ($0.043$) \\
First maximum & independent & $0.659$ ($0.003$) & $0.753$ & $8.68\times10^{-4}$ ($2.19\times10^{-4}$) & $0.706$ & $0.778$ ($0.041$) \\
 & without replacement & $0.595$ ($0.003$) & $0.750$ & $8.31\times10^{-4}$ ($2.53\times10^{-4}$) & $0.647$ & $0.774$ ($0.041$) \\
\bottomrule
\end{tabular}

\end{table}

The discovery report reaches the level before the last look on a minority of trajectories: $90.4\%$ of all trajectories are reported at the last look with independent clicks, and $92.3\%$ without replacement.
The level is a bin edge in both coordinates, so no group straddles the level, and whether the report falls at a look is a function of the group at that look.
The grouping is therefore sufficient for this time in the sense of Section~\ref{sec:estimating}.
Its estimated debt is exactly $0$ under both unit models, against permutation floors of $1.37\times10^{-5}$ and $5.39\times10^{-6}$ nats, and its estimated index is $1$ on every trajectory.

The last-maximum report is the most significant interim look.
Its estimated debt exceeds the permutation floor by $0.791$ nats with independent clicks and by $0.789$ without replacement.
The first-maximum report, which differs from the last-maximum report only on trajectories whose maximum is attained at more than one look, exceeds its floor by $0.752$ and $0.749$ nats.
Each estimate is more than $800$ times its permutation floor.
The estimated index of the two reports spreads across trajectories with a standard deviation between $0.774$ and $0.800$, against permutation floors between $0.041$ and $0.043$.
For the last-maximum report with independent clicks, its $5$th and $95$th percentiles are $0.30$ and $2.75$.
The index is larger on the trajectories that end with more evidence: for both reports under both unit models, its covariance with the final log e-value exceeds the mean of its permuted values by $216$ to $239$ of their standard deviations.
The grouping is not sufficient for either maximum report.

The factor is computed exactly, arm by arm.
The closed form of Proposition~\ref{prop:maxsel-debt} does not apply, since the looks of one trajectory are dependent.
Each exact debt is the mean of $\log M_\tau$ over the eight streams of every arm, so it has the standard error shown in Table~\ref{tab:upworthy-timing}.
The information at a look holds the arm, its impressions and both click rates, and the clicks of the arm and of its control up to that look.
The two cumulative counts are a Markov chain and determine the e-value.
Let $m$ be the largest e-value before look $s$.
The last maximum has not come before look $s$ exactly when some look from $s$ on reaches $m$.
So $P(\tau\ge s\mid\cF_s)$ is one when the e-value at $s$ is at least $m$ and is otherwise the probability that a later look reaches $m$, while $P(\tau\ge s\mid\cF_{s-1})$ is this probability one look earlier.
For the first maximum a look has to exceed $m$.
These probabilities solve a backward recursion over the looks on the grid of the two counts, which leaves out counts of probability below $10^{-13}$.
On streams of three looks with three impressions each, the recursion agrees with an enumeration of all click paths.

The estimates lie above the exact debts by $0.067$ and $0.117$ nats for the last maximum, and by $0.094$ and $0.155$ for the first.
The exact index has standard deviation between $0.647$ and $0.761$.
Its mean is within two standard errors of one, where each standard error is $0.002$.

The null arms show the bound~\eqref{eq:price} at work.
An arm is null when its realized click rate is at most its control's.
On the $8{,}268$ null arms with independent clicks the wealth is a nonnegative supermartingale that starts at one and does not use the report, so the bound~\eqref{eq:price} holds for this wealth too, by Theorem~\ref{thm:main}(ii) and Jensen's inequality.
The log-wealth at either maximum report averages $-0.092$, against debts of $0.696$ and $0.595$ nats.

\subsection{The stock returns with random signs}\label{app:b-exp-returns}

Appendix~\ref{sec:peeking} counts false alarms on daily stock returns whose signs are random.
The returns are computed from closing prices, adjusted for splits and dividends, that were retrieved from Yahoo Finance on 11 November 2026.
The data set holds the $503$ members of the S\&P~500 index listed in November 2026 and $41$ exchange-traded funds.
Of these, $539$ have at least $600$ closes, and they supply $4{,}612{,}327$ daily log returns.
The days of the common calendar are those on which at least $60\%$ of the series then listed report a return.
The calendar is cut into disjoint windows of $1{,}000$ days.
A block is one series over one window.
A block is kept when the series has a return on every day of the window, and when the $250$ returns before its first day have positive variance and fewer than $50$ zeros.
This leaves $3{,}646$ blocks of $524$ series in $13$ windows.

Each return of a block is centered by the mean of its series outside the block and divided by a scale computed from the earlier returns.
The square of the scale is an exponentially weighted average of past squared deviations, with weight $0.94$ on the past~\cite{longerstaey1996riskmetricstmtechnical}, or a quarter of the variance of the $250$ preceding returns when that is larger.
The deviation of a return is its distance from the mean of the $250$ preceding returns.
The standardized returns have mean square $1.17$.
Every day of a block then gets a fair sign, independent of the returns and of the other signs.
The signs of each block are drawn $100$ times.

\subsection{Registries and leaderboards}\label{sec:exp-registries}

Among $16{,}769$ ClinicalTrials.gov trials with posted results, $45.8\%$ are \emph{switched}: the posted primary outcomes differ as a set from those first registered. The others are \emph{concordant}.
The median switched trial owes $1.72$ nats more search debt than the median concordant one ($2.01$ against $0.29$; bootstrap $95\%$ interval $[1.66,1.79]$; Figure~\ref{fig:real-corpus-deployment}(a)).
Both the switch flag and the estimate $\hat K$ come from comparing the first registration with the posted outcomes.
The estimate prices in nats both dropped registered outcomes and added undeclared outcomes, primary and secondary alike (Appendix~\ref{app:b-exp-registry}).
On $64$ trials that COMPare~\cite{goldacre2019compare} audited in five journals, where its decision to require a correction letter is a human label made from the same discrepancies, median $\hat K$ is $0.98$ nats on the $55$ trials requiring a letter and $0.18$ on the other $9$ (gap $0.80$, interval $[0.29,0.99]$).

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{real-corpus-deployment.pdf}
\caption{\textbf{The same search debt measures selection in two unrelated real corpora.}
(a) Median search debt $\hat K$ on $16{,}769$ registered clinical trials with posted results, split by whether the posted primary outcomes match the originally registered ones.
Before smoothing (Appendix~\ref{app:b-exp-registry}), $\hat K$ is $-\log(1-s)$, where $s$ is the share of the registered or posted outcomes, primary and secondary, that were dropped or added.
The median switched trial owes $1.72$ nats more than the median concordant one.
The box gives the median gap, its two-sample bootstrap $95\%$ interval and the rank-biserial effect size, the probability that a switched trial's $\hat K$ exceeds a concordant one's less the probability of the reverse.
The switch flag and $\hat K$ are both read from that same registered-versus-posted comparison.
(b) Search-debt growth across $376$ machine-learning leaderboards: the histogram of the per-board slopes, with the random-effects pooled slope (thick solid line), the median board (dashed line) and zero (thin solid line).
Leaderboard debt climbs by a pooled $0.43$ nats per year.
Of the $376$ boards, $373$ have a positive slope and none a significantly negative one.
The search debt of a submission that beats $N_{\mathrm{beat}}$ strictly earlier ones is $\log(N_{\mathrm{beat}}+1)$.}
\label{fig:real-corpus-deployment}
\end{figure}

On machine-learning leaderboards, the DerSimonian--Laird random-effects pooled slope of the search debt against submission year, an average of the per-board slopes that allows for their spread, is $0.43$ nats per year (Figure~\ref{fig:real-corpus-deployment}(b), Appendix~\ref{app:b-exp-leaderboards}).
Across the $376$ leaderboards that admit a slope, the debt climbs with submission year on $373$ and falls significantly on none.
Let $N_{\mathrm{beat}}$ count the strictly earlier submissions beaten by a new one. A uniform audit prior over those submissions and the new one gives search debt $\log(N_{\mathrm{beat}}+1)$.
Growth is largely mechanical because the number of earlier submissions rises over time. Adding unreported runs to the library can increase the debt.
The trial and leaderboard libraries are fixed only after the results. These readings therefore use the branch decomposition as an audit (Theorem~\ref{thm:branch-correction}).

\subsection{The search debt on 16{,}769 registered clinical trials}\label{app:b-exp-registry}

The search debt is read on $16{,}769$ of the trials on ClinicalTrials.gov that have posted results.
We took $17{,}988$ trials with a posted primary outcome, in the order in which the registry returns trials with results, and kept those whose first registered version was retrieved and lists a primary outcome.
We read the registry's \emph{own structured record}, which already contains both halves of the comparison: the originally registered outcome library and the posted-results outcome set~\cite{clinicaltrialsgov2026}.

Sponsors align a trial's \emph{current} registered outcomes to the reported ones: on the first $1{,}000$ trials with results that the registry lists in its data of 3 December 2026, the current and the posted primaries differ on none under the matcher below.
We therefore take the outcome library at \emph{version~0} of the record's change history (first public registration, before results), recovered per trial from the registry's history-of-changes endpoint, and compare it with the posted results.
The comparison finds outcome switching, in line with the registry-based literature~\cite{ramagopalan2014prevalence}.

For each trial the search debt $K_k=\log(q_k(\hat a_k)/\pi_k(\hat a_k))$ of Theorem~\ref{thm:branch-correction} is estimated from outcome counts, in two terms.
Let $m_{\mathrm{pre}}$ be the number of originally registered outcomes, $n_{\mathrm{rep}}$ the number of them matched in the posted set, and $n_{\mathrm{und}}$ the number of posted outcomes matching \emph{no} registered outcome, all counted over the primary and the secondary outcomes.
An audit prior uniform on the registered outcomes gives the matched ones the share $n_{\mathrm{rep}}/m_{\mathrm{pre}}$, while a selection uniform over the matched ones gives them mass one, so its search debt at every matched outcome is the log-ratio of the two masses.
With the share smoothed by Jeffreys' $+\tfrac12$, which keeps the estimate finite when $n_{\mathrm{rep}}=0$, that log-ratio is the \emph{suppression debt} $\hat K_{\mathrm{supp}}=\log\!\big((m_{\mathrm{pre}}+1)/(n_{\mathrm{rep}}+\tfrac12)\big)$, the term of the search debt that grows with each dropped outcome.
Enlarging the library by the undeclared outcomes lowers the prior mass of the registered ones from one to $m_{\mathrm{pre}}/(m_{\mathrm{pre}}+n_{\mathrm{und}})$, which adds the \emph{undeclared-search debt} $\hat K_{\mathrm{add}}=\log\!\big((m_{\mathrm{pre}}+n_{\mathrm{und}})/m_{\mathrm{pre}}\big)$, and the total is $\hat K=\hat K_{\mathrm{supp}}+\hat K_{\mathrm{add}}$.
Across the corpus the mean total debt is $1.19$ nats, split $0.71$ suppression $+\,0.49$ undeclared search (each rounded separately).
The median is $0.79$ nats, the $90$th percentile $2.95$ and the maximum $5.90$.
Call a trial \emph{switched} when its posted primary outcomes differ as a set from its originally registered primaries (a dropped registered primary or an added, unregistered one).
By this flag $45.8\%$ of trials switch.
Outcomes are matched by their titles.
Each outcome title is folded to lower-case ASCII, with every character other than a letter or a digit replaced by a space.
Its tokens, less single characters and stopwords, form a set.
The stopwords are \emph{the, a, an, of, in, on, at, to, for, and, or, with, by, from, is, are, as, that, this, based, measured, assessment, assessed, using, per, over, up, was, were, number, rate, score, change, mean, total, study, patients, subjects, participants} and \emph{baseline}.
Two sets $a$ and $b$ have Dice coefficient $2|a\cap b|/(|a|+|b|)$.
A registered outcome, primary or secondary, counts toward $n_{\mathrm{rep}}$ when its best Dice coefficient against the posted outcomes reaches the threshold $0.5$.
A posted outcome counts toward $n_{\mathrm{und}}$ when its best coefficient against the registered outcomes falls below the threshold.
The switch flag compares the posted primaries with the registered primaries in the same way.
Moving the threshold over $\{0.4,0.5,0.6\}$ moves the median debt over $\{0.60,0.79,1.10\}$ and the primary-switch rate over $\{40.4\%,45.8\%,53.0\%\}$, so the matcher sets the level of both.
At every threshold more than two trials in five are switched.
The registry records and their history-of-changes versions were accessed on 11 July 2026.
A matcher-\emph{independent} check agrees: comparing only the \emph{counts} of primary outcomes, $19.5\%$ of trials post \emph{more} primary outcomes than they registered and $7.9\%$ post fewer, a mean expansion of $+0.52$ primaries per trial.

The total search debt separates the groups: median $\hat K$ is $2.01$ nats on the $7{,}676$ switched trials versus $0.29$ on the $9{,}093$ concordant ones.
The concordant median is $\log\tfrac43$, the value given by the smoothing alone to a trial with one registered outcome, reported and with none added.
The median gap of $1.72$ nats has a two-sample bootstrap $95\%$ confidence interval $[1.66,\,1.79]$ that excludes zero (permutation $p<10^{-4}$, Mann--Whitney $p<10^{-300}$, rank-biserial effect $0.75$).
$\hat K$ rank-correlates with the per-trial primary-switch severity (dropped $+$ added primaries) at Spearman $\rho=0.67$ ($p<10^{-300}$).
The flag and $\hat K$ are both read from the registered-versus-posted comparison, so $\hat K$ is not an independent classifier.
The flag reads the primary outcomes only, and $\hat K$ prices in nats the dropped and added outcomes, primary and secondary alike.

\subsection{The search debt on the COMPare trials}\label{app:b-exp-compare}

We read the search debt on an audited corpus of outcome switching: the COMPare project~\cite{goldacre2019compare}.
COMPare prospectively checked every trial published in five leading medical journals over a fixed window and recorded, per trial, how many prespecified outcomes were correctly reported and how many non-prespecified outcomes were silently added.
The public results table lists COMPare's $67$ trials; $65$ of them list at least one prespecified outcome, and the two that list none are excluded.

COMPare records counts but no $p$-values.
With $m_{\mathrm{pre}}$ prespecified outcomes, $n_{\mathrm{rep}}$ of them correctly reported and $n_{\mathrm{und}}$ silently added, the suppression debt and the undeclared-search debt are those of Appendix~\ref{app:b-exp-registry}.
Six analyzed trials have $n_{\mathrm{rep}}=0$.
A perfectly reported trial has $\hat K_{\mathrm{add}}=0$ and the smoothing floor $\hat K_{\mathrm{supp}}=\log\!\big((m_{\mathrm{pre}}+1)/(m_{\mathrm{pre}}+\tfrac12)\big)$.
Across the corpus the mean total debt is $1.19$ nats, split $0.74$ suppression $+\,0.44$ undeclared search (each rounded separately).
The median is $0.80$ nats and the maximum $4.35$.
The audit prior, the selection law and the smoothing are the modeling choices.

COMPare classified each trial by whether a correction letter was warranted, a human-assigned label made from the same outcome discrepancies as the search debt.
COMPare required a correction letter for $58$ of its $67$ trials.
The comparison below uses the $64$ trials that list a prespecified outcome and have an entry in the final-decision column of the public table, $55$ letter-required and $9$ not.
The search debt, a continuous information quantity computed only from counts, separates the two groups: median $\hat K$ is $0.98$ nats on the $55$ flagged (letter-required) trials versus $0.18$ on the $9$ unflagged trials.
The median gap of $0.80$ nats has a two-sample bootstrap $95\%$ confidence interval $[0.29,\,0.99]$ that excludes zero (permutation $p=0.013$). The one other trial that lists a prespecified outcome has a blank final-decision entry, though a letter was sent, and is left out of the comparison.

\subsection{The search debt on 376 machine-learning leaderboards}\label{app:b-exp-leaderboards}

A public leaderboard is a real branch library: each submission chooses, after seeing the standing entries, what to report on one fixed public test set.
We read the search debt on the archived Papers-with-Code evaluation tables, the dataset \texttt{pwc-archive/evaluation-tables} on Hugging Face (CC-BY-SA, after paperswithcode.com was retired in 2025), with one leaderboard a $(\text{dataset},\,\text{primary quality metric})$ pair.
The primary quality metric of a dataset is the one with the most dated, parseable submissions, metrics of model size and compute excluded.
A leaderboard is admitted when it has at least $30$ such submissions and its better direction can be read from the metric's name or, on $22$ boards, from the trend of its values with the date.
This yields $378$ leaderboards over $83$ tasks and $21{,}264$ dated submissions.
For submission $j$ on a board, let $N_{\mathrm{beat}}(j)$ count the strictly earlier submissions it improved upon; under a uniform audit prior over submission $j$ and these $N_{\mathrm{beat}}(j)$ earlier ones the pathwise search debt is $\hat K_j=\log(N_{\mathrm{beat}}(j)+1)$.
A library that also has the submission's unreported runs over settings gives a larger debt.
Within each board we regress $\hat K_j$ on submission year over its submissions with $N_{\mathrm{beat}}(j)\ge1$; $376$ of the $378$ boards, with $21{,}159$ submissions in all, have at least five submissions with $N_{\mathrm{beat}}(j)\ge1$ spread over more than a quarter of a year, and so a per-board slope in nats per year.
A DerSimonian--Laird random-effects meta-analysis pools these to $0.426$ nats per year, with a share $I^2=93.8\%$ of the variance of the estimated slopes due to differences between boards and the remainder to sampling error.
Of the $376$ boards, $373$ ($99.2\%$) have a positive slope and none a negative one significant at the two-sided $5\%$ level of its least-squares fit (median $0.384$, mean $0.438$).
The boards are heterogeneous observational corpora that share underlying data and whose related slopes move together. The reading prices the branch breadth faced by a submission.

\subsection{Model search on five OpenML tasks}\label{app:b-exp-model-search}

Five tabular classification tasks are taken from OpenML~\cite{vanschoren2014openml}, each in version~1: adult~\cite{becker1996adult} (data id $179$), covertype~\cite{blackard1999comparative} ($180$), higgs~\cite{baldi2014searching} ($4532$), electricity~\cite{harries1999splice2} ($151$) and MiniBooNE~\cite{roe2005boosted} ($41150$).
Each is subsampled to $20{,}000$ rows and split once into training and validation sets.
A pool of $512$ hyperparameter configurations drawn from a fixed space over regularized logistic regression, random forests and shallow multilayer perceptrons is trained once per task and scored by validation accuracy; every subsequent measurement reads the cached scores, so no model is retrained.
A search draws a sub-pool of $K$ distinct configurations in uniformly random order, $K\in\{2,4,8,\ldots,256\}$, and reports $\hat\tau=\arg\max_k V_k$, the first maximum of their validation scores $V_1,\dots,V_K$ in evaluation order, with $\cF_t=\sigma(V_1,\dots,V_t)$ and the pool known.
The fits and the ranges below use $K\ge 8$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{eval_model_search_detail.pdf}
\caption{\textbf{Over $K$ from $8$ to $256$ the debt of reporting the best of $K$ models has a slope near zero against $\log K$.}
(a) Least-squares slope of the exact debt $\E[\log M_{\hat\tau}]$ against $\log K$ over $K=8,16,32,\dots,256$, on the five tasks and on a pool of $512$ scores without ties, whose debt depends on the pool size and $K$ alone.
The dotted line is slope $1$, a $\log K$ law.
(b) The debt at each $K$ from $8$ to $256$ (dots) and its range, with the ends printed rounded outward; the dotted line is the i.i.d.\ limit of Proposition~\ref{prop:maxsel-debt}.
(c) For the five tasks, least-squares slope against $\sqrt{\log K}$ of the score gap (filled) and the benchmark $\sqrt 2\,\hat\sigma$ (open).
The line through a filled mark, visible only on adult, is the $95\%$ Monte Carlo interval of its slope, from the spread of the gap over the $500$ sub-pools at each $K$.
A model's score is its validation accuracy.
The score gap is the reported maximum less the mean of the $K$ scores, averaged over random draws of the $K$ models.
The benchmark is the leading-order constant for i.i.d.\ Gaussian scores, with $\hat\sigma$ the mean over the sweep of the standard deviation of the $K$ scores.}
\label{fig:model-search-detail}
\end{figure}

Let $m$ be the maximum of the first $t-1$ scores.
The members of the sub-pool after the first $t-1$ are a uniformly random subset of the other $512-t+1$ configurations, so $P(\hat\tau\ge t\mid\cF_{t-1})$, the probability that one of the $K-t+1$ scores still to come exceeds $m$, is one minus a ratio of binomial coefficients.
So is $\widetilde S_t=P(\hat\tau\ge t\mid\cF_t)$ when $V_t\le m$, and $\widetilde S_t=1$ when $V_t>m$.
The $t$-th term of the product $M$, $\widetilde S_t/P(\hat\tau\ge t\mid\cF_{t-1})$, is $\cF_t$-measurable, so $\E[\log M_{\hat\tau}]=\sum_{t=2}^K\E\bigl[\widetilde S_t\log\bigl(\widetilde S_t/P(\hat\tau\ge t\mid\cF_{t-1})\bigr)\bigr]$ with $0\log0=0$, and averaging over the exact law of $m$, ties among the scores included, gives the debt as a finite sum.
A second route, along the running maximum as a Markov chain, reproduces the debt and gives $\E[M_t]=1$ at every $t$.
Over the $500$ sub-pools drawn at each $K$, the mean of $\log M_{\hat\tau}$ lies within $2.5$ exact standard errors of the exact debt on each of the five tasks and the three synthetic pools below, at every $K$.

The debt does not grow like $\log K$.
Over $K\ge8$ it stays between $0.24$ and $0.44$ nats on the five tasks (Figure~\ref{fig:model-search-detail}(b)).
Its slope against $\log K$ lies between $-0.029$ and $-0.007$ nats per unit, against the slope $1$ of a $\log K$ law (Figure~\ref{fig:model-search-detail}(a)).
The selection reads the scores only through their order, so on a pool without ties the debt depends on the pool size and $K$ alone.
For $512$ distinct scores it is $0.2495$ at $K=2$ and $0.4341$ at $K=32$, its largest value on the sweep, and it falls to $0.3075$ at $K=256$. At every $K$ swept this debt is below the i.i.d.\ value of Proposition~\ref{prop:maxsel-debt}.
The fall reflects the known pool: at $K=512$ the first maximum is the time at which the pool's best score appears, a stopping time, and the debt is zero.
The three synthetic pools of standard Gaussian, Student $t_3$ and Beta$(2,5)$ draws have no ties, so the tie-free debt is the exact debt of each.
Ties move the debt, most when they sit near the top of the pool.
Adult's best $32$ scores take $3$ distinct values; its debt ranges from $0.24$ to $0.36$ nats over $K\ge8$.
Breaking only the ties among those $32$ scores brings adult's debt within $0.01$ nats of the tie-free debt at every $K\ge8$.
The other four tasks have at least $20$ distinct values among their best $32$ scores.
Their debt stays within $0.02$ nats of the tie-free debt at every $K$.

The score gap is the reported maximum less the mean of the $K$ scores, averaged over the $500$ sub-pools at each $K$.
Its expectation cannot fall as $K$ grows: dropping a uniformly chosen member of a uniform sub-pool of size $K+1$ leaves a uniform sub-pool of size $K$, whose maximum is no larger and whose mean has the same expectation.
A rising gap is therefore expected and is no evidence of a rate.
We compare the fitted slope of the gap against $\sqrt{\log K}$ with the benchmark $\sqrt 2\,\hat\sigma$, the leading-order constant for i.i.d.\ Gaussian scores (Figure~\ref{fig:model-search-detail}(c)).
Here $\hat\sigma$ is the mean, over $K$ and over the sub-pools, of the standard deviation of the $K$ scores.
Fixed pools of $512$ correlated candidates do not establish an asymptotic rate.
On four of the five tasks the fitted slope sits below half the benchmark: from $0.31$ of it on covertype down to $0.06$ on adult.
On electricity the fitted slope is $0.92$ of the benchmark.
The benchmark is a reference scale.
For independent candidates this design gives other multiples: the three synthetic pools, whose candidates are independent draws, give $0.87$, $1.54$ and $1.28$ times the benchmark.
The shortfall comes from the shape of each pool.
On the four tasks that fall short, the spread of the pool's scores from the 75th to the 99th percentile, in units of a Gaussian pool's spread with the same $\hat\sigma$, lies between $0.17$ and $0.36$.
On electricity it is $1.24$.

\section{Proofs}\label{app:proofs}

Each proof stands under the subject of its statement.
The subjects follow the order of the paper.
Table~\ref{tab:guide} gives the page of every statement and of every proof in the paper.

\subsection{Means at a random time}

\begin{proof}[Proof of Proposition~\ref{prop:factorization}]\leavevmode\label{pf:factorization}%
(i) Induct on $t$.
At $t=1$, $M_1(1-\Clk_0) = M_1 = \widetilde S_1 / \PP(\tau \ge 1 \mid \cF_0) = \widetilde S_1$ since $\tau \ge 1$ everywhere.
Assume $M_{t-1}(1-\Clk_{t-2}) = \widetilde S_{t-1}$.
Since $S_{t-1} = \widetilde S_{t-1}(1 - H_{t-1}) = \widetilde S_{t-1} - \alpha_{t-1}(t-1)$ and $\PP(\tau \ge t \mid \cF_{t-1}) = \PP(\tau > t-1 \mid \cF_{t-1}) = S_{t-1}$,
\[
  M_t (1 - \Clk_{t-1})
  = M_{t-1}\,\frac{\widetilde S_t}{S_{t-1}}\,(1-\Clk_{t-2})(1-H_{t-1})
  = \widetilde S_{t-1}(1-H_{t-1})\,\frac{\widetilde S_t}{S_{t-1}}
  = \widetilde S_t
\]
where the degenerate branches are checked directly: on $\{S_{t-1} = 0\}$ the tail $\widetilde S_t$ vanishes as well and both sides are $0$, the $t$-th term of the product $M$ being read as $1$.
(ii) $(1-\Clk_t)M_t = (1-H_t)\,(1-\Clk_{t-1})M_t = (1-H_t)\widetilde S_t = \widetilde S_t - \alpha_t(t) = S_t$.
(iii) $M_t(\Clk_t - \Clk_{t-1}) = M_t(1-\Clk_{t-1})H_t = \widetilde S_t H_t = \alpha_t(t)$.
(iv) $M$ is adapted and nonnegative with $M_0 = 1$.
On $G := \{\PP(\tau \ge t \mid \cF_{t-1}) = 0\} \in \cF_{t-1}$ the tail $\widetilde S_t$ vanishes almost surely, since $\E[\widetilde S_t \ind_G] = \E[\PP(\tau \ge t \mid \cF_{t-1})\, \ind_G] = 0$, so the $t$-th term of the product $M$ is $1$ there.
Off $G$ the tower property gives $\E[\widetilde S_t \mid \cF_{t-1}] = \PP(\tau \ge t \mid \cF_{t-1})$.
Hence $\E[M_t \mid \cF_{t-1}] = M_{t-1}$, and $\E[M_t] = 1$ by induction.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:positivity}]\leavevmode\label{pf:positivity}%
$\E[\ind\{\alpha_t(\theta) = 0\}\ind\{\tau=\theta\}] = \E[\ind\{\alpha_t(\theta)=0\}\,\alpha_t(\theta)] = 0$ by the tower property, which is the first claim.
For the second, on $\{\tau=\theta\}$ the tail satisfies $\widetilde S_s \ge \alpha_s(\theta) > 0$ for $s \le \theta$, and $\PP(\tau \ge s \mid \cF_{s-1}) \ge \alpha_{s-1}(\theta) > 0$, so every term of the product $M_\theta$ in \eqref{eq:coords} is finite and positive there; Proposition~\ref{prop:factorization}(iii) then gives $M_\theta (\Clk_\theta - \Clk_{\theta-1}) = \alpha_\theta(\theta) > 0$, forcing both factors positive, and $M_\theta = \alpha_\theta(\theta)/(\Clk_\theta - \Clk_{\theta-1}) \ge \alpha_\theta(\theta)$ since $\Clk_\theta - \Clk_{\theta-1} \le 1$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:zeros}]\leavevmode\label{pf:zeros}%
If $M_\theta=0$ then $\widetilde S_\theta=M_\theta(1-\Clk_{\theta-1})=0$ by Proposition~\ref{prop:factorization}(i), so $H_\theta=0$ by the $0/0$ convention and $\Delta \Clk_\theta=(1-\Clk_{\theta-1})H_\theta=0$.
For the first identity in \eqref{eq:invM}, Lemma~\ref{lem:positivity} makes $1/M_\tau$ almost surely finite, and
\[
  \E\!\left[\frac{1}{M_\tau}\right]
  = \sum_\theta \E\!\left[\frac{\ind\{\tau=\theta\}}{M_\theta}\right]
  = \sum_\theta \E\!\left[\frac{\alpha_\theta(\theta)}{M_\theta}\,\ind\{M_\theta > 0\}\right]
  = \sum_\theta \E\big[\Delta \Clk_\theta\, \ind\{M_\theta > 0\}\big]
  = \sum_\theta \E[\Delta \Clk_\theta] = \E[\Clk_T]
\]
using the tower property, the diagonal identity, and the inclusion just proved (which lets the indicator be dropped).
The second identity is the same computation with the roles exchanged,
$\E[\ind\{\tau=\theta\}/\Delta \Clk_\theta] = \E[\alpha_\theta(\theta)\ind\{\Delta \Clk_\theta>0\}/\Delta \Clk_\theta] = \E[M_\theta \ind\{\Delta \Clk_\theta > 0\}]$,
and the bound follows from $\E[M_\theta \ind\{\Delta \Clk_\theta > 0\}] \le \E[M_\theta] = 1$, by Proposition~\ref{prop:factorization}(iv), with $\sum_\theta \alpha_0(\theta) = 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rep}]\leavevmode\label{pf:rep}%
The tower property gives $\E[|V_t| \ind\{\tau=t\}] = \E[|V_t|\, \alpha_t(t)]$, so the hypothesis makes every term below integrable, and $\E[V_\tau] = \sum_t \E[V_t \ind\{\tau=t\}] = \sum_t \E[V_t\, \alpha_t(t)]$ by the tower property again.
The second equality of~\eqref{eq:rep} follows from the diagonal identity $\alpha_t(t) = M_t \Delta \Clk_t$ of Proposition~\ref{prop:factorization}(iii).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:report-covariance}]\leavevmode\label{pf:report-covariance}%
(i) The tower property gives $\E[|V_t|\ind\{\tau=t\}]=\E[|V_t|\,\alpha_t(t)]$, so the hypothesis makes the sum of these means finite.
Hence $\E[V_\tau\ind\{\tau<\infty\}]=\sum_t\E[V_t\,\alpha_t(t)]$ by the tower property again, while $\sum_t\E[\alpha_t(t)]=\sum_tP(\tau=t)=P(\tau<\infty)$.
Subtract $v$ times the second identity from the first, with $\E[V_t\,\alpha_t(t)]-v\,\E[\alpha_t(t)]=\Cov(V_t,\alpha_t(t))$, and divide by $P(\tau<\infty)$.

(ii) A covariance is the mean of the covariance given $\cF_{t-1}$ plus the covariance of the two means given $\cF_{t-1}$.
The second is zero, since $\E[V_t\mid\cF_{t-1}]$ is constant.
Where $\alpha_t(t)$ is $\cF_{t-1}$-measurable, its covariance with $V_t$ given $\cF_{t-1}$ is zero, and~(i) gives the claim.

(iii) Write $a_1$ and $a_0$ for the two conditional probabilities on the right.
Then $\E[V_t\,\alpha_t(t)\mid\cF_{t-1}]=P(\tau=t,V_t=1\mid\cF_{t-1})=p\,a_1$ and $\E[\alpha_t(t)\mid\cF_{t-1}]=p\,a_1+(1-p)\,a_0$, so the covariance is $p\,a_1-p\,\big(p\,a_1+(1-p)\,a_0\big)=p(1-p)(a_1-a_0)$.

(iv) The proof of Proposition~\ref{prop:factorization} does not use that $\tau$ is finite, so $\alpha_t(t)=M_t\,\Delta \Clk_t=\Delta \Clk_t+(M_t-1)\,\Delta \Clk_t$.
Multiply by $V_t-v$ and take means, with $\E[(V_t-v)A]=\Cov(V_t,A)$ for every bounded variable $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]\leavevmode\label{pf:main}%
(i) For $V\ge0$, monotone convergence and the tower property give $\E[V_\tau]=\sum_t\E[V_t\ind\{\tau=t\}]=\sum_t\E[V_t\,\alpha_t(t)]$, and $\alpha_t(t)=M_t\,\Delta \Clk_t$ by Proposition~\ref{prop:factorization}(iii).
For $\E|V_\tau|<\infty$, apply this to the positive and negative parts of $V$.

For the other parts put $\Clk_{-1}:=0$ and let $G\in\cF_\sigma$.
On $\{\sigma=k\}$ the probability $P(\tau\ge\sigma\mid\cF_\sigma)$ is $\widetilde S_k$ if $k\ge1$ and one if $k=0$, so Proposition~\ref{prop:factorization}(i) gives
\begin{equation}\label{eq:look-survival}
  P(\tau\ge\sigma\mid\cF_\sigma)=M_\sigma\,(1-\Clk_{\sigma-1})
\end{equation}

(ii) Since $\E[\sum_t\ind\{\tau=t\}\ind\{\alpha_t(t)=0\}]=0$, almost surely $\alpha_\tau(\tau)>0$, hence $M_\tau>0$.
The process $V_t:=\ind_{G\cap\{\sigma\le t\}}\ind\{M_t>0\}N_t/M_t$ is adapted and nonnegative, with $V_\tau=\ind_{G\cap\{\tau\ge\sigma\}}N_\tau/M_\tau$.
By~(i),
\[
  \E\Bigl[\ind_{G\cap\{\tau\ge\sigma\}}\frac{N_\tau}{M_\tau}\Bigr]\le\sum_{k\ge0}\E\Bigl[\ind_{G\cap\{\sigma=k\}}\sum_{t\ge\max(k,1)}N_t\,\Delta \Clk_t\Bigr]
\]
Put $U_t:=1-\Clk_t\in[0,1]$ and $m:=\max(k,1)$. For $n\ge m$, summation by parts gives
\[
  \sum_{t=m}^{n}N_t\,(U_{t-1}-U_t)=N_m\,U_{m-1}-N_n\,U_n+\sum_{t=m+1}^{n}U_{t-1}\,(N_t-N_{t-1})
\]
On $G\cap\{\sigma=k\}\in\cF_k$ each summand of the last sum has nonpositive mean, since $U_{t-1}\ge0$ is bounded and $\cF_{t-1}$-measurable and $N$ is a supermartingale.
So the mean of the left side over $G\cap\{\sigma=k\}$ is at most $\E[\ind_{G\cap\{\sigma=k\}}N_m\,U_{m-1}]$, which is $\E[\ind_{G\cap\{\sigma=k\}}N_k\,(1-\Clk_{k-1})]$ if $k\ge1$ and at most that if $k=0$, where $U_0=1$.
Let $n\to\infty$ by monotone convergence and sum over $k$: $\E[\ind_{G\cap\{\tau\ge\sigma\}}N_\tau/M_\tau]\le\E[\ind_G\,(1-\Clk_{\sigma-1})\,N_\sigma]$ for every $G\in\cF_\sigma$.
Hence $\E[\ind\{\tau\ge\sigma\}N_\tau/M_\tau\mid\cF_\sigma]\le(1-\Clk_{\sigma-1})N_\sigma$, and division by~\eqref{eq:look-survival} where it is positive gives~(ii).

(iii) The process $V_t:=\ind_{G\cap\{\sigma\le t\}}(B_t-B_\sigma)$ is bounded and adapted, so
\begin{equation}\label{eq:look-martingale}
  \E[\ind_{G\cap\{\tau\ge\sigma\}}(B_\tau-B_\sigma)]=\sum_{t\ge1}\E[\ind_{G\cap\{\sigma\le t\}}(B_t-B_\sigma)\,\alpha_t(t)]=\E\Bigl[\ind_G\,(B_\infty-B_\sigma)\sum_{t\ge\sigma}\alpha_t(t)\Bigr]
\end{equation}
where the second equality conditions on $\cF_t$.
By~\eqref{eq:interim} the last sum is $P(\tau\ge\sigma\mid\cF_\sigma)\,\Aix_{\ge\sigma}$ where that probability is positive, and it vanishes almost surely elsewhere, because $\E[\alpha_t(t)\mid\cF_\sigma]=P(\tau=t\mid\cF_\sigma)$ on $\{\sigma\le t\}$.
The same identity gives $\E[\Aix_{\ge\sigma}\mid\cF_\sigma]=1$.
Hence $\E[B_\tau-B_\sigma\mid\cF_\sigma,\tau\ge\sigma]=\E[(B_\infty-B_\sigma)\,\Aix_{\ge\sigma}\mid\cF_\sigma]=\Cov(B_\infty,\Aix_{\ge\sigma}\mid\cF_\sigma)$.

(iv) Let $M\equiv1$. Then $\sum_t\alpha_t(t)=\sum_t\Delta \Clk_t=\Clk_\infty\le1$ has mean one, so $\Clk_\infty=1$ almost surely, and $\sum_{t\ge\sigma}\alpha_t(t)=1-\Clk_{\sigma-1}=P(\tau\ge\sigma\mid\cF_\sigma)$ by~\eqref{eq:look-survival}.
For a uniformly integrable $B$, $\E|B_\tau|=\E[\sum_t|B_t|\,\Delta \Clk_t]\le\E[\sum_t|B_\infty|\,\Delta \Clk_t]=\E|B_\infty|<\infty$, so~\eqref{eq:look-martingale} holds for $B$ too, and its right side is $\E[\ind_G\,(1-\Clk_{\sigma-1})\,(B_\infty-B_\sigma)]=0$, since $1-\Clk_{\sigma-1}$ is $\cF_\sigma$-measurable.

At a stopping time $P(\tau\ge t\mid\cF_t)=P(\tau\ge t\mid\cF_{t-1})=\ind\{\tau\ge t\}$, so every term of the product $M$ in~\eqref{eq:coords} is one, a fact used in the remarks after the theorem.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:index}]\leavevmode\label{pf:index}%
Each $\alpha_t(t)$ is $\cF_t$-measurable with values in $[0,1]$, so $\Aix$ is nonnegative and $\cF_\infty$-measurable.

(i) By Tonelli's theorem and the tower property,
\[
  \E[\Aix]
  = \sum_{t \ge 1} \E[\alpha_t(t)]
  = \sum_{t \ge 1} P(\tau = t)
  = P(\tau < \infty)
  = 1
\]
For every $t \ge 1$, $\alpha_t(t) > 0$ almost surely on $\{\tau = t\}$ by Lemma~\ref{lem:positivity}.
Since $\tau$ takes values in the positive integers, $\Aix \ge \alpha_\tau(\tau) > 0$ almost surely.

(ii) Let $|B_t| \le c$ for every $t$.
By the martingale convergence theorem $B_t \to B_\infty$ almost surely and $B_t = \E[B_\infty \mid \cF_t]$ for every $t$.
The partial sums of $B_\tau = \sum_{t \ge 1} B_t\,\ind\{\tau = t\}$ are bounded by $c$.
The partial sums of $B_\infty\,\Aix = \sum_{t \ge 1} B_\infty\,\alpha_t(t)$ are bounded by $c\,\Aix$, which is integrable by part~(i).
Dominated convergence therefore exchanges the first and the last sum below with the expectation, and
\[
  \E[B_\tau]
  = \sum_{t \ge 1} \E\big[B_t\,\ind\{\tau = t\}\big]
  = \sum_{t \ge 1} \E\big[B_t\,\alpha_t(t)\big]
  = \sum_{t \ge 1} \E\big[B_\infty\,\alpha_t(t)\big]
  = \E[B_\infty\,\Aix]
\]
The second equality is the tower property, since $B_t$ is bounded and $\cF_t$-measurable.
The third holds because $\alpha_t(t)$ is bounded and $\cF_t$-measurable and $B_t = \E[B_\infty \mid \cF_t]$.
Now let $\tau \le T$ almost surely and let $(N_t)_{t \le T}$ be a nonnegative $\cF$-martingale.
For $t > T$, $\E[\alpha_t(t)] = P(\tau = t) = 0$, so $\alpha_t(t) = 0$ almost surely and $\Aix = \sum_{t \le T} \alpha_t(t)$ almost surely.
The same steps over this finite sum, with $N_t = \E[N_T \mid \cF_t]$ in place of $B_t = \E[B_\infty \mid \cF_t]$, give
\[
  \E[N_\tau]
  = \sum_{t \le T} \E\big[N_t\,\ind\{\tau = t\}\big]
  = \sum_{t \le T} \E\big[N_t\,\alpha_t(t)\big]
  = \sum_{t \le T} \E\big[N_T\,\alpha_t(t)\big]
  = \E[N_T\,\Aix]
\]

(iii) Since $\Aix$ is integrable, $(\Aix_t)$ is an $\cF$-martingale.
L\'evy's upward theorem gives $\Aix_t \to \E[\Aix \mid \cF_\infty] = \Aix$ almost surely.
Fix $t \ge 0$.
The terms of $\Aix$ are nonnegative, so conditional monotone convergence gives $\Aix_t = \sum_{s \ge 1} \E[\alpha_s(s) \mid \cF_t]$.
For $1 \le s < t$ the term is $\alpha_s(s)$, which is $\cF_t$-measurable.
For $s \ge t$ the tower property gives $\E[\alpha_s(s) \mid \cF_t] = P(\tau = s \mid \cF_t) = \alpha_t(s)$.
These terms sum to $\widetilde S_t$ by~\eqref{eq:surv-tail}.
Hence $\Aix_t = \sum_{s=1}^{t-1} \alpha_s(s) + \widetilde S_t$.
At $t = 0$ the sum is empty and $\widetilde S_0 = 1$, since $\tau \ge 1$, so $\Aix_0 = 1$.
For the increment at $t \ge 1$, the event $\{\tau \ge t-1\}$ is the disjoint union of $\{\tau = t-1\}$ and $\{\tau \ge t\}$, so $\widetilde S_{t-1} = P(\tau = t-1 \mid \cF_{t-1}) + P(\tau \ge t \mid \cF_{t-1})$.
The first term is $\alpha_{t-1}(t-1)$ for $t \ge 2$ and $0$ for $t = 1$.
The diagonal sums in the formulas for $\Aix_t$ and $\Aix_{t-1}$ differ by the same quantity.
Subtracting the two formulas therefore gives $\Aix_t - \Aix_{t-1} = \widetilde S_t - P(\tau \ge t \mid \cF_{t-1})$.
\end{proof}

\subsection{Pseudo-stopping times, stopping times and honest times}

\begin{proof}[Proof of Theorem~\ref{thm:pseudo-char}]\leavevmode\label{pf:pseudo-char}%
A bounded martingale $B$ converges almost surely to a limit $B_\infty$ with $B_t=\E[B_\infty\mid\cF_t]$, so $\E[B_0]=\E[B_\infty]$.
Proposition~\ref{prop:index}(ii) then gives
\[
  \E[B_\tau]-\E[B_0]=\E\bigl[B_\infty(\Aix-1)\bigr]
\]
for every bounded martingale $B$.

(i)$\Leftrightarrow$(ii).
If $\Aix=1$ almost surely, the right side vanishes for every bounded martingale.
Conversely, let $\xi:=\ind\{\Aix>1\}-\ind\{\Aix<1\}$, a bounded $\cF_\infty$-measurable random variable, and let $B_t:=\E[\xi\mid\cF_t]$.
L\'evy's upward theorem gives $B_\infty=\xi$.
Condition~(i) then gives $0=\E[\xi(\Aix-1)]=\E|\Aix-1|$, so $\Aix=1$ almost surely.

(ii)$\Leftrightarrow$(iv).
By Proposition~\ref{prop:index}(iii) the index process has increments $\Aix_t-\Aix_{t-1}=\widetilde S_t-P(\tau\ge t\mid\cF_{t-1})$ for $t\ge1$.
Condition~(iv) therefore says that every increment vanishes.
If $\Aix=1$, then $\Aix_t=1$ for every $t$ and every increment vanishes.
Conversely, if every increment vanishes, then $\Aix_t=\Aix_0$ for every $t$, and $\Aix_0=\E[\Aix]=1$ by Proposition~\ref{prop:index}(i), since $\cF_0$ is trivial.
The index is integrable and $\cF_\infty$-measurable, so L\'evy's upward theorem gives $\Aix=\lim_t\Aix_t=1$ almost surely.

(iii)$\Leftrightarrow$(iv).
Fix $t\ge1$ and write $r_t:=P(\tau\ge t\mid\cF_{t-1})$.
The $t$-th term of the product $M$ is $\widetilde S_t/r_t$, read as $1$ where numerator and denominator both vanish.
The tower property gives $\E[\widetilde S_t\mid\cF_{t-1}]=r_t$, so $\E[\widetilde S_t\ind\{r_t=0\}]=\E[r_t\ind\{r_t=0\}]=0$.
Hence $\widetilde S_t=0$ almost surely on $\{r_t=0\}$.
There the $t$-th term is $0/0$, read as $1$, and $\widetilde S_t=r_t$.
On $\{r_t>0\}$ the $t$-th term is $1$ exactly when $\widetilde S_t=r_t$.
The $t$-th term is therefore $1$ almost surely if and only if $\widetilde S_t=r_t$ almost surely.
Since $M_0=1$ and $M_t$ is the product of the first $t$ terms, $M_t=1$ almost surely for every $t$ exactly when every term is $1$ almost surely, which is~(iv).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stop-char}]\leavevmode\label{pf:stop-char}%
$(\Rightarrow)$: If $\tau$ is a stopping time, $P(\tau = t \mid \cF_t) = \ind\{\tau = t\}$,
so $H_t = \ind\{\tau = t\}$ on $\{\tau \geq t\}$.
Before $\tau$, $H_t = 0$, so $\Clk$ stays at $0$.
At $\tau$, $H_\tau = 1$, so $\Clk$ jumps to $1$.

$(\Leftarrow)$: Suppose $\Clk_\tau=1$ and $\Clk_{\tau-1}=0$ a.s.  Since $t\mapsto \Clk_t=1-\prod_{s\le t}(1-H_s)$ is nondecreasing with values in $[0,1]$, the condition $\Clk_{\tau-1}=0$ forces $H_s=0$ for all $s<\tau$, and $\Clk_\tau=1$ forces $H_\tau=1$; i.e.\ the accumulated-hazard clock is flat at $0$ until $\tau$ and jumps to $1$ exactly at $\tau$.
Each $\Clk_t\in\cF_t$ (it is built from the $\cF_t$-conditional hazards), so $\{\tau\le t\}=\{\Clk_t=1\}\in\cF_t$, making $\tau$ a stopping time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conditional}]\leavevmode\label{pf:conditional}%
The $\sigma$-field $\cF_\tau$ consists, up to null sets, of the disjoint unions of sets $G\cap\{\tau=t\}$ with $G\in\cF_t$: for such a set take $V_s=\ind_G\ind\{s=t\}$.
Conversely, an event with indicator $V_\tau$ is $\bigcup_t(\{V_t=1\}\cap\{\tau=t\})$.
Let $B$ be a bounded martingale, $t\ge1$ and $G\in\cF_t$. Since $B_\infty\ind_G$ is $\cF_\infty$-measurable,
\begin{equation}\label{eq:conditional-atoms}
  \E[B_\infty\ind_G\ind\{\tau=t\}]=\E[B_\infty\ind_G\,P(\tau=t\mid\cF_\infty)]=\E[\ind_G\,\alpha_t(t)\,\E[B_\infty\rho_t\mid\cF_t]]
\end{equation}
because $P(\tau=t\mid\cF_\infty)=\alpha_t(t)\,\rho_t$, both sides vanishing where $\alpha_t(t)=0$.
The right side is $\E[\ind_G\ind\{\tau=t\}\,\E[B_\infty\rho_t\mid\cF_t]]$, which proves~(i).

(ii) By~\eqref{eq:conditional-atoms} and $\E[B_\tau\ind_G\ind\{\tau=t\}]=\E[B_t\ind_G\,\alpha_t(t)]=\E[B_\infty\ind_G\,\alpha_t(t)]$, the identity $\E[B_\infty\mid\cF_\tau]=B_\tau$ holds for every bounded martingale if and only if $\E[B_\infty\ind_G\,(P(\tau=t\mid\cF_\infty)-\alpha_t(t))]=0$ for every $t$, every $G\in\cF_t$ and every bounded $\cF_\infty$-measurable $B_\infty$, that is, if and only if $P(\tau=t\mid\cF_\infty)=\alpha_t(t)$ almost surely for every $t$.

(iii) Then $\Aix=\sum_tP(\tau=t\mid\cF_\infty)=1$, so $\tau$ is a pseudo-stopping time by Theorem~\ref{thm:pseudo-char}.
If $\tau$ is also $\cF_\infty$-measurable, then $\ind\{\tau=t\}=P(\tau=t\mid\cF_\infty)=\alpha_t(t)$ is $\cF_t$-measurable for every $t$, so $\tau$ is a stopping time.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:honest-pair}]\leavevmode\label{pf:honest-pair}%
By Proposition~\ref{prop:factorization}(iii), $M_t\,\Delta \Clk_t=P(\tau=t\mid\cF_t)$.
Adding part~(ii), $S_t=(1-\Clk_t)M_t$, gives $(1-\Clk_{t-1})M_t=P(\tau=t\mid\cF_t)+P(\tau>t\mid\cF_t)=P(\tau\ge t\mid\cF_t)$.
The condition is therefore $P(\tau=t\mid\cF_t)\,P(\tau<t\mid\cF_t)=0$ a.s.\ for every $t$.

Let $\tau$ be honest with witness $Y$, fix $t$, and put $G:=\{Y_t=t\}\in\cF_t$.
On $\{\tau\le t\}$ the time equals $Y_t$, so $\{\tau=t\}\subseteq G$ and $\{\tau<t\}\subseteq G^c$.
Hence $P(\tau=t\mid\cF_t)$ vanishes off $G$ and $P(\tau<t\mid\cF_t)$ vanishes on $G$, so their product is zero.

Conversely let the product vanish for every $t$.
Put $\Gamma_t:=\{P(\tau=t\mid\cF_t)>0\}\in\cF_t$.
Then $P(\{\tau=t\}\setminus \Gamma_t)=\E[\ind_{\Gamma_t^c}\,P(\tau=t\mid\cF_t)]=0$, and $P(\{\tau<t\}\cap \Gamma_t)=\E[\ind_{\Gamma_t}\,P(\tau<t\mid\cF_t)]=0$ because the second factor vanishes on $\Gamma_t$.
Almost surely, therefore, $\Gamma_\tau$ occurs and no $\Gamma_t$ with $t>\tau$ does.
The adapted process $Y_t:=\max\{s\le t:\ \Gamma_s\text{ occurs}\}$, with $\max\emptyset:=0$, then equals $\tau$ on $\{\tau\le t\}$ for every $t$, so $\tau$ is honest.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:honest-boundary}]\leavevmode\label{pf:honest-boundary}%
A stopping time is honest and, by optional stopping, a pseudo-stopping time.
Conversely let $\tau$ be honest and pseudo-stopping.
Then $M\equiv1$ and $\Clk_\infty=\sum_t\Delta \Clk_t=\Aix=1$ almost surely (Theorem~\ref{thm:pseudo-char}), so Proposition~\ref{prop:honest-pair} reads $\Clk_{t-1}\,\Delta \Clk_t=0$ for every $t$: the clock increases only from $0$, hence once, from $0$ to $1$.
It increases at $\tau$, since $\Delta \Clk_\tau>0$ (Lemma~\ref{lem:positivity}), so $\Clk_{\tau-1}=0$ and $\Clk_\tau=1$, and $\tau$ is a stopping time by Theorem~\ref{thm:stop-char}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:honest-normal-form}]\leavevmode\label{pf:honest-normal-form}%
\emph{(i)} is the Nikeghbali--Yor representation of the Az\'ema supermartingale of an honest time under (CA)~\cite{Nikeghbali2006essay}.

\emph{(ii)} The identity $P(g>t\mid\cF_t)=N_t/\overline N_t$ for $g=\sup\{t:N_t=\overline N_t\}$ is likewise from~\cite{Nikeghbali2006essay}.
Honesty of $g$ follows from the definition of Section~\ref{sec:honest}, in its continuous-time form as the end of an optional set: $g$ is the end of the record set $\{(t,\omega):N_t=\overline N_t\}$, which is optional because $N$ and $\overline N$ are continuous and adapted.
The supremum is attained and finite because $N$ is continuous with $N_0=1$ and $N_t\to 0$, so $\overline N_\infty\in[1,\infty)$ and the maximum is attained on a compact time interval.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:honest-identification}]\leavevmode\label{pf:honest-identification}%
For uniqueness, suppose $S=DM=D'M'$ with both pairs of the stated type.
On $\{S>0\}$ all four processes are strictly positive.
Since $D$ is continuous of finite variation and $M$ is a continuous semimartingale, the product rule contributes no covariation term:
\[
  \dd S_t=D_t\,\dd M_t+M_t\,\dd D_t
\]
Dividing by $S_t=D_tM_t>0$ expresses the stochastic logarithm of $S$ as a sum,
\[
  \frac{\dd S_t}{S_t}=\frac{\dd M_t}{M_t}+\frac{\dd D_t}{D_t}
\]
The first term is a continuous local martingale null at $0$, because $M$ is a continuous local martingale and $1/M$ is locally bounded on $\{S>0\}$; the second is $\dd\log D_t$, continuous of finite variation and null at $0$.
The canonical decomposition of a continuous semimartingale into a continuous local martingale null at $0$ and a continuous finite-variation process null at $0$ is unique, so $\int_0^\cdot \dd M/M=\int_0^\cdot \dd M'/M'$ and $\log D=\log D'$.
Hence $D=D'$, and $M=S/D=S/D'=M'$.

For the value on the normal form, the process $\overline N$ is nondecreasing, continuous, and satisfies $\overline N_0=N_0=1$ and $\overline
N\ge 1$, so $1/\overline N$ is continuous, nonincreasing, and starts at $1$;
and $N$ is a continuous local martingale starting at $1$.
Thus $S=(1/\overline N)\cdot N$ is a decomposition of the stated type and, by uniqueness, the only one, which gives the second equality in~\eqref{eq:honest-identification} and the value of $D$.
The identification of $D$ with $1-\Clk$ follows from the definition of the continuous-time multiplicative clock complement: $1-\Clk=e^{-\Lambda}$ is continuous nonincreasing with $1-\Clk_0=1$ and $M=S/(1-\Clk)$ is a local martingale, so uniqueness applies to $(1-\Clk,M)$, itself a pair of the stated type.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:honest-clock-law}]\leavevmode\label{pf:honest-clock-law}%
The clock stops at $\tau$, since the running maximum $\overline N$ increases only on the record set $\{N=\overline N\}$, whose last point is $\tau$~\cite[Theorem~8.15]{Nikeghbali2006essay}.
Hence $\overline N_\tau=\overline
N_\infty$, and $1-\Clk_\tau=1/\overline N_\tau=1/\overline N_\infty=1-\Clk_\infty$.

For the law, $-\log(1-\Clk_\infty)=\log\overline N_\infty$ by Proposition~\ref{prop:honest-identification}.
For $x\ge1$ let $\sigma_x:=\inf\{t:N_t\ge x\}$.
The stopped local martingale $N_{t\wedge\sigma_x}$ takes values in $[0,x]$, so it is a martingale with mean $1$.
As $t\to\infty$ it tends to $x$ on $\{\sigma_x<\infty\}$ and to $0$ elsewhere, so bounded convergence gives $x\,P(\sigma_x<\infty)=1$.
Hence $P(\overline N_\infty\ge x)=1/x$, that is, $\log\overline N_\infty\sim\mathrm{Exp}(1)$, with mean $1$.
\end{proof}

\subsection{The anticipation debt}

\begin{proof}[Proof of Proposition~\ref{prop:debt-divergence}]\leavevmode\label{pf:debt-divergence}%
The sets $G\times\{t\}$ with $G\in\cF_t$ generate the $\sigma$-field and are closed under intersection, so both set functions extend uniquely.
By Proposition~\ref{prop:factorization}(iii), $R(G\times\{t\})=\E[\ind_G\,P(\tau=t\mid\cF_t)]=\E[\ind_G M_t(\Clk_t-\Clk_{t-1})]$, which is the integral of $M_t$ over $G\times\{t\}$ against $\widehat P$; hence $\dd R/\dd\widehat P=M_t$.
Summing over $t$ gives $R(\widehat\Omega)=\sum_t P(\tau=t)=1$ and $\widehat P(\widehat\Omega)=\E[\Clk_\infty]$, which is at most $1$ because $\Clk$ is nondecreasing with $\Clk_t\in[0,1]$ for every $t$.
Since $x\log x\ge-1/e$ for $x\ge0$ and $\widehat P$ is finite, the negative part of $\log M_t$ is $R$-integrable, so $\int\log M_t\,\dd R$ exists and is the sum of its parts over $t$.
Therefore
\[
  \KL\bigl(R\,\|\,\widehat P\bigr)
   =\int\log\frac{\dd R}{\dd\widehat P}\,\dd R
   =\sum_t\E\bigl[M_t(\Clk_t-\Clk_{t-1})\log M_t\bigr]
   =\sum_t\E\bigl[\ind\{\tau=t\}\log M_t\bigr]
   =\E[\log M_\tau]
\]
the third equality by the tower property, $\log M_t$ being $\cF_t$-measurable.
The log-sum inequality applied to the two total masses gives $\KL(R\|\widehat P)\ge R(\widehat\Omega)\log\bigl(R(\widehat\Omega)/\widehat P(\widehat\Omega)\bigr)=-\log\E[\Clk_\infty]\ge 0$.
Equality in the first holds exactly when $\dd R/\dd\widehat P$ is $\widehat P$-a.e.\ constant, the constant being $R(\widehat\Omega)/\widehat P(\widehat\Omega)=1/\E[\Clk_\infty]$; equality in the second is $\E[\Clk_\infty]=1$, so the two together read $M_t=1$ $R$-a.e., that is, $M_\tau=1$ almost surely.
Conversely $M_\tau=1$ almost surely makes the divergence vanish, which forces $\E[\Clk_\infty]=1$ and equality throughout.
If $M_\tau=1$ almost surely, then $\E[\alpha_t(t)\ind\{M_t\ne1\}]=P(\tau=t,\,M_t\ne1)=0$, so $\alpha_t(t)=0$ almost surely on $\{M_t\ne1\}$ for every $t$.
By the diagonal identity $\Aix=\sum_t\ind\{M_t=1\}\,\Delta \Clk_t\le \Clk_\infty\le1$, and $\E[\Aix]=1$ makes $\Aix=1$ almost surely, so $\tau$ is a pseudo-stopping time by Theorem~\ref{thm:pseudo-char}.
Conversely $M\equiv1$ at a pseudo-stopping time, by the same theorem.
The projection $(\omega,t)\mapsto t$ pushes $R$ forward to $p$ and $\widehat P$ to $p^{\Clk}$.
Relative entropy does not increase under a pushforward.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:numeraire}]\leavevmode\label{pf:numeraire}%
On $\{\tau = t\}$ the factor $M_t$ is positive by Lemma~\ref{lem:positivity}, so the tower property, the diagonal identity and the inclusion of Lemma~\ref{lem:zeros} give
\begin{align*}
  \E\Big[\frac{N_\tau}{M_\tau}\Big]
  &= \sum_t \E\Big[\alpha_t(t)\, \frac{N_t}{M_t}\, \ind\{M_t > 0\}\Big]
  = \sum_t \E\big[\Delta \Clk_t\, N_t\, \ind\{M_t > 0\}\big] \\
  &= \sum_t \E[\Delta \Clk_t\, N_t]
  = \sum_t \E[\Delta \Clk_t\, N_T]
  = \E[N_T \Clk_T]
\end{align*}
the fourth equality by the martingale property of $N$ and the $\cF_t$-measurability of $\Delta \Clk_t$.
Since $0 \le \Clk_T \le 1$ and $N_T \ge 0$, the last expectation satisfies $\E[N_T \Clk_T] \le \E[N_T] = 1$.
If $N_\tau > 0$ almost surely, the weight $w = N \Delta \Clk$ is positive on every atom of $\cO$ of positive $R$-mass, with density $\dd R/\dd(N\Delta \Clk \cdot \PP) = M_t/N_t$ there, so $\KL(R\,\|\,N\Delta \Clk \cdot \PP) = \E[\log M_\tau] - \E[\log N_\tau]$, and the mass $|N \Delta \Clk \cdot \PP| = \E[N_T \Clk_T] \le 1$ gives \eqref{eq:numeraire}.
The factor $M$ is itself such a martingale by Proposition~\ref{prop:factorization}(iv), positive at the time by Lemma~\ref{lem:positivity}.
At $N = M$ the measure $M \Delta \Clk \cdot \PP$ is $R$ itself, so the divergence vanishes and the maximum is attained.
For a nonnegative supermartingale $N$ started at one with $N_\tau > 0$ almost surely, the first three equalities still give $|N\Delta \Clk \cdot \PP| = \E[N_\tau/M_\tau]$, which is at most one by~\cite[Proposition~1.12]{kardaras2015stochastic}, and the density computation is unchanged, so $\E[\log M_\tau] - \E[\log N_\tau] = \KL(R\,\|\,N\Delta \Clk \cdot \PP) \ge \log(1/\E[N_\tau/M_\tau]) \ge 0$ for such $N$ as well.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:debt-bridge}]\leavevmode\label{pf:debt-bridge}%
The factor $M$ is a nonnegative martingale with $M_0=1$ (Proposition~\ref{prop:factorization}(iv)).
Every term below is nonnegative, so sums and expectations exchange.
Since $\tau$ is almost surely finite and each $M_t$ is $\cF_t$-measurable, the tower property gives $\E[M_\tau]=\sum_t\E[M_t\ind\{\tau=t\}]=\sum_t\E[M_t\,\alpha_t(t)]$.
Fix $n$.
Since $M_t=\E[M_n\mid\cF_t]$ and $\alpha_t(t)\in[0,1]$ is $\cF_t$-measurable for $t\le n$, the partial sums satisfy
\[
  \sum_{t\le n}\E[M_t\,\alpha_t(t)]
  =\E\Bigl[M_n\sum_{t\le n}\alpha_t(t)\Bigr]
  \le\E[M_n\,\Aix]
  \le\esssup\Aix
\]
where the middle step uses $\sum_{t\le n}\alpha_t(t)\le\Aix$ and $M_n\ge0$, and the last uses $\Aix\le\esssup\Aix$ almost surely and $\E[M_n]=1$.
The partial sums increase to $\E[M_\tau]$ as $n\to\infty$, so $\E[M_\tau]\le\esssup\Aix$.
Taking logarithms gives the second inequality.
The first is Jensen's inequality for the concave logarithm, with $\log0=-\infty$, and it holds trivially when $\E[M_\tau]=\infty$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:one-nat-ceiling}]\leavevmode\label{pf:one-nat-ceiling}%
The first inequality is pointwise.  For the second, $\sup_t N_t\ge N_0=1$, so the layer-cake formula gives $\E[\log\sup_t N_t]=\int_1^\infty P(\sup_t N_t\ge x)\,\dd x/x$, and Ville's inequality bounds the integrand by $1/x$, leaving $\int_1^\infty x^{-2}\,\dd x=1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ceiling-attainment}]\leavevmode\label{pf:ceiling-attainment}%
\emph{(i).}  By Corollary~\ref{cor:one-nat-ceiling} and the layer-cake formula,
\[
\E[\log M_\tau]\le\E\bigl[\log\sup_t M_t\bigr]=\int_1^\infty P\bigl(\sup_t M_t\ge x\bigr)\,\frac{\dd x}{x}
\]
Since $\int_1^\infty x^{-2}\,\dd x=1$, equality with $1$ requires $P(\sup_t M_t\ge x)=1/x$ for Lebesgue-almost every $x\ge 1$.
Fix such an $x$ that is not an atom of the law of $\sup_t M_t$, which excludes only countably many levels, and let $\sigma_x$ be the first time $M$ reaches $[x,\infty)$; then $\{\sigma_x<\infty\}$ and $\{\sup_t M_t\ge x\}$ differ by a null set, so $P(\sigma_x<\infty)=1/x$.
Optional stopping gives $x\,P(\sigma_x<\infty)\le\E[M_{\sigma_x}\ind\{\sigma_x<\infty\}]\le 1$, so $P(\sigma_x<\infty)=1/x$ forces $M_{\sigma_x}=x$ almost surely on $\{\sigma_x<\infty\}$: the first crossing lands on the level exactly.
A discrete-time path visits countably many values, so the set of levels on which its first crossing lands exactly is Lebesgue-null, and Fubini gives $P(M_{\sigma_x}=x,\ \sigma_x<\infty)=0$ for almost every $x$.
The two requirements are incompatible, so $P(\sup_tM_t\ge x)<1/x$ for almost every $x\ge1$ and $\E[\log M_\tau]<1$.
For sharpness, the factorization of $\tau_r$ is explicit.
On $\{\sigma>t\}$ the time has not yet been decided and $P(\tau_r\ge t\mid\cF_t)=1$, while $P(\tau_r\ge t\mid\cF_{t-1})=1/r$ on $\{\sigma>t-1\}$, so each living step contributes the ratio $r$ and $M_t=r^{\,t}\ind\{\sigma>t\}$, a martingale since each step multiplies by $r$ with probability $1/r$.
At the time itself $M_{\tau_r}=r^{\sigma-1}$, and $\sigma$ is geometric with $P(\sigma=k)=r^{-(k-1)}(1-1/r)$, so $\E[\log M_{\tau_r}]=\E[\sigma-1]\log r=(\log r)/(r-1)$, which increases to $1$ as $r\downarrow 1$.

\emph{(ii).}  Proposition~\ref{prop:honest-identification}, with the remark after it for the times at which $N$ has reached $0$, identifies the multiplicative decomposition of $S=N/\overline N$ as $1-\Clk=1/\overline N$ and $M=N$.
The record set $\{t:N_t=\overline N_t\}$ is closed by continuity, so $g$ belongs to it and $N_g=\overline N_g$; no record is set after $g$, so $\overline N_g=\overline N_\infty$ and $M_g=N_g=\overline N_\infty$.
Proposition~\ref{prop:honest-clock-law} gives $\log\overline N_\infty\sim\mathrm{Exp}(1)$, so $\E[\log M_g]=\E[\log\overline N_\infty]=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ville-tight}]\leavevmode\label{pf:ville-tight}%
Fix $x\ge 1$.
In continuous time $\sigma_x$ is the d\'ebut of a progressive set, hence a stopping time of the usual augmentation of the filtration, for which the right-continuous martingale $N$ is still a martingale.

For~\eqref{eq:ville-mass}, optional stopping at the bounded time $\sigma_x\wedge T$ gives, for every $T$,
\[
1=\E\bigl[N_{\sigma_x}\ind\{\sigma_x\le T\}\bigr]+\E\bigl[N_T\ind\{\sigma_x>T\}\bigr]
\]
As $T\to\infty$ the first term increases to $\E[N_{\sigma_x}\ind\{\sigma_x<\infty\}]$, while the second tends to $0$ by bounded convergence, since $N_T<x$ on $\{\sigma_x>T\}$ and $N_T\to0$ almost surely.

For~\eqref{eq:ville-tight}, on $\{\sigma_x<\infty\}$ write $N_{\sigma_x}=x+O_x$ with $O_x\ge 0$; in discrete time $N_{\sigma_x}\ge x$ by the definition of $\sigma_x$, in continuous time by right-continuity of the paths.
Substituting into~\eqref{eq:ville-mass},
\[
1=\E\!\bigl[(x+O_x)\ind\{\sigma_x<\infty\}\bigr]
 =x\,P(\sigma_x<\infty)+\E\!\bigl[O_x\ind\{\sigma_x<\infty\}\bigr]
\]
and solving for $P(\sigma_x<\infty)=P(N_{\tau^*}\ge x)$ gives~\eqref{eq:ville-tight}.

If $N$ is continuous, or c\`adl\`ag with no upward jump at level $x$, then $N_{\sigma_x}=x$ exactly on $\{\sigma_x<\infty\}$, so $O_x=0$ a.s.\ and~\eqref{eq:ville-tight} reduces to the Pareto tail $P(N_{\tau^*}\ge x)=1/x$.
Discarding the nonnegative overshoot term instead returns the classical inequality $P(N_{\tau^*}\ge x)\le 1/x$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:max-debt-exact}]\leavevmode\label{pf:max-debt-exact}%
The layer-cake formula in the proof of Corollary~\ref{cor:one-nat-ceiling} and~\eqref{eq:ville-tight} give
\[
  \E\Bigl[\log\sup_t N_t\Bigr]
   =\int_1^\infty P\Bigl(\sup_tN_t\ge x\Bigr)\,\frac{\dd x}{x}
   =\int_1^\infty\frac{\dd x}{x^2}
    -\int_1^\infty\E\bigl[O_x\ind\{\sigma_x<\infty\}\bigr]\frac{\dd x}{x^2}
\]
where both integrands are nonnegative and the first integral is $1$.
The left side is $\E[\log N_{\tau^*}]$, since $N_{\tau^*}=\sup_tN_t$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:one-step-peek}]\leavevmode\label{pf:one-step-peek}%
Here $\{\tau\ge t\}=\{\sigma>t\}\in\cF_t$, so $\widetilde S_t=\ind\{\sigma>t\}$ and $P(\tau\ge t\mid\cF_{t-1})=P(\sigma>t\mid\cF_{t-1})$.
By~\eqref{eq:coords}, $M_t=\prod_{s\le t}1/P(\sigma>s\mid\cF_{s-1})$ on $\{\sigma>t\}$, and this event occurs at $t=\tau=\sigma-1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:maxsel-debt}]\leavevmode\label{pf:maxsel-debt}%
The selection reads the scores only through their order, so applying a strictly increasing map to every $V_k$ leaves $\hat\tau$ and the generated $\sigma$-fields unchanged, and with them the factor.
Take the $V_k$ uniform on $(0,1)$ and write $m:=\max(V_1,\dots,V_{t-1})$.
Since $\hat\tau\ge1$ always, the factor at $t=1$ is $1$, and for $t\ge2$
\[
  P(\hat\tau\ge t\mid\cF_t)=\ind\{V_t>m\}+\ind\{V_t<m\}\bigl(1-m^{K-t}\bigr),
  \qquad
  P(\hat\tau\ge t\mid\cF_{t-1})=1-m^{K-t+1}
\]
because $\hat\tau\ge t$ holds when $V_t$ sets a record and otherwise exactly when one of the $K-t$ later scores exceeds $m$.
The variable $m$ has density $(t-1)m^{t-2}$ on $(0,1)$.
Writing $\varphi(x):=-x\log x$ and conditioning on $m$,
\[
  \E\bigl[\ind\{\hat\tau\ge t\}\log(M_t/M_{t-1})\bigm| m\bigr]
  =\varphi\bigl(1-m^{K-t+1}\bigr)-m\,\varphi\bigl(1-m^{K-t}\bigr)
\]
obtained by adding the contribution of the event $\{V_t>m\}$, of probability $1-m$, on which the ratio is $1/(1-m^{K-t+1})$, and that of the event $\{V_t<m\}$, on which the time survives with probability $1-m^{K-t}$ and the ratio is $(1-m^{K-t})/(1-m^{K-t+1})$.
The terms in $\log(1-m^{K-t+1})$ from both events combine into the first term, because $(1-m)+m(1-m^{K-t})=1-m^{K-t+1}$.
Set $\Phi_j:=\int_0^1 m^{j-1}\varphi\bigl(1-m^{K-j}\bigr)\dif m$ for $1\le j\le K$.
In the sum over $t$, the $t$-th summand is $j(\Phi_j-\Phi_{j+1})$ at $j=t-1$, so summation by parts gives $\E[\log M_{\hat\tau}]=\sum_{j=1}^{K-1}\Phi_j-(K-1)\Phi_K$, and $\Phi_K=0$ because $\varphi(0)=0$.
Substituting $x=m^{K-j}$ turns $\Phi_j$ into a derivative of the Beta function in its second argument,
\[
  \Phi_j=\frac{1}{K-j}\,B\!\left(\frac{j}{K-j},2\right)
      \left(\psi\!\left(2+\frac{j}{K-j}\right)-\psi(2)\right)
\]
and $B(c,2)=1/(c(c+1))$ at $c=j/(K-j)$ gives $\Phi_j=\frac{K-j}{jK}(\psi(2+\frac{j}{K-j})-\psi(2))$, which is~\eqref{eq:maxsel-debt}.

For the bound and the increase, write $a_K$ for the right side of~\eqref{eq:maxsel-debt}, put $a_\infty:=1-\sum_{n\ge2}\log n/(n(n-1)^2)$, and set
\[
  f(u):=\sum_{n\ge2}\frac{1-u}{n\bigl(n-(n-1)u\bigr)},\qquad 0\le u\le1
\]
For $0<u<1$ the expansion $\psi(2+y)-\psi(2)=\sum_{n\ge2}y/(n(n+y))$ at $y=u/(1-u)$ gives $f(u)=\frac{1-u}{u}\bigl(\psi(2+\tfrac{u}{1-u})-\psi(2)\bigr)$, so $a_K=\frac1K\sum_{j=1}^{K}f(j/K)$, where the added term $j=K$ is $f(1)/K=0$.
With $w:=n-(n-1)u$, the $n$-th term of $f$ equals $(1-1/w)/(n(n-1))$.
The map $u\mapsto w$ decreases affinely from $n$ at $u=0$ to $1$ at $u=1$, and $w\mapsto1-1/w$ is strictly increasing and strictly concave on $(0,\infty)$.
Each term is therefore continuous, strictly decreasing and strictly concave on $[0,1]$, with values between $0$ and $1/n^2$.
By the bound $1/n^2$, the series converges uniformly on $[0,1]$.
Concavity and monotonicity pass to the uniform limit.
The terms with $n\ge3$ sum to a concave nonincreasing function.
Adding the term $n=2$ makes both properties strict, so $f$ is continuous, strictly decreasing and strictly concave on $[0,1]$, with $f(0)=\sum_{n\ge2}n^{-2}=\pi^2/6-1$ and $f(1)=0$.
Integrating term by term, as justified by the uniform convergence, and changing the variable to $w$ gives $\int_0^1f(u)\dif u=\sum_{n\ge2}(n-1-\log n)/(n(n-1)^2)$, which equals $a_\infty$ because $\sum_{n\ge2}1/(n(n-1))=1$.
On each interval $[\frac{j-1}{K},\frac{j}{K}]$, strict concavity puts $f$ strictly above its chord inside the interval and monotonicity puts $f$ below its value at the left end, so
\[
  \frac{1}{2K}\Bigl(f\bigl(\tfrac{j-1}{K}\bigr)+f\bigl(\tfrac{j}{K}\bigr)\Bigr)
  <\int_{(j-1)/K}^{j/K}f(u)\dif u
  \le\frac{1}{K}\,f\bigl(\tfrac{j-1}{K}\bigr)
\]
Summing over $j=1,\dots,K$ gives
\[
  a_\infty-\frac{f(0)}{K}\le a_K<a_\infty-\frac{f(0)}{2K}\qquad(K\ge1)
\]
so $a_K$ converges to $a_\infty$ and stays below $a_\infty$ at every $K$.
For the increase, fix $K\ge1$ and $1\le r\le K$.
The point $\frac{r}{K+1}$ equals $\frac{r}{K+1}\cdot\frac{r-1}{K}+\frac{K+1-r}{K+1}\cdot\frac{r}{K}$, so concavity gives
\[
  f\bigl(\tfrac{r}{K+1}\bigr)\ge\tfrac{r}{K+1}\,f\bigl(\tfrac{r-1}{K}\bigr)+\tfrac{K+1-r}{K+1}\,f\bigl(\tfrac{r}{K}\bigr)
\]
Summing over $r=1,\dots,K$ and using $f(1)=0$ gives $(K+1)^2a_{K+1}\ge f(0)+K(K+2)a_K$, that is,
\[
  (K+1)^2(a_{K+1}-a_K)\ge f(0)-a_K=\frac{1}{K}\sum_{j=1}^{K}\Bigl(f(0)-f\bigl(\tfrac{j}{K}\bigr)\Bigr)>0
\]
Hence $a_K$ increases strictly in $K$.
The terms of $\sum_{n\ge2}\log n/(n(n-1)^2)$ are positive, so the series exceeds its partial sum to $n=30$, which is more than $0.54$.
Hence $a_\infty<0.46$.
\end{proof}

\subsection{Chosen looks and chosen analyses}

\begin{proof}[Proof of Proposition~\ref{prop:peeking-selection}]\leavevmode\label{pf:peeking-selection}%
By construction $E_{\tau_\star}=\max_j W_j$ pointwise, and
\[
\max_j W_j=\sum_j W_j-\Bigl(\sum_j W_j-\max_j W_j\Bigr)
\]
Taking expectations gives $\E[E_{\tau_\star}]=\E[\max_j W_j]=\sum_j a_j-\mathcal V_k$, which is \eqref{eq:peeking-selection}.
Nonnegativity of $\mathcal V_k$ is $\max_j W_j\le\sum_j W_j$; the upper bound $\mathcal V_k/k\le1-1/k$ is $\max_j W_j\ge k^{-1}\sum_j W_j$ together with $a_j\le1$.
Each $a_j=\E[E_{\tau_j}]\le 1$ because $E$ is a nonnegative supermartingale and $\tau_j$ is a stopping or pseudo-stopping time.
Substituting gives \eqref{eq:peeking-logk}, with equality exactly when every $a_j=1$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:branch-correction}.]\leavevmode\label{pf:branch-correction}%
Condition on $\F_{\tau_k}$. Since $\hat a_k$ is sampled from $q_k(\cdot)$ given this $\sigma$-field,
\[
\E_0\!\left[\left. E^{\hat a_k}_{\tau_k}\frac{\pi_k(\hat a_k)}{q_k(\hat a_k)}\,\right|\,\F_{\tau_k}\right]
= \sum_{a\in\Lib_k:\,q_k(a)>0} q_k(a) E^a_{\tau_k}\frac{\pi_k(a)}{q_k(a)}
= \sum_{a\in\Lib_k:\,q_k(a)>0}\pi_k(a)E^a_{\tau_k}
\le \sum_{a\in\Lib_k}\pi_k(a)E^a_{\tau_k}
= \bar E^{(k)}_{\tau_k}
\]
The sums run over the support of $q_k$ because $P_0(q_k(\hat a_k)=0)=0$. Wherever $\bar E^{(k)}_{\tau_k}<\infty$, which holds almost surely, the inequality is an equality exactly when $\pi_k(a)E^a_{\tau_k}=0$ for every $a$ with $q_k(a)=0$. A deterministic rule makes $q_k$ a point mass and violates this condition whenever an unselected branch has $\pi_k(a)E^a_{\tau_k}>0$. Taking expectations and using optional stopping for the nonnegative supermartingale $\bar E^{(k)}_t$ yields
\[
\E_0[\widehat E_k]\le\E_0[\bar E^{(k)}_{\tau_k}]\le \E_0\big[\bar E^{(k)}_0\big]\le 1
\]
The log decomposition is immediate from \eqref{eq:adjusted-e}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:cumulative-balance}.]\leavevmode\label{pf:cumulative-balance}%
The proof uses the rules of decomposition, weak union and contraction for conditional independence.
If $X$ is independent of $(Y,W)$ given $Z$, it is independent of $Y$ given $Z$ (decomposition) and of $Y$ given $(Z,W)$ (weak union).
If $X$ is independent of $Y$ given $Z$ and of $W$ given $(Z,Y)$, it is independent of $(Y,W)$ given $Z$ (contraction).

Put $\tau_0:=0$ and $\mathcal I_0:=\F_0$, and fix $k$. By decomposition, hypothesis~(iv) makes $\hat a_k$ conditionally independent of $\sigma(\hat a_{<k})$ given $\F_{\tau_k}$, so $q_k$ is also the conditional law of $\hat a_k$ given $\F_{\tau_k}\vee\sigma(\hat a_{<k})$. The variables $E^a_{\tau_k}$, $\pi_k(a)$ and $q_k(a)$ are measurable with respect to that $\sigma$-field. The computation in the proof of Theorem~\ref{thm:branch-correction}, with $\F_{\tau_k}$ replaced by $\F_{\tau_k}\vee\sigma(\hat a_{<k})$, therefore gives
\[
\E_0\big[\widehat E_k\mid\F_{\tau_k}\vee\sigma(\hat a_{<k})\big]=\sum_{a\in\Lib_k:\,q_k(a)>0}\pi_k(a)E^a_{\tau_k}\le\bar E^{(k)}_{\tau_k}
\]
Hypothesis~(iv) also makes $\sigma(\hat a_1,\dots,\hat a_k)$ conditionally independent of $\F_\infty$ given $\F_{\tau_k}$, by induction on $k$. At $k=1$ this is~(iv). If it holds at $k-1$, weak union lets $\F_{\tau_{k-1}}$ grow to $\F_{\tau_k}\subseteq\F_\infty$. Weak union applied to~(iv) makes $\hat a_k$ conditionally independent of $\F_\infty$ given $\F_{\tau_k}\vee\sigma(\hat a_{<k})$. Contraction then adds $\hat a_k$. Hence $\E_0[Y\mid\mathcal I_{k-1}]=\E_0[Y\mid\F_{\tau_{k-1}}]$ for every nonnegative $\F_\infty$-measurable $Y$. Since $\mathcal I_{k-1}\subseteq\F_{\tau_k}\vee\sigma(\hat a_{<k})$, the tower property, this identity with $Y=\bar E^{(k)}_{\tau_k}$, and optional stopping for the nonnegative supermartingale $\bar E^{(k)}_t$ from $\tau_{k-1}$ to $\tau_k$ give
\[
\E_0[\widehat E_k\mid\mathcal I_{k-1}]\le\E_0\big[\bar E^{(k)}_{\tau_k}\mid\F_{\tau_{k-1}}\big]\le\bar E^{(k)}_{\tau_{k-1}}\le 1
\]
The last step uses hypothesis~(iii) for $k\ge 2$ and $E^a_0\le 1$ for $k=1$, where the display gives the bound of Theorem~\ref{thm:branch-correction}. The product $\prod_{k=1}^{J-1}\widehat E_k$ is nonnegative and $\mathcal I_{J-1}$-measurable, so by the tower property
\[
\E_0\Big[\prod_{k=1}^J\widehat E_k\Big]
= \E_0\Big[\prod_{k=1}^{J-1}\widehat E_k\cdot\E_0[\widehat E_J\mid\mathcal I_{J-1}]\Big]
\le \E_0\Big[\prod_{k=1}^{J-1}\widehat E_k\Big]\le\dots\le 1
\]
Hence $Q_J$ is a sub-probability.
The logarithmic identity follows from \eqref{eq:adjusted-e}.
Under the additional hypotheses the support condition makes the first display an equality. By the identity above, $\E_0[\bar E^{(k)}_{\tau_k}\mid\F_{\tau_{k-1}}]=1$ then gives $\E_0[\widehat E_k\mid\mathcal I_{k-1}]=1$ a.s.\ for every $k$. Each inequality in the last display is then an equality, so $Q_J(\Omega)=1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:combined-rn}]\leavevmode\label{pf:combined-rn}%
Write $\tau$ for $\tau_k$.
The computation in the proof of Theorem~\ref{thm:branch-correction} gives $\E_0[\widehat E_k\mid\F_\tau]\le\bar E^{(k)}_\tau$.
The factor $M_\tau$ is $\F_\tau$-measurable and positive almost surely, so $\E_0[\widehat E_k/M_\tau]\le\E_0[\bar E^{(k)}_\tau/M_\tau]$.
The mixture $\bar E^{(k)}$ is a nonnegative supermartingale with $\bar E^{(k)}_0\le1$, so the num\'eraire bound $\E[N_\tau/M_\tau]\le1$ of Theorem~\ref{thm:main}(ii)~\cite[Proposition~1.12]{kardaras2015stochastic} bounds the right side by $1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:declared-report}]\leavevmode\label{pf:declared-report}%
Fix $t$.
Given $\F_{t-1}\vee\sigma(X_t)$ the branch $\hat a_t$ has law $q_t$.
Every $e_t(a)$ and $\pi_t(a)$ is measurable for that $\sigma$-field, so
\[
\E_0\Big[e_t(\hat a_t)\,\frac{\pi_t(\hat a_t)}{q_t(\hat a_t)}\,\Big|\,\F_{t-1}\vee\sigma(X_t)\Big]=\sum_{a:\,q_t(a)>0}\pi_t(a)\,e_t(a)\le\sum_{a\in\Lib}\pi_t(a)\,e_t(a)
\]
because every $e_t(a)$ is nonnegative.
Conditioning on $\F_{t-1}$ and using $\E_0[e_t(a)\mid\F_{t-1}]\le1$ gives $\E_0[\widehat W_t\mid\F_{t-1}]\le\widehat W_{t-1}$, with equality when every $e_t(a)$ has conditional mean one and $q_t(a)>0$ for every $a$.
So $\widehat W$ is a nonnegative supermartingale with $\widehat W_0=1$.
It is a martingale when every $e_t(a)$ has conditional mean one and every $q_t$ has full support.
On $\{\tau=t\}$ the diagonal $\alpha_t(t)$ is positive almost surely (Lemma~\ref{lem:positivity}).
Since $\widehat W_t$, $\kappa_t$ and $\alpha_t(t)$ are $\F_t$-measurable, conditioning each term on $\F_t$ gives
\[
\E_0\Big[\widehat W_\tau\,\frac{\kappa_\tau}{\alpha_\tau(\tau)}\Big]=\sum_{t\le T}\E_0\big[\widehat W_t\,\kappa_t\,\ind\{\alpha_t(t)>0\}\big]\le\sum_{t\le T}\E_0\big[\widehat W_t\,\kappa_t\big]
\]
Write $\bar\kappa_t:=\sum_{t\le s\le T}\kappa_s=1-\sum_{s<t}\kappa_s$ for the declared mass not yet spent, which lies in $[0,1]$, is $\F_{t-1}$-measurable and has $\bar\kappa_1=1$.
Summation by parts gives
\[
\sum_{t\le T}\kappa_t\,\widehat W_t=\widehat W_1+\sum_{t=2}^{T}\bar\kappa_t\,\big(\widehat W_t-\widehat W_{t-1}\big)
\]
Each term has $\E_0[\bar\kappa_t(\widehat W_t-\widehat W_{t-1})]=\E_0\big[\bar\kappa_t\,(\E_0[\widehat W_t\mid\F_{t-1}]-\widehat W_{t-1})\big]\le0$, and $\E_0[\widehat W_1]\le\widehat W_0=1$, which proves~\eqref{eq:declared-report}.
Since $\widehat W_\tau\kappa_\tau\le\sum_{t\le T}\kappa_t\widehat W_t$ on every path, the same bound gives $\E_0[\widehat W_\tau\kappa_\tau]\le1$.
When every $e_t(a)$ has conditional mean one and every $q_t$ has full support, $\widehat W$ is a martingale, so every term vanishes and $\E_0[\widehat W_1]=1$; if also $\alpha_t(t)>0$ whenever $\kappa_t>0$, the first inequality is an equality, and so is~\eqref{eq:declared-report}.
\end{proof}

\subsection{The ledger, the nearest rules and the recoupling}

\begin{proof}[Proof of Theorem~\ref{thm:ledger} and Proposition~\ref{prop:ledger-divergences}]\leavevmode\label{pf:ledger}\label{pf:ledger-divergences}%
By Lemma~\ref{lem:positivity} every ratio below is almost surely positive and finite on $\{\tau = \theta\}$.
Pointwise at $\theta = \tau$,
\[
  \log\frac{\alpha_T(\tau)}{\alpha_0(\tau)}
  = \log\frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}
  + \log\frac{\alpha_\tau(\tau)}{\Clk_\tau - \Clk_{\tau-1}}
  + \log\frac{\Clk_\tau - \Clk_{\tau-1}}{\alpha_0(\tau)}
  = \log\frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}
  + \log M_\tau
  + \log\frac{\Clk_\tau - \Clk_{\tau-1}}{\alpha_0(\tau)}
\]
the second equality by the diagonal identity of Proposition~\ref{prop:factorization}(iii).
Taking expectations gives \eqref{eq:ledger}, with each term finite on a finite path space by Lemma~\ref{lem:positivity}.

Parts (i) and (iii) compare $R = \alpha^\diamond \cdot \PP$ with a finite measure $w \cdot \PP$ on $\cO$.
Here $\alpha^\diamond_t:=\alpha_t(t)$, and for an adapted weight $w\ge0$ the measure $w\cdot\PP$ gives each set $G\times\{t\}$ with $G\in\cF_t$ the mass $\E[\ind_G w_t]$.
On an atom $G \times \{t\}$ of $\cO$ of positive $R$-mass with $w_t > 0$ on $G$, the density is $\dd R/\dd(w \cdot \PP) = \alpha_t(t)/w_t$, finite and positive by Lemma~\ref{lem:positivity}.
For (i), the weight $w = \Delta \Clk$ is positive on every atom of positive $R$-mass, the diagonal identity turns the density into $M_t$, and so $\KL(R\,\|\,\widehat\PP) = \E[\log M_\tau]$; the mass $|\widehat\PP| = \E[\sum_t \Delta \Clk_t] = \E[\Clk_T]$ is at most one and gives the floor.
The weight $w = \alpha_0$ gives the density $\alpha_t(t)/\alpha_0(t)$ in the same way, which is the second identity in \eqref{eq:chain}.
For (iii), the weight $w = M \alpha_0 \ind\{\Delta \Clk > 0\}$ is positive on every atom of positive $R$-mass, where $M_t > 0$, $\Delta \Clk_t > 0$ and $\alpha_0(t) = \PP(\tau = t) > 0$, and the density is $\alpha_t(t)/(M_t\alpha_0(t)) = \Delta \Clk_t/\alpha_0(t)$, so $\KL(R\,\|\,\lambda)$ is the clock alignment.
Its mass is $|\lambda| = \sum_\theta \alpha_0(\theta)\, \E[M_\theta \ind\{\Delta \Clk_\theta > 0\}] \le \sum_\theta \alpha_0(\theta)\, \E[M_\theta] = 1$, the second part of \eqref{eq:invM}, so the alignment is at least $\log(1/|\lambda|) \ge 0$.
It vanishes exactly when $|\lambda| = 1$ and $R = \lambda$, that is, when $\Delta \Clk_\tau = \alpha_0(\tau)$ almost surely.

For (ii), $\mu_{\mathrm{rev}}$ has total mass $\sum_\theta \E[\alpha_\theta(\theta)] = \sum_\theta \PP(\tau = \theta) = 1$.
For $G \in \cF_\theta$ the tower property gives $\mu_P(G \times \{\theta\}) = \E[\ind_G\, \alpha_T(\theta)] = \E[\ind_G\, \alpha_\theta(\theta)] = \mu_{\mathrm{rev}}(G \times \{\theta\})$, so the two laws agree on $\cO$.
The same identity on the $\cF_\theta$-measurable event $\{\alpha_\theta(\theta) = 0\}$ gives $\alpha_T(\theta) = 0$ almost surely there, so $\mu_P \ll \mu_{\mathrm{rev}}$ with density $\alpha_T(\theta)/\alpha_\theta(\theta)$ on the slice $\{\theta\}$, and $\KL(\mu_P\,\|\,\mu_{\mathrm{rev}}) = \E[\log(\alpha_T(\tau)/\alpha_\tau(\tau))]$.
The divergence vanishes exactly when $\mu_P = \mu_{\mathrm{rev}}$, that is, when $\alpha_T(\theta) = \alpha_\theta(\theta)$ almost surely for every $\theta$.

For the theorem, relative entropies between a probability measure and a measure of mass at most one are nonnegative.
The debt vanishes exactly at pseudo-stopping times by Proposition~\ref{prop:debt-divergence}.
Since $\alpha_T(\theta)=P(\tau=\theta\mid\cF_\infty)$ at this horizon, the condition of~(ii) says that every weight $\rho_\theta$ of Theorem~\ref{thm:conditional} is one, and the times with this property are the randomized stopping times.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:revision-bridge}]\leavevmode\label{pf:revision-bridge}%
For $G \in \cF_T$ the definition of $\mu_{\mathrm{rev}}$ in Proposition~\ref{prop:ledger-divergences}(ii) gives
\[
  \mu_{\mathrm{rev}}(G \times \{1,\dots,T\})
  \;=\; \sum_{\theta \le T} \E[\ind_G\, \alpha_\theta(\theta)]
  \;=\; \E[\ind_G\, \Aix]
\]
which is the first claim, since $\tau\le T$ makes $\alpha_\theta(\theta)=0$ for $\theta>T$ and so $\Aix=\sum_{\theta\le T}\alpha_\theta(\theta)$.
On a finite path space $\alpha_\theta(\theta) = \E[\alpha_T(\theta) \mid \cF_\theta]$ averages $\alpha_T(\theta)$ over an atom of $\cF_\theta$ of positive mass, so $\alpha_\theta(\theta) > 0$ wherever $\alpha_T(\theta) > 0$.
Every path has some $\theta$ with $\alpha_T(\theta) > 0$, since $\sum_{\theta \le T} \alpha_T(\theta) = 1$.
Hence $\Aix > 0$ on every path, and every logarithm below is finite.
Split the logarithm in the revision as
\[
  \log\frac{\alpha_T(\tau)}{\alpha_\tau(\tau)}
  \;=\; \log\frac{\Aix\,\alpha_T(\tau)}{\alpha_\tau(\tau)} \;-\; \log \Aix
\]
Since $\Aix$ is $\cF_T$-measurable, the tower property gives
\[
  \E\!\left[\log\frac{\Aix\,\alpha_T(\tau)}{\alpha_\tau(\tau)}\right]
  \;=\; \E\!\left[\sum_{\theta \le T} \alpha_T(\theta)\, \log\frac{\alpha_T(\theta)}{\alpha_\theta(\theta)/\Aix}\right]
\]
with each summand read as $0$ where $\alpha_T(\theta) = 0$.
On each path, $(\alpha_T(\theta))_{\theta \le T}$ and $(\alpha_\theta(\theta)/\Aix)_{\theta \le T}$ are probability vectors, the first absolutely continuous with respect to the second.
The inner sum is therefore a relative entropy, so it is nonnegative.
Hence the revision is at least $-\E[\log \Aix]$.
Since $\E[\Aix] = \sum_{\theta \le T} \PP(\tau = \theta) = 1$, Jensen's inequality gives $-\E[\log \Aix] \ge -\log \E[\Aix] = 0$.
Equality holds if and only if $\Aix$ is almost surely constant, that is, if and only if $\Aix = 1$ almost surely.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ladder}]\leavevmode\label{pf:ladder}%
(i) By Theorem~\ref{thm:pseudo-char} applied to each recoupling, $\cPS$ is the set of recouplings with predictable tails.
On a finite path space these are given by a fixed path marginal together with, for each $t$ and each atom $G$ of $\cF_t$ with parent atom $G'$ of $\cF_{t-1}$, the equality $\mu_Q(\tau \ge t,\, G)/\PP(G) = \mu_Q(\tau \ge t,\, G')/\PP(G')$.
These constraints are affine in $\mu_Q$ once the path marginal is fixed, so $\cPS$ is a compact convex polytope.
Let $Q$ have a kernel $\kappa$ with $\kappa(\theta)$ $\cF_\theta$-measurable for every $\theta$.
Then $\alpha^Q_t(t) = \E[\kappa(t) \mid \cF_t] = \kappa(t)$, so $\Aix^Q = \sum_{t \le T} \kappa(t) = 1$, and $Q \in \cPS$ by Theorem~\ref{thm:pseudo-char}.
The independent recoupling has the constant kernel $\alpha_0$, so it lies in $\cS$, and $\cPS$ is nonempty.
Relative entropy is lower semicontinuous in its second argument on the finite-dimensional simplex, so the minimum in \eqref{eq:distance} is attained.

(ii) Fix $Q \in \cPS$ with $\mu_P \ll \mu_Q$ and let $L := \dd\mu_P/\dd\mu_Q$.
The factor $M$ is a nonnegative $\cF$-martingale under $\PP$ with $M_0 = 1$ by Proposition~\ref{prop:factorization}(iv), and $\Aix^Q = 1$ by Theorem~\ref{thm:pseudo-char}.
So \eqref{eq:recoupling-index} gives $\E_{\mu_Q}[M_\tau] = \E[M_T\, \Aix^Q] = \E[M_T] = 1$: the measure $M_\tau \cdot \mu_Q$ is a probability law.
By Lemma~\ref{lem:positivity}, $M_\tau > 0$ $\mu_P$-almost surely, so $\mu_P \ll M_\tau \cdot \mu_Q$ with density $L/M_\tau$, and
\[
  \KL(\mu_P \,\|\, M_\tau \cdot \mu_Q)
  = \E_{\mu_P}[\log L] - \E_{\mu_P}[\log M_\tau]
  = \KL(\mu_P \,\|\, \mu_Q) - \E[\log M_\tau]
\]
which is \eqref{eq:sandwich-identity}.

(iii) The kernel $\kappa^{\Clk}$ is adapted, so $Q^{\Clk} \in \cS$.
On $\{\tau = \theta\}$, Lemma~\ref{lem:positivity} gives $\Delta \Clk_\theta > 0$ and $\alpha_\theta(\theta) > 0$.
At $\theta = T$ the tail there is $\widetilde S_T = \alpha_T(T) > 0$, so $H_T = 1$ and $\Delta \Clk_T = 1 - \Clk_{T-1}$.
Hence $\kappa^{\Clk}(\tau) = \Delta \Clk_\tau$ $\mu_P$-almost surely, and $\mu_P \ll \mu_{Q^{\Clk}}$.
The diagonal identity of Proposition~\ref{prop:factorization}(iii) gives the density
\[
  E^{\Clk}(\cdot, \theta) \;=\; \frac{\alpha_T(\theta)}{\Delta \Clk_\theta} \;=\; \frac{M_\theta\, \alpha_T(\theta)}{\alpha_\theta(\theta)}
\]
on the slice $\{\theta\}$ of the support of $\mu_P$.
So $\KL(\mu_P \,\|\, \mu_{Q^{\Clk}}) = \E_{\mu_P}[\log E^{\Clk}] = \E[\log M_\tau] + \E[\log(\alpha_T(\tau)/\alpha_\tau(\tau))]$.
Now let $Q \in \cS$ have the kernel $\kappa$.
In the slice $\{\theta\}$ the support of $\mu_P$ is $\{\alpha_T(\theta) > 0\}$, on which $\alpha_\theta(\theta) > 0$ by Lemma~\ref{lem:positivity}.
So $E^{\Clk}(\cdot,\theta) = M_\theta\, \alpha_T(\theta)\, \ind\{\alpha_\theta(\theta) > 0\}/\alpha_\theta(\theta)$ everywhere.
The tower property, the $\cF_\theta$-measurability of $\kappa(\theta)$ and the martingale property of $M$ give
\[
  \E_{\mu_Q}[E^{\Clk}]
  \;=\; \sum_{\theta \le T} \E\big[\kappa(\theta)\, M_\theta\, \ind\{\alpha_\theta(\theta) > 0\}\big]
  \;\le\; \sum_{\theta \le T} \E[\kappa(\theta)\, M_\theta]
  \;=\; \sum_{\theta \le T} \E[\kappa(\theta)\, M_T]
  \;=\; \E[M_T]
  \;=\; 1
\]
If $\mu_P \ll \mu_Q$, Jensen's inequality and the vanishing of $E^{\Clk}$ off the support of $\mu_P$ give
\[
  \KL(\mu_P \,\|\, \mu_Q) - \E_{\mu_P}[\log E^{\Clk}]
  \;=\; -\E_{\mu_P}\!\left[\log \Big(E^{\Clk}\, \frac{\dd\mu_Q}{\dd\mu_P}\Big)\right]
  \;\ge\; -\log \E_{\mu_Q}[E^{\Clk}]
  \;\ge\; 0
\]
and otherwise $\KL(\mu_P \,\|\, \mu_Q) = \infty$.
So the minimum over $\cS$ is attained at $Q^{\Clk}$, which is \eqref{eq:third-rung}.

(iv) A recoupling $Q \in \cPS$ with $\mu_P \not\ll \mu_Q$ has infinite divergence, so minimizing \eqref{eq:sandwich-identity} over $\cPS$ gives the first inequality.
The second follows from $\cS \subseteq \cPS$ and (iii).
By \eqref{eq:ledger} the third term of \eqref{eq:ladder} is $I(\tau;\cF_T)$ less the clock alignment, which is nonnegative by Theorem~\ref{thm:ledger}(iii) and vanishes exactly when $\Delta \Clk_\tau = \alpha_0(\tau)$ almost surely.
For the equality case of the first inequality, $M \equiv 1$ makes the tails of the model predictable by Theorem~\ref{thm:pseudo-char}, so $\mu_P \in \cPS$ and $\mathcal{D}(\tau) = 0 = \E[\log M_\tau]$.
Conversely, equality forces $\KL(\mu_P \,\|\, M_\tau \cdot \mu_{Q^\circ}) = 0$ at a minimizer $Q^\circ$, so $\mu_P = M_\tau \cdot \mu_{Q^\circ}$.
Wherever $M_\theta(\omega) > 0$ this reads $\mu_{Q^\circ}(\omega,\theta) = \mu_P(\omega,\theta)/M_\theta(\omega)$.
Suppose $M_s = 1$ for every $s < t$, which holds at $t = 2$ because $M_1 = \widetilde S_1 = 1$.
On an atom $X$ of $\cF_t$ the path law of $\mu_{Q^\circ}$ is $\PP$, so $\mu_{Q^\circ}(\tau < t \mid \cF_t) = \sum_{\theta < t} \alpha_t(\theta)/M_\theta = 1 - \widetilde S_t$ there.
The tails of $Q^\circ \in \cPS$ are predictable, so $1 - \widetilde S_t$ is $\cF_{t-1}$-measurable, hence $\widetilde S_t = \E[\widetilde S_t \mid \cF_{t-1}] = \PP(\tau \ge t \mid \cF_{t-1})$ and $M_t = M_{t-1} = 1$, the $t$-th term of the product $M$ being read as $1$ where $\widetilde S_t = 0$.
Induction on $t$ gives $M \equiv 1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:grow}]\leavevmode\label{pf:grow}%
For $Q \in \cPS$ and $\varepsilon \in (0,1]$, convexity gives $Q_\varepsilon := (1-\varepsilon) Q^\circ + \varepsilon Q \in \cPS$. By optimality of $Q^\circ$, $\phi(\varepsilon) := \KL(\mu_P \| \mu_{Q_\varepsilon})$ is minimal at $\varepsilon = 0$.
On a finite space $\phi$ is differentiable from the right at $0$ with $\phi'(0+) = \E_{\mu_P}\big[(\dd\mu_{Q^\circ} - \dd\mu_Q)/\dd\mu_{Q^\circ}\big] \ge 0$,
so $\E_{\mu_P}[\dd\mu_Q / \dd\mu_{Q^\circ}] \le 1$.
The left side equals $\E_{\mu_Q}[\dd\mu_P/\dd\mu_{Q^\circ}\,] = \E_{\mu_Q}[E^\circ]$ by direct summation over the finite support.
At $Q = Q^\circ$ the left side is $\E_{\mu_P}[1] = 1$, so the bound is attained there.
By definition, $\E_{\mu_P}[\log E^\circ] = \KL(\mu_P\|\mu_{Q^\circ}) = \mathcal{D}(\tau)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recouple}]\leavevmode\label{pf:recouple}%
(i) $\alpha^{Q^*}_t(\theta) = \E[\alpha_0(\theta) \mid \cF_t] = \alpha_0(\theta)$; the survival pair of~\eqref{eq:coords} built from a frozen field is deterministic, so $M^{Q^*} \equiv 1$, and every ratio in \eqref{eq:ledger} evaluated under $Q^*$ is $1$, so every term vanishes.
For domination, $\mu_{Q^*}(G \times \{\theta\}) = \PP(G)\,\alpha_0(\theta) = 0$ forces $\PP(G) = 0$ or $\PP(\tau=\theta) = 0$, and in either case $\mu_P(G \times \{\theta\}) = \E[\ind_G \alpha_T(\theta)] = 0$.
The density is $\dd\mu_P/\dd\mu_{Q^*} = \alpha_T(\theta)/\alpha_0(\theta)$ on $\{\alpha_0(\theta) > 0\}$, so $\KL(\mu_P\|\mu_{Q^*}) = \E[\log(\alpha_T(\tau)/\alpha_0(\tau))] = I(\tau;\cF_T)$.
(ii) $\mu_{Q^*} \ll \mu_P$ requires $\mu_P(G \times \{\theta\}) = \E[\ind_G \alpha_T(\theta)] = 0 \Rightarrow \PP(G)\alpha_0(\theta) = 0$; taking $G = \{\alpha_T(\theta) = 0\}$ gives the necessity of $\PP(\alpha_T(\theta)=0) = 0$ whenever $\alpha_0(\theta) > 0$, while sufficiency is direct.
For the mass identity,
\[
  \E\Big[\frac{\alpha_0(\tau)}{\alpha_T(\tau)}\Big]
  = \sum_\theta \alpha_0(\theta)\, \E\Big[\frac{\E[\ind\{\tau=\theta\}\mid\cF_T]}{\alpha_T(\theta)}\Big]
  = \sum_\theta \alpha_0(\theta)\, \E\big[\ind\{\alpha_T(\theta) > 0\}\big]
\]
which is $1$ exactly under the stated positivity.
When it is $1$, $Z = \alpha_0(\tau)/\alpha_T(\tau)$ is a probability density, and for $G \in \cF_T$,
$\E[Z \ind_G] = \sum_\theta \alpha_0(\theta) \E[\ind_G \ind\{\alpha_T(\theta)>0\}] = \PP(G)$,
so $Z \cdot \PP = \PP$ on $\cF_T$; by the same computation the field under $Z\cdot\PP$ is frozen, $\alpha^{Z\PP}_t(\theta) = \E[Z\ind\{\tau=\theta\}\mid\cF_t]/\E[Z\mid\cF_t] = \alpha_0(\theta)$ for $t\le T$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:directed-split}]\leavevmode\label{pf:directed-split}%
Each summand in \eqref{eq:directed} is the mean of the logarithm of a ratio of two conditional probabilities of realized values.
Fix $\theta$ and work on $\{\tau = \theta\}$.
By Lemma~\ref{lem:positivity}, $\alpha_s(\theta) > 0$ there for every $s$, so $\widetilde S_s \ge \alpha_s(\theta) > 0$ and $\PP(\tau \ge s \mid \cF_{s-1}) \ge \alpha_{s-1}(\theta) > 0$ for $s \le \theta$.
Every ratio below is therefore positive and finite.

(i) For $t > \theta$ the history $\chi^{t-1}$ ends in $1$.
Then $\chi_t = 1$ with conditional probability $1$ given $\chi^{t-1}$, with or without $\cF_t$, so the $t$-th ratio is $1$.
For $t \le \theta$ the history $\chi^{t-1} = 0$ is the event $\{\tau \ge t\}$, on which $\{\chi_t = 1\} = \{\tau = t\}$.
Given $\cF_t$ as well, the realized value of $\chi_t$ has the conditional probability $H_t = \alpha_t(t)/\widetilde S_t$ if $t = \theta$ and $1 - H_t = S_t/\widetilde S_t$ if $t < \theta$.
Given $\chi^{t-1}$ alone, its probability is $H^0_t := \alpha_0(t)/\PP(\tau \ge t)$ or $1 - H^0_t$ in the same two cases.
By \eqref{eq:coords}, $1 - \Clk_t = \prod_{s \le t}(1 - H_s)$.
The same product for the hazard $H^0$ of the law of the time is $\PP(\tau > t)$.
The logarithms of the ratios therefore sum over $t$ to
\[
  \log \frac{H_\theta \prod_{t < \theta}(1 - H_t)}{H^0_\theta \prod_{t < \theta}(1 - H^0_t)}
  \;=\; \log \frac{\Delta \Clk_\theta}{\alpha_0(\theta)}
\]
Taking expectations gives (i).

(ii) For $t \le \theta$ the history $\chi^{t-1}$ is the event $\{\tau \ge t\}$.
By Bayes' rule, conditioning the realized atom of $\cF_t$ on that event as well as on $\cF_{t-1}$ multiplies its conditional probability by
\[
  \frac{\PP(\tau \ge t \mid \cF_t)}{\PP(\tau \ge t \mid \cF_{t-1})}
  \;=\; \frac{\widetilde S_t}{\PP(\tau \ge t \mid \cF_{t-1})}
  \;=\; \frac{M_t}{M_{t-1}}
\]
the last ratio being the $t$-th term of the product $M$ in \eqref{eq:coords}.
For $t > \theta$ the history is the event $\{\tau = \theta\}$, so the same rule gives the multiplier $\alpha_t(\theta)/\alpha_{t-1}(\theta)$.
Taking expectations gives the identity at each $t$.
Summed over $t \le \theta$ the logarithms telescope to $\log M_\theta$, since $M_0 = 1$, and summed over $t > \theta$ to $\log(\alpha_T(\theta)/\alpha_\theta(\theta))$.
The expectation of the sum is therefore $\E[\log M_\tau] + \E[\log(\alpha_T(\tau)/\alpha_\tau(\tau))]$, the minimum over $\cS$ by \eqref{eq:third-rung}.

(iii) By (i), (ii) and \eqref{eq:ledger}, the sum is $I(\tau; \cF_T)$.

(iv) Let $\kappa^\beta$ be a version and work on $\{\tau = \theta\}$.
For $t \le \theta$ with $t < T$, $\widetilde S_t > 0$ there, so $\beta_t = H_t$.
Hence $\kappa^\beta(\theta) = H_\theta \prod_{t < \theta}(1 - H_t) = \Delta \Clk_\theta = \kappa^{\Clk}(\theta)$ if $\theta < T$, and $\kappa^\beta(T) = \prod_{t < T}(1 - H_t) = 1 - \Clk_{T-1} = \kappa^{\Clk}(T)$.
So $\kappa^\beta(\tau) = \kappa^{\Clk}(\tau)$ almost surely.
Each $\kappa^\beta(\theta)$ is $\cF_\theta$-measurable and $\sum_{\theta \le T} \kappa^\beta(\theta) = 1$, so $\PP \otimes \kappa^\beta \in \cS$.
By the proof of Theorem~\ref{thm:ladder}(iii), $\kappa^{\Clk}(\tau) = \Delta \Clk_\tau > 0$ almost surely.
Hence $\mu_P \ll \PP \otimes \kappa^\beta$ with the density $E^{\Clk}$, so $\KL(\mu_P \,\|\, \PP \otimes \kappa^\beta) = \KL(\mu_P \,\|\, \mu_{Q^{\Clk}})$, the minimum in \eqref{eq:third-rung}.

For the uniqueness, Proposition~\ref{prop:factorization}(i) gives $\widetilde S_t = M_t(1 - \Clk_{t-1})$, so $\{\widetilde S_t = 0\} \cap \{\Clk_{t-1} < 1\} = \{M_t = 0\} \cap \{\Clk_{t-1} < 1\}$.
Suppose that $M_t > 0$ almost surely on $\{\Clk_{t-1} < 1\}$ for every $t < T$, so that $\Clk_{t-1} = 1$ almost surely on $\{\widetilde S_t = 0\}$.
Induction on $t$ gives $\prod_{s \le t}(1 - \beta_s) = 1 - \Clk_t$ for every $t < T$.
Where $\widetilde S_t > 0$ the inductive step uses $\beta_t = H_t$.
Where $\widetilde S_t = 0$ both sides vanish, since $\Clk_{t-1} = 1$ there and the clock is nondecreasing and at most $1$.
Hence $\kappa^\beta(\theta) = \beta_\theta(1 - \Clk_{\theta-1}) = \Delta \Clk_\theta$ for $\theta < T$, both sides vanishing where $\widetilde S_\theta = 0$.
Also $\kappa^\beta(T) = 1 - \Clk_{T-1}$, so $\kappa^\beta = \kappa^{\Clk}$.
Conversely, suppose that $G := \{M_t = 0,\ \Clk_{t-1} < 1\}$ has positive probability for some $t < T$.
The event $G$ lies in $\cF_t$ and inside $\{\widetilde S_t = 0\}$, where $H_t = 0$ by the convention $0/0 := 0$.
The version with $\beta_t := 1$ on $G$ and $\beta = H$ elsewhere has $\kappa^\beta(t) = 1 - \Clk_{t-1} > 0 = \Delta \Clk_t = \kappa^{\Clk}(t)$ on $G$.
\end{proof}

\subsection{The post-streak selection}

\begin{proof}[Proof of Corollary~\ref{cor:hot-hand-covariance}]\leavevmode\label{pf:hot-hand-covariance}%
Write $\zeta_t$, a product of the $k$ flips before $t$, for the indicator that $t$ is a streak position.
Given all flips, the selector picks each streak position with probability $J^{-1}$, read as zero at $J=0$, so $\alpha_t(t)=\zeta_t\,\E[J^{-1}\mid\cF_t]$ for $k<t\le n$, and $\alpha_t(t)=0$ for every other $t$.
Put $V_t=X_t$ for $t\le n$ and $V_t=p$ for $t>n$, so that Proposition~\ref{prop:report-covariance} applies with $v=p$.
Its parts~(ii) and~(iii) give
\[
  \Cov\big(X_t,\alpha_t(t)\big)=p(1-p)\,\E\Big[\zeta_t\,\big(\E[J^{-1}\mid\cF_{t-1},X_t=1]-\E[J^{-1}\mid\cF_{t-1},X_t=0]\big)\Big]
\]
At $t=n$ the count $J$ is $\cF_{n-1}$-measurable, so the term is zero.
Let $k+1\le t\le n-1$ and $\zeta_t=1$, and fix the flips after $t$.
Every indicator $\zeta_s$ is a product of flips, so it is nondecreasing in $X_t$, and $\zeta_{t+1}=X_t$ because the $k-1$ flips before $t$ are hits.
So $J$ is larger after a hit at $t$ than after a miss, by at least one, and $J^{-1}$ is strictly smaller.
Averaging over the later flips, the difference in the bracket is negative on $\{\zeta_t=1\}$, which has probability $p^k>0$.

At $n=k+2$ the one term is that of $t=k+1$, where $J=2$ after a hit and $J=1$ after a miss, so it is $p(1-p)\,p^k\,(\tfrac12-1)$.
A streak position exists when flips $2$ to $k$ are hits and flip $1$ or flip $k+1$ is one, with probability $p^{k-1}\big(1-(1-p)^2\big)=p^k(2-p)$.
The quotient is $-\frac{p(1-p)}{2(2-p)}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:hot-hand-boundary}]\leavevmode\label{pf:hot-hand-boundary}%
Write $\zeta_t$ for the indicator that $t$ is a streak position, that is, that its window $X_{t-k},\dots,X_{t-1}$ consists of hits, so that $J=\sum_{t\le n}\zeta_t$ and $J_{<t}=\sum_{s<t}\zeta_s$.
Each $\zeta_s$ is a function of $X_{s-k},\dots,X_{s-1}$, so $J_{<t}$ is $\cF_{t-1}$-measurable and $J$ is $\cF_{n-1}$-measurable.
Given $\cF_n$, the selector picks each streak position with probability $J^{-1}$, so $P(\tau=s\mid\cF_n)=\zeta_s\,J^{-1}$.

\emph{(i)} For $s<t$, the $\cF_{t-1}$-measurability of $\zeta_s$ and the tower property give $P(\tau=s\mid\cF_t)=\zeta_s\,\E[J^{-1}\mid\cF_t]$ and $P(\tau=s\mid\cF_{t-1})=\zeta_s\,\E[J^{-1}\mid\cF_{t-1}]$.
Summing over $s<t$ and subtracting from one gives the two survival formulas, which~\eqref{eq:coords} turns into the product.

The terms of the product $M$ at $s\le k+1$ and at $s\ge n$ equal one for every $n\ge k+1$.
No streak position precedes $k+1$, so for $s\le k+1$ the count $J_{<s}$ is zero and the $s$-th term has numerator and denominator one.
For $s\ge n$ the count $J$ is $\cF_{s-1}$-measurable, so $\E[J^{-1}\mid\cF_s]=\E[J^{-1}\mid\cF_{s-1}]=J^{-1}$.
The $s$-th term then has equal numerator and denominator, so it is one, under the convention of~\eqref{eq:coords} where both are zero.
Hence $M_t=1$ for $t\le k+1$ and $M_t=M_{n-1}$ for $t\ge n-1$.

\emph{(ii)} For $n\le k+2$ every $s\ge 1$ satisfies $s\le k+1$ or $s\ge n$, so every term is one and $M\equiv 1$.
The count $J$ is then $\cF_{k+1}$-measurable, so $P(\tau=s\mid\cF_n)=\zeta_s\,J^{-1}$ is $\cF_s$-measurable for every $s\ge1$.

\emph{(iii)} The event $\mathcal{H}$ lies in $\cF_{k+1}$ and inside $\{J\ge 1\}$, since $k+1$ is a streak position on $\mathcal{H}$.
Given $\cF_{k+1}$ on $\mathcal{H}$, the flips $X_{k+2},\dots,X_n$ are therefore i.i.d.\ fair under $P$, as under the unconditional law.
On $\mathcal{H}$ the only streak position before $k+2$ is $k+1$, so $J_{<k+2}=1$ and part~(i) gives $P(\tau\ge k+2\mid\cF_{k+2})=1-\E[J^{-1}\mid\cF_{k+2}]=v_{X_{k+2}}$ there.
Fix the flips $X_{k+3},\dots,X_n$, and write $J^{(x)}$ for the count on $\mathcal{H}\cap\{X_{k+2}=x\}$.
Each $\zeta_t$ is a product of flips, hence nondecreasing in $X_{k+2}$.
On $\mathcal{H}$ every flip of the window $X_3,\dots,X_{k+2}$ of the position $k+3\le n$ other than $X_{k+2}$ is a hit, so $\zeta_{k+3}=X_{k+2}$.
Hence $J^{(1)}\ge J^{(0)}+1$ for every choice of the later flips.
Averaging the strict inequality $1/J^{(1)}<1/J^{(0)}$ over those flips gives $v_0<v_1$.
By the tower property $P(\tau\ge k+2\mid\cF_{k+1})=\tfrac12(v_0+v_1)$ on $\mathcal{H}$, which is positive because $v_1>v_0\ge 0$.
Since $M_{k+1}=1$, \eqref{eq:coords} gives $M_{k+2}=2v_{X_{k+2}}/(v_0+v_1)\neq 1$ on $\mathcal{H}$, above one after a hit and below one after a miss.
Both cases have positive probability, so $M\not\equiv 1$.
At $n=k+3$ the windows of $k+1$ and $k+2$ lie inside $X_1,\dots,X_{k+1}$, so the count on $\mathcal{H}$ is $J=2+X_{k+2}$ whatever the value of $X_{k+3}$.
Hence $v_1=1-\tfrac13=\tfrac23$, $v_0=1-\tfrac12=\tfrac12$ and $M_{k+2}\in\{\tfrac87,\tfrac67\}$.

\emph{(iv)} At $n=k+3$ the $(k+2)$-th term of the product $M$ is the only term that can differ from one, so $M_t=1$ for $t\le k+1$ and $M_t=M_{k+2}$ for $t\ge k+2$.
Off $\{X_1=\cdots=X_k=1\}$ that term is one, because $J_{<k+2}=\zeta_{k+1}=0$ there.
On $\{X_1=\cdots=X_k=1\}$ with $k\ge 2$, the windows of $k+2$ and $k+3$ give $\zeta_{k+2}=X_{k+1}$ and $\zeta_{k+3}=X_{k+1}X_{k+2}$, so $J=1+X_{k+1}(1+X_{k+2})$.
If moreover $X_{k+1}=0$, then $J=1$, so the numerator and the denominator of the $(k+2)$-th term are both zero and the term is one.
The $(k+2)$-th term therefore differs from one only on $\mathcal{H}$, where part~(iii) gives $M_{k+2}\in\{\tfrac87,\tfrac67\}$; hence $\max_t|M_t-1|=\tfrac17$ on $\mathcal{H}$ and $M_t=1$ for every $t$ off $\mathcal{H}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:hot-hand-rate}]\leavevmode\label{pf:hot-hand-rate}%
Write $\zeta_t$ for the indicator that $t$ is a streak position.
Then $J=\sum_{t\le n}\zeta_t$ counts the streak positions, and on $\{J\ge 1\}$ the share is $\hat p_k=J^{-1}\sum_{t\le n}\zeta_tX_t$.

\emph{(i)} Given $X_1,\dots,X_n$ on $\{J\ge 1\}$, the selector picks each streak position with probability $J^{-1}$, so $P(X_\tau=1\mid X_1,\dots,X_n)=J^{-1}\sum_{t\le n}\zeta_tX_t=\hat p_k$ there.
The event $\{J\ge 1\}$ is determined by the flips, so averaging over it gives~(i).

\emph{(ii)} Put $R_0=0$ and $R_t=X_t\min(R_{t-1}+1,k)$ for $t\ge 1$.
By induction on $t$, $R_t$ is the number of consecutive hits ending at flip $t$, capped at $k$.
Hence $\zeta_t=\ind\{R_{t-1}=k\}$ for every $t\le n$: for $t\ge k+1$ both say that $X_{t-k}=\cdots=X_{t-1}=1$, and for $t\le k$ both are zero.
The state $Z_t:=\bigl(R_t,\sum_{s\le t}\zeta_s,\sum_{s\le t}\zeta_sX_s\bigr)$ therefore starts at $Z_0=(0,0,0)$.
Computed from $Z_{t-1}$, the state $Z_t$ is the first of the two states displayed in~(ii) when $X_t=0$ and the second when $X_t=1$.
Since $Z_{t-1}$ is a function of $X_1,\dots,X_{t-1}$, the flip $X_t$ is fair and independent of it, so the law of $Z_t$ arises from the law of $Z_{t-1}$ by the rule of~(ii).
By induction from $t=0$, $\nu_t$ is the law of $Z_t$ for every $t\le n$, which is the stated reading of $\nu_t$.
At $t=n$ the last two coordinates of $Z_n$ are $J$ and $J\hat p_k$, so the numerator of the formula for $\E[\hat p_k]$ in~(ii) is $\E[\hat p_k\ind\{J\ge 1\}]$ and the denominator is $P(J\ge 1)$, which is positive because the sequence of $n$ hits has a streak position.

\emph{(iii)} Let $k=1$, so that $J=\sum_{t<n}X_t$ and $J\hat p_1=\sum_{t<n}X_tX_{t+1}$, and let $S=\sum_{t\le n}X_t$ count the hits.
Given $S$ and $X_n$, every placement of the other $S-X_n$ hits among the first $n-1$ positions is equally likely, and $J=S-X_n$.
If $X_n=0$, then $J\hat p_1$ counts the adjacent pairs of hits among the first $n-1$ positions; for $n\ge 3$ each of the $n-2$ pairs of adjacent positions there holds two hits with probability $S(S-1)/((n-1)(n-2))$, so $\E[J\hat p_1\mid S,X_n]=S(S-1)/(n-1)$, which also holds at $n=2$, where $S\le 1$ and there is no pair.
If $X_n=1$, the same count for the $S-1$ other hits gives $(S-1)(S-2)/(n-1)$, and the pair $(n-1,n)$ adds $\E[X_{n-1}\mid S,X_n]=(S-1)/(n-1)$, so $\E[J\hat p_1\mid S,X_n]=(S-1)^2/(n-1)$.
In both cases $J$ is fixed by $S$ and $X_n$, so $\E[\hat p_1\mid S,X_n]=(S-1)/(n-1)$ on $\{J\ge 1\}$, an event determined by $S$ and $X_n$.
On $\{J=0\}=\{X_1=\cdots=X_{n-1}=0\}$ the value $S-1=X_n-1$ is $-1$ exactly when all $n$ flips are misses, so
\[
  \E[\hat p_1\ind\{J\ge 1\}]=\frac{\E[S-1]-\E[(S-1)\ind\{J=0\}]}{n-1}=\frac{n/2-1+2^{-n}}{n-1}
\]
Dividing by $P(J\ge 1)=1-2^{1-n}$ and multiplying the numerator and the denominator by $2^n$ gives~(iii).

\emph{(iv)} Let $n=k+2$.
The only candidates are $k+1$, a streak position when $X_1=\cdots=X_k=1$, and $k+2$, a streak position when $X_2=\cdots=X_{k+1}=1$.
So $J\ge 1$ in exactly three disjoint cases, each of probability $2^{-(k+1)}$ and each determined by $X_1,\dots,X_{k+1}$.
If $X_1=\cdots=X_{k+1}=1$, both are streak positions and $\hat p_k=(1+X_{k+2})/2$, with mean $\tfrac34$.
If $X_1=\cdots=X_k=1$ and $X_{k+1}=0$, only $k+1$ is, and $\hat p_k=X_{k+1}=0$.
If $X_1=0$ and $X_2=\cdots=X_{k+1}=1$, only $k+2$ is, and $\hat p_k=X_{k+2}$, with mean $\tfrac12$.
The flip $X_{k+2}$ is independent of each case.
The three cases are equally likely given $J\ge 1$, so $\E[\hat p_k]=\tfrac13\bigl(\tfrac34+0+\tfrac12\bigr)=\tfrac5{12}$.
\end{proof}

\subsection{Close games}

\begin{proof}[Proof of Corollary~\ref{cor:close-games}]\leavevmode\label{pf:close-games}%
Work under the law given $D_{t-1}=d$, put $V_t=X_t$ and $V_s=p$ for $s\neq t$, and let $\tau=t$ on $A$ and $\tau=\infty$ off $A$.
Given the steps up to $t$, the event $A$ has the probability $q_j(D_t)$, by the independence of the later steps.
So $\alpha_t(t)=q_j(D_t)$, with $D_t=d+1$ when $X_t=1$ and $D_t=d-1$ when $X_t=0$.
Parts~(ii) and~(iii) of Proposition~\ref{prop:report-covariance} give $\Cov(X_t,\alpha_t(t))=p(1-p)\big(q_j(d+1)-q_j(d-1)\big)$, and $P(\tau<\infty)=\E[\alpha_t(t)]=p\,q_j(d+1)+(1-p)\,q_j(d-1)$.
Part~(i) of that proposition, whose sum has the one term $t$, is~\eqref{eq:close-games}.

Let $p=\tfrac12$.
Then $q_j(-d)=q_j(d)$ by symmetry, so the right side of~\eqref{eq:close-games} changes sign with $d$.
Let $1\le d\le\delta$.
If $d+1+j\le\delta$, a lead that starts at $d+1$ or at $d-1$ cannot leave the band in $j$ steps, so both probabilities are one.
Now let $d+1+j>\delta$.
Let $Y$ be a walk with fair steps that starts at $d+1$, and let $Y'$ be its mirror image $2d-Y$ up to the first time at which $Y$ is at $d$, and equal to $Y$ from then on.
Then $Y'$ is a walk with fair steps that starts at $d-1$.
While $Y$ is above $d$ and at most $\delta$, its mirror image lies in $[2d-\delta,d)$, inside the band.
So $Y'$ stays in the band whenever $Y$ does, and $q_j(d-1)\ge q_j(d+1)$.
The inequality is strict: with positive probability $Y$ climbs in its first $\delta-d\le j$ steps to $\delta+1$, while $Y'$ falls to $2d-1-\delta>-\delta$ and stays in the band for the remaining steps.

For the limit, let $N_j(d,e)$ count the paths of $j$ steps of $\pm1$ from $d$ to $e$ inside the band, and put $r=p/(1-p)$.
Every such path has $e-d$ more steps up than down, so its probability is $(p(1-p))^{j/2}\,r^{(e-d)/2}$, and $q_j(d)=(p(1-p))^{j/2}\,r^{-d/2}\sum_e r^{e/2}N_j(d,e)$.
Since $p\,r^{-(d+1)/2}=(1-p)\,r^{-(d-1)/2}$, the sums for the step up and the step down have equal constants in front, which cancel, and
\[
  P(X_t=1\mid A,\,D_{t-1}=d)=\frac{p\,q_j(d+1)}{p\,q_j(d+1)+(1-p)\,q_j(d-1)}
  =\frac{\sum_e r^{e/2}N_j(d+1,e)}{\sum_e r^{e/2}\big(N_j(d+1,e)+N_j(d-1,e)\big)}
\]
Put $\varphi_m(d)=\sin\frac{\pi m(d+\delta+1)}{2\delta+2}$ and $\lambda_m=2\cos\frac{\pi m}{2\delta+2}$.
The matrix of single steps inside the band has the eigenvectors $\varphi_m$ with the eigenvalues $\lambda_m$, $m=1,\dots,2\delta+1$, so $N_j(d,e)=\frac1{\delta+1}\sum_m\lambda_m^j\,\varphi_m(d)\,\varphi_m(e)$, which also holds, as zero, at $d=\pm(\delta+1)$.
The terms $m=1$ and $m=2\delta+1$, whose eigenvalues are $\lambda_1$ and $-\lambda_1$, dominate the others.
They cancel where $j+d+e$ is odd, and elsewhere $N_j(d,e)=\lambda_1^j\big(\tfrac2{\delta+1}\varphi_1(d)\,\varphi_1(e)+o(1)\big)$.
The states $d+1$ and $d-1$ have the same parity, so the same states $e$ remain for both, and the common sum over $e$ cancels.
The limit is $\varphi_1(d+1)/(\varphi_1(d+1)+\varphi_1(d-1))$.
With $\varphi_1(d)=\cos\frac{\pi d}{2\delta+2}$, $a=\frac{\pi d}{2\delta+2}$ and $b=\frac{\pi}{2\delta+2}$ this is $\frac{\cos(a+b)}{2\cos a\cos b}=\tfrac12(1-\tan a\tan b)$.
\end{proof}

\end{document}